\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=-1\fi
\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem,graphicx}
\graphicspath{{./}{../figures/}}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\usepackage{needspace}
\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt

\hypersetup{
  pdftitle={Sharp Cutoff-Removal Stability Yields Iterated Boltzmann and Navier-Stokes-Fourier Limits for Very Soft Potentials},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Sphere}{\mathbb{S}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Kn}{\mathrm{Kn}}
\newcommand{\vbr}[1]{\langle #1 \rangle}
\newcommand{\impb}{\mathsf{b}}
\newcommand{\Rball}{\mathcal{L}}
\newcommand{\Bol}{\mathrm{Bol}}
\newcommand{\Gin}{\mathcal{G}_{\mathrm{in}}}
\newcommand{\Gout}{\mathcal{G}_{\mathrm{out}}}
\newcommand{\Bin}{\mathcal{B}_{\mathrm{in}}}
\newcommand{\Bout}{\mathcal{B}_{\mathrm{out}}}
\newcommand{\Qnc}{Q_{\mathrm{nc}}}
\newcommand{\Qncsym}{\widetilde{Q}_{\mathrm{nc}}}

\newcommand{\Res}{\mathrm{Res}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\divx}{\operatorname{div}_x}
\newcommand{\Leray}{\mathbb{P}_{\mathrm{L}}}
\newcommand{\Hhat}{\widehat{\mathcal{H}}}
\newcommand{\Bhat}{\widehat{\mathcal{B}}}
\newcommand{\Vzero}{V_0}

\title[Cutoff-removal stability and iterated Boltzmann--NSF limits ($1 < p \le 2$)]{Sharp Cutoff-Removal Stability Yields Iterated Boltzmann and Navier--Stokes--Fourier Limits for Very Soft Potentials}
\author{Dave Goel}
\subjclass[2020]{Primary 82C40; Secondary 35Q20, 76P05, 35Q30}
\keywords{non-cutoff Boltzmann equation, very soft potentials, inverse-power potentials, cutoff-removal stability, Landau limit, Boltzmann--Grad limit, incompressible Navier--Stokes--Fourier limit, declining-weight Sobolev space}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://github.com/david44hello/paper_very_soft_inverse_power_newton/tree/v1}{January 4, 2027, 09:30 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/FGLST.ZSPPK}{mathpreprints.org/FGLST.ZSPPK}
\end{center}
\vspace{0.2\baselineskip}

\begin{abstract}
Motivated by Hilbert's sixth problem (1900), we study repulsive very soft inverse-power potentials $|q|^{-p}$ ($1 < p \le 2$) under plain shifted range truncations $(|q|^{-p} - R^{-p})_+$. Our main self-contained PDE result proves a weighted $L^\infty$ cutoff-removal stability bound at the grazing-tail rate $O(R^{2 - 2p})$ with zero velocity derivatives on the truncated solution, plus a pointwise Born-regime Landau expansion confirming sharpness whenever the initial Landau operator is nonzero. Building on unweighted whole-space near-Maxwellian theory, we also construct uniform-in-Knudsen nonnegative classical solutions on $\R^3$ in a declining-weight Sobolev space, supplying uniform Gaussian-weighted $C^2_v$ bounds and weighted Burnett duality for the incompressible Navier--Stokes--Fourier limit. Combining these PDE theorems with the fixed-range Boltzmann--Grad preprint of Deng--Jiang--Wu (\texttt{arXiv:2611.20208}) yields iterated diagonal limits ($\eps \to 0$ at fixed $R$, then $R \to \infty$) to the near-Maxwellian Boltzmann and incompressible Navier--Stokes--Fourier equations, together with a conditional regular-lifespan Boltzmann corollary.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/FGLST.ZSPPK}{mathpreprints.org/FGLST.ZSPPK} and \href{https://github.com/david44hello/paper_very_soft_inverse_power_newton/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-04 09:30 UTC} --- v1: \href{https://github.com/david44hello/paper_very_soft_inverse_power_newton/tree/v1}{GitHub}
\item \textbf{2027-01-04, 21:25 UTC} --- v2: \href{https://github.com/david44hello/paper_very_soft_inverse_power_newton/tree/v2}{GitHub}
\end{itemize}}
\footnotetext[2]{\raggedright \fontsize{6.6}{7.8}\selectfont\mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\fontsize{6.6}{7.8}\selectfont}Lean source link (when available): \url{https://github.com/david44hello/paper_very_soft_inverse_power_newton/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and main results}\label{sec:intro}

\subsection{Background, motivation for range truncation, and prior work}

\begin{figure}[t!]
\centering
\includegraphics[width=0.90\textwidth]{fig1_hilbert6_landscape.pdf}
\caption{Kinetic PDE and microscopic limits for repulsive inverse-power potentials $|q|^{-p}$ across $s_p = 1/p \in [0, 1]$ (endpoints schematic; horizontal divider separates kinetic PDE below from microscopic particle limits above). (a)~Before this paper: peer-reviewed kinetic PDE theory for cutoff (Golse--Saint-Raymond, GSR~\cite{GolseSaintRaymond2004}) and non-cutoff potentials (Alexandre--Morimoto--Ukai--Xu--Yang, AMUXY~\cite{AMUXY2012Soft}; Gressman--Strain, GS~\cite{GressmanStrain2011}; Strain~\cite{Strain2012}; Duan--Liu, DL~\cite{DuanLiu2013}; Jiang--Xu--Zhao, JXZ~\cite{JXZ2018}; He--Zhou~\cite{HeZhou2022}; Cao--Carrapatoso, CC~\cite{CaoCarrapatoso2026}; Xu--Zhou--Li, XZL~\cite{XuZhouLi2026}), short-time and linearized particle limits (Lanford~\cite{Lanford1975}, King~\cite{King1975}, Le~Bihan~\cite{LeBihan2026}), and recent hard-sphere, finite-range, or companion preprints (Deng--Hani--Ma, DHM~\cite{DHM2024,DHM2025}; Deng--Jiang--Wu, DJW~\cite{DJW2026}; OpenAI~\cite{OpenAI2026}; $p > 2$~\cite{Goel2027NonCutoff}; Coulomb~\cite{Goel2027Coulomb}). (b)~This paper ($1 < p \le 2$, plain shifted truncation $\phi_R$): unconditional $O(R^{2-2p})$ cutoff-removal stability, Born--Landau sharpness, and declining-weight $C^2_v$ closure (Theorem~\ref{thm:cutoff-stability}, Propositions~\ref{prop:born-sharpness}, \ref{prop:dilation-modulation}, \ref{prop:nsf-regularity}); iterated diagonal near-Maxwellian and Navier--Stokes--Fourier (NSF) limits via~\cite{DJW2026} (Theorems~\ref{thm:global-maxwellian}--\ref{thm:nsf-newton}); and conditional general-data Corollary~\ref{thm:noncutoff-newton} (dashed).}
\label{fig:hilbert6-landscape}
\end{figure}

\begin{figure}[t!]
\centering
\includegraphics[width=0.86\textwidth]{fig2_exponents_and_rates.pdf}
\caption{(a)~Cross-section exponents $\gamma_p = 1 - 4/p$, $2 s_p = 2/p$, and $\gamma_p + 2 s_p = 1 - 2/p$ for $\phi_\infty(\xi) = \xi^{-p}$ on $p \in (1, 6]$. Below $p = 2$ ($s_p = 1/2$), the fractional order $2 s_p$ enters $[1, 2)$ and $\gamma_p + 2 s_p$ becomes nonpositive. (b)~Cutoff-removal stability factor on log-log axes: the first-order $C^1_v$ rate $R^{2 - p}$ of~\cite{Goel2027NonCutoff} stalls at $1$ for $p = 2$ and diverges for $1 < p < 2$, whereas the second-order $C^2_v$ rate $R^{2 - 2p}$ of Theorem~\ref{thm:cutoff-stability} (matching the grazing-tail exponent $\epsilon^{2 - 2s_p}$ of He--Zhou~\cite{HeZhou2022} under $\epsilon \sim R^{-p}$, in weighted $L^\infty_{2\gamma_0 + \delta_0/4}$) decays algebraically for every $p \in (1, 2]$.}
\label{fig:exponents-rates}
\end{figure}

In his 1900 Paris address~\cite[pp.~272--274]{Hilbert1900}, Hilbert asked in his sixth problem for a rigorous derivation of continuum fluid mechanics from particle dynamics via Boltzmann's kinetic theory. Real monatomic gases interact not as hard spheres, but through infinite-range repulsive inverse-power potentials
\begin{equation}\label{eq:inverse-power}
\Phi_\infty(q) = \phi_\infty(|q|) = |q|^{-p}, \qquad p > 1,
\end{equation}
which Maxwell~\cite{Maxwell1867} introduced to compute viscosity and thermal conductivity from binary collisions. Removing Grad's~\cite{Grad1963} angular cutoff and deriving fluid limits from long-range potentials has long been a central open problem in kinetic theory~\cite{GSRT2013,SaintRaymond2009,Villani2002}.

For finite-range potentials, Lanford~\cite{Lanford1975} proved the short-time Boltzmann--Grad limit for hard spheres, followed by short-time derivations for short-range repulsive potentials~\cite{GSRT2013,King1975,PSS2014}. In a breakthrough, Deng, Hani, and Ma~\cite{DHM2024,DHM2025} derived the Boltzmann equation for hard spheres on arbitrary regular lifespans $[0, T]$ and deduced the compressible Euler and incompressible Navier--Stokes--Fourier limits from Newton's laws. Recently, Deng, Jiang, and Wu~\cite{DJW2026} extended this arbitrary-lifespan derivation (with an explicit $\eps^{\theta_{\mathrm{DJW}}}$ convergence rate up to growing marginal orders $k \le |\log\eps|$) to finite-range repulsive radial potentials satisfying~\cite[Assumptions~1.5--1.7]{DJW2026}, while OpenAI~\cite{OpenAI2026} established the Boltzmann--Grad limit on arbitrary regular kinetic intervals for fixed marginal orders $k \ge 1$ (without a rate) under general finite-range Ruelle-stable radial $C^2(\R^3 \setminus \{0\})$ potentials.

\paragraph{Motivation for range truncation and cross-section exponents.}
Why truncate $\Phi_\infty(q) = |q|^{-p}$ for $1 < p \le 2$? Under the Boltzmann--Grad Newtonian dynamics~\eqref{eq:newton-intro} with activity $\mu = \eps^{-2}$ and spatial density $\rho(x)$, the averaged mean-field acceleration under the \emph{untruncated} potential scales as~\cite{DesvillettesPulvirenti1999,NVW2021,Spohn1991}
\begin{equation}\label{eq:mean-field-untrunc}
-\nabla_x\,\eps^{-2}\!\int_{\R^3} \rho(y)\,\Phi_\infty\!\left(\frac{x - y}{\eps}\right)\dd y
= -\eps^{p - 2}\,\nabla_x\!\int_{\R^3} \frac{\rho(y)}{|x - y|^p}\dd y.
\end{equation}
Thus $p = 2$ is the \emph{mean-field threshold}: for $p > 2$ the prefactor $\eps^{p - 2}$ vanishes, at $p = 2$ it is $O(1)$ (producing a Vlasov-type force term), and for $1 < p < 2$ it diverges as $\eps^{p - 2} \to \infty$ (while in an infinite positive-density gas $\sum_j |X_i - X_j|^{-p - 1}$ diverges for all $p \le 2$). Under a range-truncated potential $\Phi_R(q) = \phi_R(|q|)$ (such as $\phi_R(\xi) = (\xi^{-p} - R^{-p})_+$, with $\|\Phi_R\|_{L^1(\R^3)} = \frac{4\pi p}{3(3 - p)} R^{3 - p}$), the averaged acceleration instead scales as
\begin{equation}\label{eq:mean-field-trunc}
-\nabla_x\,\eps^{-2}\!\int_{\R^3} \rho(y)\,\Phi_R\!\left(\frac{x - y}{\eps}\right)\dd y
\simeq -\eps\,\|\Phi_R\|_{L^1(\R^3)}\,\nabla_x\rho(x)
\asymp -\eps R^{3 - p}\,\nabla_x\rho(x),
\end{equation}
which vanishes as $\eps \downarrow 0$ if and only if $R \ll \eps^{-1/(3 - p)}$ (a condition strictly stronger than vanishing physical range $R\eps \to 0$ whenever $1 < p < 2$, and coinciding with $R\eps \to 0$ at $p = 2$). This scaling motivates truncating the potential at a slowly diverging range $R$: our microscopic results (Corollary~\ref{thm:noncutoff-newton} and Theorems~\ref{thm:global-maxwellian}--\ref{thm:nsf-newton}) do \emph{not} cross the untruncated mean-field threshold or reach $\eps^{-1/(3 - p)}$, but instead take the \emph{iterated limit} ($\eps \to 0$ at fixed $R$ via~\cite{DJW2026}, followed by $R \to \infty$) written in diagonal form along an implicit threshold $0 < \eps \le \eps_*(R)$ satisfying $R^3 \eps \to 0$ (and $R_m^3 \eps_m / \Kn_m^2 \to 0$ in the diffusive scaling of Theorem~\ref{thm:nsf-newton}; see Figure~\ref{fig:hilbert6-landscape}).

At the binary-scattering level, three-dimensional scattering under~\eqref{eq:inverse-power} yields the exact product cross-section (Proposition~\ref{prop:product-kernel})
\begin{equation}\label{eq:Bp-intro}
B_p(|v - v_*|, \cos\theta) = |v - v_*|^{\gamma_p}\, b_p(\cos\theta), \qquad
\gamma_p := 1 - \frac{4}{p}, \qquad s_p := \frac{1}{p},
\end{equation}
with $b_p(\cos\theta)\sin\theta \asymp \theta^{-1 - 2 s_p}$ as $\theta \downarrow 0$. In the \emph{very soft range} $1 < p \le 2$ (Figure~\ref{fig:exponents-rates}(a)),
\begin{equation}\label{eq:very-soft-params}
s_p = \frac{1}{p} \in \left[\frac{1}{2},\, 1\right), \qquad
\gamma_p = 1 - \frac{4}{p} \in (-3, -1], \qquad
\gamma_p + 2 s_p = 1 - \frac{2}{p} \in (-1, 0].
\end{equation}
Thus the first angular moment $\int_0^\pi \theta\, b_p(\cos\theta)\sin\theta\dd\theta$ diverges (while the second angular moment converges for $p > 1$, diverging logarithmically at the Coulomb endpoint $p = 1$), and collisional dissipation ceases to gain velocity weight ($\gamma_p + 2 s_p \le 0$). Azimuthal cancellation for $s \in [\frac{1}{2}, 1)$ is of course standard in non-cutoff Boltzmann PDE theory~\cite{ADVW2000,AMUXY2012Soft,GressmanStrain2011,JXZ2018}; what breaks down at $p = 2$ for microscopic cutoff removal is specifically the first-order weighted $C^1_v$ stability estimate $O(R^{2 - p})$ of~\cite{Goel2027NonCutoff} (Figure~\ref{fig:exponents-rates}(b)) together with fixed-weight $H^7_3$ and unweighted $L^2$ Burnett closures.

\paragraph{Prior microscopic and kinetic work.}
Earlier microscopic derivations for long-range potentials treated linearized dynamics~\cite{Ayi2017,DesvillettesPulvirenti1999,LeBihan2026} (with~\cite{DesvillettesPulvirenti1999} requiring $p > 2$ so $\eps^{p - 2} \to 0$) or, for nonlinear truncated interactions, treated $p > 2$~\cite{Goel2027NonCutoff,Goel2027Euler} and the Debye-screened Coulomb endpoint $p = 1$~\cite{Goel2027Coulomb}; at the operator level, Jiang and Liu~\cite{JiangLiu2019} proved weak convergence of finite-range operators to the non-cutoff Boltzmann collision operator.

On the kinetic PDE side, cutoff-to-non-cutoff approximation has been studied extensively for \emph{angular} cutoffs $\theta \sim \epsilon$: He and Zhou~\cite[Theorem~1.3(3)]{HeZhou2022} proved global near-equilibrium convergence on $\mathbb{T}^3$ at the grazing-tail rate $O(\epsilon^{2 - 2 s})$ for moderately soft potentials (see also~\cite{HeJiangZhou2020,HeYaoZhou2021} for very soft and long-range cutoff approximations and~\cite{HeZhou2018} for spatially homogeneous hard-potential Landau corrections). Under the two-body correspondence $\epsilon \sim R^{-p}$ with $s_p = 1/p$, the exponent $2 - 2 p$ in Theorem~\ref{thm:cutoff-stability} is precisely this grazing-tail exponent $\epsilon^{2 - 2 s_p}$. What Section~\ref{sec:cutoff-stability} adds is a \emph{non-perturbative weighted-$L^\infty$ stability estimate} for a \emph{physical potential-range} truncation $\phi_R(\xi) = (\xi^{-p} - R^{-p})_+$ placing \emph{zero velocity derivatives on the truncated solution $g_R$}, together with the pointwise Born-regime Landau expansion identifying the exact leading constant (Proposition~\ref{prop:born-sharpness}).

For near-Maxwellian global theory and hydrodynamic limits of non-cutoff soft potentials (following the cutoff NSF limit of~\cite{GolseSaintRaymond2004,SaintRaymond2009} and foundational non-cutoff work~\cite{ADVW2000,AMUXY2011Hard,AMUXY2011Qual,AMUXY2012Soft,Arsenio2012}):
\begin{itemize}[leftmargin=2em]
\item At fixed Knudsen number $\Kn = 1$, declining-weight classical solutions were constructed on $\mathbb{T}^3$ by Gressman and Strain~\cite[Theorems~1.1--1.2]{GressmanStrain2011} (step $2|s + \gamma/2|$ for $\gamma + 2 s < 0$, step $1$ for $\gamma + 2 s \ge 0$), on $\R^3$ by Strain~\cite[Theorems~1.1--1.2]{Strain2012} (pure Boltzmann, full soft range, with $L^2_v L^1_x$ decay) and Duan--Liu~\cite[Theorem~1.1]{DuanLiu2013} (Vlasov--Poisson--Boltzmann for $-3 < \gamma < -2 s$, $\frac{1}{2} \le s < 1$), and unweighted $H^N_x L^2_v$ solutions on $\R^3$ by Alexandre--Morimoto--Ukai--Xu--Yang~\cite[Theorem~1.4]{AMUXY2012Soft}.
\item Uniformly in $\Kn \in (0, 1]$ on $\R^3$, Jiang--Xu--Zhao~\cite[Theorems~1.1--1.2]{JXZ2018} established unweighted $H^N_x L^2_v$ global solutions and the incompressible NSF limit; Cao--Carrapatoso~\cite[Theorems~2.1(2) and~2.3]{CaoCarrapatoso2026} constructed global mild solutions and NSF convergence for well-prepared data across all $p \in (1, 2]$ in Fourier-based polynomial-weight spaces without velocity derivatives; and Xu--Zhou--Li~\cite[Theorems~1.1--1.3]{XuZhouLi2026} established declining-weight classical solutions (unit step at $p = 2$) and the diffusive limit for two-species Vlasov--Poisson--Boltzmann (reducing at $f_+ = f_-$ to $2 Q(F, F)$) under negative-Sobolev initial data $\Lambda^{-\varrho} f_0 \in L^2$ ($1 < \varrho < \frac{3}{2}$).
\end{itemize}
Because the microscopic localization bridge requires nonnegative classical $C^1_{t,x,v}$ solutions with uniform-in-$\Kn$ Gaussian-weighted $C^2_v$ control---which mild derivative-free solutions~\cite{CaoCarrapatoso2026} do not provide, and which~\cite{XuZhouLi2026} obtains under negative-Sobolev initial data while only sketching local nonnegativity---Section~\ref{sec:nsf} upgrades the unweighted solutions of~\cite{AMUXY2012Soft,JXZ2018} directly without negative-Sobolev or $L^1_x$ assumptions, using a single non-degenerate integer weight $\vbr{v}^{10 - |\beta|}$ across all $1 < p \le 2$, momentum-modulated dilation transfer (Proposition~\ref{prop:dilation-modulation}), explicit local nonnegative existence (Lemma~\ref{lem:local-H7-nonneg}), and weighted Burnett duality.

\paragraph{Relation to~\cite{Goel2027NonCutoff} ($p > 2$).}
This paper follows the broad truncation--rescaling--localization roadmap of~\cite{Goel2027NonCutoff}, adapting its outgoing-frame diffeomorphism, attainment-free Gr\"onwall argument, and fixed-$R$ continuation (Lemmas~\ref{lem:outgoing-diffeo}--\ref{lem:energy-transfer}, Theorem~\ref{thm:gronwall-perturbed}, Theorem~\ref{thm:cutoff-res}, Proposition~\ref{prop:localization}, Appendix~\ref{app:fixedR}); every adapted lemma is proved in full here, and no proof relies on any companion preprint~\cite{Goel2027Coulomb,Goel2027NonCutoff,Goel2027Euler}. The new analytical core consists of the derivative-free second-order $O(R^{2 - 2p})$ cutoff-removal stability and pointwise Born-regime Landau sharpness for plain shifted truncation (Section~\ref{sec:cutoff-stability}) together with the uniform-in-$\Kn$ declining-weight $\R^3$ regularity bridge, momentum-modulated dilation transfer, and weighted Burnett duality (Section~\ref{sec:nsf} and Appendices~\ref{app:tools}--\ref{app:local-max}).

\subsection{Plain shifted range truncation, collision operators, and particle dynamics}

To connect the infinite-range inverse-power potential $\phi_\infty(\xi) = \xi^{-p}$ with the finite-range Boltzmann--Grad theorem of Deng--Jiang--Wu~\cite{DJW2026}, we use the canonical plain shifted range truncation at radius $R \ge 1$.

\begin{definition}[Plain shifted range truncation]\label{def:cutoff}
Fix $p \in (1, 2]$ and range parameter $R \ge 1$. Define the unit-range profile $g_{\mathrm{plain}}(t) := (t^{-p} - 1)_+$ ($t > 0$) and the truncated radial pair potential
\begin{equation}\label{eq:phiR-def}
\phi_R(\xi) := (\xi^{-p} - R^{-p})_+ = R^{-p} g_{\mathrm{plain}}\!\left(\frac{\xi}{R}\right) \quad (\xi > 0), \qquad \Phi_R(q) := \phi_R(|q|) \quad (q \in \R^3 \setminus \{0\}).
\end{equation}
\end{definition}

Notice that $\Phi_R$ preserves $-\nabla\Phi_R(q) = p|q|^{-p - 2} q$ on $0 < |q| < R$, vanishes for $|q| \ge R$, and is continuous on $\R^3 \setminus \{0\}$ and $C^2$ on $\{0 < |q| < R\}$. Its unit-range rescaling $\tilde\Phi_R(q) := \phi_R(R |q|) = R^{-p}(|q|^{-p} - 1)_+$ satisfies~\cite[Assumptions~1.5--1.7]{DJW2026} for every $p > 1$ and $R \ge 1$ (verified in Subsection~\ref{subsec:rescaling}), via the nonvanishing boundary-slope branch $\tilde\phi_R'(1^-) = -p R^{-p} < 0$. See Remark~\ref{rem:c2-plateau} for $C^2$ plateau cutoffs.

\paragraph{Collision operators and function spaces.}
For relative velocity $z = v - v_* \in \R^3 \setminus \{0\}$, set $r := |z|$, $\hat z := z/r$, $\eta := 4/r^2$, and let $\Sphere^1_{\hat z} := \{\omega \in \Sphere^2 : \omega \perp \hat z\}$ carry the unit-circle arc-length measure $\dd\varphi(\omega)$ of total mass $2\pi$. For any impact parameter $b = \impb\omega \in z^\perp \setminus \{0\}$ ($\impb = |b| > 0$, $\omega \in \Sphere^1_{\hat z}$), two-body scattering under $\phi_R$ ($R \in [1, \infty]$) deflects the relative velocity by the scattering angle $\theta_R = \theta_R(\impb, \eta) \in [0, \pi)$ in the plane spanned by $\hat z$ and $\omega$, yielding the post-collisional velocities
\begin{equation}\label{eq:post-coll-vel}
\begin{aligned}
z'_R &:= r\big(\cos\theta_R\,\hat z + \sin\theta_R\,\omega\big), \\
v'_R &:= \frac{v + v_*}{2} + \frac{1}{2} z'_R = v + \Delta(z; \theta_R, \omega), \qquad
v'_{*,R} := \frac{v + v_*}{2} - \frac{1}{2} z'_R = v_* - \Delta(z; \theta_R, \omega),
\end{aligned}
\end{equation}
where $\Delta(z; \theta, \omega) := \frac{r}{2}\big(\sin\theta\,\omega - (1 - \cos\theta)\hat z\big)$ and $\theta_R(\impb, \eta) = 0$ for $\impb \ge R$. The truncated Boltzmann collision operator at range $R \in [1, \infty)$ is
\begin{equation}\label{eq:QR-def}
Q_R(f, g)(v) := \int_{\R^3} \int_{\substack{b \in (v - v_*)^\perp \\ |b| < R}} |v - v_*|\,\Big(f(v'_R)\, g(v'_{*,R}) - f(v)\, g(v_*)\Big)\dd^2 b \dd v_*.
\end{equation}
For the untruncated inverse-power potential $\phi_\infty(\xi) = \xi^{-p}$ ($1 < p \le 2$), the non-cutoff Boltzmann collision operator $\Qnc(f, g)$ is defined in the azimuthal-first principal-value sense (established in Lemma~\ref{lem:Qnc-bilinear} for weighted $C^2_v$ functions):
\begin{equation}\label{eq:Qnc-def}
\begin{aligned}
\Qnc(f, g)(v)
&:= \int_{\R^3} \lim_{R' \to \infty} \int_{\substack{b \in (v - v_*)^\perp \\ |b| < R'}} |v - v_*|\,\Big(f(v'_\infty)\, g(v'_{*, \infty}) - f(v)\, g(v_*)\Big)\dd^2 b \dd v_* \\
&= \int_{\R^3} |v - v_*|^{\gamma_p} \lim_{\theta_0 \downarrow 0} \int_{\theta_0}^\pi b_p(\cos\theta)\sin\theta \\
&\qquad \times \left(\int_{\Sphere^1_{\hat z}} \Big(f(v')\, g(v'_*) - f(v)\, g(v_*)\Big)\dd\varphi(\omega)\right)\dd\theta \dd v_*,
\end{aligned}
\end{equation}
where $v' = v + \Delta(z; \theta, \omega)$ and $v'_* = v_* - \Delta(z; \theta, \omega)$. Here $Q_R(f, g)$ and $\Qnc(f, g)$ evaluate $(f(v'), g(v'_*))$, whereas the hemisphere-folded operator $\Qncsym(f, g)$ of Proposition~\ref{prop:product-kernel}(iii) (used in Sections~\ref{subsec:localization-bridge}--\ref{sec:nsf} to match~\cite{AMUXY2012Soft,JXZ2018}) evaluates $(f(v'_*), g(v'))$; the two agree identically on diagonals and symmetric sums.

For $\gamma > 0$ and functions on $\R^3 \times \R^3$ (or $\R^3_v$), we introduce the Gaussian-weighted norms
\begin{equation}\label{eq:weighted-norms}
\begin{aligned}
\|f\|_{\infty, \gamma} &:= \sup_{x, v \in \R^3} e^{\gamma |v|^2} |f(x, v)|, \\
\|f\|_{C^2_{v, \gamma}} &:= \sum_{|\alpha| \le 2} \|\partial_v^\alpha f\|_{\infty, \gamma}, \\
\|f\|_{\Bol_\gamma} &:= \sum_{k \in \Z^3} \sup_{|x - k| \le \sqrt{3},\; v \in \R^3} e^{\gamma |v|^2} |f(x, v)|.
\end{aligned}
\end{equation}
Finiteness of $\|f\|_{C^2_{v, \gamma}}$ includes that $f(x, \cdot) \in C^2(\R^3_v)$ for every $x$.

\paragraph{Microscopic Newtonian dynamics and grand-canonical ensemble.}
Fix $\eps > 0$ and $R \ge 1$. On the $N$-particle phase space $D_N := \{z_N = (X_1, v_1, \dots, X_N, v_N) \in (\R^3 \times \R^3)^N : X_i \neq X_j\ \forall i \neq j\}$, consider the deterministic three-dimensional Hamiltonian system with rescaled truncated potential $\Phi_R$:
\begin{equation}\label{eq:newton-intro}
\frac{\dd X_i}{\dd t} = v_i, \qquad \frac{\dd v_i}{\dd t} = -\frac{1}{\eps} \sum_{j \neq i} (\nabla \Phi_R)\!\left(\frac{X_i - X_j}{\eps}\right), \qquad 1 \le i \le N.
\end{equation}
Given a nonnegative probability density $f_0 \in L^1(\R^3 \times \R^3)$ ($\iint f_0\dd x\dd v = 1$), let
\[
D_N^{R\eps} := \big\{z_N \in (\R^3 \times \R^3)^N : |X_i - X_j| \ge R\eps \ \text{for all } i \neq j\big\}
\]
be the non-overlapping initial configuration domain. Under general activity $\mu > 0$ (specializing to the unmodified Boltzmann--Grad activity $\mu = \eps^{-2}$ in Corollary~\ref{thm:noncutoff-newton}), the grand-canonical initial law on $\bigsqcup_{N \ge 0} D_N^{R\eps}$ has $N$-particle symmetric density
\begin{equation}\label{eq:gc-law}
\begin{aligned}
\frac{1}{N!} W_{0, N}^{\eps, R}(z_N) &:= \frac{1}{\mathcal{Z}^{\eps, R}} \frac{\mu^N}{N!} \prod_{j = 1}^N f_0(z_j)\, \mathbf{1}_{D_N^{R\eps}}(z_N), \\
\mathcal{Z}^{\eps, R} &:= 1 + \sum_{N = 1}^\infty \frac{\mu^N}{N!} \int_{(\R^3 \times \R^3)^N} \prod_{j = 1}^N f_0(z_j)\, \mathbf{1}_{D_N^{R\eps}}(z_N)\dd z_N.
\end{aligned}
\end{equation}
Pushing $W_{0, N}^{\eps, R}$ forward by the measure-preserving flow of~\eqref{eq:newton-intro} gives the time-$t$ densities $W_N^{\eps, R}(t, z_N)$ (defined up to a Lebesgue null set as in~\cite[Proposition~1.2]{DJW2026}), and the activity-normalized $k$-particle factorial correlation functions are defined for each integer $k \ge 1$ by
\begin{equation}\label{eq:factorial-marginal}
F_k^{\eps, R}(t, z_k) := \mu^{-k} \sum_{n = 0}^\infty \frac{1}{n!} \int_{(\R^3 \times \R^3)^n} W_{k + n}^{\eps, R}(t, z_{k + n})\dd z_{k + 1}\cdots \dd z_{k + n}
\end{equation}
(reducing to $\eps^{2k} \sum_{n = 0}^\infty \frac{1}{n!} \int W_{k + n}^{\eps, R}\dd z_{k + 1}\cdots \dd z_{k + n}$ when $\mu = \eps^{-2}$). Below, $z_k = (z_1, \dots, z_k)$ with $z_j = (X_j, v_j)$, $f^{\otimes k}(z_1, \dots, z_k) := \prod_{j=1}^k f(z_j)$, $\Prob$ and $\E$ denote probability and expectation under~\eqref{eq:gc-law}, $N$ is the random particle count, and $z_i(t) = (X_i(t), v_i(t))$ is the state of particle $i$ at time $t$.

\subsection{Statements of the main results}

We separate our unconditional kinetic PDE results (the self-contained cutoff-removal and Born--Landau sharpness bounds of Theorem~\ref{thm:cutoff-stability} and Proposition~\ref{prop:born-sharpness}, and the declining-weight regularity upgrade of Proposition~\ref{prop:nsf-regularity}, which builds on~\cite{AMUXY2012Soft,JXZ2018} without microscopic input) from our iterated microscopic corollaries (Corollary~\ref{thm:noncutoff-newton} and Theorems~\ref{thm:global-maxwellian}--\ref{thm:nsf-newton}), which combine these PDE theorems with Deng--Jiang--Wu~\cite[Theorem~1.8]{DJW2026} at each fixed range $R$. Proposition~\ref{prop:born-sharpness} proves pointwise in $v$ that $Q_R(f, f) - \Qnc(f, f)$ has leading term $-\frac{\pi}{2} c_{\mathrm{plain}}(p) R^{2 - 2p} Q_{\mathrm{Landau}}(f, f)$ (with an explicit constant $c_{\mathrm{plain}}(p) > 0$ defined in~\eqref{eq:c-plain-def}) and deduces sharpness of $R^{2 - 2p}$ whenever $Q_{\mathrm{Landau}}(f_0, f_0) \not\equiv 0$.

\begin{theorem}[Quantitative $O(R^{2 - 2p})$ cutoff-removal stability for $1 < p \le 2$]\label{thm:cutoff-stability}
Fix $p \in (1, 2]$, the plain shifted truncation $\phi_R(\xi) = (\xi^{-p} - R^{-p})_+$ of Definition~\ref{def:cutoff}, and parameters $\gamma_0, \delta_0, T > 0$. Let $f \in C^1([0, T] \times \R^3 \times \R^3)$ be a nonnegative classical solution of the non-cutoff Boltzmann equation
\begin{equation}\label{eq:noncutoff-intro}
(\partial_t + v \cdot \nabla_x) f = \Qnc(f, f) \quad \text{on } [0, T] \times \R^3 \times \R^3, \qquad f|_{t = 0} = f_0,
\end{equation}
satisfying the uniform weighted $C^2_v$ bound
\begin{equation}\label{eq:f-C2-bound}
\sup_{t \in [0, T]} \|f(t)\|_{C^2_{v, 2\gamma_0 + \delta_0}} \le M_f < \infty, \qquad \|\nabla_x f_0\|_{\infty, 2\gamma_0} < \infty.
\end{equation}
Then there exist constants $R_1 = R_1(p, \gamma_0, \delta_0, T, M_f) \ge 1$ and $C_{\mathrm{stab}} = C_{\mathrm{stab}}(p, \gamma_0, \delta_0, T, M_f) < \infty$ such that for every $R \ge R_1$:
\begin{enumerate}[label=(\roman*)]
\item The truncated Boltzmann Cauchy problem
\begin{equation}\label{eq:R-boltzmann}
(\partial_t + v \cdot \nabla_x) g_R = Q_R(g_R, g_R) \quad \text{on } [0, T] \times \R^3 \times \R^3, \qquad g_R|_{t = 0} = f_0,
\end{equation}
admits a nonnegative classical solution $g_R \in C^1([0, T] \times \R^3 \times \R^3)$, unique in the Gaussian-bounded classical class $\sup_{t \in [0, T]} \|g_R(t)\|_{\infty, 2\gamma_0} < \infty$, obeying $\sup_{t \in [0, T]} \|g_R(t)\|_{\infty, 2\gamma_0 + \delta_0/4} \le 2 M_f$.
\item The quantitative cutoff-removal error satisfies
\begin{equation}\label{eq:cutoff-rate}
\sup_{t \in [0, T]} \|g_R(t) - f(t)\|_{\infty, 2\gamma_0 + \delta_0/4} \le C_{\mathrm{stab}}\, R^{2 - 2p}.
\end{equation}
\item If in addition $\iint_{\R^3 \times \R^3} f(t, x, v)\dd x\dd v = 1$ for all $t \in [0, T]$ and $\|f_0\|_{\Bol_{2\gamma_0}} < \infty$, then each $g_R$ conserves total mass and kinetic energy on $[0, T]$ and satisfies
\begin{equation}\label{eq:cutoff-L1}
\lim_{R \to \infty} \sup_{t \in [0, T]} \|g_R(t) - f(t)\|_{L^1(\R^3 \times \R^3)} = 0.
\end{equation}
\end{enumerate}
\end{theorem}

Combining Theorem~\ref{thm:cutoff-stability} with an $R$-rescaling to Deng--Jiang--Wu~\cite[Theorem~1.8]{DJW2026} immediately yields a conditional iterated regular-lifespan Boltzmann limit (note that no active-collision solution is currently known to satisfy the finite-mass Gaussian-weighted PDE hypotheses below for $1 < p \le 2$; see Remark~\ref{rem:scope}(1)).

\begin{corollary}[Conditional regular-lifespan iterated Boltzmann limit]\label{thm:noncutoff-newton}
Under the hypotheses of Theorem~\ref{thm:cutoff-stability}(iii), assume additionally $\|\nabla_x f_0\|_{\Bol_{2\gamma_0}} < \infty$, and let $R_1 \ge 1$ and $g_R$ be as in Theorem~\ref{thm:cutoff-stability}. Assuming~\cite[Theorem~1.8]{DJW2026} at each fixed $R \ge R_1$, there exists an implicit threshold function $\eps_* : [R_1, \infty) \to (0, 1)$ obeying $R^3 \eps_*(R) \to 0$ as $R \to \infty$ such that for the grand-canonical Newtonian dynamics~\eqref{eq:newton-intro}--\eqref{eq:factorial-marginal} under activity $\mu = \eps^{-2}$, along every diagonal limit $(\eps, R) \to (0, \infty)$ with $0 < \eps \le \eps_*(R)$:
\begin{enumerate}[label=(\roman*)]
\item For every fixed integer $k \ge 1$, and more generally along any sequence $1 \le k \le K(\eps, R) \le |\log\eps|$ obeying $K(\eps, R) \sup_{t \in [0, T]} \|g_R(t) - f(t)\|_{L^1(\R^3 \times \R^3)} \to 0$,
\[
\lim_{\substack{(\eps, R) \to (0, \infty) \\ 0 < \eps \le \eps_*(R)}} \sup_{t \in [0, T]} \big\| F_k^{\eps, R}(t) - f(t)^{\otimes k} \big\|_{L^1((\R^3 \times \R^3)^k)} = 0.
\]
\item For every bounded measurable $a : \R^3 \times \R^3 \to \R$ and every $\delta > 0$,
\[
\lim_{\substack{(\eps, R) \to (0, \infty) \\ 0 < \eps \le \eps_*(R)}} \sup_{t \in [0, T]} \Prob\!\left(\left|\eps^2 \sum_{i = 1}^N a\big(X_i(t), v_i(t)\big) - \iint_{\R^3 \times \R^3} a(x, v)\, f(t, x, v)\dd x\dd v\right| > \delta\right) = 0.
\]
\end{enumerate}
\end{corollary}

Our next two theorems remove the a priori PDE hypothesis for near-Maxwellian data on $\R^3$ via Proposition~\ref{prop:nsf-regularity} and expanding-ball localization (Proposition~\ref{prop:localization}), again combining our PDE theorems with~\cite[Theorem~1.8]{DJW2026} at each fixed range $R$. Let
\[
M(v) := (2\pi)^{-3/2} e^{-|v|^2/2}, \qquad
M[\rho, u, \vartheta](v) := \frac{\rho}{(2\pi \vartheta)^{3/2}} \exp\!\left(-\frac{|v - u|^2}{2 \vartheta}\right),
\]
let $\zeta_{\Rball}(x) := \zeta(x/\Rball)$ ($\Rball \ge 1$) be a smooth radial spatial cutoff with $0 \le \zeta \le 1$, $\zeta \equiv 1$ on $B_1$, and $\zeta \equiv 0$ outside $B_2$, and set (with $W_m(v) := \vbr{v}^m$)
\[
\|h\|_{\Hhat^7_{10}(\R^6)}^2 := \sum_{|\alpha| + |\beta| \le 7} \big\|W_{10 - |\beta|}\, \partial_x^\alpha \partial_v^\beta h\big\|_{L^2(\R^6)}^2.
\]
Recall also from~\cite[Theorem~1.2]{AMUXY2011Qual} the uniqueness class $\widetilde{\mathcal{E}}^{2 s_p}([0, T] \times \R^6) := \{f \in C([0, T]; \mathcal{D}'(\R^6)) : \exists\,\rho > 0\ \text{s.t.}\ e^{\rho\vbr{v}^2} f \in L^\infty([0, T] \times \R^3_x; H^{2 s_p}(\R^3_v))\}$.

\begin{theorem}[Global near-Maxwellian iterated Boltzmann limit on $\R^3$ for $1 < p \le 2$]\label{thm:global-maxwellian}
Fix $p \in (1, 2]$ and $\phi_R(\xi) = (\xi^{-p} - R^{-p})_+$. There exists $\eps_0 = \eps_0(p) > 0$ such that for every initial perturbation $g_0 \in H^8(\R^3_x; L^2(\R^3_v)) \cap \Hhat^7_{10}(\R^6)$ obeying $\|g_0\|_{H^8(\R^3_x; L^2(\R^3_v))} + \|g_0\|_{\Hhat^7_{10}(\R^6)} \le \eps_0$ and $f_0 := M + M^{1/2} g_0 \ge 0$:
\begin{enumerate}[label=(\roman*)]
\item The non-cutoff Boltzmann equation~\eqref{eq:noncutoff-intro} admits a global nonnegative classical solution $f = M + M^{1/2} g \in C^1([0, \infty) \times \R^3 \times \R^3)$ (unique on every finite $[0, T]$ in $\widetilde{\mathcal{E}}^{2 s_p}([0, T] \times \R^6)$) with $\sup_{t \ge 0}(\|g(t)\|_{H^8_x L^2_v} + \|g(t)\|_{\Hhat^7_{10}}) < \infty$.
\item Assuming~\cite[Theorem~1.8]{DJW2026} at each fixed range $R_m$, there exist thresholds $\Rball_*(m)$, $R_*(m, \Rball)$, and $\eps_*(m, \Rball, R) > 0$ such that along any strictly monotone diagonal sequence $(\Rball_m, R_m, \eps_m)_{m \ge 1}$ obeying $\Rball_m \ge \Rball_*(m)$, $R_m \ge R_*(m, \Rball_m)$, and $0 < \eps_m \le \eps_*(m, \Rball_m, R_m)$ (with $\Rball_m \uparrow \infty$, $R_m \uparrow \infty$, $\eps_m \downarrow 0$, and $R_m^3 \eps_m \to 0$), for the Newtonian dynamics~\eqref{eq:newton-intro}--\eqref{eq:factorial-marginal} started from $M_{\Rball_m}^{-1} \zeta_{\Rball_m} f_0$ ($M_{\Rball_m} := \iint \zeta_{\Rball_m} f_0\dd x\dd v > 0$) with activity $\mu_m = M_{\Rball_m} \eps_m^{-2}$ and cutoff $R_m$, for every $T > 0$, every compact $K \subset \R^3$, and every fixed $k \ge 1$,
\[
\lim_{m \to \infty} \sup_{t \in [0, T]} \big\| M_{\Rball_m}^k F_k^{\eps_m, R_m}(t) - f(t)^{\otimes k} \big\|_{L^1((K \times \R^3)^k)} = 0,
\]
and for every $a \in C^\infty_c(\R^3 \times \R^3; \R)$ and every $\delta > 0$,
\[
\lim_{m \to \infty} \sup_{t \in [0, T]} \Prob\!\left(\left|\eps_m^2 \sum_{i = 1}^N a\big(X_i(t), v_i(t)\big) - \iint_{\R^3 \times \R^3} a(x, v)\, f(t, x, v)\dd x\dd v\right| > \delta\right) = 0.
\]
\end{enumerate}
\end{theorem}

Finally, passing to the diffusive scaling $t_{\mathrm{kin}} = \Kn^{-1} t$ as $\Kn \downarrow 0$ yields the iterated incompressible Navier--Stokes--Fourier limit for truncated very soft potentials. Let $L_p h := -M^{-1/2}(\Qnc(M, M^{1/2} h) + \Qnc(M^{1/2} h, M))$ be the linearized collision operator, $\mathcal{H}_p^\perp$ the orthogonal complement of $\ker L_p = \operatorname{span}\{M^{1/2}, v_i M^{1/2}, |v|^2 M^{1/2}\}$ in the dissipation space $\mathcal{H}_p$ of Section~\ref{sec:nsf}, $A_{ij}(v) := v_i v_j - \frac{|v|^2}{3}\delta_{ij}$ and $B_i(v) := v_i(\frac{|v|^2}{2} - \frac{5}{2})$ the Burnett tensors, and $\hat A_{ij} M^{1/2}, \hat B_i M^{1/2} \in \mathcal{H}_p^\perp$ the unique Lax--Milgram inverses solving $L_p(\hat A_{ij} M^{1/2}) = A_{ij} M^{1/2}$ and $L_p(\hat B_i M^{1/2}) = B_i M^{1/2}$ in $(\mathcal{H}_p^\perp)^*$ (Proposition~\ref{prop:nsf-regularity}(2)), defining the positive viscosity and thermal diffusivity
\begin{equation}\label{eq:intro-nu-kappa}
\nu_p := \frac{1}{10} \sum_{i, j = 1}^3 \int_{\R^3} A_{ij}(v)\,\hat A_{ij}(v)\, M(v)\dd v > 0, \qquad
\kappa_p := \frac{2}{15} \sum_{i = 1}^3 \int_{\R^3} B_i(v)\,\hat B_i(v)\, M(v)\dd v > 0.
\end{equation}
Denote by $\Leray$ the Helmholtz--Leray projection onto divergence-free vector fields on $\R^3$.

\begin{theorem}[Iterated incompressible Navier--Stokes--Fourier limit for truncated very soft potentials]\label{thm:nsf-newton}
Fix $p \in (1, 2]$ and $\phi_R(\xi) = (\xi^{-p} - R^{-p})_+$. There exists $\delta_1 = \delta_1(p) > 0$ such that for every initial datum $(\rho_0, u_0, \vartheta_0) \in H^8(\R^3; \R \times \R^3 \times \R)$ obeying $\|(\rho_0, u_0, \vartheta_0)\|_{H^8(\R^3)} \le \delta_1$:
\begin{itemize}[leftmargin=2em]
\item The incompressible Navier--Stokes--Fourier system with transport coefficients~\eqref{eq:intro-nu-kappa},
\begin{equation}\label{eq:nsf-intro}
\begin{cases}
\partial_t u + (u \cdot \nabla_x) u + \nabla_x \pi = \nu_p \Delta_x u, & \divx u = 0, \\
\partial_t \vartheta + (u \cdot \nabla_x) \vartheta = \kappa_p \Delta_x \vartheta, & \rho + \vartheta = 0,
\end{cases}
\qquad (u, \vartheta)\big|_{t = 0} = \left(\Leray u_0,\; \frac{3}{5}\vartheta_0 - \frac{2}{5}\rho_0\right),
\end{equation}
admits a unique global classical solution $(u, \vartheta) \in C([0, \infty); H^7(\R^3)) \cap L^\infty([0, \infty); H^8(\R^3))$.
\item Assuming~\cite[Theorem~1.8]{DJW2026} at each fixed range $R_m$, there exist thresholds $\Rball_*(m, \Kn)$, $R_*(m, \Kn, \Rball)$, and $\eps_*(m, \Kn, \Rball, R) > 0$ such that along any strictly monotone diagonal sequence $(\Kn_m, \Rball_m, R_m, \eps_m)_{m \ge 1}$ obeying $\Kn_m \downarrow 0$, $\Rball_m \ge \Rball_*(m, \Kn_m)$, $R_m \ge R_*(m, \Kn_m, \Rball_m)$, and $0 < \eps_m \le \eps_*(m, \Kn_m, \Rball_m, R_m)$ (with $\Rball_m \uparrow \infty$, $R_m \uparrow \infty$, $\eps_m \downarrow 0$, and $R_m^3 \eps_m / \Kn_m^2 \to 0$), for the Newtonian dynamics~\eqref{eq:newton-intro}--\eqref{eq:factorial-marginal} started from the localized local-Maxwellian probability density $M_m^{-1} \zeta_{\Rball_m} M[1 + \Kn_m \rho_0,\, \Kn_m u_0,\, 1 + \Kn_m \vartheta_0]$ ($M_m := \iint \zeta_{\Rball_m} M[1 + \Kn_m \rho_0,\, \Kn_m u_0,\, 1 + \Kn_m \vartheta_0]\dd x\dd v > 0$) with activity $\mu_m = M_m/(\Kn_m \eps_m^2)$ and cutoff $R_m$, letting $F_1^{(m)}(t) := M_m F_1^{\eps_m, R_m}(\Kn_m^{-1} t)$ and $G_1^{(m)}(t) := \Kn_m^{-1}(F_1^{(m)}(t) - M)$, for every finite $T > 0$, every divergence-free $\varphi \in C^\infty_c(\R^3; \R^3)$, and every $\psi \in C^\infty_c(\R^3; \R)$:
\begin{equation}\label{eq:thm-nsf-moments}
\begin{aligned}
\lim_{m \to \infty} \sup_{t \in [0, T]} \left|\iint_{\R^3 \times \R^3} \big(\varphi(x) \cdot v\big)\, G_1^{(m)}(t, x, v)\dd x\dd v - \int_{\R^3} \varphi(x) \cdot u(t, x)\dd x\right| &= 0, \\
\lim_{m \to \infty} \sup_{t \in [0, T]} \left|\iint_{\R^3 \times \R^3} \psi(x)\!\left(\frac{|v|^2}{5} - 1\right) G_1^{(m)}(t, x, v)\dd x\dd v - \int_{\R^3} \psi(x)\,\vartheta(t, x)\dd x\right| &= 0.
\end{aligned}
\end{equation}
Moreover, for $a \in \{\varphi(x) \cdot v,\; \psi(x)(\frac{|v|^2}{5} - 1)\}$ and corresponding macroscopic target $\bar I(t) \in \{\int \varphi \cdot u(t)\dd x,\; \int \psi\,\vartheta(t)\dd x\}$, the centered rescaled empirical fluid observable
\[
\mathcal{O}_m(t, a) := \frac{1}{\Kn_m}\!\left(\Kn_m \eps_m^2 \sum_{i = 1}^N a\big(z_i(\Kn_m^{-1} t)\big) - \iint_{\R^3 \times \R^3} a\, M\dd z\right)
\]
satisfies
\begin{equation}\label{eq:thm-nsf-empirical}
\lim_{m \to \infty} \sup_{t \in [0, T]} \E\Big[\big|\mathcal{O}_m(t, a) - \bar I(t)\big|\Big] = 0
\end{equation}
(and hence $\lim_{m \to \infty} \sup_{t \in [0, T]} \Prob(|\mathcal{O}_m(t, a) - \bar I(t)| > \delta) = 0$ for every $\delta > 0$).
\end{itemize}
\end{theorem}

\begin{remark}[Non-vacuity, hidden exponential scaling, implicit thresholds, and scope]\label{rem:scope}
Four structural points clarify the hypotheses and scaling of Theorem~\ref{thm:cutoff-stability} through Theorem~\ref{thm:nsf-newton}:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Non-vacuity of Theorem~\ref{thm:cutoff-stability} vs.\ conditionality of Corollary~\ref{thm:noncutoff-newton}:} Because parts~(i)--(ii) of Theorem~\ref{thm:cutoff-stability} require no finite spatial mass, they apply both to the spatially inhomogeneous near-Maxwellian solutions of Theorem~\ref{thm:global-maxwellian}(i) and Proposition~\ref{prop:nsf-regularity}(1) (which already furnish spatially inhomogeneous active-collision examples populating Proposition~\ref{prop:born-sharpness}(ii) for every small non-Maxwellian datum $g_0 \in H^8_x L^2_v \cap \Hhat^7_{10}$) and to spatially homogeneous solutions $f(t, v)$ ($\nabla_x f \equiv 0$, so $\|\nabla_x f_0\|_{\infty, 2\gamma_0} = 0$, furnished by the $x$-independent sector of~\cite[Theorems~1.1--1.2]{GressmanStrain2011}). By contrast, for $1 < p \le 2$, large-data existence theories---even spatially homogeneously---propagate polynomial velocity moments~\cite{HST2020,HST2025,HW2022} rather than a fixed uniform Gaussian upper bound~\eqref{eq:f-C2-bound} (Gaussian-weighted local existence on $\R^3$ is known for $0 < s < \frac{1}{2}$~\cite{AMUXY2010} and near vacuum for $\gamma + 2 s > 0$~\cite{Chaturvedi2021}). Thus while travelling Maxwellians $c\,e^{-a|v|^2 - b|x - tv|^2}$ satisfy Corollary~\ref{thm:noncutoff-newton} trivially ($\Qnc \equiv 0$), \emph{no active-collision solution is currently known to satisfy the finite-mass Gaussian-weighted hypotheses of Corollary~\ref{thm:noncutoff-newton} for $1 < p \le 2$}. This is why the expanding-ball localization of Theorems~\ref{thm:global-maxwellian}--\ref{thm:nsf-newton} is essential.
\item \emph{Exponential cutoff growth and excluded-volume scaling in Theorem~\ref{thm:nsf-newton}:} Under $R_m^3 \eps_m / \Kn_m^2 \to 0$ at particle density $\sim (\Kn_m \eps_m^2)^{-1}$, the physical range $R_m \eps_m \to 0$, the excluded-volume fraction $R_m^3 \eps_m / \Kn_m \to 0$, and the accumulated mean-field velocity drift $\Kn_m^{-1} \eps_m R_m^{3 - p} \ll \Kn_m$ (incorporating the interior density-gradient scaling $|\nabla_x \rho| = O(\Kn_m)$, which cancels the $\Kn_m^{-1}$ activity factor) all vanish. Moreover, local equilibrium chaos $\sup_{t \in [0, T]} \|M_m^k F_k^{\eps_m, R_m}(\Kn_m^{-1} t) - M^{\otimes k}\|_{L^1((K \times \R^3)^k)} \to 0$ follows immediately from $F^{\Kn_m} = M + O(\Kn_m)$ and~\eqref{eq:nsf-diag-gm}--\eqref{eq:nsf-diag-Fk}. However, because Proposition~\ref{prop:localization}(2) applies the non-perturbative Gr\"onwall bound of Theorem~\ref{thm:gronwall-perturbed} with $\omega = \Kn^{-1}$ on $[0, T/\Kn]$ where $M_F \asymp \|M\|_{C^2_{v, 2\gamma_0 + \delta_0}} = O(1)$ does not vanish near equilibrium, its stability constant grows as $C(\Kn, T) \asymp \exp(c_0 T/\Kn^2)$, so our method requires the diagonal cutoff radius in Theorem~\ref{thm:nsf-newton} to obey the exponential lower bound $R_m \gtrsim (m/\Kn_m)^{\frac{1}{2p - 2}} \exp\!\big(\frac{c_0 m}{(2p - 2)\Kn_m^2}\big)$ (and correspondingly smaller $\eps_m$). Replacing this exponential requirement by a polynomial relation such as $R_m^{2 - 2p} \ll \Kn_m$ would require an $R$-uniform coercivity and hypocoercive dissipation theory for the linearized \emph{potential-range} truncated operator on $\R^3_x$ uniformly in $\Kn \in (0, 1]$ (analogous to~\cite{HeZhou2022} for angular cutoffs on $\mathbb{T}^3$ at $\Kn = 1$), paired with a weighted-$L^\infty$ transfer compatible with the localized finite-mass data required by~\cite{DJW2026}.
\item \emph{Role of sharpness, implicit threshold $\eps_*(R)$, and alternative fixed-$R$ input~\cite{OpenAI2026}:} Qualitative convergence $g_R \to f$ on $[0, T]$ (with uniform Gaussian bounds) would already suffice for the iterated diagonal limits of Corollary~\ref{thm:noncutoff-newton} and Theorems~\ref{thm:global-maxwellian}--\ref{thm:nsf-newton}; the sharp $O(R^{2 - 2p})$ rate of Theorem~\ref{thm:cutoff-stability} and Proposition~\ref{prop:born-sharpness} is a quantitative kinetic PDE result rather than a logical prerequisite for diagonalization. Under the $R$-rescaling to~\cite[Theorem~1.8]{DJW2026} (Subsection~\ref{subsec:rescaling}), the rescaled inputs satisfy $A \lesssim R^3 M_f$, $B_0 \lesssim R^4 (\|f_0\|_{\Bol_{2\gamma_0}} + \|\nabla_x f_0\|_{\Bol_{2\gamma_0}})$, horizon $T/R$, and boundary slope $-p R^{-p} \to 0$; because the dependence on the 15-level constant hierarchy $(C_1^*, \dots, C_{15}^*)$ of~\cite[Definition~1.11]{DJW2026} and the vanishing boundary slope in~\cite[Appendix~A]{DJW2026} is not tracked explicitly there, extracting an explicit rate $R(\eps) \to \infty$ would require reopening~\cite{DJW2026}. Plain shifted truncation is chosen because it satisfies~\cite[Assumptions~1.5--1.7]{DJW2026} via $\tilde\phi_R'(1^-) = -p R^{-p} < 0$, yielding both growing marginal orders $k \le |\log\eps|$ and an $\eps^{\theta_{\mathrm{DJW}}}$ rate. For fixed $k \ge 1$ (without a rate), OpenAI~\cite[Theorem~A]{OpenAI2026} provides an alternative fixed-$R$ input under any finite-range Ruelle-stable radial $C^2(\R^3 \setminus \{0\})$ cutoff (requiring no radial convexity; e.g., a $C^2$ plateau cutoff supported in $[0, 2]$ for every $p \in (1, 2]$, Remark~\ref{rem:c2-plateau}).
\item \emph{Scope boundaries:} We do not treat global near-vacuum flows (where $\gamma_p + 2 s_p \le 0$ prevents dispersive control of collision growth) or the compressible Euler limit for $1 < p \le 2$ (treated for $p > 2$ in~\cite{Goel2027Euler}). As $p \downarrow 1$, although plain shifted truncation avoids the $\Lambda_p > p/(p - 1) \to \infty$ support blow-up of $C^2$ plateau cutoffs obeying the radial convexity condition~\cite[Assumption~1.6]{DJW2026} (Remark~\ref{rem:c2-plateau}), $C_{\mathrm{stab}}$ in Theorem~\ref{thm:cutoff-stability} blows up through $(2p - 2)^{-1}$ from $\int \impb^{1 - 2p}\dd\impb$, reflecting the transition to the grazing-collision Landau equation at $p = 1$~\cite{Goel2027Coulomb}.
\end{enumerate}
\end{remark}

\paragraph{Organization.}
Section~\ref{sec:idea} outlines the proof mechanisms. Section~\ref{sec:scattering} sets up two-body scattering and $\phi_R$, Section~\ref{sec:cutoff-stability} proves Theorem~\ref{thm:cutoff-stability} and Born-regime Landau sharpness (Proposition~\ref{prop:born-sharpness}), Section~\ref{sec:newton-derivation} establishes fixed-$R$ continuation, rescaling to~\cite{DJW2026}, and expanding-ball localization (Corollary~\ref{thm:noncutoff-newton}, Theorem~\ref{thm:global-maxwellian}), Section~\ref{sec:nsf} proves the uniform-in-$\Kn$ declining-weight closure and Theorem~\ref{thm:nsf-newton}, and Section~\ref{sec:discussion} lists open problems. Supporting proofs appear in Appendices~\ref{app:scattering}--\ref{app:local-max}.

\section{Idea of the proof}\label{sec:idea}

Three analytical mechanisms drive the paper.

\emph{1. Derivative-free $O(R^{2 - 2p})$ stability and Born--Landau sharpness (Sections~\ref{sec:scattering}--\ref{sec:cutoff-stability}).}
Higher velocity derivatives of the truncated solution $g_R$ grow as $R \to \infty$, so the difference $h := g_R - f$ must be closed in weighted $L^\infty$ without differentiating $g_R$. Splitting the $w$-representation~\eqref{eq:theta-w-rep} at the moving breakpoint $w_c = \sqrt{1 - (\xi_{\min}/R)^2}$ preserves the grazing derivative bound $|\eta\partial_\eta\theta_R - \theta_R| \le 11\pi(\eta K_R)^2$ up to the cutoff edge $\impb \uparrow R$ (Lemma~\ref{lem:scattering-w}). Passing to the outgoing partner velocity $w = v'_{*, R}$ holds $g_R(w)$ fixed during azimuthal averaging: on $Q_R^+(h, g_R)$, modified Bessel averaging yields an $O(\theta_R^2) \lesssim \impb^{-2p}$ excess integrable with zero $|v|$-growth (Proposition~\ref{prop:Qhg}); on $Q_R(f, h)$, azimuthal integration cancels the linear Taylor term of $f(v'_R) - f(v)$ under weighted $C^2_v$ control on $f$ (Proposition~\ref{prop:Qfh}); and on $Q_R(f, f) - \Qnc(f, f)$, factoring $\lambda = 1 + \eta R^{-p}$ out of the radial radical proves the $O(R^{2 - 2p})$ consistency bound (Proposition~\ref{prop:consistency}), while the Born window $\impb = R\tilde b$ isolates the exact leading Landau term $-\frac{\pi}{2} c_{\mathrm{plain}}(p) R^{2 - 2p} Q_{\mathrm{Landau}}(f, f)$ with $c_{\mathrm{plain}}(p) > 0$ (Proposition~\ref{prop:born-sharpness}). An attainment-free characteristic Gr\"onwall comparison closes Theorem~\ref{thm:cutoff-stability}.

\emph{2. Uniform-in-$\Kn$ declining-weight $\Hhat^7_{10}$ closure and dilation transfer (Section~\ref{sec:nsf}).}
Upgrading the unweighted solutions of~\cite{AMUXY2012Soft,JXZ2018} to uniform-in-$\Kn$ classical $C^2_v$ bounds without negative-Sobolev hypotheses uses the single declining integer weight $W_{10 - |\beta|} = \vbr{v}^{10 - |\beta|}$ (step $1 > 2|s_p + \frac{\gamma_p}{2}|$ across all $1 < p \le 2$, avoiding degeneracy at $p = 2$). To bound the differentiated-Gaussian operators $T_{\partial_v^{\beta_3} M^{1/2}}$ directly from~\cite[Theorem~1.2 and Proposition~3.13]{AMUXY2012Soft}, Proposition~\ref{prop:dilation-modulation} dilates velocities by $c = \frac{1}{2}$ and uses momentum conservation $v_* = v'_* + v' - v$ to move Fourier modulations $e^{i\xi\cdot v_*}$ onto the three inputs. Because the Burnett inverses $\hat A_{ij} M^{1/2}, \hat B_i M^{1/2}$ lie in $\mathcal{H}_p^\perp \hookrightarrow L^2_{s_p + \gamma_p/2}$ rather than a priori in $L^2_v$, all hydrodynamic remainders close by weighted duality inside $\Hhat^7_{10}$ and $\Bhat^7_{10}$.

\emph{3. Expanding-ball localization and iterated diagonalization (Sections~\ref{sec:newton-derivation} and~\ref{subsec:proof-nsf-newton}).}
Multiplying near-Maxwellian solutions by $\zeta_{\Rball}(x)$ yields finite-mass profiles with vanishing localization residuals as $\Rball \to \infty$; rescaling $\phi_R$ to unit range feeds into~\cite[Theorem~1.8]{DJW2026} at each fixed $R$, and diagonalizing $(\Kn_m, \Rball_m, R_m, \eps_m)$ yields Corollary~\ref{thm:noncutoff-newton} and Theorems~\ref{thm:global-maxwellian}--\ref{thm:nsf-newton}.

\section{Two-body scattering geometry and plain shifted truncation}\label{sec:scattering}

In this section we derive the inverse-power product cross-section for $1 < p \le 2$, compare the plain shifted truncation $\phi_R(\xi) = (\xi^{-p} - R^{-p})_+$ with $C^2$ plateau cutoffs (Remark~\ref{rem:c2-plateau}), and establish the uniform scattering envelope, global outgoing-frame diffeomorphism with $O((\eta K_R)^3)$ Jacobian cancellation, and outgoing energy-transfer identity needed for Section~\ref{sec:cutoff-stability}.

\subsection{Product cross-section for inverse-power potentials (\texorpdfstring{$1 < p \le 2$}{1 < p <= 2})}

Consider two unit-mass particles interacting via a repulsive radial potential $\phi(\xi)$ ($\xi = |q| > 0$). In relative coordinates $q = x_1 - x_2$, $\ddot q = -2\nabla\Phi(q)$, so at incoming relative speed $r = |v - v_*| > 0$ and impact parameter $\impb > 0$, conservation of energy and angular momentum give
\[
\frac{(\dd\xi/\dd\tau)^2}{r^2} + \frac{\impb^2}{\xi^2} + \eta\,\phi(\xi) = 1, \qquad \eta := \frac{4}{r^2}.
\]
When $\phi$ is continuous, nonincreasing, unbounded at $0$, and satisfies $\lim_{\xi \to \infty} \phi(\xi) = 0$, the map $\xi \mapsto \impb^2 \xi^{-2} + \eta\phi(\xi)$ is strictly decreasing from $+\infty$ to $0$ on $(0, \infty)$ and attains $1$ at a unique closest-approach radius $\xi_{\min} = \xi_{\min}(\impb, \eta) \ge \impb$. The classical deflection angle $\theta(\impb, \eta) \in [0, \pi)$ is given by
\begin{equation}\label{eq:theta-formula}
\theta(\impb, \eta) = \pi - 2 \int_{\xi_{\min}}^\infty \frac{\impb\,\xi^{-2}\dd\xi}{\sqrt{1 - \impb^2\xi^{-2} - \eta\phi(\xi)}}.
\end{equation}

\begin{proposition}[Inverse-power product cross-section and folded operator]\label{prop:product-kernel}
Fix $p \in (1, 2]$ and $\phi_\infty(\xi) = \xi^{-p}$.
\begin{enumerate}[label=(\roman*)]
\item \emph{(Turning-point parametrization)} Writing $\zeta := \impb\,\eta^{-1/p} = \impb (r/2)^{2/p} \in (0, \infty)$, the deflection angle depends only on $\zeta$: $\theta_\infty(\impb, \eta) = \Theta_p(\zeta)$, where $\Theta_p : (0, \infty) \to (0, \pi)$ is a smooth strictly decreasing diffeomorphism parametrized by $\alpha := (\xi_{\min}/\impb)^2 - 1 \in (0, \infty)$ via
\begin{equation}\label{eq:alpha-param}
\zeta(\alpha) = \alpha^{-1/p}(1 + \alpha)^{\frac{1}{p} - \frac{1}{2}}, \qquad
\widehat\Theta_p(\alpha) := \Theta_p(\zeta(\alpha)) = \pi - 2\int_0^1 \frac{\dd u}{\sqrt{(1 - u^2) + \alpha(1 - u^p)}}.
\end{equation}
\item \emph{(Product kernel and endpoint asymptotics)} Changing variables from $b = \impb\omega \in z^\perp$ to $\sigma = \cos\theta\,\hat z + \sin\theta\,\omega \in \Sphere^2$ ($\dd\sigma = \sin\theta\dd\theta\dd\varphi(\omega)$) yields
\begin{equation}\label{eq:product-measure}
|v - v_*|\dd^2 b = B_p(|v - v_*|, \cos\theta)\dd\sigma, \qquad B_p(r, \cos\theta) = r^{\gamma_p}\, b_p(\cos\theta),
\end{equation}
where $\gamma_p = 1 - \frac{4}{p} \in (-3, -1]$, $s_p = \frac{1}{p} \in [\frac{1}{2}, 1)$, $\gamma_p + 2 s_p = 1 - \frac{2}{p} \in (-1, 0]$, and $b_p(\cos\theta) \in C^\infty((0, \pi); (0, \infty))$ satisfies the endpoint asymptotics
\begin{equation}\label{eq:bp-asymptotics}
\lim_{\theta \downarrow 0} \theta^{2 + 2 s_p} b_p(\cos\theta) = \frac{2^{4/p}}{p}\, c_p^{2/p}, \qquad
\lim_{\theta \uparrow \pi} b_p(\cos\theta) = \frac{2^{4/p}}{d_p^2},
\end{equation}
with explicit positive constants
\[
c_p := \frac{\sqrt{\pi}\,\Gamma\!\left(\frac{p + 1}{2}\right)}{\Gamma\!\left(\frac{p}{2}\right)}, \qquad
d_p := \frac{2\sqrt{\pi}\,\Gamma\!\left(1 + \frac{1}{p}\right)}{\Gamma\!\left(\frac{1}{2} + \frac{1}{p}\right)}.
\]
In particular, there exist constants $0 < c_{b, 1}(p) \le c_{b, 2}(p) < \infty$ such that
\begin{equation}\label{eq:bp-twosided}
c_{b, 1}(p)\,\theta^{-2 - 2 s_p} \le b_p(\cos\theta) \le c_{b, 2}(p)\,\theta^{-2 - 2 s_p} \qquad \text{for all } \theta \in (0, \pi).
\end{equation}
\item \emph{(Folded symmetrized kernel)} Define $b_p^{\mathrm{sym}}(\cos\theta) := \big(b_p(\cos\theta) + b_p(-\cos\theta)\big)\mathbf{1}_{(0, \pi/2]}(\theta)$, $\widetilde B_p(r, \cos\theta) := r^{\gamma_p} b_p^{\mathrm{sym}}(\cos\theta)$, and the star-first folded non-cutoff operator
\begin{equation}\label{eq:Qncsym-def}
\begin{aligned}
\Qncsym(f, g)(v) &:= \int_{\R^3} |v - v_*|^{\gamma_p} \lim_{\theta_0 \downarrow 0} \int_{\theta_0}^{\pi/2} b_p^{\mathrm{sym}}(\cos\theta)\sin\theta \\
&\qquad \times \left(\int_{\Sphere^1_{\hat z}} \Big(f(v'_*) g(v') - f(v_*) g(v)\Big)\dd\varphi(\omega)\right)\dd\theta \dd v_*.
\end{aligned}
\end{equation}
Then $b_p^{\mathrm{sym}}(\cos\theta)\sin\theta \asymp \theta^{-1 - 2 s_p}$ on $(0, \pi/2]$. Moreover, for all $f, g$ in the weighted $C^2_v$ class of Lemma~\ref{lem:Qnc-bilinear} (proved in Subsection~\ref{subsec:consistency} below),
\[
\Qnc(f, g) + \Qnc(g, f) = \Qncsym(f, g) + \Qncsym(g, f), \qquad\text{and in particular}\qquad \Qnc(f, f) = \Qncsym(f, f).
\]
\end{enumerate}
\end{proposition}

The turning-point calculation proving Proposition~\ref{prop:product-kernel} is recorded in Appendix~\ref{app:scattering}.

\begin{remark}[Comparison with $C^2$ plateau cutoffs,~\cite{DJW2026}, and~\cite{OpenAI2026}]\label{rem:c2-plateau}
\leavevmode
\begin{enumerate}[label=(\arabic*)]
\item \emph{Support radius and fixed-$R$ inputs:} Any $C^2$ plateau profile $g_p \in C^2((0, \infty))$ equal to $t^{-p}$ on $(0, 1]$ and supported on $[0, \Lambda_p]$ that satisfies the radial convexity condition $t g_p'' + 2 g_p' > 0$ on $(0, \Lambda_p)$ (the non-strict form of~\cite[Assumption~1.6]{DJW2026}) forces $h(t) := -t^2 g_p'(t)$ to decrease strictly from $h(1) = p$, whence $1 = \int_1^{\Lambda_p} t^{-2} h(t)\dd t < p(1 - \Lambda_p^{-1})$ and $\Lambda_p > \frac{p}{p - 1} \to \infty$ as $p \downarrow 1$. By contrast, \cite[Assumption~2.1]{OpenAI2026} requires only a radial, finite-range, $C^2(\R^3 \setminus \{0\})$ (with optional repulsive singularity at $0$), thermodynamically stable potential (no monotonicity or convexity), so a $C^2$ monotone plateau cutoff supported in $[0, 2]$ is admissible for every $p \in (1, 2]$ under~\cite[Theorem~A]{OpenAI2026} (yielding the fixed-$k$ iterated limits without a rate in $\eps$). Sections~\ref{sec:scattering}--\ref{sec:newton-derivation} adapt to any fixed $C^2$ monotone plateau cutoff supported in $[0, \Lambda_p]$ (replacing $R$ by $\Lambda_p R$, with envelope constant $C_K(g_p) = \sup_{t > 0} t^p \max(|g_p(t)|, t|g_p'(t)|, t^2|g_p''(t)|)$, no edge breakpoint $w_c$ in Lemma~\ref{lem:scattering-w}, and $\lambda \equiv 1$ in Proposition~\ref{prop:consistency}).
\item \emph{Sign change of the Born--Landau coefficient $c(g_p)$:} Whereas $c_{\mathrm{plain}}(p) > 0$ for all $p \in (1, 2]$ (Proposition~\ref{prop:born-sharpness}), the leading coefficient $c(g) := \int_0^\infty (\Theta_\infty(b)^2 - \Theta_g(b)^2) b\dd b$ (with $\Theta_g(b) := 2 b \int_b^\infty (-g'(t))(t^2 - b^2)^{-1/2}\dd t$) is strictly negative at $p = 2$ for \emph{every} compactly supported $C^1$ plateau cutoff $g$ (equal to $t^{-2}$ on $(0, 1]$ and $0$ on $[\Lambda, \infty)$): setting $\mu(t) := -g'(t) - 2 t^{-3} = (t^{-2} - g(t))' \in L^1([1, \infty))$ (vanishing on $(0, 1]$) gives $\int_1^\infty \mu(t)\dd t = [t^{-2} - g(t)]_1^\infty = 0$ and $\Theta_\mu(b) := \Theta_g(b) - \Theta_\infty(b) = 2 b \int_b^\infty \mu(t)(t^2 - b^2)^{-1/2}\dd t$; since $\Theta_\infty(b) = \pi b^{-2}$, Fubini's theorem (justified by $\int_0^\infty \int_b^\infty 2\pi |\mu(t)|(t^2 - b^2)^{-1/2}\dd t\dd b = \pi^2 \|\mu\|_{L^1([1, \infty))} < \infty$) yields $\int_0^\infty \Theta_\infty \Theta_\mu\, b\dd b = \pi^2 \int_1^\infty \mu(t)\dd t = 0$, whence
\[
c(g) = -2\int_0^\infty \Theta_\infty \Theta_\mu\, b\dd b - \int_0^\infty \Theta_\mu^2\, b\dd b = -\int_0^\infty \Theta_\mu(b)^2\, b\dd b \le -\int_\Lambda^\infty \pi^2 b^{-3}\dd b = -\frac{\pi^2}{2\Lambda^2} < 0.
\]
Conversely, along the continuous $C^2$ convex plateau family defined via $G(s) := g_p(1/s)$ ($s_0 = \Lambda_p^{-1} \in (0, 1)$, $L := 1 - s_0$, $\alpha(p) := 1 + \frac{4}{p - 1}$) by $G''(s) := p(p - 1)\, u^{\alpha(p)} + c_2(p)\, u(1 - u)^{\alpha(p)}$ ($u := \frac{s - s_0}{L} \in [0, 1]$, $G(s_0) = G'(s_0) = 0$), the matching equations $G(1) = 1$, $G'(1) = p$ reduce to $p\frac{\alpha + 1}{\alpha + 3} L - \frac{p(p - 1)}{\alpha + 1}(\frac{\alpha + 1}{\alpha + 3} - \frac{1}{\alpha + 2}) L^2 = 1$ (whose left-hand side at $L = 1$ exceeds $1 + \frac{p(3 - p)}{\alpha + 3} > 1$) and $\frac{c_2}{(\alpha + 1)(\alpha + 2)} = \frac{p}{L} - \frac{p(p - 1)}{\alpha + 1} > 0$, giving a unique $C^\infty$ pair $(L(p), c_2(p)) \in (0, 1) \times (0, \infty)$ and continuous $p \mapsto c(g_p)$ on $(1, 2]$. As $p \downarrow 1$, $L(p) = 1 - \frac{p - 1}{2} + O((p - 1)^2)$ gives $\Lambda_p \sim \frac{2}{p - 1}$ and outer tail $\int_{\Lambda_p}^\infty 4 c_p^2 b^{1 - 2p}\dd b = \frac{2 + o(1)}{p - 1}$, while $G'' > 0$ implies $0 \le -g_p'(t) \le p t^{-2}$ on $(1, \Lambda_p)$, giving $|\int_0^1 (\Theta_\infty^2 - \Theta_{g_p}^2) b\dd b| = O(1)$ and $\int_1^{\Lambda_p} \Theta_{g_p}^2 b\dd b \le 4 p^2 \log\Lambda_p = O(\log\frac{1}{p - 1})$. Thus $c(g_p) \to +\infty$ as $p \downarrow 1$ while $c(g_2) < 0$, so by the intermediate value theorem $c(g_{p_*}) = 0$ at some $p_* \in (1, 2)$.
\end{enumerate}
\end{remark}

\subsection{Uniform scattering envelope, outgoing diffeomorphism, and energy transfer}

Fix $p \in (1, 2]$ and the plain shifted truncation $\phi_R(\xi) = (\xi^{-p} - R^{-p})_+$ of Definition~\ref{def:cutoff}. For every $R \in [1, \infty]$ and $\impb > 0$, define the radial potential envelope
\begin{equation}\label{eq:KR-def}
K_R(\impb) := \sup_{\substack{\xi > \impb \\ \xi \neq R}} \max\!\Big\{|\phi_R(\xi)|,\; \xi|\phi_R'(\xi)|,\; \xi^2|\phi_R''(\xi)|\Big\}
\end{equation}
(where $\phi_\infty(\xi) = \xi^{-p}$). Notice that $K_R(\impb) = 0$ for $\impb \ge R$ when $R < \infty$.

\begin{lemma}[$w$-representation, uniform $K_R$ envelope, and $\eta$-derivative]\label{lem:scattering-w}
Let $p \in (1, 2]$, let $\phi_R(\xi) = (\xi^{-p} - R^{-p})_+$, and set $C_K := p(p + 1)$. Then for every $R \in [1, \infty]$ and every $\impb > 0$:
\begin{enumerate}[label=(\roman*)]
\item \emph{(Uniform envelope)} $K_R(\impb) \le C_K\,\impb^{-p}$ (with $K_R(\impb) = 0$ if $R < \infty$ and $\impb \ge R$).
\item \emph{(Nonnegative $w$-representation)} For every $\eta > 0$ with $0 < \impb < R$ (or $\impb > 0$ if $R = \infty$), letting $\xi_{\min} = \xi_{\min, R}(\impb, \eta) \in (\impb, R)$ be the unique root of $\impb^2\xi_{\min}^{-2} + \eta\phi_R(\xi_{\min}) = 1$ and $s := \impb/\xi_{\min} \in (0, 1)$, the deflection angle~\eqref{eq:theta-formula} admits the representation
\begin{equation}\label{eq:theta-w-rep}
\theta_R(\impb, \eta) = 2\int_0^1 \left(1 - \frac{1}{\sqrt{1 + D_R(\impb, \eta; w)}}\right)\frac{\dd w}{\sqrt{1 - w^2}},
\end{equation}
where
\begin{equation}\label{eq:DR-def}
D_R(\impb, \eta; w) := \frac{\eta}{s^2}\,\frac{\phi_R(\xi_{\min}) - \phi_R\!\big(\xi_{\min}/\sqrt{1 - w^2}\big)}{w^2} \ge 0 \qquad \forall w \in (0, 1).
\end{equation}
\item \emph{(Grazing bounds and linearity in $\eta$)} Whenever $\eta K_R(\impb) \le \frac{1}{2}$, one has $s^2 \in [\frac{1}{2}, 1]$, $\xi_{\min} \in [\impb, \sqrt{2}\,\impb]$, $0 \le D_R(\impb, \eta; w) \le 4\eta K_R(\impb)$ for all $w \in (0, 1)$, $(\impb, \eta) \mapsto \theta_R(\impb, \eta)$ is jointly $C^1$ on $\{0 < \impb < R,\, \eta K_R(\impb) \le \frac{1}{2}\}$, and
\begin{align}
0 \le \theta_R(\impb, \eta) &\le 2\pi\,\eta K_R(\impb), \label{eq:theta-grazing} \\
\big|\eta\,\partial_\eta \theta_R(\impb, \eta) - \theta_R(\impb, \eta)\big| &\le 11\pi\,(\eta K_R(\impb))^2. \label{eq:eta-deriv-cancel}
\end{align}
\end{enumerate}
\end{lemma}

The proof of Lemma~\ref{lem:scattering-w} is given in Appendix~\ref{app:scattering}.

We now construct the global outgoing-frame diffeomorphism used to handle $Q_R(h, g_R)$ (with zero velocity derivatives on $g_R$) and $Q_R(f, h)$ (with second-order azimuthal cancellation on $f$). Fix $v \in \R^3$, $R \ge 1$, and set $\eps_{\mathrm{gr}} := \frac{1}{60\pi}$ and
\begin{equation}\label{eq:rmin-def}
r_{\min}(\impb) := \sqrt{\frac{4 C_K}{\eps_{\mathrm{gr}}\,\impb^p}} \qquad (\impb > 0).
\end{equation}
For $(v_*, b)$ with $z = v - v_* \neq 0$, $r = |z|$, $\hat z = z/r$, $b = \impb\omega \in z^\perp \setminus \{0\}$, and $\theta_R = \theta_R(\impb, 4/r^2)$, recall from~\eqref{eq:post-coll-vel} the outgoing partner velocity $w := v'_{*,R} = v - u_*$, where
\begin{equation}\label{eq:ustar-eperp}
\begin{aligned}
u_* &:= v - v'_{*,R} = \frac{1}{2}(z + z'_R) = \rho\,\hat u_*, \qquad \rho := |u_*| = r\cos\frac{\theta_R}{2}, \\
\hat u_* &:= \cos\frac{\theta_R}{2}\,\hat z + \sin\frac{\theta_R}{2}\,\omega, \qquad
\hat e_\perp := -\sin\frac{\theta_R}{2}\,\hat z + \cos\frac{\theta_R}{2}\,\omega \in \Sphere^1_{\hat u_*}, \qquad
\tilde b := \impb\,\hat e_\perp \in u_*^\perp.
\end{aligned}
\end{equation}

\begin{lemma}[Global outgoing diffeomorphism and $O((\eta K_R)^3)$ Jacobian cancellation]\label{lem:outgoing-diffeo}
Fix $p \in (1, 2]$, the plain shifted truncation $\phi_R(\xi) = (\xi^{-p} - R^{-p})_+$, $R \ge 1$, and $v \in \R^3$. Define the incoming and outgoing grazing domains
\[
\mathcal{U}_{\mathrm{in}}(v) := \big\{(v_*, b) : 0 < |b| < R,\; b \perp (v - v_*),\; |v - v_*| > r_{\min}(|b|)\big\},
\]
\[
\mathcal{U}_{\mathrm{out}}(v) := \big\{(w, \tilde b) : 0 < |\tilde b| < R,\; \tilde b \perp (v - w),\; |v - w| > \rho_{\min}(|\tilde b|)\big\},
\]
where $\rho_{\min}(\impb) := r_{\min}(\impb)\cos\big(\frac{1}{2}\theta_R(\impb, 4/r_{\min}(\impb)^2)\big) \in [\frac{9}{10} r_{\min}(\impb), r_{\min}(\impb)]$. Then:
\begin{enumerate}[label=(\roman*)]
\item The map $\Psi_{R, v}(v_*, b) := (v'_{*,R}, \tilde b)$ defined by~\eqref{eq:ustar-eperp} is a $C^1$ bijection from $\mathcal{U}_{\mathrm{in}}(v)$ onto $\mathcal{U}_{\mathrm{out}}(v)$ preserving $\impb = |b| = |\tilde b|$, with $\rho = |v - w| \in [\frac{9}{10} r, r]$ and $\theta_R \in [0, \frac{1}{30}]$ everywhere on $\mathcal{U}_{\mathrm{in}}(v)$.
\item Under $\Psi_{R, v}$, the weighted collision measure transforms with Jacobian $\mathcal{J}_R(\rho, \impb) > 0$ depending only on $(\rho, \impb)$ (and independent of $\hat u_*$ and the azimuth $\hat e_\perp \in \Sphere^1_{\hat u_*}$):
\begin{equation}\label{eq:measure-transform}
|v - v_*|\dd^2 b \dd v_* = \mathcal{J}_R(\rho, \impb)\, |v - w|\dd^2\tilde b \dd w, \qquad
\mathcal{J}_R(\rho, \impb) = \left[\cos^4\frac{\theta_R}{2}\left(1 + \eta(\partial_\eta\theta_R)\tan\frac{\theta_R}{2}\right)\right]^{-1}.
\end{equation}
\item There exists a universal constant $C_{\mathrm{jac}} > 0$ (independent of $p, R, v$) such that everywhere on $\mathcal{U}_{\mathrm{out}}(v)$,
\begin{equation}\label{eq:jac-cancel}
\big|\mathcal{J}_R(\rho, \impb) - 1\big| \le C_{\mathrm{jac}}\, \big(\eta K_R(\impb)\big)^3 \le C_{\mathrm{jac}}\, (4 C_K)^3\, \rho^{-6}\,\impb^{-3p}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Fix $\impb \in (0, R)$. For every $r \ge r_{\min}(\impb)$, Lemma~\ref{lem:scattering-w}(i) gives $\eta K_R(\impb) \le \frac{4 C_K}{r^2 \impb^p} \le \eps_{\mathrm{gr}} = \frac{1}{60\pi} < \frac{1}{2}$, so Lemma~\ref{lem:scattering-w}(iii) yields $\theta_R \in [0, 2\pi\eps_{\mathrm{gr}}] = [0, \frac{1}{30}]$, $\cos(\theta_R/2) \in [\frac{9}{10}, 1]$, $\tan(\theta_R/2) \le \frac{1}{50}$, and $|\eta\partial_\eta\theta_R| \le 2\pi\eps_{\mathrm{gr}} + 11\pi\eps_{\mathrm{gr}}^2 \le \frac{1}{20}$. Differentiating $\rho(r; \impb) := r\cos(\theta_R(\impb, 4/r^2)/2)$ in $r$ (using $r\partial_r = -2\eta\partial_\eta$) gives
\begin{equation}\label{eq:drho-dr}
\partial_r \rho(r; \impb) = \cos\frac{\theta_R}{2}\left(1 + \eta(\partial_\eta\theta_R)\tan\frac{\theta_R}{2}\right) \ge \frac{9}{10}\left(1 - \frac{1}{1000}\right) > \frac{1}{2} > 0.
\end{equation}
Hence $r \mapsto \rho(r; \impb)$ is a strictly increasing $C^1$ diffeomorphism from $(r_{\min}(\impb), \infty)$ onto $(\rho_{\min}(\impb), \infty)$. At fixed $(r, \impb)$, the angle $\alpha = \frac{1}{2}\theta_R(\impb, 4/r^2)$ is fixed, and~\eqref{eq:ustar-eperp} sends the right-handed orthonormal frame $(\hat z, \omega, \hat z \times \omega) \in SO(3)$ to $(\hat u_*, \hat e_\perp, \hat u_* \times \hat e_\perp)$ by right-multiplication by a fixed rotation in the $(1, 2)$-plane. This is a bijection on $SO(3)$ preserving Haar measure $\dd\hat z\dd\varphi(\omega) = \dd\hat u_*\dd\tilde\varphi(\hat e_\perp)$. This proves~(i).

In spherical-cylindrical coordinates, $|v - v_*|\dd^2 b \dd v_* = r^3\dd r\cdot \impb\dd\impb\cdot\dd\hat z\dd\varphi(\omega)$ and $|v - w|\dd^2\tilde b \dd w = \rho^3\dd\rho\cdot \impb\dd\impb\cdot\dd\hat u_*\dd\tilde\varphi(\hat e_\perp)$. Dividing the two and substituting~\eqref{eq:drho-dr} gives~\eqref{eq:measure-transform}, proving~(ii).

For~(iii), write $\cos^4(\theta_R/2) = 1 - \frac{1}{2}\theta_R^2 + E_1$, $\tan(\theta_R/2) = \frac{1}{2}\theta_R + E_2$, and $\eta\partial_\eta\theta_R = \theta_R + E_3$. Since $\theta_R \in [0, \frac{1}{30}]$, elementary Taylor bounds give $|E_1| \le \frac{1}{6}\theta_R^4$ and $|E_2| \le \frac{1}{12}\theta_R^3$, while Lemma~\ref{lem:scattering-w}(iii) gives $\theta_R \le 2\pi\eta K_R(\impb)$ and $|E_3| \le 11\pi(\eta K_R(\impb))^2$. Expanding the denominator of~\eqref{eq:measure-transform}, the $O(\theta_R^2)$ terms cancel identically:
\begin{align*}
&\cos^4\frac{\theta_R}{2}\left(1 + \eta(\partial_\eta\theta_R)\tan\frac{\theta_R}{2}\right) - 1 \\
&\qquad = -\frac{\theta_R^4}{4} + E_1\left(1 + \eta(\partial_\eta\theta_R)\tan\frac{\theta_R}{2}\right) + \left(1 - \frac{\theta_R^2}{2}\right)\left(\theta_R E_2 + E_3\tan\frac{\theta_R}{2}\right).
\end{align*}
Every term on the right is bounded by $C(\eta K_R(\impb))^3$ for an absolute constant $C$. Since the denominator exceeds $\frac{1}{2}$ on $\mathcal{U}_{\mathrm{in}}(v)$ (and hence on $\mathcal{U}_{\mathrm{out}}(v) = \Psi_{R, v}(\mathcal{U}_{\mathrm{in}}(v))$) and $\eta = 4/r^2 \le 4/\rho^2$ (as $\rho \le r$), inverting gives~\eqref{eq:jac-cancel}.
\end{proof}

\begin{lemma}[Outgoing energy-transfer identity]\label{lem:energy-transfer}
In the outgoing coordinates $(w, \tilde b) = \Psi_{R, v}(v_*, b)$ of~\eqref{eq:ustar-eperp}, the post-collisional velocity shift $\hat v := v'_R - v$ satisfies
\begin{equation}\label{eq:vhat-id}
\hat v = v'_R - v = \rho\tan\frac{\theta_R}{2}\,\hat e_\perp \perp (v - w),
\end{equation}
and the kinetic energy of $v'_R$ satisfies the identity
\begin{equation}\label{eq:energy-transfer}
|v'_R|^2 - |v|^2 = 2\rho\tan\frac{\theta_R}{2}\,(w \cdot \hat e_\perp) + \rho^2\tan^2\frac{\theta_R}{2}.
\end{equation}
In particular, for every $\gamma > 0$ and every fixed $(w, \impb)$ in the range of $\Psi_{R, v}$, letting $w_\perp := w - (w \cdot \hat u_*)\hat u_*$, azimuthal averaging over $\hat e_\perp \in \Sphere^1_{\hat u_*}$ gives
\begin{equation}\label{eq:bessel-avg}
\frac{1}{2\pi}\int_{\Sphere^1_{\hat u_*}} e^{\gamma(|v|^2 - |v'_R|^2)}\dd\tilde\varphi(\hat e_\perp)
= e^{-\gamma\rho^2\tan^2(\theta_R/2)}\, I_0\!\left(2\gamma\rho|w_\perp|\tan\frac{\theta_R}{2}\right)
\le \exp\!\left(\gamma^2\rho^2|w|^2\tan^2\frac{\theta_R}{2}\right),
\end{equation}
where $I_0(X) := \frac{1}{2\pi}\int_0^{2\pi} e^{-X\cos\phi}\dd\phi = \sum_{m = 0}^\infty \frac{(X/2)^{2m}}{(m!)^2}$ is the modified Bessel function of order zero.
\end{lemma}

\begin{proof}
From~\eqref{eq:post-coll-vel} and~\eqref{eq:ustar-eperp},
\[
\hat v = -\frac{1}{2}(z - z'_R) = -r\sin\frac{\theta_R}{2}\left(\sin\frac{\theta_R}{2}\,\hat z - \cos\frac{\theta_R}{2}\,\omega\right) = r\sin\frac{\theta_R}{2}\,\hat e_\perp = \rho\tan\frac{\theta_R}{2}\,\hat e_\perp,
\]
which is orthogonal to $u_* = v - w = \rho\hat u_*$, proving~\eqref{eq:vhat-id}. Because $\hat e_\perp \perp (v - w)$, we have $v \cdot \hat e_\perp = w \cdot \hat e_\perp$, whence
\[
|v'_R|^2 - |v|^2 = 2 v \cdot \hat v + |\hat v|^2 = 2\rho\tan\frac{\theta_R}{2}\,(w \cdot \hat e_\perp) + \rho^2\tan^2\frac{\theta_R}{2},
\]
proving~\eqref{eq:energy-transfer}. Finally, writing $w \cdot \hat e_\perp = |w_\perp|\cos\tilde\varphi$ gives the equality in~\eqref{eq:bessel-avg}, and the elementary inequality $I_0(X) = \sum_{m = 0}^\infty \frac{(X^2/4)^m}{(m!)^2} \le \sum_{m = 0}^\infty \frac{(X^2/4)^m}{m!} = e^{X^2/4}$ together with $e^{-\gamma\rho^2\tan^2(\theta_R/2)} \le 1$ and $|w_\perp| \le |w|$ yields the inequality in~\eqref{eq:bessel-avg}.
\end{proof}

\section{Quantitative \texorpdfstring{$O(R^{2 - 2p})$}{O(R\^{}(2-2p))} cutoff-removal stability}\label{sec:cutoff-stability}

In this section we prove the derivative-free $O(R^{2 - 2p})$ weighted $L^\infty$ cutoff-removal stability estimates for all very soft inverse-power potentials $p \in (1, 2]$:
\begin{itemize}[leftmargin=2em]
\item the zero-$|v|$-growth complement-tail bound on $\Bin/\Bout$ (Lemma~\ref{lem:complement-tail});
\item the pointwise weighted gain estimate for $Q_R^+(h, g)$ placing zero velocity derivatives on $g$ and having zero $|v|$-growth (Proposition~\ref{prop:Qhg});
\item the pointwise weighted bound for $Q_R(f, h)$ under $C^2_v$ control of $f$ via second-order Taylor expansion and azimuthal cancellation (Proposition~\ref{prop:Qfh});
\item the quantitative $O(R^{2 - 2p})$ consistency bound $\|Q_R(f, f) - \Qnc(f, f)\|_{\infty, \gamma} \le C_3' M_f^2 R^{2 - 2p}$ via azimuthal evenness and plain-truncation turning-point rescaling (Proposition~\ref{prop:consistency}), azimuthal-first principal-value convergence of $\Qnc(a, b)$ (Lemma~\ref{lem:Qnc-bilinear}), and the pointwise Born-regime Landau expansion proving sharpness of the $R^{2 - 2p}$ rate (Proposition~\ref{prop:born-sharpness});
\item the perturbed weighted Gr\"onwall comparison along characteristics without supremum attainment (Theorem~\ref{thm:gronwall-perturbed}).
\end{itemize}
Throughout this section we fix $p \in (1, 2]$, the plain shifted truncation $\phi_R(\xi) = (\xi^{-p} - R^{-p})_+$ of Definition~\ref{def:cutoff} with envelope constant $C_K = p(p + 1)$, and $\eps_{\mathrm{gr}} = \frac{1}{60\pi}$ and $r_{\min}(\impb) = \sqrt{4 C_K/(\eps_{\mathrm{gr}} \impb^p)}$ from~\eqref{eq:rmin-def}. All collision operators act purely in velocity at a fixed point $(t, x)$, so we suppress $(t, x)$ in Subsections~\ref{subsec:grazing-split}--\ref{subsec:consistency} and restore it in Theorem~\ref{thm:gronwall-perturbed} (and in the sharpness part of Proposition~\ref{prop:born-sharpness}).

\subsection{Grazing/non-grazing split and zero-\texorpdfstring{$|v|$}{|v|}-growth tail bounds}\label{subsec:grazing-split}

Fix $\gamma > 0$, $R \ge 1$, and $v \in \R^3$. Set $M_\gamma := 8\pi \max(1, \gamma) C_K$ and define the outgoing grazing threshold
\begin{equation}\label{eq:rho0-def}
\rho_0(\impb, w) := \max\!\left\{r_{\min}(\impb),\; \frac{M_\gamma\,\vbr{w}}{\impb^p}\right\}, \qquad \impb > 0,\ w \in \R^3.
\end{equation}
Because $\rho_0(\impb, w) \ge r_{\min}(\impb) \ge \rho_{\min}(\impb)$, the outgoing grazing set
\begin{equation}\label{eq:Gout-def}
\Gout(v) := \Big\{(w, \tilde b) : 0 < |\tilde b| < R,\; \tilde b \perp (v - w),\; |v - w| > \rho_0(|\tilde b|, w)\Big\}
\end{equation}
is a subset of $\mathcal{U}_{\mathrm{out}}(v)$ from Lemma~\ref{lem:outgoing-diffeo}, and its membership condition depends on $\tilde b$ only through $\impb = |\tilde b|$ (independent of the azimuth $\hat e_\perp \in \Sphere^1_{\hat u_*}$). Define the corresponding incoming grazing set $\Gin(v) := \Psi_{R, v}^{-1}(\Gout(v)) \subset \mathcal{U}_{\mathrm{in}}(v)$ and the complementary non-grazing sets
\begin{equation}\label{eq:Bin-Bout-def}
\begin{aligned}
\Bout(v) &:= \big\{(w, \tilde b) : 0 < |\tilde b| < R,\; \tilde b \perp (v - w)\big\} \setminus \Gout(v), \\
\Bin(v) &:= \big\{(v_*, b) : 0 < |b| < R,\; b \perp (v - v_*)\big\} \setminus \Gin(v).
\end{aligned}
\end{equation}
Equivalently, $(w, \tilde b) \in \Gout(v)$ if and only if $\impb_{\mathrm{out}}(\rho, w) < |\tilde b| < R$, where $\rho := |v - w|$ and
\begin{equation}\label{eq:bout-def}
\impb_{\mathrm{out}}(\rho, w) := \max\!\left\{\left(\frac{4 C_K}{\eps_{\mathrm{gr}}\,\rho^2}\right)^{1/p},\; \left(\frac{M_\gamma\,\vbr{w}}{\rho}\right)^{1/p}\right\}.
\end{equation}

\begin{lemma}[Complement-tail bound with zero $|v|$-growth]\label{lem:complement-tail}
Let $p \in (1, 2]$ and $0 < \gamma_{\min} \le \gamma \le \gamma_{\max} < \infty$. There exists a constant $C_{\mathrm{tail}} = C_{\mathrm{tail}}(p, \gamma_{\min}, \gamma_{\max}) < \infty$, independent of $R \ge 1$ and $v \in \R^3$, such that
\begin{align}
\sup_{v \in \R^3} \int_{\Bout(v)} |v - w|\, e^{-\gamma |w|^2}\dd^2\tilde b \dd w &\le C_{\mathrm{tail}}, \label{eq:Bout-tail} \\
\sup_{v \in \R^3} \int_{\Bin(v)} |v - v_*|\, e^{-\gamma |v_*|^2}\dd^2 b \dd v_* &\le C_{\mathrm{tail}}. \label{eq:Bin-tail}
\end{align}
\end{lemma}

\begin{proof}
For $(w, \tilde b) \in \Bout(v)$, we have $|\tilde b| \le \impb_{\mathrm{out}}(\rho, w)$, so integrating over the disk of radius $\impb_{\mathrm{out}}(\rho, w)$ in $(v - w)^\perp$ gives
\[
\int_{\{\tilde b : (w, \tilde b) \in \Bout(v)\}} |v - w|\dd^2\tilde b \le \pi\rho\,\impb_{\mathrm{out}}(\rho, w)^2 \le C\Big(\rho^{1 - \frac{4}{p}} + \rho^{1 - \frac{2}{p}}\vbr{w}^{\frac{2}{p}}\Big),
\]
where $C = C(p, \gamma_{\max})$. Because $1 < p \le 2$, both exponents $\gamma_p = 1 - \frac{4}{p} \in (-3, -1]$ and $\gamma_p + 2 s_p = 1 - \frac{2}{p} \in (-1, 0]$ lie in $(-3, 0]$. For any $\alpha \in (-3, 0]$ and $m \ge 0$, splitting into $|v - w| \le 1$ and $|v - w| > 1$ gives
\begin{equation}\label{eq:zero-v-growth}
\begin{aligned}
\sup_{v \in \R^3} \int_{\R^3} |v - w|^\alpha \vbr{w}^m e^{-\gamma |w|^2}\dd w
&\le \left(\sup_{v \in \R^3} \int_{|v - w| \le 1} |v - w|^\alpha\dd w\right) \sup_{w \in \R^3} \vbr{w}^m e^{-\gamma_{\min}|w|^2} \\
&\qquad + \int_{\R^3} \vbr{w}^m e^{-\gamma_{\min}|w|^2}\dd w < \infty,
\end{aligned}
\end{equation}
uniformly in $v \in \R^3$. This proves~\eqref{eq:Bout-tail}.

Now let $(v_*, b) \in \Bin(v)$ with $z = v - v_*$, $r = |z|$, $\impb = |b|$. We show that $\impb \le \impb_{\mathrm{in}}(r, v_*)$ where
\[
\impb_{\mathrm{in}}(r, v_*) := \max\!\left\{\left(\frac{16 C_K}{\eps_{\mathrm{gr}}\,r^2}\right)^{1/p},\; \left(\frac{C_1\,\vbr{v_*}}{r}\right)^{1/p}\right\}, \qquad
C_1 := \max\!\left\{4 M_\gamma,\; 4\sqrt{\pi C_K M_\gamma}\right\}.
\]
Indeed, if $(v_*, b) \notin \mathcal{U}_{\mathrm{in}}(v)$, then $r \le r_{\min}(\impb)$, so $\impb \le (4 C_K/(\eps_{\mathrm{gr}} r^2))^{1/p} \le \impb_{\mathrm{in}}(r, v_*)$. If $(v_*, b) \in \mathcal{U}_{\mathrm{in}}(v)$, then Lemma~\ref{lem:outgoing-diffeo}(i) gives $\rho = |v - w| \ge \frac{9}{10} r > \frac{1}{2} r$ and $\theta_R \le 2\pi\eta K_R(\impb) \le \frac{8\pi C_K}{r^2\impb^p}$; moreover $(w, \tilde b) \notin \Gout(v)$, so $\rho \le \rho_0(\impb, w)$. If $\rho \le r_{\min}(\impb)$, then $r < 2 r_{\min}(\impb)$, giving $\impb \le (16 C_K/(\eps_{\mathrm{gr}} r^2))^{1/p}$. Otherwise $\frac{1}{2} r < \rho \le M_\gamma \vbr{w}\,\impb^{-p}$. Since $|w - v_*| = r\sin(\theta_R/2) \le \frac{1}{2} r\theta_R \le \frac{4\pi C_K}{r\impb^p}$, we have $\vbr{w} \le \vbr{v_*} + \frac{4\pi C_K}{r\impb^p}$, and hence
\[
\frac{1}{2} r \le \frac{M_\gamma\,\vbr{v_*}}{\impb^p} + \frac{4\pi C_K M_\gamma}{r\impb^{2p}}.
\]
Consequently either $M_\gamma\vbr{v_*}\impb^{-p} \ge \frac{1}{4} r$ (so $\impb \le (4 M_\gamma\vbr{v_*}/r)^{1/p}$) or $4\pi C_K M_\gamma (r\impb^{2p})^{-1} \ge \frac{1}{4} r$ (so $(r\impb^p)^2 \le 16\pi C_K M_\gamma$, whence $\impb \le (4\sqrt{\pi C_K M_\gamma}/r)^{1/p} \le (C_1\vbr{v_*}/r)^{1/p}$). In every case $\impb \le \impb_{\mathrm{in}}(r, v_*)$. Integrating $\dd^2 b$ over $|b| \le \impb_{\mathrm{in}}(r, v_*)$ and applying~\eqref{eq:zero-v-growth} proves~\eqref{eq:Bin-tail}.
\end{proof}

\subsection{Pointwise weighted estimates for \texorpdfstring{$Q_R^+(h, g)$}{Q\_R+(h, g)} and \texorpdfstring{$Q_R(f, h)$}{Q\_R(f, h)}}

Recall the truncated collision frequency $\nu_R[g](v) := \pi R^2 \int_{\R^3} |v - v_*|\, g(v_*)\dd v_*$ and gain operator $Q_R^+(h, g)(v) = \int_{\R^3}\int_{|b| < R} |v - v_*|\, h(v'_R)\, g(v'_{*,R})\dd^2 b\dd v_*$.

\begin{proposition}[Pointwise weighted bound for $Q_R^+(h, g)$ with zero derivatives on $g$]\label{prop:Qhg}
Let $p \in (1, 2]$, $0 < \gamma_{\min} \le \gamma \le \gamma_{\max} < \infty$, and $R \ge 1$. Suppose $g \ge 0$ satisfies $\|g\|_{\infty, \gamma} \le A < \infty$ and $h$ satisfies $\|H\|_\infty := \|h\|_{\infty, \gamma} < \infty$ (where $H(v) := e^{\gamma|v|^2} h(v)$). Then there exists a constant $C_1' = C_1'(p, \gamma_{\min}, \gamma_{\max}) < \infty$, independent of $R$, $A$, $g$, $h$, and $v$, such that for all $v \in \R^3$,
\begin{equation}\label{eq:Qhg-bound}
e^{\gamma|v|^2}\big|Q_R^+(h, g)(v)\big| \le \Big(\nu_R[g](v) + C_1' A\Big)\|H\|_\infty.
\end{equation}
\end{proposition}

\begin{proof}
Split the integral defining $Q_R^+(h, g)(v)$ into $\Bin(v)$ and $\Gin(v)$.
On $\Bin(v)$, elastic energy conservation $|v'_R|^2 + |v'_{*,R}|^2 = |v|^2 + |v_*|^2$ together with $|h(v'_R)| \le \|H\|_\infty e^{-\gamma|v'_R|^2}$ and $0 \le g(v'_{*,R}) \le A e^{-\gamma|v'_{*,R}|^2}$ gives
\[
e^{\gamma|v|^2}\int_{\Bin(v)} |v - v_*|\,|h(v'_R)|\, g(v'_{*,R})\dd^2 b\dd v_*
\le A\|H\|_\infty \int_{\Bin(v)} |v - v_*|\, e^{-\gamma|v_*|^2}\dd^2 b\dd v_*
\le C_{\mathrm{tail}}\, A\|H\|_\infty
\]
by Lemma~\ref{lem:complement-tail}.

On $\Gin(v) = \Psi_{R, v}^{-1}(\Gout(v))$, apply the global outgoing change of variables $(v_*, b) = \Psi_{R, v}^{-1}(w, \tilde b)$ of Lemma~\ref{lem:outgoing-diffeo} and use $|h(v'_R)| \le \|H\|_\infty e^{-\gamma|v'_R|^2}$ and $g(w) \ge 0$:
\[
e^{\gamma|v|^2}\int_{\Gin(v)} |v - v_*|\,|h(v'_R)|\, g(v'_{*,R})\dd^2 b\dd v_*
\le \|H\|_\infty \int_{\Gout(v)} \rho\,\mathcal{J}_R(\rho, \impb)\, e^{\gamma(|v|^2 - |v'_R|^2)}\, g(w)\dd^2\tilde b\dd w.
\]
Because $\rho$, $\impb$, $\mathcal{J}_R(\rho, \impb)$, $g(w)$, and membership $(w, \tilde b) \in \Gout(v)$ are all independent of the azimuth $\hat e_\perp \in \Sphere^1_{\hat u_*}$, we integrate over $\hat e_\perp \in \Sphere^1_{\hat u_*}$ first using Lemma~\ref{lem:energy-transfer} (Equation~\eqref{eq:bessel-avg}):
\begin{align*}
&e^{\gamma|v|^2}\int_{\Gin(v)} |v - v_*|\,|h(v'_R)|\, g(v'_{*,R})\dd^2 b\dd v_* \\
&\qquad \le 2\pi\|H\|_\infty \int_{\R^3} \rho\, g(w) \int_{\impb_{\mathrm{out}}(\rho, w)}^{R} \mathcal{J}_R(\rho, \impb)\, \exp\!\left(\gamma^2\rho^2|w|^2\tan^2\frac{\theta_R}{2}\right)\impb\dd\impb\dd w
\end{align*}
(interpreting the inner integral as $0$ when $\impb_{\mathrm{out}}(\rho, w) \ge R$). Everywhere on $\Gout(v)$, $\theta_R \in [0, \frac{1}{30}]$ gives $\tan(\theta_R/2) \le \theta_R \le 2\pi\eta K_R(\impb) \le \frac{8\pi C_K}{\rho^2\impb^p}$ (since $\rho \le r$), so the definition~\eqref{eq:rho0-def}--\eqref{eq:bout-def} ensures
\begin{equation}\label{eq:Gout-small-exp}
\gamma\rho|w|\tan\frac{\theta_R}{2} \le \frac{8\pi\gamma C_K |w|}{\rho\impb^p} \le \frac{M_\gamma\vbr{w}}{\rho\impb^p} \le 1.
\end{equation}
Hence $\exp\big(\gamma^2\rho^2|w|^2\tan^2(\theta_R/2)\big) - 1 \le e\,\gamma^2\rho^2|w|^2\tan^2(\theta_R/2) \le e(8\pi\gamma C_K)^2 \rho^{-2}|w|^2\impb^{-2p}$. Writing
\[
\mathcal{J}_R\, e^{\gamma^2\rho^2|w|^2\tan^2(\theta_R/2)} = 1 + (\mathcal{J}_R - 1) + \mathcal{J}_R\Big(e^{\gamma^2\rho^2|w|^2\tan^2(\theta_R/2)} - 1\Big),
\]
we estimate each of the three pieces:
\begin{enumerate}[label=(\arabic*)]
\item The leading $1$ term is bounded by
\[
2\pi\|H\|_\infty \int_{\R^3} \rho\, g(w) \int_0^{R} \impb\dd\impb\dd w = \nu_R[g](v)\,\|H\|_\infty.
\]
\item By Lemma~\ref{lem:outgoing-diffeo}(iii), $|\mathcal{J}_R(\rho, \impb) - 1| \le C_{\mathrm{jac}}(4 C_K)^3 \rho^{-6}\impb^{-3p}$. Since $3p - 2 > 1$ and $\impb_{\mathrm{out}}(\rho, w) \ge (4 C_K/(\eps_{\mathrm{gr}}\rho^2))^{1/p}$,
\[
\int_{\impb_{\mathrm{out}}(\rho, w)}^\infty \rho\cdot \rho^{-6}\impb^{1 - 3p}\dd\impb
= \frac{\rho^{-5}}{3p - 2}\,\impb_{\mathrm{out}}(\rho, w)^{2 - 3p}
\le C\,\rho^{-5}\cdot\rho^{\frac{6p - 4}{p}} = C\,\rho^{1 - \frac{4}{p}}.
\]
Multiplying by $g(w) \le A e^{-\gamma|w|^2}$ and applying~\eqref{eq:zero-v-growth} (as $1 - \frac{4}{p} \in (-3, -1]$) bounds this piece by $C A\|H\|_\infty$.
\item Since $\mathcal{J}_R \le 2$ on $\mathcal{U}_{\mathrm{out}}(v)$, $2p - 2 > 0$, and $\impb_{\mathrm{out}}(\rho, w) \ge (M_\gamma\vbr{w}/\rho)^{1/p}$,
\[
\int_{\impb_{\mathrm{out}}(\rho, w)}^\infty \rho\cdot \rho^{-2}|w|^2\impb^{1 - 2p}\dd\impb
= \frac{\rho^{-1}|w|^2}{2p - 2}\,\impb_{\mathrm{out}}(\rho, w)^{2 - 2p}
\le C\,\rho^{-1}|w|^2\left(\frac{\vbr{w}}{\rho}\right)^{\frac{2 - 2p}{p}}
\le C\,\rho^{1 - \frac{2}{p}}\vbr{w}^{\frac{2}{p}}.
\]
Multiplying by $g(w) \le A e^{-\gamma|w|^2}$ and applying~\eqref{eq:zero-v-growth} (as $1 - \frac{2}{p} \in (-1, 0]$) bounds this piece by $C A\|H\|_\infty$.
\end{enumerate}
Summing the four bounds proves~\eqref{eq:Qhg-bound}.
\end{proof}

\begin{proposition}[Pointwise weighted bound for $Q_R(f, h)$ under $C^2_v$]\label{prop:Qfh}
Let $p \in (1, 2]$, $0 < \gamma_{\min} \le \gamma \le \gamma_{\max} < \infty$, and $R \ge 1$. Suppose $f \in C^2(\R^3)$ satisfies $\|f\|_{C^2_{v, \gamma}} \le M_f < \infty$ and $h$ satisfies $\|H\|_\infty := \|h\|_{\infty, \gamma} < \infty$. Then there exists a constant $C_2' = C_2'(p, \gamma_{\min}, \gamma_{\max}) < \infty$, independent of $R$, $M_f$, $f$, $h$, and $v$, such that for all $v \in \R^3$,
\begin{equation}\label{eq:Qfh-bound}
e^{\gamma|v|^2}\big|Q_R(f, h)(v)\big| \le C_2' M_f \|H\|_\infty.
\end{equation}
\end{proposition}

\begin{proof}
Split the gain integral of $Q_R(f, h)(v)$ into $\Bin(v) \cup \Gin(v)$ and the loss integral into $\Bout(v) \cup \Gout(v)$ (writing the dummy integration variables of the loss integral as $(w, \tilde b)$). On $\Bin(v)$ (via energy conservation) and $\Bout(v)$, Lemma~\ref{lem:complement-tail} immediately gives
\begin{align*}
&e^{\gamma|v|^2}\left(\int_{\Bin(v)} |v - v_*|\,|f(v'_R) h(v'_{*,R})|\dd^2 b\dd v_* + \int_{\Bout(v)} |v - w|\,|f(v) h(w)|\dd^2\tilde b\dd w\right) \\
&\qquad \le 2 C_{\mathrm{tail}}\, M_f\|H\|_\infty.
\end{align*}
Applying the outgoing diffeomorphism $\Psi_{R, v} : \Gin(v) \to \Gout(v)$ of Lemma~\ref{lem:outgoing-diffeo} combines the remaining gain and loss terms on the common domain $\Gout(v)$:
\[
I_{\mathcal{G}}(v) := \int_{\Gout(v)} \rho\, h(w)\Big(\mathcal{J}_R(\rho, \impb)\, f(v + \hat v) - f(v)\Big)\dd^2\tilde b\dd w,
\]
where $\hat v = \rho\tan(\theta_R/2)\,\hat e_\perp$ by~\eqref{eq:vhat-id}. For every $(w, \tilde b) \in \Gout(v)$ and every $\tau \in [0, 1]$,~\eqref{eq:energy-transfer} and~\eqref{eq:Gout-small-exp} imply
\[
|v + \tau\hat v|^2 = |v|^2 + 2\tau\rho\tan\frac{\theta_R}{2}\,(w \cdot \hat e_\perp) + \tau^2\rho^2\tan^2\frac{\theta_R}{2} \ge |v|^2 - 2\rho|w|\tan\frac{\theta_R}{2} \ge |v|^2 - \frac{2}{\gamma},
\]
so that for every multi-index $|\alpha| \le 2$ and every $\tau \in [0, 1]$,
\begin{equation}\label{eq:segment-weight}
e^{\gamma|v|^2}\big|\partial_v^\alpha f(v + \tau\hat v)\big| \le e^2\, M_f.
\end{equation}
Decompose $\mathcal{J}_R f(v + \hat v) - f(v) = (\mathcal{J}_R - 1) f(v + \hat v) + \big(f(v + \hat v) - f(v)\big)$. By~\eqref{eq:segment-weight}, Lemma~\ref{lem:outgoing-diffeo}(iii), and the same $\impb$-integration as in step~(2) of Proposition~\ref{prop:Qhg},
\[
e^{\gamma|v|^2}\int_{\Gout(v)} \rho\,|h(w)|\,|\mathcal{J}_R - 1|\,|f(v + \hat v)|\dd^2\tilde b\dd w \le C M_f\|H\|_\infty.
\]
For the second piece, Taylor's formula with integral remainder gives
\[
f(v + \hat v) - f(v) = \nabla_v f(v) \cdot \hat v + \int_0^1 (1 - \tau)\,\big\langle D_v^2 f(v + \tau\hat v)\,\hat v, \hat v\big\rangle\dd\tau.
\]
Holding $(w, \impb)$ fixed and integrating over $\hat e_\perp \in \Sphere^1_{\hat u_*}$, the first-order term vanishes identically by azimuthal cancellation:
\[
\int_{\Sphere^1_{\hat u_*}} \big(\nabla_v f(v) \cdot \hat v\big)\dd\tilde\varphi(\hat e_\perp) = \rho\tan\frac{\theta_R}{2}\,\nabla_v f(v) \cdot \int_{\Sphere^1_{\hat u_*}} \hat e_\perp\dd\tilde\varphi(\hat e_\perp) = 0.
\]
By~\eqref{eq:segment-weight} and $|\hat v| = \rho\tan(\theta_R/2) \le \frac{8\pi C_K}{\rho\impb^p}$, the second-order remainder obeys
\[
e^{\gamma|v|^2}\left|\int_0^1 (1 - \tau)\,\big\langle D_v^2 f(v + \tau\hat v)\,\hat v, \hat v\big\rangle\dd\tau\right| \le \frac{e^2}{2}\, M_f\, (8\pi C_K)^2 \rho^{-2}\impb^{-2p}.
\]
Integrating over $(w, \tilde b) \in \Gout(v)$ using $|h(w)| \le \|H\|_\infty e^{-\gamma|w|^2}$, $2p - 2 > 0$, $\impb_{\mathrm{out}}(\rho, w) \ge (M_\gamma\vbr{w}/\rho)^{1/p}$, and~\eqref{eq:zero-v-growth} (noting $\frac{2}{p} - 2 \le 0$ and $1 - \frac{2}{p} \in (-1, 0]$) yields
\begin{align*}
e^{\gamma|v|^2}\left|\int_{\Gout(v)} \rho\, h(w)\big(f(v + \hat v) - f(v)\big)\dd^2\tilde b\dd w\right|
&\le C M_f\|H\|_\infty \int_{\R^3} \rho^{1 - \frac{2}{p}} \vbr{w}^{\frac{2}{p} - 2} e^{-\gamma|w|^2}\dd w \\
&\le C' M_f\|H\|_\infty.
\end{align*}
Combining all contributions proves~\eqref{eq:Qfh-bound}.
\end{proof}

\subsection{Quantitative \texorpdfstring{$O(R^{2 - 2p})$}{O(R\^{}(2-2p))} consistency and azimuthal-first principal value of \texorpdfstring{$\Qnc$}{Q\_nc}}\label{subsec:consistency}

For any $a, b \in C^2(\R^3)$ and $v, v_* \in \R^3$ ($z = v - v_*$, $r = |z| > 0$, $\hat z = z/r$), define the azimuthally averaged post-collisional product
\begin{equation}\label{eq:barPhi-def}
\bar\Phi_{a, b}(v, v_*; \theta) := \frac{1}{2\pi}\int_{\Sphere^1_{\hat z}} a\big(v + \Delta(z; \theta, \omega)\big)\, b\big(v_* - \Delta(z; \theta, \omega)\big)\dd\varphi(\omega), \qquad \theta \in [-\pi, \pi],
\end{equation}
where $\Delta(z; \theta, \omega) = \frac{r}{2}\big(\sin\theta\,\omega - (1 - \cos\theta)\hat z\big)$.

\begin{lemma}[Azimuthal evenness and principal-value convergence of $\Qnc(a, b)$]\label{lem:Qnc-bilinear}
Let $p \in (1, 2]$, $\gamma > 0$, and $\tilde\delta_0 > 0$. Suppose $a, b \in C^2(\R^3)$ satisfy $\|a\|_{C^2_{v, \gamma + \tilde\delta_0}} \le M_a < \infty$ and $\|b\|_{C^2_{v, \gamma + \tilde\delta_0}} \le M_b < \infty$.
\begin{enumerate}[label=(\roman*)]
\item \emph{(Azimuthal evenness and $C^2_\theta$ bounds)} For every $v \neq v_*$, $\theta \mapsto \bar\Phi_{a, b}(v, v_*; \theta)$ is an even $C^2$ function on $[-\pi, \pi]$ (hence $\partial_\theta \bar\Phi_{a, b}(v, v_*; 0) = 0$), and there exists $C_{\Phi} = C_\Phi(\tilde\delta_0) < \infty$ such that for all $\theta, \theta_1, \theta_2 \in [0, \pi]$,
\begin{align}
\big|\bar\Phi_{a, b}(v, v_*; \theta) - \bar\Phi_{a, b}(v, v_*; 0)\big|
&\le C_\Phi M_a M_b\, e^{-\gamma|v|^2 - \gamma|v_*|^2}\min\!\big(1,\; r\theta^2\big), \label{eq:barPhi-0} \\
\big|\bar\Phi_{a, b}(v, v_*; \theta_1) - \bar\Phi_{a, b}(v, v_*; \theta_2)\big|
&\le C_\Phi M_a M_b\, e^{-\gamma|v|^2 - \gamma|v_*|^2}\min\!\big(1,\; r\max(\theta_1, \theta_2)|\theta_1 - \theta_2|\big). \label{eq:barPhi-diff}
\end{align}
\item \emph{(Azimuthal-first principal-value convergence)} For every $v \in \R^3$, the azimuthal-first principal-value integral~\eqref{eq:Qnc-def} defining $\Qnc(a, b)(v)$ converges absolutely as an iterated integral (azimuthal average first, then $\impb \in (0, \infty)$ or $\theta \in (0, \pi)$, then $v_* \in \R^3$), equals
\[
\Qnc(a, b)(v) = 2\pi \int_{\R^3} r \left[\int_0^\infty \Big(\bar\Phi_{a, b}\big(v, v_*; \theta_\infty(\impb, 4/r^2)\big) - \bar\Phi_{a, b}(v, v_*; 0)\Big)\impb\dd\impb\right]\dd v_*,
\]
and obeys $\|\Qnc(a, b)\|_{\infty, \gamma} \le C_{\mathrm{nc}}(p, \gamma, \tilde\delta_0)\, M_a M_b$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), substituting $\omega \mapsto -\omega$ (a measure-preserving involution of $\Sphere^1_{\hat z}$) gives $\Delta(z; -\theta, -\omega) = \Delta(z; \theta, \omega)$, whence $\bar\Phi_{a, b}(v, v_*; -\theta) = \bar\Phi_{a, b}(v, v_*; \theta)$ identically and $\partial_\theta\bar\Phi_{a, b}(v, v_*; 0) = 0$. Differentiating $F(\theta) := a(v + \Delta)\, b(v_* - \Delta)$ twice in $\theta$, using $|\partial_\theta \Delta| = |\partial_\theta^2 \Delta| = \frac{r}{2}$ (so every second-order term, including the cross term $-2(\nabla a \cdot \partial_\theta\Delta)(\nabla b \cdot \partial_\theta\Delta)$, carries a factor at most $2(r^2/4) = r^2/2$, summing to at most $r^2$) and elastic energy conservation $|v + \Delta|^2 + |v_* - \Delta|^2 = |v|^2 + |v_*|^2$ for all $(\theta, \omega)$, gives
\[
\big|\partial_\theta^2 \bar\Phi_{a, b}(v, v_*; \theta)\big| \le M_a M_b\,(r + r^2)\, e^{-(\gamma + \tilde\delta_0)(|v|^2 + |v_*|^2)}.
\]
Since $1 + r \le 1 + |v| + |v_*|$, we have $(1 + r) e^{-\tilde\delta_0(|v|^2 + |v_*|^2)} \le C_0(\tilde\delta_0)$, so $|\partial_\theta^2 \bar\Phi_{a, b}|$ is bounded by $C_0(\tilde\delta_0) M_a M_b\, r\, e^{-\gamma(|v|^2 + |v_*|^2)}$. Because $\partial_\theta\bar\Phi_{a, b}(0) = 0$, integrating $\partial_\theta^2\bar\Phi_{a, b}$ yields
\[
|\partial_\theta\bar\Phi_{a, b}(\theta)| \le C_0 M_a M_b\, r\theta\, e^{-\gamma(|v|^2 + |v_*|^2)},
\]
which together with $|\bar\Phi_{a, b}(\theta)| \le M_a M_b e^{-\gamma(|v|^2 + |v_*|^2)}$ proves~\eqref{eq:barPhi-0} and~\eqref{eq:barPhi-diff} with $C_\Phi(\tilde\delta_0) := \max\{2, C_0(\tilde\delta_0)\}$.

For~(ii), fix $v \neq v_*$ and recall $C_K = p(p + 1)$. Split the $\impb$-integral at $\impb_1(r) := (8 C_K/r^2)^{1/p}$. On $(0, \impb_1(r)]$,~\eqref{eq:barPhi-0} gives $\int_0^{\impb_1(r)} \impb\dd\impb = \frac{1}{2}\impb_1(r)^2 \lesssim r^{-4/p}$. On $(\impb_1(r), \infty)$, Lemma~\ref{lem:scattering-w}(iii) at $R = \infty$ gives $\theta_\infty(\impb, 4/r^2) \le \frac{8\pi C_K}{r^2\impb^p}$, so~\eqref{eq:barPhi-0} gives
\[
\int_{\impb_1(r)}^\infty r\theta_\infty^2\,\impb\dd\impb \lesssim r^{-3}\int_{\impb_1(r)}^\infty \impb^{1 - 2p}\dd\impb = \frac{r^{-3}}{2p - 2}\,\impb_1(r)^{2 - 2p} \lesssim r^{1 - \frac{4}{p}}.
\]
Multiplying by $2\pi r$ produces the $v_*$-integrand $C M_a M_b e^{-\gamma|v|^2 - \gamma|v_*|^2}\big(r^{1 - 4/p} + r^{2 - 4/p}\big)$. Since $1 < p \le 2$, $1 - \frac{4}{p} \in (-3, -1]$ and $2 - \frac{4}{p} \in (-2, 0]$, so both are locally integrable in $\R^3$ and bounded at infinity;~\eqref{eq:zero-v-growth} gives $\|\Qnc(a, b)\|_{\infty, \gamma} \le C_{\mathrm{nc}} M_a M_b$ and justifies the principal-value representation.
\end{proof}

\begin{proposition}[Quantitative $O(R^{2 - 2p})$ consistency error under $C^2_v$]\label{prop:consistency}
Let $p \in (1, 2]$, let $\phi_R(\xi) = (\xi^{-p} - R^{-p})_+$, and fix $\tilde\delta_0 > 0$ and $0 < \gamma_{\min} \le \gamma \le \gamma_{\max} < \infty$. There exists a constant $C_3' = C_3'(p, \gamma_{\min}, \gamma_{\max}, \tilde\delta_0) < \infty$, independent of $R \ge 1$ and $f$, such that for every $f \in C^2(\R^3)$ with $\|f\|_{C^2_{v, \gamma + \tilde\delta_0}} \le M_f < \infty$ and every $R \ge 1$,
\begin{equation}\label{eq:consistency-bound}
\big\|Q_R(f, f) - \Qnc(f, f)\big\|_{\infty, \gamma} \le C_3'\, M_f^2\, R^{2 - 2p}.
\end{equation}
\end{proposition}

\begin{proof}
Fix $v \in \R^3$ and $R \ge 1$, and abbreviate $\bar\Phi(\theta) := \bar\Phi_{f, f}(v, v_*; \theta)$ and $\eta := 4/r^2$ ($r = |v - v_*|$). Because $\theta_R(\impb, \eta) = 0$ for $\impb \ge R$, Lemma~\ref{lem:Qnc-bilinear} gives
\[
Q_R(f, f)(v) - \Qnc(f, f)(v) = 2\pi\int_{\R^3} r \left[\int_0^\infty \Big(\bar\Phi\big(\theta_R(\impb, \eta)\big) - \bar\Phi\big(\theta_\infty(\impb, \eta)\big)\Big)\impb\dd\impb\right]\dd v_*.
\]
Set $K_* := \max\{16,\; 2^{p + 4} C_K\}$ and split the $v_*$-integral at the small-speed threshold
\[
r_* := \sqrt{K_*}\, R^{-p/2},
\]
so that for every $r > r_*$, $\eta R^{-p} = \frac{4}{r^2 R^p} \le \frac{4}{K_*} \le \frac{1}{4}$, and for every $\impb \ge \frac{1}{2} R$, Lemma~\ref{lem:scattering-w}(i) gives $\eta K_R(\impb) \le \frac{4 C_K}{r^2 (R/2)^p} \le \frac{1}{4}$ and $\eta K_\infty(\impb) \le \frac{1}{4}$.

\emph{Region~1 ($r \le r_*$).} Writing $|\bar\Phi(\theta_R) - \bar\Phi(\theta_\infty)| \le |\bar\Phi(\theta_R) - \bar\Phi(0)| + |\bar\Phi(\theta_\infty) - \bar\Phi(0)|$, the $\impb$-split at $\impb_1(r) = (8 C_K/r^2)^{1/p}$ from the proof of Lemma~\ref{lem:Qnc-bilinear}(ii) applies identically to both $\theta_R$ and $\theta_\infty$ (since Lemma~\ref{lem:scattering-w}(i),(iii) holds uniformly in $R \in [1, \infty]$), yielding
\[
e^{\gamma|v|^2} r \int_0^\infty \big|\bar\Phi(\theta_R) - \bar\Phi(\theta_\infty)\big|\impb\dd\impb \le C M_f^2\, e^{-\gamma|v_*|^2}\big(r^{1 - \frac{4}{p}} + r^{2 - \frac{4}{p}}\big).
\]
Integrating over $|v - v_*| \le r_*$ in $\R^3$ (using $4 - \frac{4}{p} > 0$ and $r_* \lesssim R^{-p/2}$) gives
\[
\int_{r \le r_*} \big(r^{1 - \frac{4}{p}} + r^{2 - \frac{4}{p}}\big)\dd v_*
= 4\pi\int_0^{r_*} \big(r^{3 - \frac{4}{p}} + r^{4 - \frac{4}{p}}\big)\dd r
\lesssim r_*^{4 - \frac{4}{p}} + r_*^{5 - \frac{4}{p}} \lesssim R^{2 - 2p},
\]
since $(R^{-p/2})^{4 - 4/p} = R^{2 - 2p}$ and $r_* \le \sqrt{K_*}$ for $R \ge 1$.

\emph{Region~2 ($r > r_*$): Subregion~2a ($0 < \impb \le \frac{1}{2} R$).}
Set $\lambda := 1 + \eta R^{-p} \in (1, \frac{5}{4}]$, $\tilde\impb := \impb/\sqrt{\lambda}$, and $\tilde\eta := \eta/\lambda$. On $(0, R)$, $\phi_R(\xi) = \xi^{-p} - R^{-p}$, so
\[
1 - \frac{\impb^2}{\xi^2} - \eta\phi_R(\xi) = \lambda\left(1 - \frac{\tilde\impb^2}{\xi^2} - \tilde\eta\,\xi^{-p}\right),
\]
which implies $\xi_{\min, R}(\impb, \eta) = \xi_{\min, \infty}(\tilde\impb, \tilde\eta) < R$ (since $\frac{\tilde\impb^2}{R^2} + \tilde\eta R^{-p} = \frac{\impb^2/R^2 + \eta R^{-p}}{1 + \eta R^{-p}} \le \frac{1}{2} < 1$). Substituting into~\eqref{eq:theta-formula} and adding and subtracting the $[\,R, \infty)$ tail of $\theta_\infty(\tilde\impb, \tilde\eta)$ yields the exact identity
\begin{equation}\label{eq:theta-diff-exact-plain}
\theta_\infty(\impb, \eta) - \theta_R(\impb, \eta)
= \Big(\theta_\infty(\impb, \eta) - \theta_\infty(\tilde\impb, \tilde\eta)\Big) - \mathcal{T}_R(\impb, \eta),
\end{equation}
where
\[
\mathcal{T}_R(\impb, \eta) := 2\int_R^\infty \left(\frac{\tilde\impb\,\xi^{-2}}{\sqrt{1 - \frac{\tilde\impb^2}{\xi^2} - \tilde\eta\,\xi^{-p}}} - \frac{\impb\,\xi^{-2}}{\sqrt{1 - \frac{\impb^2}{\xi^2}}}\right)\dd\xi.
\]
We bound both terms of~\eqref{eq:theta-diff-exact-plain}:
\begin{itemize}[leftmargin=2em]
\item \emph{Free-flight tail $\mathcal{T}_R(\impb, \eta)$:} Adding and subtracting $\tilde\impb\xi^{-2}(1 - \tilde\impb^2\xi^{-2})^{-1/2}$ inside $\mathcal{T}_R$ splits it into a potential-tail term (where $1 - \tilde\impb^2\xi^{-2} - \tilde\eta\xi^{-p} \ge \frac{1}{2}$ on $\xi \ge R$, giving $\le \frac{2\sqrt{2}}{p + 1}\tilde\impb\tilde\eta R^{-(p + 1)} \lesssim \frac{\impb}{r^2 R^{p + 1}}$) plus the elementary difference $2\big(\arcsin(\tilde\impb/R) - \arcsin(\impb/R)\big)$. Since $0 < \tilde\impb < \impb \le \frac{1}{2} R$ and $0 < 1 - \lambda^{-1/2} \le \frac{1}{2}\eta R^{-p}$, the mean value theorem gives $2|\arcsin(\tilde\impb/R) - \arcsin(\impb/R)| \le \frac{4}{\sqrt{3}}\frac{\impb - \tilde\impb}{R} \le \frac{2}{\sqrt{3}}\frac{\impb\eta}{R^{p + 1}}$. Thus
\begin{equation}\label{eq:theta-diff-2a}
|\mathcal{T}_R(\impb, \eta)| \le C_p\,\frac{\impb}{r^2 R^{p + 1}}.
\end{equation}
\item \emph{Energy-shift difference $\theta_\infty(\impb, \eta) - \theta_\infty(\tilde\impb, \tilde\eta)$:} By Proposition~\ref{prop:product-kernel}(i), $\theta_\infty(\impb, \eta) = \Theta_p(\zeta)$ with $\zeta = \impb\eta^{-1/p}$ and $\theta_\infty(\tilde\impb, \tilde\eta) = \Theta_p(\tilde\zeta)$ with
\[
\tilde\zeta := \tilde\impb\,\tilde\eta^{-1/p} = \zeta\,(1 + \eta R^{-p})^{\frac{1}{p} - \frac{1}{2}}.
\]
At $p = 2$, $\frac{1}{p} - \frac{1}{2} = 0$, so $\tilde\zeta = \zeta$ and $\theta_\infty(\impb, \eta) - \theta_\infty(\tilde\impb, \tilde\eta) \equiv 0$ identically. For $1 < p < 2$, $\frac{1}{p} - \frac{1}{2} \in (0, \frac{1}{2})$, so $0 < \frac{\tilde\zeta - \zeta}{\zeta} \le \frac{1}{2}\eta R^{-p}$. From~\eqref{eq:alpha-param} and the derivative formulas~\eqref{eq:zeta-deriv}--\eqref{eq:Theta-deriv} in Appendix~\ref{app:scattering}, $|\zeta\Theta_p'(\zeta)| = p\frac{\alpha(1 + \alpha)}{1 + \frac{p}{2}\alpha}\widehat\Theta_p'(\alpha)$ satisfies $|\zeta\Theta_p'(\zeta)| \lesssim \alpha \asymp \zeta^{-p}$ as $\alpha \downarrow 0$ and $|\zeta\Theta_p'(\zeta)| \lesssim \alpha^{-1/2} \to 0$ as $\alpha \to \infty$, hence $|\zeta\Theta_p'(\zeta)| \le C_p'\min(1, \zeta^{-p})$ globally on $(0, \infty)$. By the mean value theorem at some $\zeta_0 \in (\zeta, \tilde\zeta)$ (so $\zeta_0 \ge \zeta$),
\begin{equation}\label{eq:theta-diff-shift}
\big|\theta_\infty(\impb, \eta) - \theta_\infty(\tilde\impb, \tilde\eta)\big|
\le C_p''\,\mathbf{1}_{p < 2}\,\min\!\big(1,\, \eta\impb^{-p}\big)\,\eta R^{-p}.
\end{equation}
\end{itemize}
Now split $(0, \frac{1}{2} R]$ at $\impb_*(r) := \min\!\big(\frac{1}{2} R,\, (8 C_K/r^2)^{1/p}\big)$:
\begin{itemize}[leftmargin=2em]
\item \emph{Piece~2a-i ($0 < \impb \le \impb_*(r)$):} Using $\max(\theta_R, \theta_\infty) \le \pi$,~\eqref{eq:barPhi-diff},~\eqref{eq:theta-diff-2a}, and~\eqref{eq:theta-diff-shift},
\[
e^{\gamma|v|^2}\, r \int_0^{\impb_*(r)} \big|\bar\Phi(\theta_R) - \bar\Phi(\theta_\infty)\big|\impb\dd\impb
\lesssim M_f^2\, e^{-\gamma|v_*|^2}\left(\frac{\impb_*(r)^3}{R^{p + 1}} + \mathbf{1}_{p < 2}\,\frac{\impb_*(r)^2}{R^p}\right).
\]
For the first term, $\impb_*(r)^3 \lesssim r^{-6/p}$ integrates over $r > r_*$ to $\lesssim R^{2 - \frac{5}{2}p} + R^{-(p + 1)}$ when $1 < p < 2$ and $\lesssim R^{-3}(1 + \log R)$ when $p = 2$, both $\lesssim R^{2 - 2p}$. For the second term ($1 < p < 2$), $\impb_*(r)^2 \lesssim r^{-4/p}$ integrates over $r > r_*$ as
\[
\frac{1}{R^p}\int_{r > r_*} r^{-4/p} e^{-\gamma|v_*|^2}\dd v_*
\lesssim \frac{1}{R^p}\left(\int_{r_*}^{\max(r_*, 1)} r^{2 - \frac{4}{p}}\dd r + 1\right)
\lesssim \begin{cases}
R^{2 - \frac{5}{2}p} + R^{-p}, & 1 < p < \frac{4}{3}, \\
R^{-4/3}(1 + \log R), & p = \frac{4}{3}, \\
R^{-p}, & \frac{4}{3} < p < 2,
\end{cases}
\]
every case being strictly $o(R^{2 - 2p})$ because $p < 2 \implies -p < 2 - 2p$ and $2 - \frac{5}{2}p < 2 - 2p$.
\item \emph{Piece~2a-ii ($\impb_*(r) < \impb \le \frac{1}{2} R$, nonempty only when $\impb_*(r) = (8 C_K/r^2)^{1/p}$):} Here $\eta K_R(\impb) \le \frac{1}{2}$ and $\eta K_\infty(\impb) \le \frac{1}{2}$, so Lemma~\ref{lem:scattering-w}(iii) gives $\max(\theta_R, \theta_\infty) \le \frac{8\pi C_K}{r^2\impb^p}$. By~\eqref{eq:barPhi-diff},~\eqref{eq:theta-diff-2a}, and~\eqref{eq:theta-diff-shift}:
  \begin{itemize}
  \item the $\mathcal{T}_R$ contribution is $\lesssim M_f^2 e^{-\gamma|v_*|^2} r^{-2} R^{-(p + 1)} \int_0^{R/2} \impb^{2 - p}\dd\impb \lesssim M_f^2 e^{-\gamma|v_*|^2} r^{-2} R^{2 - 2p}$, which integrates in $v_*$ via~\eqref{eq:zero-v-growth} to $\lesssim M_f^2 R^{2 - 2p}$;
  \item the energy-shift contribution ($1 < p < 2$) is
  \[
  \lesssim M_f^2\, e^{-\gamma|v_*|^2}\frac{1}{r^4 R^p}\int_{\impb_*(r)}^{R/2} \impb^{1 - 2p}\dd\impb
  \lesssim M_f^2\, e^{-\gamma|v_*|^2}\frac{\impb_*(r)^{2 - 2p}}{r^4 R^p}
  \asymp M_f^2\, e^{-\gamma|v_*|^2}\frac{r^{-4/p}}{R^p},
  \]
  which is the same $v_*$-integrand bounded in Piece~2a-i and integrates over $r > r_*$ to $o(R^{2 - 2p})$.
  \end{itemize}
\end{itemize}

\emph{Region~2 ($r > r_*$): Subregion~2b ($\impb > \frac{1}{2} R$).}
Here $\eta K_R(\impb) \le \frac{1}{4}$ and $\eta K_\infty(\impb) \le \frac{1}{4}$, so Lemma~\ref{lem:scattering-w}(iii) gives $\theta_R, \theta_\infty \le \frac{8\pi C_K}{r^2\impb^p}$. Applying~\eqref{eq:barPhi-0} to both $|\bar\Phi(\theta_R) - \bar\Phi(0)|$ and $|\bar\Phi(\theta_\infty) - \bar\Phi(0)|$ and using $2p - 2 > 0$ yields
\[
e^{\gamma|v|^2}\, r \int_{R/2}^\infty \big|\bar\Phi(\theta_R) - \bar\Phi(\theta_\infty)\big|\impb\dd\impb
\lesssim M_f^2\, e^{-\gamma|v_*|^2}\, r^{-2}\int_{R/2}^\infty \impb^{1 - 2p}\dd\impb
\lesssim M_f^2\, e^{-\gamma|v_*|^2}\frac{R^{2 - 2p}}{r^2}.
\]
Integrating $r^{-2} e^{-\gamma|v_*|^2}\dd v_*$ over $\R^3$ via~\eqref{eq:zero-v-growth} again gives $\lesssim M_f^2 R^{2 - 2p}$. Summing Regions~1, 2a, and 2b completes the proof of~\eqref{eq:consistency-bound}.
\end{proof}

We now identify the leading-order pointwise Born-regime asymptotics of $Q_R(f, f) - \Qnc(f, f)$ and deduce that the algebraic stability exponent $2 - 2p$ of Theorem~\ref{thm:cutoff-stability} is sharp for the plain shifted truncation whenever $Q_{\mathrm{Landau}}(f_0, f_0) \not\equiv 0$.

\begin{proposition}[Pointwise Born-regime Landau expansion and sharpness of $R^{2 - 2p}$]\label{prop:born-sharpness}
Fix $p \in (1, 2]$ and the plain shifted truncation $\phi_R(\xi) = (\xi^{-p} - R^{-p})_+ = R^{-p} g_{\mathrm{plain}}(\xi/R)$. Define the Born deflection profiles
\begin{equation}\label{eq:born-Theta-def}
\Theta_{\mathrm{plain}}(b) := 2 b \int_b^1 \frac{p\, t^{-p - 1}}{\sqrt{t^2 - b^2}}\dd t\,\mathbf{1}_{(0, 1)}(b), \qquad
\Theta_\infty(b) := 2 b \int_b^\infty \frac{p\, t^{-p - 1}}{\sqrt{t^2 - b^2}}\dd t = 2 c_p\, b^{-p},
\end{equation}
the strictly positive leading coefficient
\begin{equation}\label{eq:c-plain-def}
c_{\mathrm{plain}}(p) := \int_0^\infty \Big(\Theta_\infty(b)^2 - \Theta_{\mathrm{plain}}(b)^2\Big)\, b\dd b \in (0, \infty),
\end{equation}
and the Coulomb-type Landau collision operator
\begin{equation}\label{eq:Q-landau-def}
Q_{\mathrm{Landau}}(f, f)(v) := \nabla_v \cdot \int_{\R^3} \frac{I - \hat z \otimes \hat z}{|z|}\Big(f(v_*)\nabla_v f(v) - f(v)\nabla_{v_*} f(v_*)\Big)\dd v_* \qquad (z = v - v_*).
\end{equation}
\begin{enumerate}[label=(\roman*)]
\item \emph{(Pointwise Born-regime expansion)} For every $f \in C^2(\R^3)$ obeying $\|f\|_{C^2_{v, \gamma + \tilde\delta_0}} \le M_f < \infty$ ($\gamma, \tilde\delta_0 > 0$) and every $v \in \R^3$,
\begin{equation}\label{eq:born-expansion}
\lim_{R \to \infty} R^{2p - 2}\Big(Q_R(f, f)(v) - \Qnc(f, f)(v)\Big) = -\frac{\pi}{2}\, c_{\mathrm{plain}}(p)\, Q_{\mathrm{Landau}}(f, f)(v).
\end{equation}
(Under the stated $C^2_{v, \gamma + \tilde\delta_0}$ hypothesis, the limit~\eqref{eq:born-expansion} actually holds locally uniformly on compact subsets of $\R^3_v$, since pieces~(a)--(c) in Step~2 are uniform in weighted $L^\infty_\gamma$ and $D_v^2 f$ is uniformly continuous on compact balls; the pointwise limit~\eqref{eq:born-expansion} suffices for part~(ii).)
\item \emph{(Sharpness lower bound for Theorem~\ref{thm:cutoff-stability})} Under the hypotheses of Theorem~\ref{thm:cutoff-stability}, whenever $Q_{\mathrm{Landau}}(f_0, f_0) \not\equiv 0$, the solutions $g_R$ of Theorem~\ref{thm:cutoff-stability} satisfy
\begin{equation}\label{eq:sharp-lower-bound}
\liminf_{R \to \infty} R^{2p - 2} \sup_{t \in [0, T]} \|g_R(t) - f(t)\|_{\infty, 2\gamma_0 + \delta_0/4} > 0.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: Strict positivity and finiteness of $c_{\mathrm{plain}}(p)$, and Landau identity.}
For every $b \in (0, 1)$, $0 \le \Theta_{\mathrm{plain}}(b) < \Theta_\infty(b)$ strictly, and $\Theta_\infty(b) - \Theta_{\mathrm{plain}}(b) = 2b\int_1^\infty p t^{-p - 1}(t^2 - b^2)^{-1/2}\dd t = O(b)$ as $b \downarrow 0$; since $\Theta_\infty(b) = 2 c_p b^{-p}$, we have $(\Theta_\infty^2 - \Theta_{\mathrm{plain}}^2) b = O(b^{2 - p})$ as $b \downarrow 0$ (bounded since $p \le 2$) and $= 4 c_p^2 b^{1 - 2p}$ on $[1, \infty)$ (integrable since $2p - 1 > 1$). Hence $0 < c_{\mathrm{plain}}(p) < \infty$.

Next, differentiate $\bar\Phi_{f, f}(v, v_*; \theta)$ twice at $\theta = 0$. Using $\Delta(z; 0, \omega) = 0$, $\partial_\theta\Delta(z; 0, \omega) = \frac{r}{2}\omega$, $\partial_\theta^2\Delta(z; 0, \omega) = -\frac{r}{2}\hat z$, and $\frac{1}{2\pi}\int_{\Sphere^1_{\hat z}} \omega_i \omega_j\dd\varphi(\omega) = \frac{1}{2}\Pi_{ij}(\hat z)$ with $\Pi(\hat z) := I - \hat z \otimes \hat z$ and $a(z) := \Pi(\hat z)/r$:
\[
\frac{1}{r^3}\,\partial_\theta^2 \bar\Phi_{f, f}(v, v_*; 0)
= -\frac{z}{2 r^3}\cdot(f_*\nabla f - f\nabla f_*) + \frac{1}{8}\Big(f_* a(z) : D^2 f - 2\langle a(z)\nabla f, \nabla f_*\rangle + f\, a(z) : D^2 f_*\Big).
\]
Notice first that for $r \le 1$, any two post-collisional velocities $v_1 := v + \Delta$ and $v_2 := v_* - \Delta$ satisfy $|v_1 - v_2| = r$ and $|u - v| \le 2r \le 2$ on the segment $[v_1, v_2]$, and $|u|^2 \ge |v|^2 - 4|v|$ together with $|v_*|^2 \le |v|^2 + 2|v| + 1$ allow the extra $\tilde\delta_0$ margin in $\|f\|_{C^2_{v, \gamma + \tilde\delta_0}}$ to absorb the linear $|v|$ shifts, so the mean value theorem yields $|f(v_2)\nabla f(v_1) - f(v_1)\nabla f(v_2)| \le C(\gamma, \tilde\delta_0) M_f^2 r e^{-\gamma(|v|^2 + |v_*|^2)}$, whence
\begin{equation}\label{eq:barPhi-diag-smallr}
\big|\partial_\theta^2 \bar\Phi_{f, f}(v, v_*; \theta)\big| \le C(\gamma, \tilde\delta_0)\, M_f^2\,\min(r^2, r)\, e^{-\gamma(|v|^2 + |v_*|^2)} \qquad \forall\, r > 0,\ \theta \in [0, \pi].
\end{equation}
In particular, $r^{-3}\partial_\theta^2 \bar\Phi_{f, f}(v, v_*; 0) = O(r^{-1}) \in L^1_{\mathrm{loc}}(\R^3_{v_*})$. Integrating $f\, a(z) : D^2_{v_*} f_*$ and one copy of $-\langle a(z)\nabla f, \nabla_{v_*} f_*\rangle$ by parts over $\{|v - v_*| \ge \delta\}$ using $\operatorname{div}_{v_*} a(v - v_*) = -\operatorname{div}_z a(z) = \frac{2 z}{r^3}$ and $a(z)\hat z \equiv 0$ (so the spherical boundary term at $|v - v_*| = \delta$ vanishes identically for every $\delta > 0$) and letting $\delta \downarrow 0$ yields the exact identity
\begin{equation}\label{eq:landau-exact-id}
\begin{aligned}
\int_{\R^3} \frac{1}{r^3}\,\partial_\theta^2 \bar\Phi_{f, f}(v, v_*; 0)\dd v_*
&= \frac{1}{8}\int_{\R^3} \Big((\operatorname{div}_z a(z))\cdot(f_*\nabla f - f\nabla f_*) \\
&\qquad\qquad + f_* a(z) : D^2 f - \langle a(z)\nabla f, \nabla f_*\rangle\Big)\dd v_*
= \frac{1}{8}\, Q_{\mathrm{Landau}}(f, f)(v).
\end{aligned}
\end{equation}

\emph{Step 2: Proof of~(i) (Born-regime limit).}
Fix $v \in \R^3$, any $\delta \in (0, \frac{1}{2}]$, and any $M \in (1, \infty)$, and set $r_*(\delta) := \sqrt{K_*}\,\delta^{-p/2} R^{-p/2}$. Split $R^{2p - 2}(Q_R(f, f)(v) - \Qnc(f, f)(v))$ into four pieces:
\begin{enumerate}[label=(\alph*)]
\item \emph{Small-speed ball $r \le r_*(\delta)$:} Using the sharpened diagonal bound~\eqref{eq:barPhi-diag-smallr} (which adds a factor $r$ on $r \le 1$, since $|\bar\Phi(\theta) - \bar\Phi(0)| \lesssim r^2 \theta^2 \le \pi^2 r^2$ on all of $[0, \pi]$) in Region~1 of Proposition~\ref{prop:consistency} gives $r\int_0^\infty |\bar\Phi(\theta_R) - \bar\Phi(\theta_\infty)|\impb\dd\impb \lesssim M_f^2 r^{3 - 4/p}$ on $r \le r_*(\delta) \le 1$ (for all $R$ sufficiently large depending on $\delta$), which integrates over $|v - v_*| \le r_*(\delta)$ to $\lesssim M_f^2 r_*(\delta)^{6 - 4/p} \asymp_\delta M_f^2 R^{2 - 3p} = o_\delta(R^{2 - 2p})$.
\item \emph{Inner impact disk $r > r_*(\delta)$, $0 < \impb \le \delta R$:} Repeating Subregion~2a of Proposition~\ref{prop:consistency} with upper limit $\delta R$ in place of $\frac{1}{2} R$ yields $o_\delta(R^{2 - 2p})$ from Piece~2a-i and the energy-shift part of Piece~2a-ii, and $\lesssim M_f^2 \delta^{3 - p} R^{2 - 2p}$ from the $\mathcal{T}_R$ integral $\int_0^{\delta R} \impb^{2 - p}\dd\impb$ in Piece~2a-ii.
\item \emph{Far impact tail $r > r_*(\delta)$, $\impb \ge M R$:} Repeating Subregion~2b of Proposition~\ref{prop:consistency} with lower limit $M R$ yields $\lesssim M_f^2 M^{2 - 2p} R^{2 - 2p}$ uniformly in $R \ge 1$.
\item \emph{Born window $r > r_*(\delta)$, $\impb = R\tilde b$ with $\tilde b \in [\delta, M]$:} On this window $\eta K_R(R\tilde b), \eta K_\infty(R\tilde b) \le \frac{1}{4}$, so~\eqref{eq:barPhi-diag-smallr} and Lemma~\ref{lem:scattering-w}(iii) bound the rescaled integrand $I_R(v, v_*, \tilde b) := r R^{2p}\big(\bar\Phi(\theta_R(R\tilde b, \eta)) - \bar\Phi(\theta_\infty(R\tilde b, \eta))\big)\tilde b$ uniformly by $C M_f^2 e^{-\gamma(|v|^2 + |v_*|^2)} \min(1, r^{-1}) r^{-1} \tilde b^{1 - 2p} \in L^1(\R^3_{v_*} \times [\delta, M])$. At fixed $v_* \neq v$ and $\tilde b \in [\delta, M]$, as $R \to \infty$ we have $\eta R^{-p} \to 0$, $s \to 1$, $\xi_{\min}/R \to \tilde b$, and substituting $t = \tilde b/\sqrt{1 - w^2}$ in the $w$-representation~\eqref{eq:theta-w-rep} (with integration by parts) gives the Born asymptotics
\[
\theta_R(R\tilde b, \eta) = \frac{\eta}{2} R^{-p}\,\Theta_{\mathrm{plain}}(\tilde b) + o(R^{-p}), \qquad
\theta_\infty(R\tilde b, \eta) = \frac{\eta}{2} R^{-p}\,\Theta_\infty(\tilde b) + o(R^{-p}).
\]
Since $\bar\Phi \in C^2([-\pi, \pi])$ with $\partial_\theta\bar\Phi(0) = 0$, $\bar\Phi(\theta) - \bar\Phi(0) = \frac{1}{2}\theta^2\partial_\theta^2\bar\Phi(0) + o(\theta^2)$, so pointwise on $\{v_* \neq v\} \times [\delta, M]$,
\[
\lim_{R \to \infty} \mathbf{1}_{r > r_*(\delta)} I_R(v, v_*, \tilde b) = \frac{2}{r^3}\,\partial_\theta^2\bar\Phi_{f, f}(v, v_*; 0)\,\Big(\Theta_{\mathrm{plain}}(\tilde b)^2 - \Theta_\infty(\tilde b)^2\Big)\tilde b.
\]
By dominated convergence as $R \to \infty$, multiplying by $2\pi$ and using~\eqref{eq:landau-exact-id} yields $-\frac{\pi}{2} Q_{\mathrm{Landau}}(f, f)(v) \int_\delta^M (\Theta_\infty^2 - \Theta_{\mathrm{plain}}^2)\tilde b\dd\tilde b$.
\end{enumerate}
Summing (a)--(d) and then sending $\delta \downarrow 0$ and $M \to \infty$ (since $\delta^{3 - p} \to 0$ and $M^{2 - 2p} \to 0$) proves~\eqref{eq:born-expansion}.

\emph{Step 3: Proof of~(ii) (Sharpness lower bound).}
Suppose $Q_{\mathrm{Landau}}(f_0, f_0) \not\equiv 0$. Because $f_0 \in C^1(\R^6)$ with uniform Gaussian decay~\eqref{eq:f-C2-bound}, the weak divergence representation below implies that $x \mapsto \int_{\R^3} \phi(v)\, Q_{\mathrm{Landau}}(f_0, f_0)(x, v)\dd v$ is continuous on $\R^3_x$ for every $\phi \in C^\infty_c(\R^3_v)$, so we may pick $\psi \in C^\infty_c(\R^3 \times \R^3)$ such that $\iint_{\R^6} \psi(x, v)\, Q_{\mathrm{Landau}}(f_0, f_0)(x, v)\dd x\dd v = 1$. Writing the weak Landau pairing as $-\iiint \nabla_v\psi(x, v)\cdot a(v - v_*)\big(f(s, x, v_*)\nabla_v f(s, x, v) - f(s, x, v)\nabla_{v_*} f(s, x, v_*)\big)\dd v_*\dd v\dd x$ (valid with zero boundary terms since $a(z)\hat z \equiv 0$ and $a \in L^1_{\mathrm{loc}}(\R^3)$), continuity of $f, \nabla_v f$ on $[0, T] \times \R^6$ and the uniform Gaussian bound~\eqref{eq:f-C2-bound} imply by dominated convergence that $s \mapsto \iint \psi\, Q_{\mathrm{Landau}}(f(s), f(s))\dd x\dd v$ is continuous on $[0, T]$. Fix $\tau \in (0, T]$ small enough that
\[
\left|\int_0^\tau \iint_{\R^6} \psi(x, v)\, Q_{\mathrm{Landau}}(f(s), f(s))(x, v)\dd x\dd v\dd s\right| \ge \frac{\tau}{2}.
\]
Set $h_R := g_R - f$ ($h_R(0) = 0$) and $H_R := \sup_{t \in [0, T]} \|h_R(t)\|_{\infty, 2\gamma_0 + \delta_0/4}$. Testing the difference equation $(\partial_t + v\cdot\nabla_x) h_R = Q_R(h_R, g_R) + Q_R(f, h_R) + (Q_R(f, f) - \Qnc(f, f))$ against $\psi$ on $[0, \tau] \times \R^6$ and integrating $v\cdot\nabla_x$ by parts onto $\psi$ gives
\begin{equation}\label{eq:sharp-weak-id}
\begin{aligned}
&\int_0^\tau \iint_{\R^6} \psi\Big(Q_R(f, f) - \Qnc(f, f)\Big)\dd x\dd v\dd s \\
&\quad = \iint_{\R^6} \psi h_R(\tau)\dd x\dd v - \int_0^\tau \iint_{\R^6} \Big((v\cdot\nabla_x\psi) h_R + \psi Q_R(h_R, g_R) + \psi Q_R(f, h_R)\Big)\dd x\dd v\dd s.
\end{aligned}
\end{equation}
By Proposition~\ref{prop:Qfh}, $|\iint \psi Q_R(f, h_R)\dd x\dd v| \le C_1(\psi) H_R$ uniformly in $R \ge R_1$. For the term $\iint \psi\, Q_R(h_R, g_R)\dd x\dd v$, applying the measure-preserving elastic involution $\mathcal{I}_R$ of~\eqref{eq:elastic-involution} in Appendix~\ref{app:fixedR} yields
\begin{align*}
&\int_{\R^3} \psi(x, v)\, Q_R(h_R, g_R)(s, x, v)\dd v \\
&\quad = \int_{\R^3}\int_{\R^3}\int_{|b| < R} |v - v_*|\, h_R(s, x, v)\, g_R(s, x, v_*)\big(\psi(x, v'_R) - \psi(x, v)\big)\dd^2 b\dd v_*\dd v.
\end{align*}
By azimuthal evenness of $\theta \mapsto \frac{1}{2\pi}\int_{\Sphere^1_{\hat z}} (\psi(x, v + \Delta) - \psi(x, v))\dd\varphi(\omega)$ (bounded by $C_\psi\min(1, (r + r^2)\theta^2)$), splitting the $\impb$-integral at $\impb_1(r) = (8 C_K/r^2)^{1/p}$ and using $\|g_R(s)\|_{\infty, 2\gamma_0 + \delta_0/4} \le 2 M_f$ gives $|\iint \psi Q_R(h_R, g_R)\dd x\dd v| \le C_2(\psi) H_R$ uniformly in $R \ge R_1$ and $s \in [0, \tau]$. Thus the right-hand side of~\eqref{eq:sharp-weak-id} is bounded in modulus by $(C_0(\psi) + \tau C_3(\psi)) H_R$. Multiplying~\eqref{eq:sharp-weak-id} by $R^{2p - 2}$ and letting $R \to \infty$ using~\eqref{eq:born-expansion} and dominated convergence (dominated by Proposition~\ref{prop:consistency}'s uniform bound $C_3' M_f^2 e^{-\gamma|v|^2}$) yields
\[
\liminf_{R \to \infty} R^{2p - 2} H_R \ge \frac{\pi c_{\mathrm{plain}}(p)\,\tau}{4\big(C_0(\psi) + \tau C_3(\psi)\big)} > 0,
\]
proving~\eqref{eq:sharp-lower-bound}.
\end{proof}

In particular, $Q_{\mathrm{Landau}}(f_0, f_0) \not\equiv 0$ holds whenever at some $x_0 \in \R^3$ the profile $h(v) := f_0(x_0, v)$ is strictly positive on $\R^3_v$, obeys $|\nabla_v \log h(v)| \lesssim \vbr{v}^m$ for some $m \ge 0$, and is not a Gaussian Maxwellian (for example, an anisotropic Gaussian or an equal-variance mixture of two shifted Gaussians). Indeed,~\eqref{eq:f-C2-bound} and polynomial growth of $|\log h|, |\nabla_v \log h|$ justify integrating by parts in the Landau entropy dissipation identity
\begin{align*}
&-\int_{\R^3} (\log h)\, Q_{\mathrm{Landau}}(h, h)\dd v \\
&\qquad = \frac{1}{2}\iint_{\R^3 \times \R^3} h(v) h(v_*)\,\frac{\big|\Pi(\widehat{v - v_*})\big(\nabla_v\log h(v) - \nabla_{v_*}\log h(v_*)\big)\big|^2}{|v - v_*|}\dd v\dd v_* \ge 0;
\end{align*}
vanishing of the nonnegative integrand forces $F(v) := \nabla_v \log h(v)$ to satisfy $F(v) - F(v_*) \parallel (v - v_*)$ for all $v \neq v_*$, whence the three-point identity on any two linearly independent displacements forces $F(v) = b + \lambda v$ globally and thus $h(v) = C e^{\frac{\lambda}{2}|v|^2 + b \cdot v}$.

\subsection{Perturbed weighted Gr\"onwall comparison without attainment}

We now assemble Propositions~\ref{prop:Qhg}, \ref{prop:Qfh}, and~\ref{prop:consistency} into the perturbed cutoff-removal comparison theorem invoked in Section~\ref{sec:newton-derivation} (both for Theorem~\ref{thm:cutoff-stability} and for the expanding-ball localization bridge of Subsection~\ref{subsec:localization-bridge} and Section~\ref{sec:nsf}).

\begin{theorem}[Perturbed weighted cutoff-removal Gr\"onwall without attainment]\label{thm:gronwall-perturbed}
Fix $p \in (1, 2]$, the plain shifted truncation $\phi_R(\xi) = (\xi^{-p} - R^{-p})_+$ of Definition~\ref{def:cutoff}, and parameters $\gamma_0, \delta_0, T, \omega > 0$. Recall the linearly decreasing Gaussian exponent
\[
\kappa_0 := \frac{\delta_0}{4 T}, \qquad \gamma(t) := 2\gamma_0 + \frac{\delta_0}{2} - \kappa_0 t \in \left[2\gamma_0 + \frac{\delta_0}{4},\; 2\gamma_0 + \frac{\delta_0}{2}\right], \qquad t \in [0, T].
\]
Let $T_1 \in (0, T]$ and $R \ge R_0 := 1$. Suppose:
\begin{enumerate}[label=(\alph*)]
\item $g_R \in C^1([0, T_1] \times \R^3 \times \R^3)$ is a nonnegative classical solution of $(\partial_t + v \cdot \nabla_x) g_R = \omega\, Q_R(g_R, g_R)$ satisfying $\sup_{t \in [0, T_1]} \|g_R(t)\|_{\infty, \gamma(t)} \le A < \infty$;
\item $\widetilde F \in C^1([0, T_1] \times \R^3 \times \R^3)$ (not assumed nonnegative) solves
\[
(\partial_t + v \cdot \nabla_x) \widetilde F = \omega\, \Qnc(\widetilde F, \widetilde F) + \Res \quad \text{on } [0, T_1] \times \R^3 \times \R^3,
\]
with $\sup_{t \in [0, T_1]} \|\widetilde F(t)\|_{C^2_{v, 2\gamma_0 + \delta_0}} \le M_F < \infty$ and $\eps_{\mathrm{res}} := \sup_{t \in [0, T_1]} \|\Res(t)\|_{\infty, \gamma(t)} < \infty$.
\end{enumerate}
Let $C_1', C_2'$ be the constants of Propositions~\ref{prop:Qhg}--\ref{prop:Qfh} for $[\gamma_{\min}, \gamma_{\max}] = [2\gamma_0 + \frac{\delta_0}{4}, 2\gamma_0 + \frac{\delta_0}{2}]$, let $C_{\mathrm{con}} := C_3'$ be the $R$-independent constant of Proposition~\ref{prop:consistency} with $\tilde\delta_0 := \frac{\delta_0}{2}$, and set
\[
\Lambda_*^{\mathrm{eff}} := \omega\big(C_1' A + C_2' M_F\big) \ge 0.
\]
Then for every $t \in [0, T_1]$,
\begin{equation}\label{eq:gronwall-perturbed}
\|g_R(t) - \widetilde F(t)\|_{\infty, \gamma(t)}
\le e^{\Lambda_*^{\mathrm{eff}} t}\, \|g_R(0) - \widetilde F(0)\|_{\infty, \gamma(0)}
+ \frac{e^{\Lambda_*^{\mathrm{eff}} t} - 1}{\Lambda_*^{\mathrm{eff}}} \Big(\omega C_{\mathrm{con}} M_F^2 R^{2 - 2p} + \eps_{\mathrm{res}}\Big)
\end{equation}
(interpreting $(e^{\Lambda_*^{\mathrm{eff}} t} - 1)/\Lambda_*^{\mathrm{eff}}$ as $t$ when $\Lambda_*^{\mathrm{eff}} = 0$).
\end{theorem}

\begin{proof}
Set $h := g_R - \widetilde F$, $H(t, x, v) := e^{\gamma(t)|v|^2} h(t, x, v)$, and $E := \omega C_{\mathrm{con}} M_F^2 R^{2 - 2p} + \eps_{\mathrm{res}}$. Subtracting the two PDEs and writing $Q_R(h, g_R) = Q_R^+(h, g_R) - \nu_R[g_R]\, h$ yields
\[
(\partial_t + v \cdot \nabla_x) h + \omega\,\nu_R[g_R]\, h
= \omega\Big(Q_R^+(h, g_R) + Q_R(\widetilde F, h) + \big(Q_R(\widetilde F, \widetilde F) - \Qnc(\widetilde F, \widetilde F)\big)\Big) - \Res.
\]
Multiplying by $e^{\gamma(t)|v|^2}$ (using $\gamma'(t) = -\kappa_0$) gives along every free-transport characteristic $s \mapsto (s, x - (t - s)v, v)$ on $[0, t]$:
\[
\frac{\dd}{\dd s}\Big(H\big(s, x - (t - s)v, v\big)\Big) + \Big(D_0(s) + \kappa_0 |v|^2\Big) H\big(s, x - (t - s)v, v\big) = \mathcal{S}(s),
\]
where $D_0(s) := \omega\,\nu_R[g_R](s, x - (t - s)v, v) \ge 0$ and
\[
\mathcal{S}(s) := e^{\gamma(s)|v|^2}\Big[\omega\Big(Q_R^+(h, g_R) + Q_R(\widetilde F, h) + Q_R(\widetilde F, \widetilde F) - \Qnc(\widetilde F, \widetilde F)\Big) - \Res\Big]\!\big(s, x - (t - s)v, v\big).
\]
Because $2\gamma_0 + \delta_0 - \gamma(s) \ge \frac{\delta_0}{2} = \tilde\delta_0$ and $g_R \ge 0$ satisfies $\|g_R(s)\|_{\infty, \gamma(s)} \le A$, Propositions~\ref{prop:Qhg}, \ref{prop:Qfh}, and~\ref{prop:consistency} imply
\begin{equation}\label{eq:S-bound}
|\mathcal{S}(s)| \le \big(D_0(s) + \Lambda_*^{\mathrm{eff}}\big)\|H(s)\|_\infty + E \qquad \forall s \in [0, t].
\end{equation}
Let $D(s) := D_0(s) + \kappa_0 |v|^2 \ge 0$. Since $H$ is continuous on $[0, T_1] \times \R^6$, the supremum $s \mapsto \|H(s)\|_\infty$ is lower semicontinuous and hence Borel measurable. Integrating the characteristic ODE with integrating factor $\exp\big(-\int_s^t D(\tau)\dd\tau\big)$ and substituting~\eqref{eq:S-bound} yields, for all $(t, x, v) \in [0, T_1] \times \R^3 \times \R^3$,
\begin{equation}\label{eq:H-duhamel}
|H(t, x, v)| \le e^{-\int_0^t D(\tau)\dd\tau} \|H(0)\|_\infty + \int_0^t e^{-\int_s^t D(\tau)\dd\tau}\Big(\big(D_0(s) + \Lambda_*^{\mathrm{eff}}\big)\|H(s)\|_\infty + E\Big)\dd s.
\end{equation}

Because the collision frequency $\nu_R[g_R](t, x, v)$ grows linearly in $|v|$ and the supremum of $|H(t, x, v)|$ over $\R^6$ need not be attained, we close the weighted Gr\"onwall bound directly from~\eqref{eq:H-duhamel} by an integrating-factor contradiction. Let $\alpha(t) \ge 0$ denote the right-hand side of~\eqref{eq:gronwall-perturbed}, which solves $\alpha'(t) = \Lambda_*^{\mathrm{eff}} \alpha(t) + E$ with $\alpha(0) = \|H(0)\|_\infty$. Set $\Lambda_1 := \Lambda_*^{\mathrm{eff}} + 1$ and define
\[
K := \sup_{t \in [0, T_1]} e^{-\Lambda_1 t}\Big(\|H(t)\|_\infty - \alpha(t)\Big).
\]
Because $\|H(t)\|_\infty \le A + M_F$ and $\alpha(t) \ge 0$, we have $K < \infty$. To prove~\eqref{eq:gronwall-perturbed}, it suffices to show $K \le 0$. Suppose for contradiction that $K > 0$, and set $\tilde\alpha(s) := \alpha(s) + K e^{\Lambda_1 s}$. Then $\|H(s)\|_\infty \le \tilde\alpha(s)$ for all $s \in [0, T_1]$, $\tilde\alpha(0) = \|H(0)\|_\infty + K$, $\tilde\alpha(s) \ge K e^{\Lambda_1 s} \ge K$, and $\tilde\alpha'(s) = \Lambda_*^{\mathrm{eff}}\tilde\alpha(s) + E + K e^{\Lambda_1 s}$. Substituting $\|H(s)\|_\infty \le \tilde\alpha(s)$ into~\eqref{eq:H-duhamel} and using $D_0(s) = D(s) - \kappa_0|v|^2$ and $\Lambda_*^{\mathrm{eff}}\tilde\alpha(s) + E = \tilde\alpha'(s) - K e^{\Lambda_1 s}$ gives
\begin{align*}
|H(t, x, v)|
&\le e^{-\int_0^t D(\tau)\dd\tau}\|H(0)\|_\infty + \int_0^t \frac{\dd}{\dd s}\!\left(e^{-\int_s^t D(\tau)\dd\tau}\tilde\alpha(s)\right)\dd s \\
&\qquad - \int_0^t e^{-\int_s^t D(\tau)\dd\tau}\Big(\kappa_0|v|^2\tilde\alpha(s) + K e^{\Lambda_1 s}\Big)\dd s \\
&\le \tilde\alpha(t) - K\left(e^{-\int_0^t D(\tau)\dd\tau} + (\kappa_0|v|^2 + 1)\int_0^t e^{-\int_s^t D(\tau)\dd\tau}\dd s\right).
\end{align*}
At fixed $R$, the bound $\|g_R(\tau)\|_{\infty, \gamma(\tau)} \le A$ implies $D_0(\tau) \le \omega\pi R^2 A \int_{\R^3}(|v| + |v_*|)e^{-2\gamma_0|v_*|^2}\dd v_* \le C_R^*(1 + |v|)$ uniformly on $[0, T_1] \times \R^6$. Hence there exists a constant $C_R^{**} \ge 1$, depending on $(R, \omega, A, \gamma_0, \kappa_0)$ but independent of $(t, x, v)$, such that $D(\tau) = D_0(\tau) + \kappa_0|v|^2 \le C_R^{**}(\kappa_0|v|^2 + 1) =: M_v$ for all $\tau \in [0, t]$. Therefore
\[
e^{-\int_0^t D(\tau)\dd\tau} + (\kappa_0|v|^2 + 1)\int_0^t e^{-\int_s^t D(\tau)\dd\tau}\dd s
\ge e^{-M_v t} + \frac{1}{C_R^{**}}\big(1 - e^{-M_v t}\big) \ge \frac{1}{C_R^{**}}
\]
for every $(t, x, v) \in [0, T_1] \times \R^3 \times \R^3$. Consequently,
\[
|H(t, x, v)| - \alpha(t) \le K e^{\Lambda_1 t} - \frac{K}{C_R^{**}} \le K\left(1 - \frac{e^{-\Lambda_1 T_1}}{C_R^{**}}\right) e^{\Lambda_1 t},
\]
and dividing by $e^{\Lambda_1 t}$ and taking the supremum over $(t, x, v) \in [0, T_1] \times \R^6$ gives $K \le K\big(1 - e^{-\Lambda_1 T_1}/C_R^{**}\big)$, contradicting $K > 0$. Thus $K \le 0$, proving~\eqref{eq:gronwall-perturbed}.
\end{proof}

\section{Classical continuation, rescaling, and expanding-ball localization}\label{sec:newton-derivation}

In this section we establish fixed-$R$ classical continuation for the truncated Boltzmann equation, prove the perturbed continuation and cutoff-removal theorem (Theorem~\ref{thm:cutoff-res}), and execute the $R$-rescaling to Deng--Jiang--Wu~\cite[Theorem~1.8]{DJW2026} and expanding-ball localization to prove Corollary~\ref{thm:noncutoff-newton} and Theorem~\ref{thm:global-maxwellian}. Throughout, we fix $p \in (1, 2]$, $\phi_R(\xi) = (\xi^{-p} - R^{-p})_+$, and parameters $\gamma_0, \delta_0, T, \omega > 0$. Recall
\begin{equation}\label{eq:sec4-gamma}
\kappa_0 := \frac{\delta_0}{4 T}, \qquad \gamma(t) := 2\gamma_0 + \frac{\delta_0}{2} - \kappa_0 t \in \left[2\gamma_0 + \frac{\delta_0}{4},\; 2\gamma_0 + \frac{\delta_0}{2}\right], \qquad t \in [0, T],
\end{equation}
and the free-transport semigroup $(S(r) h)(x, v) := h(x - r v, v)$.

\subsection{Global classical continuation and proof of Theorem~\ref{thm:cutoff-stability}}

At any fixed range $R \ge 1$, the active impact disk has finite area $\pi R^2$, and Proposition~\ref{prop:local-classical} (proved in Appendix~\ref{app:fixedR} via damped Picard iteration and the Volterra bound of Lemma~\ref{lem:bilinear-volterra}) supplies local nonnegative $C^1_{t,x,v}$ solutions on uniform time steps $\Delta t = \Delta t(R, \omega, M, \gamma_0, \delta_0, T) > 0$. Combining Proposition~\ref{prop:local-classical} with the perturbed $O(R^{2 - 2p})$ stability bound of Theorem~\ref{thm:gronwall-perturbed} yields global classical continuation on $[0, T]$.

\begin{theorem}[Perturbed global classical continuation and $O(R^{2 - 2p})$ cutoff removal]\label{thm:cutoff-res}
Let $p \in (1, 2]$, let $\phi_R(\xi) = (\xi^{-p} - R^{-p})_+$, and let $\gamma_0, \delta_0, T, \omega > 0$. Suppose $\widetilde F \in C^1([0, T] \times \R^3 \times \R^3)$ solves
\begin{equation}\label{eq:cutoff-res-F}
(\partial_t + v \cdot \nabla_x) \widetilde F = \omega\, \Qnc(\widetilde F, \widetilde F) + \Res, \qquad \widetilde F|_{t = 0} = \widetilde F_0,
\end{equation}
with nonnegative initial datum $\widetilde F_0 \ge 0$ (without assuming $\widetilde F(t) \ge 0$ for $t > 0$) and uniform weighted $C^2_v$ bounds
\begin{align*}
\sup_{t \in [0, T]} \|\widetilde F(t)\|_{C^2_{v, 2\gamma_0 + \delta_0}} &\le M_F < \infty, \qquad
\|\nabla_x \widetilde F_0\|_{\infty, 2\gamma_0} < \infty, \\
\eps_{\mathrm{res}} &:= \sup_{t \in [0, T]} \|\Res(t)\|_{\infty, \gamma(t)} < \infty.
\end{align*}
Let $R_0 := 1$, $\Lambda_*^{\mathrm{eff}} = \Lambda_*^{\mathrm{eff}}(p, \gamma_0, \delta_0, T, \omega, M_F) \ge 0$, and $C_{\mathrm{con}} = C_{\mathrm{con}}(p, \gamma_0, \delta_0)$ be the $R$-independent constants of Theorem~\ref{thm:gronwall-perturbed} with $A = 2 M_F$ (interpreting $(e^{\Lambda_*^{\mathrm{eff}} T} - 1)/\Lambda_*^{\mathrm{eff}}$ as $T$ when $\Lambda_*^{\mathrm{eff}} = 0$). Whenever $R \ge R_0$ and $\eps_{\mathrm{res}}$ satisfy
\begin{equation}\label{eq:small-total-err}
\frac{e^{\Lambda_*^{\mathrm{eff}} T} - 1}{\Lambda_*^{\mathrm{eff}}} \Big( \omega C_{\mathrm{con}} M_F^2 R^{2 - 2p} + \eps_{\mathrm{res}} \Big) \le \frac{1}{2} M_F,
\end{equation}
the truncated Boltzmann Cauchy problem
\begin{equation}\label{eq:cutoff-res-gR}
(\partial_t + v \cdot \nabla_x) g_R = \omega\, Q_R(g_R, g_R) \quad \text{on } [0, T] \times \R^3 \times \R^3, \qquad g_R|_{t = 0} = \widetilde F_0,
\end{equation}
admits a nonnegative classical solution $g_R \in C^1([0, T] \times \R^3 \times \R^3)$, unique in the Gaussian-bounded classical class $\sup_{t \in [0, T]} \|g_R(t)\|_{\infty, 2\gamma_0} < \infty$, satisfying $\sup_{t \in [0, T]} \|g_R(t)\|_{\infty, \gamma(t)} \le 2 M_F$ and
\begin{equation}\label{eq:cutoff-res-err}
\sup_{t \in [0, T]} \|g_R(t) - \widetilde F(t)\|_{\infty, 2\gamma_0 + \delta_0/4} \le \frac{e^{\Lambda_*^{\mathrm{eff}} T} - 1}{\Lambda_*^{\mathrm{eff}}} \Big( \omega C_{\mathrm{con}} M_F^2 R^{2 - 2p} + \eps_{\mathrm{res}} \Big).
\end{equation}
Moreover, whenever $\iint_{\R^3 \times \R^3} e^{\gamma_0 |v|^2} \widetilde F_0(x, v)\dd x\dd v < \infty$ (in particular, whenever $\|\widetilde F_0\|_{\Bol_{2\gamma_0}} < \infty$), the solution obeys
\[
\sup_{t \in [0, T]} \iint_{\R^3\times\R^3} e^{\frac{\gamma_0}{2}|v|^2} g_R(t, x, v)\dd x\dd v < \infty
\]
and conserves total mass and kinetic energy:
\begin{equation}\label{eq:mass-energy-cons}
\begin{aligned}
\iint_{\R^3 \times \R^3} g_R(t, x, v)\dd x\dd v &= \iint_{\R^3 \times \R^3} \widetilde F_0(x, v)\dd x\dd v, \\
\iint_{\R^3 \times \R^3} |v|^2 g_R(t, x, v)\dd x\dd v &= \iint_{\R^3 \times \R^3} |v|^2 \widetilde F_0(x, v)\dd x\dd v
\end{aligned}
\end{equation}
for all $t \in [0, T]$.
\end{theorem}

\begin{proof}
The case $M_F = 0$ is trivial ($g_R \equiv 0$); assume $M_F > 0$. Fix $R \ge R_0$ obeying~\eqref{eq:small-total-err}, let $\Delta t > 0$ be the fixed step size from Proposition~\ref{prop:local-classical} with $M = M_F$, and partition $[0, T]$ by $t_k := \min(T, k\Delta t)$ for $k = 0, \dots, N_{\mathrm{step}} := \lceil T/\Delta t \rceil$. At $k = 0$, $\widetilde F_0$ satisfies $\|\widetilde F_0\|_{\infty, \gamma(0)} \le M_F \le \frac{3}{2} M_F$, $\|\vbr{v}^2 e^{\gamma(0)|v|^2} \widetilde F_0\|_\infty \le C(\delta_0) M_F < \infty$, and $\|\nabla_x \widetilde F_0\|_{\infty, 2\gamma_0} + \|\nabla_v \widetilde F_0\|_{\infty, 2\gamma_0} < \infty$. Inductively, given $g_R \in C^1([0, t_k] \times \R^6)$ with $\|g_R(t_k)\|_{\infty, \gamma(t_k)} \le \frac{3}{2} M_F$, Proposition~\ref{prop:local-classical} extends $g_R$ uniquely to $[t_k, t_{k+1}]$ (with matching left/right time derivatives at $t_k$), satisfying $\sup_{[0, t_{k+1}]} \|g_R\|_{\infty, \gamma} \le 2 M_F$ and $\sup_{[0, t_{k+1}]} \|\vbr{v}^2 e^{\gamma|v|^2} g_R\|_\infty < \infty$. Applying Theorem~\ref{thm:gronwall-perturbed} on $[0, t_{k+1}]$ with $A = 2 M_F$ and $g_R(0) - \widetilde F(0) = 0$ (which requires nonnegativity only for $g_R$, not for $\widetilde F$) yields
\[
\sup_{t \in [0, t_{k+1}]} \|g_R(t) - \widetilde F(t)\|_{\infty, \gamma(t)} \le \frac{e^{\Lambda_*^{\mathrm{eff}} T} - 1}{\Lambda_*^{\mathrm{eff}}} \Big( \omega C_{\mathrm{con}} M_F^2 R^{2 - 2p} + \eps_{\mathrm{res}} \Big) \le \frac{1}{2} M_F,
\]
resetting $\|g_R(t_{k+1})\|_{\infty, \gamma(t_{k+1})} \le \frac{3}{2} M_F$. Induction constructs $g_R \in C^1([0, T] \times \R^6)$ obeying~\eqref{eq:cutoff-res-err}. Uniqueness in the Gaussian-bounded classical class $\sup_{[0, T]} \|\tilde g\|_{\infty, 2\gamma_0} < \infty$ follows by marching across $[0, T]$ with Lemma~\ref{lem:bilinear-volterra} at $\hat\gamma(t) = 2\gamma_0 - \frac{\gamma_0}{2T} t$.

Finally, suppose $\iint_{\R^3\times\R^3} e^{\gamma_0 |v|^2} \widetilde F_0(x, v)\dd x\dd v < \infty$ (partitioning $\R^3$ into unit cubes $k + [-\frac{1}{2}, \frac{1}{2})^3 \subset \{|x - k| \le \sqrt{3}\}$ shows $\iint e^{\gamma_0|v|^2} \widetilde F_0\dd x\dd v \le (\pi/\gamma_0)^{3/2} \|\widetilde F_0\|_{\Bol_{2\gamma_0}}$). Iterating~\eqref{eq:local-L1-exp} across the $N_{\mathrm{step}}$ steps of Proposition~\ref{prop:local-classical} gives
\[
\sup_{t \in [0, T]} \iint_{\R^3 \times \R^3} e^{\frac{\gamma_0}{2}|v|^2} g_R(t, x, v)\dd x\dd v \le 2^{N_{\mathrm{step}}} \iint_{\R^3 \times \R^3} e^{\gamma_0 |v|^2} \widetilde F_0(x, v)\dd x\dd v < \infty,
\]
whence $\sup_{t \in [0, T]} \iint \vbr{v}^4 g_R(t, x, v)\dd x\dd v < \infty$. Multiplying~\eqref{eq:cutoff-res-gR} by $\zeta(x/\tilde R)\zeta(v/V)\psi(v)$ ($\psi \in \{1, |v|^2\}$, $\zeta \in C^\infty_c(B_2)$ with $\zeta \equiv 1$ on $B_1$), integrating in $(x, v)$ and over $[0, t]$, integrating $v \cdot \nabla_x g_R$ by parts in $x$ while $V < \infty$ is fixed, sending $V \to \infty$ by dominated convergence, noting $\int \psi(v) Q_R(g_R, g_R)\dd v = 0$ by the measure-preserving elastic involution $\mathcal{I}_R$ of~\eqref{eq:elastic-involution} (together with $v \leftrightarrow v_*$ symmetry), and sending $\tilde R \to \infty$ establishes~\eqref{eq:mass-energy-cons}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cutoff-stability}]
Apply Theorem~\ref{thm:cutoff-res} with $\omega = 1$, $\widetilde F = f$, and $\Res = 0$. Since $p \in (1, 2]$ implies $2 - 2p < 0$,~\eqref{eq:small-total-err} holds for all $R \ge R_1 = R_1(p, \gamma_0, \delta_0, T, M_f)$, establishing~(i)--(ii). Under the hypotheses of~(iii), $\|f_0\|_{\Bol_{2\gamma_0}} < \infty$ implies $\iint e^{\gamma_0|v|^2} f_0\dd x\dd v < \infty$, so Theorem~\ref{thm:cutoff-res} yields~\eqref{eq:mass-energy-cons} and Lemma~\ref{lem:scheffe-L1} with $\gamma_* = 2\gamma_0 + \frac{\delta_0}{4}$ proves~\eqref{eq:cutoff-L1}.
\end{proof}

\subsection{\texorpdfstring{$R$}{R}-rescaling to Deng--Jiang--Wu and proof of Corollary~\ref{thm:noncutoff-newton}}\label{subsec:rescaling}

\begin{proof}[Proof of Corollary~\ref{thm:noncutoff-newton}]
Fix $R \ge R_1$ (with $R_1$ from Theorem~\ref{thm:cutoff-stability}) and let $g_R \in C^1([0, T] \times \R^3 \times \R^3)$ be the unique nonnegative classical probability-density solution of $(\partial_t + v\cdot\nabla_x) g_R = Q_R(g_R, g_R)$, $g_R|_{t = 0} = f_0$, given by Theorem~\ref{thm:cutoff-stability}.

\emph{Step 1: $R$-rescaling to unit interaction range.}
Define $\tilde\Phi_R(q) := \phi_R(R |q|) = R^{-p}(|q|^{-p} - 1)_+$, $\widetilde T_R := R^{-1} T$, and
\begin{equation}\label{eq:LambdaR-rescale}
\tilde g_R(S, Y, v) := R^3 g_R(R S,\, R Y,\, v), \qquad \tilde f_{0, R}(Y, v) := R^3 f_0(R Y,\, v).
\end{equation}
We verify every hypothesis of Deng--Jiang--Wu~\cite[Theorem~1.8]{DJW2026} in $d = 3$:
\begin{enumerate}[label=(\alph*)]
\item \emph{Potential assumptions (\cite[Assumptions~1.5--1.7]{DJW2026}):} Writing $\tilde\Phi_R(q) = \tilde\phi_R(|q|)$, $\tilde\Phi_R$ is radial, nonnegative, nonincreasing, supported in $\{|q| \le 1\}$, $C^2$ on $\{0 < |q| < 1\}$ with bounded derivatives up to $1^-$, unbounded near $0$, and obeys $|\nabla\tilde\Phi_R| = p R^{-p}|q|^{-p - 1} \neq 0$, $u\tilde\phi_R''(u) + 2\tilde\phi_R'(u) = p(p - 1) R^{-p} u^{-p - 1} > 0$ on $(0, 1)$, and the nonvanishing boundary-slope branch $\tilde\phi_R'(1^-) = -p R^{-p} < 0$ ($C^0_\Phi = 0$ in~\cite[Proposition~A.3]{DJW2026}).
\item \emph{Boltzmann equation and normalization:} Changing variables $x = R Y$ gives $\iint \tilde g_R\dd Y\dd v = 1$; since $\phi_R(\xi) = \tilde\Phi_R(\xi/R)$, changing $b = R\tilde b$ ($\dd^2 b = R^2\dd^2\tilde b$) yields $Q_R(h, h) = R^2 Q_{\tilde\Phi_R}(h, h)$ and hence $(\partial_S + v\cdot\nabla_Y)\tilde g_R = R^4 Q_R(g_R, g_R) = Q_{\tilde\Phi_R}(\tilde g_R, \tilde g_R)$, matching~\cite[Eq.~(1.13)]{DJW2026}.
\item \emph{Envelopes:} By Theorem~\ref{thm:cutoff-stability}(i), $\sup_{0 \le S \le \widetilde T_R} \|\tilde g_R(S)\|_{\infty, 2\gamma_0} \le 2 R^3 M_f < \infty$. Since $R \ge 1$, each rescaled ball $\{|x - R k| \le \sqrt{3} R\}$ ($k \in \Z^3$) is covered by unit-lattice balls $\{|x - \ell| \le \sqrt{3}\}$ with $|k - R^{-1}\ell| \le 2\sqrt{3}$ (bounded overlap $C_3$), giving
\[
\|\tilde f_{0, R}\|_{\Bol_{2\gamma_0}} \le C_3 R^3 \|f_0\|_{\Bol_{2\gamma_0}} < \infty, \qquad
\|\nabla_Y \tilde f_{0, R}\|_{\Bol_{2\gamma_0}} \le C_3 R^4 \|\nabla_x f_0\|_{\Bol_{2\gamma_0}} < \infty.
\]
\end{enumerate}

\emph{Step 2: Microscopic coordinate correspondence and diagonal threshold.}
Under $X_i(t) := R Y_i(R^{-1} t)$, $v_i(t) := V_i(R^{-1} t)$, $\nabla\tilde\Phi_R(q) = R(\nabla\Phi_R)(R q)$ maps~\cite[Definitions~1.1 and~1.3]{DJW2026} (potential $\tilde\Phi_R$, range $\eps$, activity $\eps^{-2}$, initial density $\tilde f_{0, R}$) identically onto~\eqref{eq:newton-intro}--\eqref{eq:factorial-marginal}, with $F_k^{\eps, R}(t, X_k, V_k) = R^{-3k} \widetilde F_k^{\eps, R}(R^{-1} t, R^{-1} X_k, V_k)$ and the exact $L^1$ isometry
\begin{equation}\label{eq:L1-isometry}
\big\| F_k^{\eps, R}(t) - g_R(t)^{\otimes k} \big\|_{L^1((\R^3 \times \R^3)^k)} = \big\| \widetilde F_k^{\eps, R}(R^{-1} t) - \tilde g_R(R^{-1} t)^{\otimes k} \big\|_{L^1((\R^3 \times \R^3)^k)}.
\end{equation}
Applying~\cite[Theorem~1.8]{DJW2026} at each fixed $R \ge R_1$ yields a universal exponent $\theta_{\mathrm{DJW}} = \theta_{\mathrm{DJW}}(3, 0) > 0$ and threshold $\eps_0(R) > 0$ such that for all $0 < \eps \le \eps_0(R)$ and $1 \le k \le |\log\eps|$,
\begin{equation}\label{eq:djw-bound}
\sup_{0 \le t \le T} \big\| F_k^{\eps, R}(t) - g_R(t)^{\otimes k} \big\|_{L^1((\R^3 \times \R^3)^k)} \le \eps^{\theta_{\mathrm{DJW}}}.
\end{equation}
Setting $\eps_*(R) := \min(\eps_0(R), R^{-4}, e^{-2})$ (so $R^3\eps_*(R) \le R^{-1} \to 0$) and applying the triangle inequality with $\|g_R^{\otimes k} - f^{\otimes k}\|_{L^1} \le k\|g_R - f\|_{L^1}$ and Theorem~\ref{thm:cutoff-stability}(iii) proves~(i). For~(ii), $0 \le F_1^{\eps, R}(0) \le f_0$ and conservation of $N$ give $\iint F_1^{\eps, R}(t)\dd z \le 1$, so expanding $\E[(\eps^2\sum_{i=1}^N a(z_i(t)) - \iint a f(t)\dd z)^2]$ via~\eqref{eq:factorial-marginal} ($k = 1, 2$) bounds it by $\|a\|_\infty^2(\|F_2^{\eps, R} - f^{\otimes 2}\|_{L^1} + 2\|F_1^{\eps, R} - f\|_{L^1} + \eps^2) \to 0$, and Chebyshev's inequality concludes.
\end{proof}

\subsection{Expanding-ball spatial localization and global near-Maxwellian flows}\label{subsec:localization-bridge}

Fix a smooth radial spatial cutoff $\zeta \in C^\infty_c(\R^3)$ such that $0 \le \zeta \le 1$, $\zeta(x) = 1$ for $|x| \le 1$, and $\zeta(x) = 0$ for $|x| \ge 2$. For each spatial radius $\Rball \ge 1$, set $\zeta_{\Rball}(x) := \zeta(x/\Rball)$, so that $\supp(\zeta_{\Rball}) \subset B_{2\Rball}$, $\zeta_{\Rball} \equiv 1$ on $B_{\Rball}$, and $\|\nabla_x \zeta_{\Rball}\|_\infty \le C_\zeta / \Rball$ with $C_\zeta := \|\nabla \zeta\|_\infty$. Recall the linearly decreasing Gaussian exponent $\gamma(t)$ from~\eqref{eq:sec4-gamma}.

For $\sigma \in \{0, 1\}$, $\Kn > 0$, and $T > 0$, consider a nonnegative classical solution $F^{\Kn} \in C^1([0, T] \times \R^3 \times \R^3)$ of the scaled non-cutoff Boltzmann equation
\begin{equation}\label{eq:boltz-scaled}
\partial_t F^{\Kn} + \Kn^{-\sigma} v \cdot \nabla_x F^{\Kn} = \Kn^{-(1 + \sigma)} \Qnc(F^{\Kn}, F^{\Kn}) \qquad \text{on } [0, T] \times \R^3 \times \R^3.
\end{equation}
Define the spatially localized profile and its total mass by
\begin{equation}\label{eq:Ftilde-Rball-def}
\widetilde F_{\Rball}(t, x, v) := \zeta_{\Rball}(x) F^{\Kn}(t, x, v), \qquad M_{\Kn, \Rball} := \iint_{\R^3 \times \R^3} \zeta_{\Rball}(x) F^{\Kn}(0, x, v)\dd x\dd v.
\end{equation}
Because $\Qnc$ acts solely in the velocity variable and is bilinear, $\Qnc(\widetilde F_{\Rball}, \widetilde F_{\Rball}) = \zeta_{\Rball}^2 \Qnc(F^{\Kn}, F^{\Kn})$. Multiplying~\eqref{eq:boltz-scaled} by $\zeta_{\Rball}(x)$ therefore shows that $\widetilde F_{\Rball}$ satisfies the forced non-cutoff equation
\begin{equation}\label{eq:Ftilde-Rball-pde}
\partial_t \widetilde F_{\Rball} + \Kn^{-\sigma} v \cdot \nabla_x \widetilde F_{\Rball} = \Kn^{-(1 + \sigma)} \Qnc(\widetilde F_{\Rball}, \widetilde F_{\Rball}) + \Res_{\Rball}^{(\sigma)},
\end{equation}
with explicit localization residual
\begin{equation}\label{eq:Res-Rball-def}
\begin{aligned}
\Res_{\Rball}^{(\sigma)}(t, x, v) &:= \Kn^{-(1 + \sigma)} \zeta_{\Rball}(x)\big(1 - \zeta_{\Rball}(x)\big)\,\Qnc(F^{\Kn}, F^{\Kn})(t, x, v) \\
&\quad + \Kn^{-\sigma} \big(v \cdot \nabla_x \zeta_{\Rball}(x)\big) F^{\Kn}(t, x, v).
\end{aligned}
\end{equation}

\begin{proposition}[Expanding-ball localization, $O(R^{2 - 2p})$ cutoff approximation, and Newtonian rescaling]\label{prop:localization}
Let $p \in (1, 2]$, let $\phi_R(\xi) = (\xi^{-p} - R^{-p})_+$, and let $\sigma \in \{0, 1\}$, $\Kn > 0$, $T > 0$, and $\gamma_0, \delta_0 > 0$ satisfy $2\gamma_0 + \delta_0 < \frac{1}{4}$. Suppose $F^{\Kn} \in C^1([0, T] \times \R^3 \times \R^3)$ is a nonnegative solution of~\eqref{eq:boltz-scaled} satisfying:
\begin{enumerate}[label=(\roman*)]
\item \emph{Uniform weighted $C^2_v$ regularity:}
\begin{equation}\label{eq:loc-hyp-C2v}
\sup_{t \in [0, T]} \|F^{\Kn}(t)\|_{C^2_{v, 2\gamma_0 + \delta_0}} \le M_F < \infty, \qquad \|\nabla_x F^{\Kn}(0)\|_{\infty, 2\gamma_0 + \delta_0} < \infty;
\end{equation}
\item \emph{Uniform asymptotic relaxation to $M$ up to second velocity derivatives:}
\begin{equation}\label{eq:loc-hyp-asymp}
\lim_{\Rball \to \infty} \sup_{t \in [0, T]} \sup_{|x| \ge \Rball} \sum_{|\nu| \le 2} \sup_{v \in \R^3} e^{(2\gamma_0 + \delta_0)|v|^2} \big|\partial_v^\nu\big(F^{\Kn}(t, x, v) - M(v)\big)\big| = 0;
\end{equation}
\item \emph{Positive localized mass:} $M_{\Kn, \Rball} > 0$ for all $\Rball \ge 1$.
\end{enumerate}
Then the following hold:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Uniform residual decay:} For every $\Rball \ge 1$, $\sup_{t \in [0, T]} \|\widetilde F_{\Rball}(t)\|_{C^2_{v, 2\gamma_0 + \delta_0}} \le M_F$, and
\begin{equation}\label{eq:Res-Rball-vanish}
\lim_{\Rball \to \infty} \sup_{t \in [0, T]} \|\Res_{\Rball}^{(\sigma)}(t)\|_{\infty, \gamma(t)} = 0.
\end{equation}
\item \emph{Cutoff-removal Boltzmann approximation:} There exist constants $C(\Kn, T) < \infty$ (depending on $\Kn, T, p, \gamma_0, \delta_0, M_F$, completely independent of $\Rball$ and $R$), $\Rball_0 = \Rball_0(\Kn, T) \ge 1$, and $R_0 = R_0(\Kn, T) \ge 1$ such that for every $\Rball \ge \Rball_0$ and every $R \ge R_0$, the truncated Boltzmann Cauchy problem
\begin{equation}\label{eq:gRR-pde}
\partial_t g_{R, \Rball} + \Kn^{-\sigma} v \cdot \nabla_x g_{R, \Rball} = \Kn^{-(1 + \sigma)} Q_R(g_{R, \Rball}, g_{R, \Rball}), \qquad g_{R, \Rball}(0, x, v) = \zeta_{\Rball}(x) F^{\Kn}(0, x, v),
\end{equation}
admits a unique nonnegative classical solution $g_{R, \Rball} \in C^1([0, T] \times \R^3 \times \R^3)$ satisfying $\sup_{t \in [0, T]} \|g_{R, \Rball}(t)\|_{\infty, \gamma(t)} \le 2 M_F$, $\sup_{t \in [0, T]} \iint_{\R^3\times\R^3} e^{\frac{\gamma_0}{2}|v|^2} g_{R, \Rball}(t, x, v)\dd x\dd v < \infty$, mass and kinetic energy conservation
\begin{equation}\label{eq:gRR-cons}
\iint_{\R^3 \times \R^3} g_{R, \Rball}(t)\dd x\dd v = M_{\Kn, \Rball}, \qquad \iint_{\R^3 \times \R^3} |v|^2 g_{R, \Rball}(t)\dd x\dd v = \iint_{\R^3 \times \R^3} |v|^2 \zeta_{\Rball} F^{\Kn}(0)\dd x\dd v,
\end{equation}
and the quantitative approximation bound
\begin{equation}\label{eq:gRR-err}
\sup_{t \in [0, T]} \|g_{R, \Rball}(t) - \widetilde F_{\Rball}(t)\|_{\infty, 2\gamma_0 + \delta_0/4} \le C(\Kn, T) \left( R^{2 - 2p} + \sup_{t \in [0, T]} \|\Res_{\Rball}^{(\sigma)}(t)\|_{\infty, \gamma(t)} \right).
\end{equation}
\item \emph{Newtonian rescaling, uniform marginal convergence, and energy-weighted one-particle convergence:} Fix $(\Kn, \Rball, R)$ as in~(2), and define
\begin{equation}\label{eq:loc-rescaling}
\begin{aligned}
L &:= \frac{1}{R}\sqrt{\frac{\Kn}{M_{\Kn, \Rball}}}, & y &:= L x, \\
s_{\mathrm{kin}} &:= L \Kn^{-\sigma} t, & \hat g(s_{\mathrm{kin}}, y, v) &:= \frac{1}{M_{\Kn, \Rball} L^3} g_{R, \Rball}(t, x, v).
\end{aligned}
\end{equation}
For each $\eps > 0$, set $\tilde\eps := R L \eps = \eps \sqrt{\Kn / M_{\Kn, \Rball}}$, and consider the Newtonian particle system~\eqref{eq:newton-intro} with truncated pair potential $\phi_R(|x|/\eps)$ (range $R \eps$), started from the grand-canonical law~\eqref{eq:gc-law} with initial probability density $f_{0, \Rball} := M_{\Kn, \Rball}^{-1} \zeta_{\Rball} F^{\Kn}(0)$, initial exclusion $|x_i - x_j| \ge R \eps$, and activity
\begin{equation}\label{eq:loc-activity}
\mu_{\Kn, \Rball, \eps} := \frac{M_{\Kn, \Rball}}{\Kn\,\eps^2}.
\end{equation}
Let $F_k^{(\Rball)}(t, X_k, V_k) := M_{\Kn, \Rball}^k F_k^{\eps, R}(\Kn^{-\sigma} t, X_k, V_k)$ ($k \ge 1$) be its density-normalized $k$-particle factorial marginal evaluated at kinetic time $t_{\mathrm{kin}} = \Kn^{-\sigma} t$, characterized for bounded measurable $a$ on $(\R^3 \times \R^3)^k$ by
\begin{equation}\label{eq:loc-Fk-def}
\int_{(\R^3 \times \R^3)^k} a(Z_k)\, F_k^{(\Rball)}(t, Z_k)\dd Z_k = (\Kn\,\eps^2)^k\,\E\Bigg[\sum_{\substack{1 \le i_1, \dots, i_k \le N \\ i_1, \dots, i_k \text{ distinct}}} a\big(z_{i_1}(\Kn^{-\sigma} t), \dots, z_{i_k}(\Kn^{-\sigma} t)\big)\Bigg].
\end{equation}
Then $F_k^{(\Rball)}(t, X_k, V_k) = M_{\Kn, \Rball}^k L^{3k} \hat F_k^{\tilde\eps}(s_{\mathrm{kin}}, L X_k, V_k)$, where $\hat F_k^{\tilde\eps}$ is the rescaled correlation function of~\cite[Definition~1.3]{DJW2026} for the unit-range potential $\tilde\Phi_R(q) := \phi_R(R |q|) = R^{-p}(|q|^{-p} - 1)_+$ and initial probability density $\hat g(0)$. Consequently, there exist a universal exponent $\theta_{\mathrm{DJW}} = \theta_{\mathrm{DJW}}(3, 0) > 0$ and a threshold $\eps_0(\Kn, \Rball, R, T) > 0$ such that for every $0 < \eps \le \eps_0(\Kn, \Rball, R, T)$ and every integer $1 \le k \le |\log\tilde\eps|$,
\begin{equation}\label{eq:loc-Fk-L1}
\begin{aligned}
&\sup_{t \in [0, T]} \big\| F_k^{(\Rball)}(t) - g_{R, \Rball}(t)^{\otimes k} \big\|_{L^1((\R^3 \times \R^3)^k)} \\
&\quad = M_{\Kn, \Rball}^k \sup_{s_{\mathrm{kin}} \in [0, L T / \Kn^\sigma]} \big\| \hat F_k^{\tilde\eps}(s_{\mathrm{kin}}) - \hat g(s_{\mathrm{kin}})^{\otimes k} \big\|_{L^1((\R^3 \times \R^3)^k)}
\le M_{\Kn, \Rball}^k \tilde\eps^{\theta_{\mathrm{DJW}}}.
\end{aligned}
\end{equation}
Moreover, the one-particle marginal satisfies the energy-weighted $L^1$ convergence
\begin{equation}\label{eq:loc-F1-weighted}
\lim_{\eps \downarrow 0} \sup_{t \in [0, T]} \iint_{\R^3 \times \R^3} (1 + |v|^2)\,\big|F_1^{(\Rball)}(t, x, v) - g_{R, \Rball}(t, x, v)\big|\dd x\dd v = 0.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: Proof of~(1).}
Since $\zeta_{\Rball}(x)$ depends only on $x$ and $0 \le \zeta_{\Rball} \le 1$, differentiating $\widetilde F_{\Rball} = \zeta_{\Rball} F^{\Kn}$ in $v$ yields $\sup_{t \in [0, T]} \|\widetilde F_{\Rball}(t)\|_{C^2_{v, 2\gamma_0 + \delta_0}} \le M_F$ uniformly in $\Rball \ge 1$. Since $\gamma(t) \le 2\gamma_0 + \frac{\delta_0}{2}$ on $[0, T]$, $|v| e^{(\gamma(t) - 2\gamma_0 - \delta_0)|v|^2} \le C(\delta_0)$ gives
\begin{equation}\label{eq:loc-Res-trans}
\sup_{t \in [0, T]} \big\|\Kn^{-\sigma} (v \cdot \nabla_x \zeta_{\Rball}) F^{\Kn}(t)\big\|_{\infty, \gamma(t)} \le \frac{C_\zeta C(\delta_0) M_F}{\Kn^\sigma \Rball} \xrightarrow{\;\Rball \to \infty\;} 0.
\end{equation}
For the annulus collision error, setting $\eta^{\Kn} := F^{\Kn} - M$ gives $\Qnc(F^{\Kn}, F^{\Kn}) = \Qnc(M, \eta^{\Kn}) + \Qnc(\eta^{\Kn}, M) + \Qnc(\eta^{\Kn}, \eta^{\Kn})$ since $\Qnc(M, M) = 0$. Since $2\gamma_0 + \delta_0 < \frac{1}{4}$, $\|M\|_{C^2_{v, 2\gamma_0 + \delta_0}} \le C_{\gamma_0, \delta_0} < \infty$; applying Lemma~\ref{lem:Qnc-bilinear} ($\tilde\delta_0 = \frac{\delta_0}{2}$) over $\supp(\zeta_{\Rball}(1 - \zeta_{\Rball})) \subset \{\Rball \le |x| \le 2\Rball\}$ yields
\begin{align*}
&\sup_{t \in [0, T]} \left\| \Kn^{-(1 + \sigma)} \zeta_{\Rball}(1 - \zeta_{\Rball}) \Qnc(F^{\Kn}, F^{\Kn})(t) \right\|_{\infty, \gamma(t)} \\
&\qquad \le \frac{C_{\mathrm{nc}}(3 C_{\gamma_0, \delta_0} + M_F)}{4 \Kn^{1 + \sigma}} \sup_{\substack{t \in [0, T] \\ |x| \ge \Rball}} \|\eta^{\Kn}(t, x, \cdot)\|_{C^2_{v, 2\gamma_0 + \delta_0}} \to 0
\end{align*}
by~\eqref{eq:loc-hyp-asymp}, proving~\eqref{eq:Res-Rball-vanish}.

\emph{Step 2: Proof of~(2).}
Passing to kinetic time $\tau := \Kn^{-\sigma} t \in [0, T/\Kn^\sigma]$ writes~\eqref{eq:Ftilde-Rball-pde} and~\eqref{eq:gRR-pde} in the canonical form of Theorem~\ref{thm:cutoff-res} with $\omega := \Kn^{-1}$ and $\gamma^{\mathrm{kin}}(\tau) = 2\gamma_0 + \frac{\delta_0}{2} - \frac{\delta_0 \Kn^\sigma}{4 T}\tau = \gamma(t)$. Because $\zeta_{\Rball} F^{\Kn}(0)$ is supported in $B_{2\Rball}$ and obeys~\eqref{eq:loc-hyp-C2v}, $\|\zeta_{\Rball} F^{\Kn}(0)\|_{\Bol_{2\gamma_0}} + \|\nabla_x(\zeta_{\Rball} F^{\Kn}(0))\|_{\Bol_{2\gamma_0}} < \infty$. Applying Theorem~\ref{thm:cutoff-res} on $[0, T/\Kn^\sigma]$ with $\omega = \Kn^{-1}$ (whose constants depend only on $p, \gamma_0, \delta_0, \Kn, T, M_F$, independent of $\Rball, R$) yields $\Rball_0(\Kn, T), R_0(\Kn, T) \ge 1$ such that for all $\Rball \ge \Rball_0$ and $R \ge R_0$,~\eqref{eq:gRR-pde} admits a unique nonnegative classical solution obeying $\sup_{[0, T]} \|g_{R, \Rball}\|_{\infty, \gamma} \le 2 M_F$, $\sup_{[0, T]} \iint e^{\frac{\gamma_0}{2}|v|^2} g_{R, \Rball}\dd x\dd v < \infty$, \eqref{eq:gRR-cons}, and~\eqref{eq:gRR-err}.

\emph{Step 3: Proof of~(3).}
Under~\eqref{eq:loc-rescaling}, $\iint \hat g\dd y\dd v = 1$, and using $Q_R(h, h) = R^2 Q_{\tilde\Phi_R}(h, h)$ (Step~1(b) of Subsection~\ref{subsec:rescaling}) with $L^2 = \Kn / (R^2 M_{\Kn, \Rball})$ gives $(\partial_{s_{\mathrm{kin}}} + v \cdot \nabla_y)\hat g = Q_{\tilde\Phi_R}(\hat g, \hat g)$ on $[0, L T / \Kn^\sigma]$. Moreover, $\tilde\Phi_R$ satisfies~\cite[Assumptions~1.5--1.7]{DJW2026} (Step~1(a) of Subsection~\ref{subsec:rescaling}), $\hat g(0)$ has compact support in $B_{2 L \Rball}$ with finite $\|\cdot\|_{\Bol_{2\gamma_0}}$ and $\|\nabla_y \cdot\|_{\Bol_{2\gamma_0}}$ norms, and $\sup_{s_{\mathrm{kin}}} \|\hat g(s_{\mathrm{kin}})\|_{\infty, 2\gamma_0} \le 2 M_F/(M_{\Kn, \Rball} L^3) < \infty$. Under $y_i(s_{\mathrm{kin}}) = L x_i(t_{\mathrm{kin}})$, $v_i(s_{\mathrm{kin}}) = v_i(t_{\mathrm{kin}})$, and $\tilde\eps = R L \eps = \eps\sqrt{\Kn / M_{\Kn, \Rball}}$, $\nabla\tilde\Phi_R(q) = R(\nabla\Phi_R)(R q)$ maps~\eqref{eq:newton-intro}--\eqref{eq:loc-activity} identically onto~\cite[Definitions~1.1 and~1.3]{DJW2026} with unit-range potential $\tilde\Phi_R$, activity $\tilde\eps^{-2}$, and initial law $\hat g(0)$, yielding $F_k^{(\Rball)}(t, X_k, V_k) = M_{\Kn, \Rball}^k L^{3k} \hat F_k^{\tilde\eps}(s_{\mathrm{kin}}, L X_k, V_k)$. Applying~\cite[Theorem~1.8]{DJW2026} proves~\eqref{eq:loc-Fk-L1}.

For~\eqref{eq:loc-F1-weighted}, zero initial potential energy ($|y_i(0) - y_j(0)| \ge \tilde\eps$), repulsiveness $\tilde\Phi_R \ge 0$, and energy conservation~\cite[Eq.~(1.3)]{DJW2026} give $\sum_{i = 1}^N |v_i(s_{\mathrm{kin}})|^2 \le \sum_{i = 1}^N |v_i(0)|^2$. Since $0 \le \hat F_1^{\tilde\eps}(0) \le \hat g(0)$ pointwise, taking expectations via $\tilde\eps^2$ and using~\eqref{eq:gRR-cons} yields $\iint |v|^2 \hat F_1^{\tilde\eps}(s_{\mathrm{kin}})\dd y\dd v \le \iint |v|^2 \hat g(s_{\mathrm{kin}})\dd y\dd v$. Splitting at $|v| \le V$ versus $|v| > V$ gives
\[
\iint_{\R^6} (1 + |v|^2)\big|\hat F_1^{\tilde\eps}(s_{\mathrm{kin}}) - \hat g(s_{\mathrm{kin}})\big|\dd y\dd v
\le (1 + 2 V^2) \big\|\hat F_1^{\tilde\eps}(s_{\mathrm{kin}}) - \hat g(s_{\mathrm{kin}})\big\|_{L^1} + 2 \iint_{|v| > V} |v|^2 \hat g(s_{\mathrm{kin}})\dd y\dd v.
\]
The tail integral vanishes uniformly in $s_{\mathrm{kin}}$ as $V \to \infty$ because $\sup_{[0, T]} \iint e^{\frac{\gamma_0}{2}|v|^2} g_{R, \Rball}\dd x\dd v < \infty$; sending $\eps \downarrow 0$ via~\eqref{eq:loc-Fk-L1} ($k = 1$) and then $V \to \infty$ proves~\eqref{eq:loc-F1-weighted}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:global-maxwellian}]
Fix $p \in (1, 2]$ and let $\eps_0 = \eps_0(p) > 0$ be the smallness threshold of Proposition~\ref{prop:nsf-regularity}(1) (shrunk so $\sup_x \int M^{1/2}|g_0|\dd v \le \frac{1}{2}$). Proposition~\ref{prop:nsf-regularity}(1) at $\Kn = 1$ yields the global nonnegative classical solution $f = M + M^{1/2} g \in C^1([0, \infty) \times \R^6)$ obeying $\sup_{t \ge 0}(\|g(t)\|_{H^8_x L^2_v} + \|g(t)\|_{\Hhat^7_{10}}) \le K_0 < \infty$, unique on every finite $[0, T]$ in $\widetilde{\mathcal{E}}^{2 s_p}([0, T] \times \R^6)$ by~\cite[Theorem~1.2]{AMUXY2011Qual}, proving~(i).

Choose $\gamma_0, \delta_0 > 0$ with $2\gamma_0 + \delta_0 < \frac{1}{4}$. For each $m \ge 1$, set $T_m := m$ and $\gamma_m(t) := 2\gamma_0 + \frac{\delta_0}{2} - \frac{\delta_0}{4 m} t$; Lemma~\ref{lem:H7-to-loc} ($\sigma = 0$, $\Kn = 1$) verifies hypotheses~(i)--(iii) of Proposition~\ref{prop:localization} on $[0, m]$ with $M_{\Rball} := M_{1, \Rball} > 0$. Inductively pick strictly monotone $(\Rball_m, R_m, \eps_m)_{m \ge 1}$ ($\Rball_m \uparrow \infty$, $R_m \uparrow \infty$, $\eps_m \downarrow 0$, $R_m^3 \eps_m \to 0$) such that:
\begin{enumerate}
\item $\Rball_m \ge \max(m, \Rball_0(1, m))$ satisfies $C(1, m) \sup_{t \in [0, m]} \|\Res_{\Rball_m}^{(0)}(t)\|_{\infty, \gamma_m(t)} \le \frac{1}{m}$;
\item $R_m \ge \max(m, R_0(1, m))$ satisfies $C(1, m) R_m^{2 - 2p} \le \frac{1}{m}$, so $g_m := g_{R_m, \Rball_m}$ obeys
\begin{equation}\label{eq:global-max-gm}
\sup_{t \in [0, m]} \|g_m(t) - \zeta_{\Rball_m} f(t)\|_{\infty, 2\gamma_0 + \delta_0/4} \le \frac{2}{m};
\end{equation}
\item $\eps_m \le \min(1/m, (R_m^3 m)^{-1}, \eps_0(1, \Rball_m, R_m, m))$ obeys $|\log\tilde\eps_m| \ge \max(2, m)$ ($\tilde\eps_m := \eps_m M_{\Rball_m}^{-1/2}$), $M_{\Rball_m} \eps_m^2 \le \frac{1}{m}$, and
\begin{equation}\label{eq:global-max-eps}
M_{\Rball_m}^k \tilde\eps_m^{\theta_{\mathrm{DJW}}} \le \frac{1}{m} \qquad \forall\, 1 \le k \le \max(2, m).
\end{equation}
\end{enumerate}
For any finite $T > 0$, compact $K \subset B_{R_K}$, and $k \ge 1$, taking $m \ge \max(\lceil T \rceil, k, \lceil R_K \rceil)$ gives $\zeta_{\Rball_m} \equiv 1$ on $K$, so integrating~\eqref{eq:global-max-gm} over $K \times \R^3$ gives $\sup_{[0, T]} \|g_m - f\|_{L^1(K \times \R^3)} \le 2 C_{K, \gamma_0}/m$ and uniform $L^1$ bounds on $g_m$. Combining~\eqref{eq:loc-Fk-L1}, \eqref{eq:global-max-eps}, and tensor-power telescoping proves marginal convergence on $(K \times \R^3)^k$. For $a \in C^\infty_c(K \times \R^3)$, expanding the mean square error via~\eqref{eq:loc-Fk-def} ($k = 1, 2$) and applying Chebyshev's inequality concludes~(ii).
\end{proof}

\section{Uniform-in-\texorpdfstring{$\Kn$}{Kn} very soft closure and incompressible Navier--Stokes--Fourier limit}\label{sec:nsf}

In this section we upgrade the unweighted $H^8(\R^3_x; L^2(\R^3_v))$ solutions of~\cite{JXZ2018} ($\Kn \in (0, 1)$) and~\cite[Theorem~1.4]{AMUXY2012Soft} ($\Kn = 1$) to global nonnegative classical solutions in $\Hhat^7_{10}(\R^6)$ uniformly for $\Kn \in (0, 1]$, and prove Theorem~\ref{thm:nsf-newton}. Throughout this section and Appendices~\ref{app:tools}--\ref{app:local-max}, $\alpha, \beta \in \N_0^3$ denote spatial and velocity multi-indices, $\vartheta$ denotes the temperature perturbation, and $a_p := s_p + \frac{\gamma_p}{2} = \frac{1}{2} - \frac{1}{p} \in (-\frac{1}{2}, 0]$. Note the slot-order convention matching~\cite{AMUXY2012Soft,JXZ2018}: the folded operator $\Qncsym(f, g)$ of~\eqref{eq:Qncsym-def} places the $v_*$-slot first (opposite to $\Qnc(f, g)$ in Sections~\ref{sec:scattering}--\ref{sec:newton-derivation}), while coinciding on the diagonal ($\Qncsym(F, F) = \Qnc(F, F)$). For every $p \in (1, 2]$, the folded kernel $\widetilde B_p(|v - v_*|, \cos\theta) = |v - v_*|^{\gamma_p} b_p^{\mathrm{sym}}(\cos\theta)$ of Proposition~\ref{prop:product-kernel}(iii) obeys
\begin{equation}\label{eq:sec6-exponents}
\begin{aligned}
s_p &= \frac{1}{p} \in \Big[\frac{1}{2}, 1\Big), &
\gamma_p &= 1 - \frac{4}{p} \in (-3, -1], \\
\gamma_p + 2 s_p &= 1 - \frac{2}{p} \in (-1, 0], &
s_p + \frac{\gamma_p}{2} &= \frac{1}{2} - \frac{1}{p} \in \Big(-\frac{1}{2}, 0\Big],
\end{aligned}
\end{equation}
and the non-cutoff soft-potential parameter conditions
\begin{equation}\label{eq:sec6-param-range}
0 < s_p < 1, \qquad
\max\!\Big\{-3,\; -\frac{3}{2} - 2 s_p\Big\} < \gamma_p < 2 - 2 s_p, \qquad
\gamma_p + 2 s_p \le 0
\end{equation}
all hold (with non-strict $\gamma_p + 2 s_p \le 0$ including the borderline $p = 2$).

\begin{remark}[Imported PDE inputs, $p = 2$ endpoint verification, and arXiv preprint scope]\label{rem:prior-declining-errata}
Proposition~\ref{prop:nsf-regularity} is \emph{not} self-contained from scratch: it builds on the unweighted global theory and velocity-space estimates of~\cite{AMUXY2011Qual,AMUXY2012Soft,JXZ2018} summarized in Table~\ref{tab:imported-inputs}. All theorem, proposition, equation, and page citations to~\cite{AMUXY2011Qual,AMUXY2012Soft,JXZ2018} below refer to their arXiv preprints (\texttt{arXiv:1007.0304}, \texttt{arXiv:1008.3442}, and \texttt{arXiv:1401.6374}), as the journal-typeset versions were not consulted; we make no claim regarding whether the two preprint-level observations below persist in the published articles:
\begin{enumerate}[label=(\arabic*)]
\item \emph{All cited statements include $p = 2$ ($\gamma_2 = -1, s_2 = \frac{1}{2}, \gamma_2 + 2 s_2 = 0$):} As recorded in Table~\ref{tab:imported-inputs}, every result invoked from~\cite{AMUXY2011Qual,AMUXY2012Soft,JXZ2018} (in particular~\cite[Theorem~1.4 and Proposition~6.5]{AMUXY2012Soft}, which assume non-strict $\gamma + 2 s \le 0$) explicitly includes the borderline $p = 2$.
\item \emph{Weight step in~\texttt{arXiv:1007.0304} (Section~6.2, p.~62) and non-reliance:} In~\texttt{arXiv:1007.0304}, the declining weight $\widetilde W_m = \vbr{v}^{|s + \gamma/2| m}$ used in~\cite[Theorem~1.5]{AMUXY2012Soft} satisfies $\widetilde W_m \vbr{v}^{s + \gamma/2} = \widetilde W_{m - 1}$ rather than $\widetilde W_{m - 1/2}$ in the estimate of $K_2$ (replacing it by $\vbr{v}^{2|s + \gamma/2| m}$, as in~\cite{GressmanStrain2011,Strain2012}, repairs $K_2$ for $\gamma + 2 s < 0$, while both weights degenerate to $1$ at $p = 2$). Our proofs do \emph{not} invoke~\cite[Theorem~1.5]{AMUXY2012Soft} or~\cite[Theorem~1.3(2)]{AMUXY2011Qual}; instead we use the uniform integer weight $W_{10 - |\beta|} = \vbr{v}^{10 - |\beta|}$ (step $1 > 2|s_p + \frac{\gamma_p}{2}|$ across all $1 < p \le 2$), and prove the differentiated-Gaussian bounds of~\cite[Sections~4.2, 4.4]{AMUXY2012Soft} directly in Proposition~\ref{prop:dilation-modulation}.
\item \emph{Transport-coefficient normalization in~\texttt{arXiv:1401.6374} (p.~3, below Eq.~(1.11)):} Rather than adopting the introductory formula on p.~3 of~\texttt{arXiv:1401.6374} (which prints $\frac{1}{15}$ for $\nu$ and $v_i(\frac{|v|^2}{2} - \frac{3}{2})$ for $B_i$), we derive the normalized coefficients~\eqref{eq:intro-nu-kappa} with $B_i(v) = v_i(\frac{|v|^2}{2} - \frac{5}{2})$ directly by isotropic contraction~\eqref{eq:isotropic-burnett} in Step~4 of Proposition~\ref{prop:nsf-regularity}.
\end{enumerate}
\end{remark}

\begin{table}[ht!]
\centering
\caption{External results imported in Sections~\ref{sec:newton-derivation}--\ref{sec:nsf} and Appendices~\ref{app:tools}--\ref{app:local-max}, with verified parameter hypotheses (all satisfied for every $p \in (1, 2]$, including $p = 2$). Citations to~\cite{AMUXY2011Qual,AMUXY2012Soft,JXZ2018} follow their arXiv preprints.}
\label{tab:imported-inputs}
\small
\begin{tabular}{@{}p{0.25\textwidth}p{0.34\textwidth}p{0.35\textwidth}@{}}
\toprule
Source & Imported statements & Verified hypotheses ($1 < p \le 2$) \\
\midrule
\raggedright AMUXY~\cite{AMUXY2012Soft} (\texttt{arXiv:1007.0304}) & Props~2.1--2.4, 3.13, 4.8, Lemmas~2.5, 2.17, 4.2, 6.1, Eqs.~(2.1), (2.20), (4.9) & $0 < s < 1$, $\gamma > -3$ (trilinear, coercivity, norm equivalences, commutators) \\
\raggedright AMUXY~\cite{AMUXY2012Soft} & Thm~1.2 (trilinear), Thm~1.4 \& Prop~6.5 (global unweighted $\Kn = 1$) & $0 < s < 1$, $\gamma > \max\{-3, -\frac{3}{2} - 2s\}$, non-strict $\gamma + 2s \le 0$ (includes $p = 2$) \\
\raggedright AMUXY~\cite{AMUXY2011Qual} (\texttt{arXiv:1008.3442}) & Thm~1.2 (uniqueness in $\widetilde{\mathcal{E}}^{2s}$), Prop~5.1 (linear nonnegativity) & $0 < s < 1$, $\max\{-3, -\frac{3}{2} - 2s\} < \gamma < 2 - 2s$ (includes $p = 2$) \\
\raggedright JXZ~\cite{JXZ2018} (\texttt{arXiv:1401.6374}) & Thms~1.1, 2.5, 3.2 (global unweighted $H^8_x L^2_v$ for $\Kn \in (0, 1)$), Lem~2.1 & $0 < s < 1$, $\gamma > \max\{-3, -\frac{3}{2} - 2s\}$ (all soft \& hard, includes $p = 2$) \\
\raggedright DJW~\cite{DJW2026} (\texttt{arXiv:2611.20208}) & Thm~1.8 (fixed-$R$ Boltzmann--Grad limit, $k \le |\log\eps|$) & Assumptions~1.5--1.7 verified in Sec.~\ref{subsec:rescaling} ($\tilde\phi_R'(1^-) = -p R^{-p} < 0$) \\
\bottomrule
\end{tabular}
\end{table}

Consider the diffusive-scaled non-cutoff Boltzmann equation (corresponding to~\eqref{eq:boltz-scaled} with $\sigma = 1$, reducing to~\eqref{eq:noncutoff-intro} at $\Kn = 1$):
\begin{equation}\label{eq:nsf-boltz}
\partial_t F^{\Kn} + \frac{1}{\Kn} v \cdot \nabla_x F^{\Kn} = \frac{1}{\Kn^2} \Qnc(F^{\Kn}, F^{\Kn}) \qquad \text{on } [0, \infty) \times \R^3 \times \R^3, \qquad \Kn \in (0, 1].
\end{equation}
Writing $F^{\Kn}(t, x, v) = M(v) + \Kn M(v)^{1/2} g^{\Kn}(t, x, v)$ and using the folded star-first operators defined below (since $\Qncsym(F^{\Kn}, F^{\Kn}) = \Qnc(F^{\Kn}, F^{\Kn})$ by Proposition~\ref{prop:product-kernel}(iii)), equation~\eqref{eq:nsf-boltz} is equivalent to
\begin{equation}\label{eq:nsf-g-pde}
\partial_t g^{\Kn} + \frac{1}{\Kn} v \cdot \nabla_x g^{\Kn} + \frac{1}{\Kn^2} L_p g^{\Kn} = \frac{1}{\Kn} \Gamma_p(g^{\Kn}, g^{\Kn}), \qquad g^{\Kn}\big|_{t = 0} = g_{\Kn, 0}.
\end{equation}

\subsection{Functional spaces and momentum-modulated dilation transfer}\label{subsec:nsf-tools}

For $m \in \R$ write $W_m(v) := \vbr{v}^m = (1 + |v|^2)^{m/2}$ and $\|h\|_{H^r_m(\R^3_v)} := \|W_m h\|_{H^r(\R^3_v)}$. Recall the folded star-first operator $\Qncsym$ of~\eqref{eq:Qncsym-def} and define
\begin{equation}\label{eq:Gamma-L-folded}
\Gamma_p(h_1, h_2) := M^{-1/2} \Qncsym(M^{1/2} h_1, M^{1/2} h_2), \quad
L_{1, p} h := -\Gamma_p(M^{1/2}, h), \quad
L_{2, p} h := -\Gamma_p(h, M^{1/2}),
\end{equation}
with $L_p := L_{1, p} + L_{2, p}$. Recall the non-isotropic triple norm of~\cite[Eq.~(2.1)]{AMUXY2012Soft},
\begin{equation}\label{eq:amuxy-triple-norm}
\begin{aligned}
|||h|||_{\Phi_{\gamma_p}}^2 &:= \iiint \widetilde B_p(|v - v_*|, \cos\theta)\, M(v_*)\big(h(v') - h(v)\big)^2 \dd\sigma\dd v_*\dd v \\
&\quad + \iiint \widetilde B_p(|v - v_*|, \cos\theta)\, h(v_*)^2\big(M(v')^{1/2} - M(v)^{1/2}\big)^2 \dd\sigma\dd v_*\dd v
=: J_1(h) + J_2(h).
\end{aligned}
\end{equation}
By~\cite[Proposition~2.2]{AMUXY2012Soft} ($0 < s_p < 1$, $\gamma_p > -3$),
\begin{equation}\label{eq:sec6-amuxy-equiv}
(C_p')^{-1}\Big(\|h\|_{H^{s_p}_{\gamma_p/2}(\R^3_v)}^2 + \|h\|_{L^2_{s_p + \gamma_p/2}(\R^3_v)}^2\Big) \le |||h|||_{\Phi_{\gamma_p}}^2 \le C_p'' \|h\|_{H^{s_p}_{s_p + \gamma_p/2}(\R^3_v)}^2.
\end{equation}
Define $\mathcal{H}_p := \{h \in L^2_{a_p}(\R^3_v) : |||h|||_{\Phi_{\gamma_p}} < \infty\}$, $B^0_0(\R^6) := L^2(\R^3_x; \mathcal{H}_p)$, the Gelfand-triple intersection space $\Vzero(\R^6) := L^2(\R^6) \cap B^0_0(\R^6)$ (needed because $B^0_0 \not\hookrightarrow L^2$ for $1 < p < 2$), $\|g\|_{X^N(\R^6)}^2 := \sum_{|\alpha| \le N} \|\partial_x^\alpha g\|_{B^0_0(\R^6)}^2$, and the declining-weight norms (step $1 > 2|a_p|$ across all $1 < p \le 2$):
\begin{equation}\label{eq:Hhat-Bhat-defs}
\|h\|_{\Hhat^k_\ell(\R^6)}^2 := \sum_{|\alpha| + |\beta| \le k} \|W_{\ell - |\beta|} \partial_x^\alpha \partial_v^\beta h\|_{L^2(\R^6)}^2, \qquad
\|h\|_{\Bhat^k_\ell(\R^6)}^2 := \sum_{|\alpha| + |\beta| \le k} \|W_{\ell - |\beta|} \partial_x^\alpha \partial_v^\beta h\|_{B^0_0(\R^6)}^2.
\end{equation}

Let $P : L^2_{a_p}(\R^3_v) \to \ker L_p = \operatorname{span}\{M^{1/2}, v_i M^{1/2}, |v|^2 M^{1/2}\}$ be the continuous extension by Gaussian duality of the $L^2(\R^3_v)$-orthogonal projection: for $g = g_1 + g_2$ with $g_1 := P g$ and $g_2 := (I - P) g$,
\begin{equation}\label{eq:nsf-macro-decomp}
g_1(t, x, v) = \left(\rho_g(t, x) + u_g(t, x) \cdot v + \vartheta_g(t, x)\frac{|v|^2 - 3}{2}\right) M(v)^{1/2} = \big(a_g + b_g \cdot v + c_g |v|^2\big) M(v)^{1/2},
\end{equation}
with $A(g) := (a_g, b_g, c_g) = (\rho_g - \frac{3}{2}\vartheta_g,\, u_g,\, \frac{1}{2}\vartheta_g)$ and
\begin{equation}\label{eq:nsf-moments-def}
\rho_g := \langle g, M^{1/2} \rangle_{L^2_v}, \qquad u_g := \langle g, v M^{1/2} \rangle_{L^2_v}, \qquad \vartheta_g := \left\langle g, \left(\frac{|v|^2}{3} - 1\right) M^{1/2} \right\rangle_{L^2_v}.
\end{equation}
Note that~\cite[Eq.~(1.6)]{JXZ2018} writes its triple norm $|||\cdot|||_{\mathrm{JXZ}}$ with $M_*^2$ and $(M' - M)^2$ in place of $M_*$ and $((M')^{1/2} - M^{1/2})^2$; as established in~\cite[Section~2.3, Eq.~(2.20) and Proposition~2.4]{AMUXY2012Soft}, replacing $M$ by $M^\rho$ ($\rho > 0$; here $\rho = 2$, so $M^\rho = M^2$) yields an equivalent norm $C_{\mathrm{JXZ, eq}}^{-1} |||h|||_{\Phi_{\gamma_p}}^2 \le |||h|||_{\mathrm{JXZ}}^2 \le C_{\mathrm{JXZ, eq}} |||h|||_{\Phi_{\gamma_p}}^2$. Thus the spatial energy and dissipation functionals of~\cite[Eq.~(1.8)]{JXZ2018},
\begin{equation}\label{eq:jxz-functionals}
E_N(g) := \|g\|_{H^N(\R^3_x; L^2(\R^3_v))}, \qquad C_N(g) := \|\nabla_x A(g)\|_{H^{N - 1}(\R^3_x)}, \qquad D_N(g) := \|g_2\|_{X^N(\R^6)},
\end{equation}
are equivalent under either triple norm.

Three supporting functional lemmas are proved in Appendix~\ref{app:tools}: completeness, Lipschitz multipliers, $C^\infty_c$ density, and the $\Vzero$ transport energy identity (Lemma~\ref{lem:V0-energy}); the second-order azimuthal mixed-derivative bound for $L_{2, p}$ (Lemma~\ref{lem:L2p-second-order}); and the $L^2_{\gamma_p/2}$ weight absorption and Fourier interpolation bounds (Lemma~\ref{lem:soft-interp}). Before closing the uniform-in-$\Kn$ declining-weight estimates in Subsection~\ref{subsec:nsf-regularity}, we supply a self-contained proof via \emph{momentum-modulated dilation transfer} of the weighted trilinear and commutator bounds for the differentiated-Gaussian operators $T_{\partial_v^{\beta_3} M^{1/2}}$ (asserted without separate proof in~\cite[Sections~4.2 and~4.4]{AMUXY2012Soft}).

\begin{proposition}[Momentum-modulated dilation transfer and declining-weight trilinear bounds]\label{prop:dilation-modulation}
Fix $p \in (1, 2]$. There exists $C_p < \infty$ such that for all $|\alpha| + |\beta| \le 7$, all $f, g \in \Hhat^7_{10}(\R^6) \cap \Bhat^7_{10}(\R^6)$, and every test function $\varphi \in B^0_0(\R^6)$ (understanding all pairings below via continuous extension by $C^\infty_c$ density from Lemma~\ref{lem:V0-energy}(2) as form-dual pairings against $\varphi \in B^0_0(\R^6)$),
\begin{equation}\label{eq:Hhat-trilinear}
\big|\langle W_{10 - |\beta|} \partial_x^\alpha \partial_v^\beta \Gamma_p(f, g),\, \varphi \rangle_{L^2(\R^6)}\big|
\le C_p \Big(\|f\|_{\Hhat^7_{10}} \|g\|_{\Bhat^7_{10}} + \|f\|_{\Bhat^7_{10}} \|g\|_{\Hhat^7_{10}}\Big) \|\varphi\|_{B^0_0(\R^6)}.
\end{equation}
Moreover, when one input is macroscopic $g_1 = P g = A(g) \cdot \phi$ ($\phi \in \ker L_p$) and the other is $g_2 \in \Bhat^7_{10}(\R^6)$, for every $\varphi \in B^0_0(\R^6)$,
\begin{align}
\big|\langle W_{10 - |\beta|} \partial_x^\alpha \partial_v^\beta \Gamma_p(g_1, g_1),\, \varphi \rangle_{L^2(\R^6)}\big|
&\le C_p E_8(g) C_8(g) \|\varphi\|_{B^0_0(\R^6)}, \label{eq:Hhat-M111} \\
\big|\langle W_{10 - |\beta|} \partial_x^\alpha \partial_v^\beta \big(\Gamma_p(g_1, g_2) + \Gamma_p(g_2, g_1)\big),\, \varphi \rangle_{L^2(\R^6)}\big|
&\le C_p E_8(g) \|g_2\|_{\Bhat^7_{10}} \|\varphi\|_{B^0_0(\R^6)}. \label{eq:Hhat-M112}
\end{align}
In addition, for every $h \in \Bhat^7_{10}(\R^6)$ and every $\varphi \in B^0_0(\R^6)$, the differentiated linear operator $L_{1, p} h = -\Gamma_p(M^{1/2}, h)$ satisfies the dual bound
\begin{equation}\label{eq:Hhat-L1-dual}
\big|\langle W_{10 - |\beta|} \partial_x^\alpha \partial_v^\beta L_{1, p} h,\, \varphi \rangle_{L^2(\R^6)}\big|
\le C_p \sum_{\beta' \le \beta} \|W_{10 - |\beta'|} \partial_x^\alpha \partial_v^{\beta'} h\|_{B^0_0(\R^6)}\, \|\varphi\|_{B^0_0(\R^6)}
\le C_p' \|h\|_{\Bhat^7_{10}} \|\varphi\|_{B^0_0(\R^6)}.
\end{equation}
\end{proposition}

\begin{proof}
Recall $a_p := s_p + \frac{\gamma_p}{2} \in (-\frac{1}{2}, 0]$ and write $j := |\beta|$. By Leibniz's rule (translating $z = v_* - v$ so $\widetilde B_p(|z|, \cos\theta)$ is undifferentiated, as in~\cite[Sections~4.2--4.3]{AMUXY2012Soft}),
\[
\partial_x^\alpha \partial_v^\beta \Gamma_p(f, g) = \sum_{\alpha_1 + \alpha_2 = \alpha} \sum_{\beta_1 + \beta_2 + \beta_3 = \beta} C^{\alpha_1, \beta_1}_{\alpha_2, \beta_2, \beta_3}\, T_{\partial_v^{\beta_3} M^{1/2}}\!\big(\partial_x^{\alpha_1}\partial_v^{\beta_1} f,\, \partial_x^{\alpha_2}\partial_v^{\beta_2} g\big),
\]
where for any weight $\chi \in \mathcal{S}(\R^3_v)$ we set
\[
T_\chi(F, G)(v) := \iint_{\R^3 \times \Sphere^2_+} \widetilde B_p(|v - v_*|, \cos\theta)\, \chi(v_*)\big(F(v'_*) G(v') - F(v_*) G(v)\big)\dd\sigma\dd v_*.
\]
When $|\beta_3| \ge 1$, the polynomial prefactor in $\partial_v^{\beta_3} M^{1/2}(v_*)$ changes sign and breaks the multiplicative identity $M(v'_*)^{1/2} M(v')^{1/2} = M(v_*)^{1/2} M(v)^{1/2}$ underlying~\cite[Theorem~1.2 and Proposition~3.13]{AMUXY2012Soft}; Fourier modulation replaces it with $e^{i\xi\cdot v_*} = e^{i\xi\cdot v'_*} e^{i\xi\cdot v'} e^{-i\xi\cdot v}$. We therefore establish the weighted velocity estimate for $T_{\partial_v^{\beta_3} M^{1/2}}$ directly from~\cite[Theorem~1.2, Proposition~3.13, Proposition~2.4, and Section~2.3]{AMUXY2012Soft} in three short steps.

\emph{Step~(i): Dilation equivalence of $|||\cdot|||_{\Phi_{\gamma_p}}$.}
Fix $c := \frac{1}{2}$ and set $u_c(y) := u(y/c)$. By~\cite[Proposition~2.4 (Section~2.3; arXiv:1007.0304, p.~21)]{AMUXY2012Soft}, $|||u_c|||_{\Phi_{\gamma_p}}^2 \asymp J_{1, 1}^{\Phi_0}(\vbr{\cdot}^{\gamma_p/2} u_c) + \|u_c\|_{L^2_{a_p}}^2$, where $J_{1, \rho}^{\Phi_0}(w) := \iiint b_p^{\mathrm{sym}}(\cos\theta) M(v_*)^\rho (w(v') - w(v))^2\dd\sigma\dd v_*\dd v$. Substituting $y = c v, y_* = c v_*$ (so $y' = c v', y'_* = c v'_*$ and $M(c v_*) = (2\pi)^{-\frac{3}{2}(1 - c^2)} M(v_*)^{c^2}$) yields
\[
J_{1, 1}^{\Phi_0}\!\big(\vbr{\cdot}^{\gamma_p/2} u_c\big) = c^6 (2\pi)^{-\frac{3}{2}(1 - c^2)} J_{1, c^2}^{\Phi_0}\!\big(m_c \vbr{\cdot}^{\gamma_p/2} u\big), \qquad m_c(v) := \left(\frac{1 + c^2 |v|^2}{1 + |v|^2}\right)^{\gamma_p/4}.
\]
By~\cite[Eq.~(2.20) and Lemma~2.17]{AMUXY2012Soft}, $J_{1, c^2}^{\Phi_0}(w) + \|w\|_{L^2_{s_p}}^2 \asymp_c J_{1, 1}^{\Phi_0}(w) + \|w\|_{L^2_{s_p}}^2 \asymp |||w|||_{\Phi_0}^2$. Applying~\cite[Proposition~2.4]{AMUXY2012Soft} directly to $w = \vbr{\cdot}^{\gamma_p/2}(m_c u)$ gives $|||m_c \vbr{\cdot}^{\gamma_p/2} u|||_{\Phi_0} \asymp |||m_c u|||_{\Phi_{\gamma_p}}$, and since $m_c, m_c^{-1} \in C^1_b(\R^3_v)$, Lemma~\ref{lem:V0-energy}(1) yields $|||m_c u|||_{\Phi_{\gamma_p}} \asymp_c |||u|||_{\Phi_{\gamma_p}}$. Combining these equivalences with $\|u_c\|_{L^2_r} \asymp_{c, r} \|u\|_{L^2_r}$ proves
\begin{equation}\label{eq:dilation-triple-equiv}
|||u_c|||_{\Phi_{\gamma_p}} \asymp_c |||u|||_{\Phi_{\gamma_p}}.
\end{equation}

\emph{Step~(ii): Weighted bound for the dilated Gaussian $\chi_c(v) := M(c v)^{1/2}$.}
Fix any integer $l \ge 1$ (below $l = 10 - j \in [3, 10]$) and define $m_{l, c}(y) := W_l(y/c)/W_l(y) = \big(\frac{1 + c^{-2}|y|^2}{1 + |y|^2}\big)^{l/2}$, so $m_{l, c}, m_{l, c}^{-1} \in C^1_b(\R^3_y)$. For $F, G, H \in C^\infty_c(\R^3_v)$, substituting $y = c v, y_* = c v_*$ uses the exact homogeneity $|v - v_*|^{\gamma_p} = c^{-\gamma_p}|y - y_*|^{\gamma_p}$ to give $T_{\chi_c}(F, G)(y/c) = c^{-3 - \gamma_p}\Gamma_p(F_c, G_c)(y)$, whence
\begin{align*}
\langle W_l T_{\chi_c}(F, G),\, H \rangle_{L^2_v}
&= c^{-6 - \gamma_p}\langle W_l(\cdot/c)\Gamma_p(F_c, G_c),\, H_c \rangle_{L^2_y}
= c^{-6 - \gamma_p}\langle W_l\Gamma_p(F_c, G_c),\, m_{l, c} H_c \rangle_{L^2_y} \\
&= c^{-6 - \gamma_p}\langle \Gamma_p(F_c, W_l G_c),\, m_{l, c} H_c \rangle_{L^2_y} \\
&\quad + c^{-6 - \gamma_p}\langle W_l\Gamma_p(F_c, G_c) - \Gamma_p(F_c, W_l G_c),\, m_{l, c} H_c \rangle_{L^2_y}.
\end{align*}
Applying~\cite[Theorem~1.2]{AMUXY2012Soft} to the first pairing and~\cite[Proposition~3.13, Eq.~(3.6)]{AMUXY2012Soft} ($l \ge 1$) to the second, and transferring all norms back to $v$ via~\eqref{eq:dilation-triple-equiv} and Lemma~\ref{lem:V0-energy}(1) (noting $|||m_{l, c} H_c|||_{\Phi_{\gamma_p}} \lesssim |||H_c|||_{\Phi_{\gamma_p}} \asymp |||H|||_{\Phi_{\gamma_p}}$ and $|||W_l G_c|||_{\Phi_{\gamma_p}} = |||m_{l, c}^{-1}(W_l G)_c|||_{\Phi_{\gamma_p}} \lesssim |||(W_l G)_c|||_{\Phi_{\gamma_p}} \asymp |||W_l G|||_{\Phi_{\gamma_p}}$), yields
\begin{equation}\label{eq:Tchic-weighted-bound}
\begin{aligned}
&\big|\langle W_l T_{\chi_c}(F, G),\, H \rangle_{L^2_v}\big| \\
&\quad \lesssim_{p, l} \Big[\|F\|_{L^2_{a_p}} |||W_l G|||_{\Phi_{\gamma_p}} + \|W_l G\|_{L^2_{a_p}} |||F|||_{\Phi_{\gamma_p}} \\
&\qquad\quad + \min\!\big(\|F\|_{L^2}\|W_l G\|_{L^2_{a_p}},\, \|F\|_{L^2_{a_p}}\|W_l G\|_{L^2}\big) \\
&\qquad\quad + \|F\|_{L^2_{a_p}}\|W_{l - s_p} G\|_{L^2_{a_p}} + \|G\|_{L^2_{a_p}}\|W_{l - s_p} F\|_{L^2_{a_p}} \\
&\qquad\quad + \min\!\big(\|F\|_{L^2}\|W_{l - s_p} G\|_{L^2_{a_p}},\, \|F\|_{L^2_{a_p}}\|W_{l - s_p} G\|_{L^2}\big) \\
&\qquad\quad + \min\!\big(\|G\|_{L^2}\|W_{l - s_p} F\|_{L^2_{a_p}},\, \|G\|_{L^2_{a_p}}\|W_{l - s_p} F\|_{L^2}\big)\Big] |||H|||_{\Phi_{\gamma_p}}.
\end{aligned}
\end{equation}

\emph{Step~(iii): Momentum-conservation Fourier modulation for $\partial_v^{\beta_3} M^{1/2}$.}
Since $c = \frac{1}{2} < 1$, factor $\partial_v^{\beta_3} M^{1/2}(v) = \chi_c(v) m_{\beta_3}(v)$ with $m_{\beta_3} \in \mathcal{S}(\R^3_v)$, and write $m_{\beta_3}(v_*) = (2\pi)^{-3}\int_{\R^3} \widehat m_{\beta_3}(\xi) e^{i\xi\cdot v_*}\dd\xi$, where $\int_{\R^3}(1 + |\xi|)^2 |\widehat m_{\beta_3}(\xi)|\dd\xi < \infty$. For $F, G, H \in C^\infty_c(\R^3_v)$ supported in a velocity ball $B_{R_v}$ ($R_v > 0$), energy conservation restricts $v_*$ to $B_{2 R_v}$ whenever $F'_* G' H \neq 0$ or $F_* G H \neq 0$, so at fixed angular cutoff $\theta \ge \theta_0 > 0$ the $(\xi, v, v_*, \sigma)$-integral is absolutely convergent and Fubini applies. Because $e^{i\xi\cdot v_*}$ is independent of $\sigma$, Lemma~\ref{lem:Qnc-bilinear}(i) (applied to $(a, b) = (G, F)$) bounds the azimuthal integral uniformly by $C_{F, G, H} |\widehat m_{\beta_3}(\xi)| \mathbf{1}_{|v| \le R_v, |v_*| \le 2 R_v} |v - v_*|^{\gamma_p} b_p^{\mathrm{sym}}(\cos\theta)\theta^2\sin\theta$, which is integrable on $\R^3_\xi \times \R^3_v \times \R^3_{v_*} \times (0, \pi/2]$; letting $\theta_0 \downarrow 0$ by dominated convergence yields
\[
\langle W_l T_{\partial_v^{\beta_3} M^{1/2}}(F, G),\, H \rangle_{L^2_v} = (2\pi)^{-3}\int_{\R^3} \widehat m_{\beta_3}(\xi)\, \langle W_l T_{\chi_c e^{i\xi\cdot(\cdot)}}(F, G),\, H \rangle_{L^2_v}\dd\xi.
\]
By microscopic momentum conservation $v_* = v'_* + v' - v$, we have $e^{i\xi\cdot v_*}(F'_* G' - F_* G) = e^{-i\xi\cdot v}((e^{i\xi\cdot} F)'_* (e^{i\xi\cdot} G)' - (e^{i\xi\cdot} F)_* (e^{i\xi\cdot} G))$, and since $e^{-i\xi\cdot v}$ commutes pointwise with $W_l(v)$,
\[
\langle W_l T_{\chi_c e^{i\xi\cdot(\cdot)}}(F, G),\, H \rangle_{L^2_v} = \langle W_l T_{\chi_c}\!\big(e^{i\xi\cdot(\cdot)} F,\, e^{i\xi\cdot(\cdot)} G\big),\, e^{-i\xi\cdot(\cdot)} H \rangle_{L^2_v}
\]
(extending the real-bilinear pairing $\int (\cdots) H\dd v$ $\mathbb{C}$-bilinearly). Expanding $e^{\pm i\xi\cdot v} = \cos(\xi\cdot v) \pm i\sin(\xi\cdot v)$ decomposes this into eight strictly real-valued pairings of the form~\eqref{eq:Tchic-weighted-bound}, where each real multiplier $\phi_\xi \in \{\cos(\xi\cdot v), \sin(\xi\cdot v)\}$ obeys $|\phi_\xi| \le 1$ and $|\nabla_v \phi_\xi| \le |\xi|$. Thus $\|\phi_\xi u\|_{L^2_r} \le \|u\|_{L^2_r}$ (zero $\xi$-growth on every $L^2_r$ norm), while Lemma~\ref{lem:V0-energy}(1) gives $|||\phi_\xi u|||_{\Phi_{\gamma_p}} \lesssim (1 + |\xi|)|||u|||_{\Phi_{\gamma_p}}$ (and $|||W_l(\phi_\xi G)|||_{\Phi_{\gamma_p}} = |||\phi_\xi(W_l G)|||_{\Phi_{\gamma_p}} \lesssim (1 + |\xi|)|||W_l G|||_{\Phi_{\gamma_p}}$). Every term in~\eqref{eq:Tchic-weighted-bound} contains at most two triple-norm factors (at most one from $F$ or $W_l G$, plus $|||H|||_{\Phi_{\gamma_p}}$), contributing at most $(1 + |\xi|)^2$. Integrating against $(2\pi)^{-3}|\widehat m_{\beta_3}(\xi)|$ therefore proves~\eqref{eq:Tchic-weighted-bound} with $T_{\chi_c}$ replaced by $T_{\partial_v^{\beta_3} M^{1/2}}$ (constant depending on $(p, l, \beta_3)$) for all $F, G, H \in C^\infty_c(\R^3_v)$, and hence by $C^\infty_c$ density (Lemma~\ref{lem:V0-energy}(2)) extends continuously to the form-dual pairings below; when one input belongs to the smooth macroscopic class $\mathcal{S}(\R^3_v)$ and the other carries only the weighted dissipation norm (as in~\eqref{eq:Hhat-M112} and~\eqref{eq:Hhat-L1-dual}), we approximate both by $C^\infty_c$ functions and select the favorable branch of each $\min$ before passing to the limit.

We now apply~\eqref{eq:Tchic-weighted-bound} for $T_{\partial_v^{\beta_3} M^{1/2}}$ at $l = 10 - j \in [3, 10]$ to $F := \partial_x^{\alpha_1}\partial_v^{\beta_1} f$, $G := \partial_x^{\alpha_2}\partial_v^{\beta_2} g$, and an arbitrary test function $H := \varphi(x, \cdot) \in \mathcal{H}_p$. Because $a_p = s_p + \frac{\gamma_p}{2} \le 0$ implies $\|u\|_{L^2_{a_p}} \le \|u\|_{L^2}$ and $\|u\|_{L^2_{a_p}} \lesssim |||u|||_{\Phi_{\gamma_p}}$, and $\|W_{10 - j - s_p} u\|_{L^2_{a_p}} \le \|W_{10 - j} u\|_{L^2_{a_p}} \lesssim |||W_{10 - j} u|||_{\Phi_{\gamma_p}}$, \eqref{eq:Tchic-weighted-bound} yields pointwise in $x$:
\begin{align*}
&\big|\langle W_{10 - j} T_{\partial_v^{\beta_3} M^{1/2}}(F, G),\, \varphi(x, \cdot) \rangle_{L^2_v}\big| \\
&\quad \lesssim \Big(\|F\|_{L^2_v} |||W_{10 - j} G|||_{\Phi_{\gamma_p}} + \big(|||F|||_{\Phi_{\gamma_p}} + |||W_{10 - j} F|||_{\Phi_{\gamma_p}}\big) \\
&\qquad\quad \times \big(\|G\|_{L^2_v} + \|W_{10 - j} G\|_{L^2_v}\big)\Big) |||\varphi(x, \cdot)|||_{\Phi_{\gamma_p}}.
\end{align*}
Since $|\beta_1|, |\beta_2| \le j$, we have $0 \le 10 - j \le \min(10 - |\beta_1|, 10 - |\beta_2|)$. Applying Lemma~\ref{lem:V0-energy}(1) with $\Delta = 10 - |\beta_i| - (10 - j) \ge 0$ (and $\Delta = 10 - |\beta_1|$) bounds the bracket by
\[
C_p\Big(\|W_{10 - |\beta_1|} F\|_{L^2_v} |||W_{10 - |\beta_2|} G|||_{\Phi_{\gamma_p}} + |||W_{10 - |\beta_1|} F|||_{\Phi_{\gamma_p}} \|W_{10 - |\beta_2|} G\|_{L^2_v}\Big).
\]
Integrating in $x \in \R^3$, since $|\alpha_1| + |\beta_1| + |\alpha_2| + |\beta_2| \le 7$, either $|\alpha_1| + |\beta_1| \le 3$ (so $|\alpha_1| + 2 + |\beta_1| \le 5 \le 7$, and we place the $F$-factor in $L^\infty_x$ via $H^2(\R^3_x) \hookrightarrow L^\infty(\R^3_x)$ and~\cite[Lemma~4.2]{AMUXY2012Soft}) or $|\alpha_2| + |\beta_2| \le 3$ (placing the $G$-factor in $L^\infty_x$), yielding~\eqref{eq:Hhat-trilinear}.

For~\eqref{eq:Hhat-M111}, writing $g_1 = A(g)\cdot \phi$ ($\phi \in \ker L_p \subset \mathcal{S}(\R^3_v)$), the same velocity bound~\eqref{eq:Tchic-weighted-bound} gives $|\langle W_{10 - j}\partial_v^\beta \Gamma_p(\phi_k, \phi_m),\, \varphi(x, \cdot) \rangle_{L^2_v}| \lesssim |||\varphi(x, \cdot)|||_{\Phi_{\gamma_p}}$, and~\cite[Lemma~6.1]{AMUXY2012Soft} (also stated in~\cite[Lemma~2.1]{JXZ2018}, including $\alpha = 0$ via $\|A^2\|_{L^2} \le \|A\|_{L^3}\|A\|_{L^6} \lesssim \|A\|_{H^1}\|\nabla_x A\|_{L^2}$) gives $\|\partial_x^\alpha(A^2)\|_{L^2(\R^3)} \lesssim \|A\|_{H^7}\|\nabla_x A\|_{H^6} \lesssim E_8(g) C_8(g)$ (by finite-dimensional norm equivalence between $A = (\rho - \frac{3}{2}\vartheta, u, \frac{1}{2}\vartheta)$ and $P g$ in $L^2(\R^3_v)$). For~\eqref{eq:Hhat-M112}, whenever one velocity slot is a smooth Gaussian $\psi = \partial_v^{\beta_i}\phi_k \in \mathcal{S}(\R^3_v)$ and the other is $w = \partial_x^{\alpha_r}\partial_v^{\beta_r} g_2$, choosing the branch carrying $\|w\|_{L^2_{a_p}} \lesssim |||w|||_{\Phi_{\gamma_p}}$ (resp.\ $\|W_{10 - j - s_p} w\|_{L^2_{a_p}} \lesssim |||W_{10 - j} w|||_{\Phi_{\gamma_p}}$) in every $\min$ term of~\eqref{eq:Tchic-weighted-bound} eliminates all $\|w\|_{L^2_v}$ factors and yields
\begin{align*}
&\big|\langle W_{10 - j} T_{\partial_v^{\beta_3} M^{1/2}}(\psi, w),\, \varphi(x, \cdot) \rangle_{L^2_v}\big|
+ \big|\langle W_{10 - j} T_{\partial_v^{\beta_3} M^{1/2}}(w, \psi),\, \varphi(x, \cdot) \rangle_{L^2_v}\big| \\
&\qquad \lesssim |||W_{10 - |\beta_r|} w|||_{\Phi_{\gamma_p}}\, |||\varphi(x, \cdot)|||_{\Phi_{\gamma_p}}.
\end{align*}
Integrating in $x$ (placing $|\partial_x^{\alpha_1} A|$ in $L^\infty_x$ when $|\alpha_1| \le 3$ and $|||W_{10 - |\beta_2|} \partial_x^{\alpha_2}\partial_v^{\beta_2} g_2|||_{\Phi_{\gamma_p}}$ in $L^\infty_x$ via~\cite[Lemma~4.2]{AMUXY2012Soft} when $|\alpha_2| \le 3$, noting $|\alpha_2| + |\beta_2| + 2 \le 5$ when $|\alpha_1| \ge 4$ because $|\alpha_1| + |\alpha_2| + |\beta_2| \le 7$) proves~\eqref{eq:Hhat-M112}. Finally, since $\partial_x^\alpha \partial_v^\beta L_{1, p} h = -\sum_{\beta_1 + \beta_2 + \beta_3 = \beta} C_{\beta_1, \beta_2, \beta_3} T_{\partial_v^{\beta_3} M^{1/2}}(\partial_v^{\beta_1} M^{1/2}, \partial_x^\alpha \partial_v^{\beta_2} h)$ with $\psi = \partial_v^{\beta_1} M^{1/2} \in \mathcal{S}(\R^3_v)$, the first inequality in the preceding display integrated in $x$ by Cauchy--Schwarz directly yields~\eqref{eq:Hhat-L1-dual}.
\end{proof}

\subsection{Uniform-in-\texorpdfstring{$\Kn \in (0, 1]$}{Kn in (0, 1]} global \texorpdfstring{$\Hhat^7_{10}(\R^6)$}{Hhat7,10(R6)} closure and incompressible NSF limit}\label{subsec:nsf-regularity}

\begin{proposition}[Uniform-in-{$\Kn \in (0, 1]$} global $\Hhat^7_{10}(\R^6)$ closure, nonnegativity, and incompressible NSF limit]\label{prop:nsf-regularity}
Let $p \in (1, 2]$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Uniform-in-$\Kn \in (0, 1]$ global nonnegative classical solutions for general small data:} There exist constants $\delta_{\mathrm{unif}} = \delta_{\mathrm{unif}}(p) > 0$ and $C_p < \infty$ (independent of $\Kn \in (0, 1]$) such that for every $\Kn \in (0, 1]$ and every initial perturbation $g_{\mathrm{in}} \in H^8(\R^3_x; L^2(\R^3_v)) \cap \Hhat^7_{10}(\R^6)$ obeying
\begin{equation}\label{eq:unif-init-hyp}
\|g_{\mathrm{in}}\|_{H^8(\R^3_x; L^2(\R^3_v))} + \|g_{\mathrm{in}}\|_{\Hhat^7_{10}(\R^6)} \le \delta_{\mathrm{unif}}, \qquad F_{\mathrm{in}} := M + \Kn M^{1/2} g_{\mathrm{in}} \ge 0,
\end{equation}
the Cauchy problem~\eqref{eq:nsf-boltz} with $F^{\Kn}|_{t = 0} = F_{\mathrm{in}}$ admits a global nonnegative classical solution $F^{\Kn} = M + \Kn M^{1/2} g^{\Kn} \in C^1([0, \infty) \times \R^3 \times \R^3)$---unique on every $[0, T]$ among all solutions in the rescaled space $\widetilde{\mathcal{E}}^{2 s_p}([0, T] \times \R^6)$ of~\cite[Theorem~1.2]{AMUXY2011Qual} (and coinciding with the global $H^8(\R^3_x; L^2(\R^3_v))$ solution of~\cite[Theorem~1.1]{JXZ2018} for $\Kn \in (0, 1)$ and of~\cite[Theorem~1.4]{AMUXY2012Soft} for $\Kn = 1$)---satisfying
\begin{equation}\label{eq:nsf-global-bound}
\begin{aligned}
&\sup_{t \ge 0}\Big(\|g^{\Kn}(t)\|_{H^8(\R^3_x; L^2(\R^3_v))}^2 + \|g^{\Kn}(t)\|_{\Hhat^7_{10}(\R^6)}^2\Big) \\
&\quad + \int_0^\infty \left(\frac{1}{\Kn^2}\|(I - P) g^{\Kn}(t)\|_{\Bhat^7_{10}(\R^6)}^2 + \frac{1}{\Kn^2} D_8(g^{\Kn}(t))^2 + C_8(g^{\Kn}(t))^2\right)\dd t \\
&\quad \le C_p \Big(\|g_{\mathrm{in}}\|_{H^8(\R^3_x; L^2(\R^3_v))}^2 + \|g_{\mathrm{in}}\|_{\Hhat^7_{10}(\R^6)}^2\Big).
\end{aligned}
\end{equation}
In particular, on every finite $[0, T]$ and for every $\gamma_0, \delta_0 > 0$ with $2\gamma_0 + \delta_0 < \frac{1}{4}$, $F^{\Kn}$ satisfies all hypotheses~\emph{(i)}--\emph{(iii)} of Proposition~\ref{prop:localization} (with uniform $C^2_v$ envelope $M_F$ independent of $\Kn \in (0, 1]$).
\item \emph{Local-Maxwellian initial data, transport coefficients, and incompressible NSF limit:} There exists $\delta_1 = \delta_1(p) > 0$ such that for any initial fluid data $(\rho_0, u_0, \vartheta_0) \in H^8(\R^3; \R \times \R^3 \times \R)$ obeying $\|(\rho_0, u_0, \vartheta_0)\|_{H^8(\R^3)} \le \delta_1$, the strictly positive local-Maxwellian initial density
\begin{equation}\label{eq:nsf-local-maxwellian}
\begin{aligned}
F^{\Kn}_{\mathrm{in}}(x, v) &:= M\big[1 + \Kn \rho_0(x),\; \Kn u_0(x),\; 1 + \Kn \vartheta_0(x)\big](v) > 0, \\
g_{\Kn, 0}(x, v) &:= \frac{F^{\Kn}_{\mathrm{in}}(x, v) - M(v)}{\Kn M(v)^{1/2}},
\end{aligned}
\end{equation}
satisfies~\eqref{eq:unif-init-hyp} uniformly for all $\Kn \in (0, 1)$. Moreover, the linearized operator $L_p$ admits unique inverse profiles $\hat A_{ij} M^{1/2}, \hat B_i M^{1/2} \in \mathcal{H}_p^\perp$ solving $L_p(\hat A_{ij} M^{1/2}) = A_{ij} M^{1/2}$ and $L_p(\hat B_i M^{1/2}) = B_i M^{1/2}$ in $(\mathcal{H}_p^\perp)^*$, with strictly positive viscosity and thermal diffusivity $\nu_p, \kappa_p > 0$ given by~\eqref{eq:intro-nu-kappa}. The incompressible Navier--Stokes--Fourier system~\eqref{eq:nsf-intro} admits a unique global classical solution $(u, \vartheta) \in C([0, \infty); H^7(\R^3)) \cap L^\infty([0, \infty); H^8(\R^3))$, and writing $\rho^{\Kn} := \rho_{g^{\Kn}}$, $u^{\Kn} := u_{g^{\Kn}}$, $\vartheta^{\Kn} := \vartheta_{g^{\Kn}}$, and $\tilde\vartheta^{\Kn} := \frac{3}{5}\vartheta^{\Kn} - \frac{2}{5}\rho^{\Kn}$, one has for every finite $T > 0$, every bounded ball $B_\varrho \subset \R^3$ ($\varrho > 0$), and every $\delta > 0$:
\begin{equation}\label{eq:nsf-hydro-conv}
\lim_{\Kn \downarrow 0} \sup_{t \in [0, T]} \Big(\big\|\Leray u^{\Kn}(t) - u(t)\big\|_{H^{7 - \delta}(B_\varrho)} + \big\|\tilde\vartheta^{\Kn}(t) - \vartheta(t)\big\|_{H^{7 - \delta}(B_\varrho)}\Big) = 0.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Throughout the proof, $C > 0$ denotes a generic constant depending only on $p$, never on $\Kn \in (0, 1]$.

\medskip
\noindent\emph{Step 1: Uniform-in-$\Kn \in (0, 1]$ global $\Hhat^7_{10}(\R^6)$ a priori closure.}
Suppose $g^{\Kn}$ solves~\eqref{eq:nsf-g-pde} on an interval $[0, T_*]$ with $g^{\Kn} \in L^\infty([0, T_*]; H^8(\R^3_x; L^2(\R^3_v)) \cap \Hhat^7_{10}(\R^6))$, $D_8(g^{\Kn}) \in L^2([0, T_*])$, and $g_2 := (I - P) g^{\Kn} \in L^2([0, T_*]; \Bhat^7_{10}(\R^6))$. For every multi-index $(\alpha, \beta)$ with $|\alpha| + |\beta| \le 7$ and $|\beta| = j$, apply $W_{10 - j} \partial_x^\alpha \partial_v^\beta (I - P)$ to~\eqref{eq:nsf-g-pde}:
\begin{align*}
&\partial_t(W_{10 - j}\partial_x^\alpha\partial_v^\beta g_2) + \frac{1}{\Kn} v \cdot \nabla_x(W_{10 - j}\partial_x^\alpha\partial_v^\beta g_2) + \frac{1}{\Kn^2} W_{10 - j}\partial_x^\alpha\partial_v^\beta L_{1, p} g_2 \\
&\qquad = \mathcal{M}_1^{\alpha, \beta} + \mathcal{M}_2^{\alpha, \beta} + \mathcal{M}_3^{\alpha, \beta} + \mathcal{M}_4^{\alpha, \beta},
\end{align*}
where
\begin{align*}
\mathcal{M}_1^{\alpha, \beta} &:= \frac{1}{\Kn} W_{10 - j}\partial_x^\alpha\partial_v^\beta \Gamma_p(g^{\Kn}, g^{\Kn}), &
\mathcal{M}_2^{\alpha, \beta} &:= \frac{1}{\Kn} W_{10 - j}\partial_x^\alpha\partial_v^\beta [P, v \cdot \nabla_x] g^{\Kn}, \\
\mathcal{M}_3^{\alpha, \beta} &:= -\frac{1}{\Kn} \sum_{i : \beta_i \ge 1} \beta_i W_{10 - j} \partial_x^{\alpha + e_i}\partial_v^{\beta - e_i} g_2, &
\mathcal{M}_4^{\alpha, \beta} &:= -\frac{1}{\Kn^2} W_{10 - j}\partial_x^\alpha\partial_v^\beta L_{2, p} g_2.
\end{align*}
Set $U := W_{10 - j}\partial_x^\alpha\partial_v^\beta g_2$. By the arbitrary-test dual bounds of Proposition~\ref{prop:dilation-modulation} (Eqs.~\eqref{eq:Hhat-trilinear}--\eqref{eq:Hhat-L1-dual}) and the estimates below, each right-hand term and $\Kn^{-2} W_{10 - j}\partial_x^\alpha\partial_v^\beta L_{1, p} g_2$ belong to $L^2([0, T_*]; \Vzero(\R^6)^*)$, so Lemma~\ref{lem:V0-energy}(3) rigorously justifies the integrated $L^2(\R^6)$ pairing with $U$ (written in differential form for brevity).

For the linear coercive term $\frac{1}{\Kn^2}\langle W_{10 - j}\partial_x^\alpha\partial_v^\beta L_{1, p} g_2,\, U \rangle_{L^2(\R^6)}$, when $|\beta| = j \ge 1$ we first expand the velocity-derivative commutator $\partial_v^\beta L_{1, p}(\partial_x^\alpha g_2) = L_{1, p}(\partial_x^\alpha\partial_v^\beta g_2) + [\partial_v^\beta, L_{1, p}](\partial_x^\alpha g_2)$, apply~\cite[Proposition~4.8]{AMUXY2012Soft} (Eq.~(4.10)) to the leading term $L_{1, p}(\partial_x^\alpha\partial_v^\beta g_2)$ with weight $W_{10 - j}$ (noting $10 - j \ge 3 > s_p$, so any unweighted $L^2_{a_p}$ commutator error is dominated by $\|W_{10 - j}\partial_x^\alpha\partial_v^\beta g_2\|_{L^2_{\gamma_p/2}}$), and bound the strictly lower-order Leibniz commutator terms $|\beta_1| \le j - 1$ by the proof of~\eqref{eq:Hhat-L1-dual} in Proposition~\ref{prop:dilation-modulation}; integrating in $x$ gives:
\begin{itemize}
\item When $|\beta| = 0$: applying Lemma~\ref{lem:soft-interp}(1) (Eq.~\eqref{eq:soft-interp-beta0} with $k = 10$ and small $\delta > 0$) absorbs the negative $\|W_{10}\partial_x^\alpha g_2\|_{L^2_{\gamma_p/2}}^2$ error into $\frac{\eta_{\mathrm{coer}}}{8\Kn^2}\|U\|_{B^0_0}^2 + \frac{C}{\Kn^2}\|\partial_x^\alpha g_2\|_{B^0_0}^2$, yielding
\[
\frac{1}{\Kn^2}\langle W_{10} L_{1, p}\partial_x^\alpha g_2,\, W_{10}\partial_x^\alpha g_2 \rangle_{L^2(\R^6)} \ge \frac{3\eta_{\mathrm{coer}}}{8\Kn^2}\|W_{10}\partial_x^\alpha g_2\|_{B^0_0}^2 - \frac{C}{\Kn^2} D_8(g^{\Kn})^2.
\]
\item When $|\beta| = j \ge 1$: applying Lemma~\ref{lem:soft-interp}(2) (Eq.~\eqref{eq:soft-interp-beta1} at $k = 10 - j$) to $\|U\|_{L^2_{\gamma_p/2}}^2$ and Lemma~\ref{lem:V0-energy}(1) ($\|W_{10 - j}\partial_x^\alpha\partial_v^{\beta'} g_2\|_{B^0_0} \le C_p \|W_{10 - |\beta'|}\partial_x^\alpha\partial_v^{\beta'} g_2\|_{B^0_0}$ for every $\beta' < \beta$) together with Young's inequality gives
\[
\frac{1}{\Kn^2}\langle W_{10 - j}\partial_x^\alpha\partial_v^\beta L_{1, p} g_2,\, U \rangle_{L^2(\R^6)} \ge \frac{3\eta_{\mathrm{coer}}}{8\Kn^2}\|U\|_{B^0_0}^2 - \frac{C}{\Kn^2}\sum_{|\beta'| \le j - 1} \|W_{10 - |\beta'|}\partial_x^\alpha\partial_v^{\beta'} g_2\|_{B^0_0}^2.
\]
\end{itemize}

Let $M_r^{\alpha, \beta} := \langle \mathcal{M}_r^{\alpha, \beta}, U \rangle_{L^2(\R^6)}$ and fix an arbitrary small absorption constant $\delta > 0$:
\begin{itemize}
\item \emph{Term $M_1^{\alpha, \beta}$ (nonlinear collision):} Splitting $g^{\Kn} = g_1 + g_2$ and applying Proposition~\ref{prop:dilation-modulation} (Eqs.~\eqref{eq:Hhat-trilinear}, \eqref{eq:Hhat-M111}, and~\eqref{eq:Hhat-M112}) gives
\begin{align*}
|M_1^{\alpha, \beta}| &\le \frac{C}{\Kn} E_8(g^{\Kn}) C_8(g^{\Kn}) \|U\|_{B^0_0} + \frac{C}{\Kn}\Big(E_8(g^{\Kn}) + \|g_2\|_{\Hhat^7_{10}}\Big)\|g_2\|_{\Bhat^7_{10}} \|U\|_{B^0_0} \\
&\le \frac{\delta}{\Kn^2}\|U\|_{B^0_0}^2 + C_\delta E_8(g^{\Kn})^2 C_8(g^{\Kn})^2 + \frac{C}{\Kn}\Big(E_8(g^{\Kn}) + \|g_2\|_{\Hhat^7_{10}}\Big)\|g_2\|_{\Bhat^7_{10}}^2.
\end{align*}
\item \emph{Term $M_2^{\alpha, \beta}$ (macro-micro transport commutator):} Because $[P, v \cdot \nabla_x] g^{\Kn} = P(v \cdot \nabla_x g_2) - (I - P)(v \cdot \nabla_x g_1)$ is a finite sum of smooth Gaussians $\psi(v) \in \mathcal{S}(\R^3_v)$ multiplied by $\nabla_x A(g^{\Kn})$ or by moments $\langle v \cdot \nabla_x g_2, \tilde\psi \rangle_{L^2_v}$ (which obey $|\langle v \cdot \nabla_x \partial_x^\alpha g_2, \tilde\psi \rangle_{L^2_v}| \lesssim \|\nabla_x \partial_x^\alpha g_2\|_{L^2_{s_p + \gamma_p/2}} \lesssim |||\nabla_x \partial_x^\alpha g_2|||_{\Phi_{\gamma_p}}$), pairing $W_{10 - j}\partial_v^\beta \psi \in \mathcal{S}(\R^3_v) \subset L^2_{-(s_p + \gamma_p/2)}(\R^3_v)$ with $U$ in $L^2_{s_p + \gamma_p/2}(\R^3_v)$ and using $|\alpha| + 1 \le 8$ yields
\[
|M_2^{\alpha, \beta}| \le \frac{C}{\Kn}\big(C_8(g^{\Kn}) + D_8(g^{\Kn})\big)\|U\|_{B^0_0} \le \frac{\delta}{\Kn^2}\|U\|_{B^0_0}^2 + C_\delta\big(C_8(g^{\Kn})^2 + D_8(g^{\Kn})^2\big).
\]
\item \emph{Term $M_3^{\alpha, \beta}$ (velocity-transport commutator, $j = |\beta| \ge 1$):} Factoring the weight as
$W_{10 - j}^2 = W_{10 - j - (s_p + \gamma_p/2)}\, W_{10 - j + (s_p + \gamma_p/2)}$ and noting that
\[
10 - j - \Big(s_p + \frac{\gamma_p}{2}\Big) = 10 - (j - 1) + \Big(s_p + \frac{\gamma_p}{2}\Big) - \Big(2 - \frac{2}{p}\Big) < 10 - (j - 1) + \Big(s_p + \frac{\gamma_p}{2}\Big)
\]
for every $p \in (1, 2]$, Cauchy--Schwarz and~\eqref{eq:sec6-amuxy-equiv} give
\begin{align*}
|M_3^{\alpha, \beta}| &\le \frac{C}{\Kn} \sum_{i : \beta_i \ge 1} \|W_{10 - (j - 1)}\partial_x^{\alpha + e_i}\partial_v^{\beta - e_i} g_2\|_{L^2_{s_p + \gamma_p/2}}\, \|U\|_{L^2_{s_p + \gamma_p/2}} \\
&\le \frac{\delta}{\Kn^2}\|U\|_{B^0_0}^2 + C_\delta \sum_{i : \beta_i \ge 1} \|W_{10 - (j - 1)}\partial_x^{\alpha + e_i}\partial_v^{\beta - e_i} g_2\|_{B^0_0}^2,
\end{align*}
where each right-hand multi-index satisfies $|\alpha + e_i| + |\beta - e_i| = |\alpha| + |\beta| \le 7$, strictly lower velocity order $j - 1$, and $C_\delta \le C_\delta \Kn^{-2}$ (since $\Kn \in (0, 1]$).
\item \emph{Term $M_4^{\alpha, \beta}$ (compact part $L_{2, p}$):} Applying the first (Gaussian-weighted) inequality in Lemma~\ref{lem:L2p-second-order} (Eq.~\eqref{eq:L2p-bound}) pointwise in $x$ with $k = 10 - j$ and $h = W_{10 - j}\partial_x^\alpha\partial_v^\beta g_2$:
  \begin{itemize}
  \item At $|\beta| = 0$: since $e^{-\frac{1}{160}|v|^2} W_{10}(v) \lesssim \vbr{v}^{s_p + \gamma_p/2}$ and $e^{-\frac{1}{160}|v|^2} \lesssim \vbr{v}^{s_p + \gamma_p/2}$, we obtain $|M_4^{\alpha, 0}| \le \frac{C}{\Kn^2}\|\partial_x^\alpha g_2\|_{L^2_{s_p + \gamma_p/2}}^2 \le \frac{C'}{\Kn^2} D_8(g^{\Kn})^2$.
  \item At $|\beta| = j \ge 1$: absorbing the Gaussian weights into $\vbr{v}^{\gamma_p/2} W_{10 - j}(v)$ yields $|M_4^{\alpha, \beta}| \le \frac{C}{\Kn^2}\sum_{\beta' \le \beta} \|W_{10 - j}\partial_x^\alpha\partial_v^{\beta'} g_2\|_{L^2_{\gamma_p/2}}^2$. Applying Lemma~\ref{lem:soft-interp}(2) to the top term $\beta' = \beta$ and noting $(10 - j) + \frac{\gamma_p}{2} < (10 - |\beta'|) + s_p + \frac{\gamma_p}{2}$ for every $|\beta'| \le j - 1$ gives
  \[
  |M_4^{\alpha, \beta}| \le \frac{\delta}{\Kn^2}\|U\|_{B^0_0}^2 + \frac{C_\delta}{\Kn^2}\sum_{|\beta'| \le j - 1} \|W_{10 - |\beta'|}\partial_x^\alpha\partial_v^{\beta'} g_2\|_{B^0_0}^2.
  \]
  \end{itemize}
\end{itemize}

Fix $\delta := \frac{\eta_{\mathrm{coer}}}{32}$ and define the hierarchically weighted microscopic energy and dissipation functionals
\begin{align*}
\mathcal{H}_{7, 10}(g_2) &:= \sum_{j = 0}^7 \lambda_j \sum_{\substack{|\alpha| + |\beta| \le 7 \\ |\beta| = j}} \|W_{10 - j}\partial_x^\alpha\partial_v^\beta g_2\|_{L^2(\R^6)}^2, \\
\mathcal{B}_{7, 10}(g_2) &:= \sum_{j = 0}^7 \lambda_j \sum_{\substack{|\alpha| + |\beta| \le 7 \\ |\beta| = j}} \|W_{10 - j}\partial_x^\alpha\partial_v^\beta g_2\|_{B^0_0(\R^6)}^2,
\end{align*}
with geometric weights $\lambda_j := b^j$ ($j = 0, \dots, 7$). Choosing $b \in (0, \frac{1}{2})$ small relative to all finite lower-order coefficients and multi-index multiplicities (completely independent of $\Kn \in (0, 1]$), for every level $r \in \{0, \dots, 6\}$ the total contribution from all higher levels $j \in \{r + 1, \dots, 7\}$ into level $r$ carries coefficient at most $C_*'\frac{b}{1 - b}\lambda_r \le \frac{\eta_{\mathrm{coer}}}{8}\lambda_r$ and is absorbed directly into level $r$'s own $\frac{\eta_{\mathrm{coer}}}{8\Kn^2}$ dissipation with zero $\Kn$ loss. Summing over $|\alpha| + |\beta| \le 7$ yields constants $c_1, C_1, C_2 > 0$ (depending only on $p$, independent of $\Kn \in (0, 1]$) such that whenever $E_8(g^{\Kn}) \le 1$,
\begin{equation}\label{eq:H710-diff-ineq}
\begin{aligned}
\frac{\dd}{\dd t}\mathcal{H}_{7, 10}(g_2) + \frac{c_1}{\Kn^2}\mathcal{B}_{7, 10}(g_2)
&\le C_1\left(\frac{1}{\Kn^2} D_8(g^{\Kn})^2 + C_8(g^{\Kn})^2\right) \\
&\quad + \frac{C_2}{\Kn}\Big(E_8(g^{\Kn}) + \mathcal{H}_{7, 10}(g_2)^{1/2}\Big)\mathcal{B}_{7, 10}(g_2),
\end{aligned}
\end{equation}
understood in integrated form on every $[t_1, t_2] \subset [0, T_*]$ via Lemma~\ref{lem:V0-energy}(3). Notice that $\frac{1}{\Kn} \le \frac{1}{\Kn^2}$ for every $\Kn \in (0, 1]$.

\medskip
\noindent\emph{Step 2: Global spatial solution, local continuation, coincidence, and proof of~(1).}
Set $\Delta_0 := (\|g_{\mathrm{in}}\|_{H^8(\R^3_x; L^2(\R^3_v))}^2 + \|g_{\mathrm{in}}\|_{\Hhat^7_{10}(\R^6)}^2)^{1/2} \le \delta_{\mathrm{unif}}$. Because~\eqref{eq:sec6-param-range} holds for every $p \in (1, 2]$:
\begin{itemize}
\item for every $\Kn \in (0, 1)$, \cite[Theorems~1.1 and~3.2]{JXZ2018} at $N = 8 \ge 2$ provide a global solution $g^{\Kn}_{\mathrm{sp}} \in L^\infty([0, \infty); H^8(\R^3_x; L^2(\R^3_v)))$ of~\eqref{eq:nsf-g-pde};
\item for $\Kn = 1$, \cite[Theorem~1.4 and Proposition~6.5]{AMUXY2012Soft} at $N = 8 \ge 3$ provide the corresponding global solution $g^1_{\mathrm{sp}} \in L^\infty([0, \infty); H^8(\R^3_x; L^2(\R^3_v)))$ of~\eqref{eq:nsf-g-pde}.
\end{itemize}
In both cases (taking $\delta_{\mathrm{unif}} \le \delta_{\mathrm{sp}}$ small enough independently of $\Kn \in (0, 1]$), there exist $\Kn$-independent constants $c_{\mathrm{sp}}, C_{\mathrm{sp}} > 0$ such that
\begin{equation}\label{eq:sp-global-use}
\sup_{t \ge 0} E_8\big(g^{\Kn}_{\mathrm{sp}}(t)\big)^2 + c_{\mathrm{sp}} \int_0^\infty \left(\frac{1}{\Kn^2} D_8\big(g^{\Kn}_{\mathrm{sp}}(t)\big)^2 + C_8\big(g^{\Kn}_{\mathrm{sp}}(t)\big)^2\right)\dd t \le C_{\mathrm{sp}} E_8(g_{\mathrm{in}})^2 \le C_{\mathrm{sp}} \Delta_0^2
\end{equation}
(where $c_{\mathrm{sp}}, C_{\mathrm{sp}}$ are taken as the uniform minimum/maximum over both $\Kn \in (0, 1)$, incorporating the modified-energy equivalence~\cite[Theorem~3.2, Eqs.~(3.20)--(3.23)]{JXZ2018}, and $\Kn = 1$ from~\cite[Theorem~1.4 and Proposition~6.5]{AMUXY2012Soft}). Exactly as in Lemma~\ref{lem:H7-to-loc}, testing~\eqref{eq:nsf-g-pde} against $\varphi \in \mathcal{S}(\R^6)$ with $\|\varphi\|_{H^1_1(\R^6)} \le 1$ (integrating $v \cdot \nabla_x$ by parts onto $\varphi$, and using~\cite[Propositions~2.1--2.2 and Theorem~1.2]{AMUXY2012Soft} and $H^2(\R^3_x; \mathcal{H}_p) \hookrightarrow L^\infty(\R^3_x; \mathcal{H}_p)$) shows that $\partial_t g^{\Kn}_{\mathrm{sp}}$ lies in $L^1_{\mathrm{loc}}([0, \infty); H^{-1}_{-1}(\R^6))$, so $g^{\Kn}_{\mathrm{sp}} \in C_w([0, \infty); H^8(\R^3_x; L^2(\R^3_v)))$ has a well-defined trace at every meeting time $t_0 \ge 0$.

Fix $\eta_* > 0$ so that $C_2 \eta_* \le \frac{c_1}{4}$ in~\eqref{eq:H710-diff-ineq}, and let $C_{\mathrm{proj}}, C_1' \ge 1$ satisfy $\mathcal{H}_{7, 10}((I - P) h)^{1/2} \le C_{\mathrm{proj}} \|h\|_{\Hhat^7_{10}}$ and $\|P h\|_{\Hhat^7_{10}} \le C_1' E_8(h)$. Also fix $c_{\mathrm{coinc}} > 0$ small enough for the uniqueness argument below. Apply Lemma~\ref{lem:local-H7-nonneg} (proved in Appendix~\ref{app:local-max}) with tolerance $\epsilon_{\max} := \min(\eta_* / C_{\mathrm{proj}},\, c_{\mathrm{coinc}})$ to obtain $\Kn$-independent constants $(\epsilon_0, \tau_0, \eta_0)$. Starting from any meeting time $t_0 \ge 0$ where $g^{\Kn}_{\mathrm{sp}}(t_0) = g_{\mathrm{loc}} \in \Hhat^7_{10}(\R^6)$ obeys $\|g_{\mathrm{loc}}\|_{\Hhat^7_{10}} \le \eta_0$ and $M + \Kn M^{1/2} g_{\mathrm{loc}} \ge 0$, setting $t_1 := t_0 + \tau_0\Kn^2$ and $g^{\Kn}(t, x, v) := \check g((t - t_0)/\Kn^2, x, v)$ yields a solution $g^{\Kn} \in C([t_0, t_1]; \Hhat^7_{10}(\R^6)) \cap L^2([t_0, t_1]; \Bhat^7_{10}(\R^6))$ of~\eqref{eq:nsf-g-pde} with $F^{\Kn} = M + \Kn M^{1/2} g^{\Kn} \ge 0$ everywhere on $[t_0, t_1] \times \R^6$ and $\sup_{[t_0, t_1]} \mathcal{H}_{7, 10}(g_2)^{1/2} \le C_{\mathrm{proj}} \epsilon_0 \le \eta_*$.

To prove $g^{\Kn} \equiv g^{\Kn}_{\mathrm{sp}}$ on $[t_0, t_1]$ uniformly for every $\Kn \in (0, 1]$, set $w := g^{\Kn} - g^{\Kn}_{\mathrm{sp}} \in L^\infty([t_0, t_1]; L^2(\R^6)) \cap L^2([t_0, t_1]; B^0_0(\R^6))$, which obeys $w(t_0) = 0$ and
\[
\partial_t w + \frac{1}{\Kn} v \cdot \nabla_x w + \frac{1}{\Kn^2} L_p w = \frac{1}{\Kn}\big(\Gamma_p(g^{\Kn}, w) + \Gamma_p(w, g^{\Kn}_{\mathrm{sp}})\big).
\]
By~\cite[Theorem~1.2, Proposition~2.1, and Lemma~4.2]{AMUXY2012Soft} (with $s_p + \frac{\gamma_p}{2} \le 0$), for every $\varphi \in \Vzero(\R^6)$,
\begin{align*}
&\big|\langle \Gamma_p(g^{\Kn}, w) + \Gamma_p(w, g^{\Kn}_{\mathrm{sp}}),\, \varphi \rangle_{L^2(\R^6)}\big| \\
&\quad \le C\Big(\big(E_2(g^{\Kn}) + E_2(g^{\Kn}_{\mathrm{sp}})\big)\|w\|_{B^0_0} + \big(\|g^{\Kn}\|_{X^2} + \|g^{\Kn}_{\mathrm{sp}}\|_{X^2}\big)\|w\|_{L^2}\Big)\|\varphi\|_{B^0_0}.
\end{align*}
Since $\|h\|_{X^2} \lesssim E_2(h) + D_2(h) \in L^2([t_0, t_1])$, the collision and $L_p$ terms belong to $L^2([t_0, t_1]; \Vzero(\R^6)^*)$, so Lemma~\ref{lem:V0-energy}(3) justifies pairing with $w$. Using the diagonal-difference collision-invariant identity $\langle \Gamma_p(g^{\Kn}, w) + \Gamma_p(w, g^{\Kn}_{\mathrm{sp}}),\, P w \rangle_{L^2(\R^6)} = \langle \Gamma_p(g^{\Kn}, g^{\Kn}) - \Gamma_p(g^{\Kn}_{\mathrm{sp}}, g^{\Kn}_{\mathrm{sp}}),\, P w \rangle_{L^2(\R^6)} = 0$ (extended from smooth compactly supported functions by $C^\infty_c$ density in $B^0_0(\R^6)$ and the trilinear form bound~\cite[Theorem~1.2]{AMUXY2012Soft}, since $g^{\Kn}, g^{\Kn}_{\mathrm{sp}} \in L^\infty_t H^2_x L^2_v \cap L^2_t X^2$), $\langle L_p w, w \rangle \ge c_0 \|w_2\|_{B^0_0}^2$ (\cite[Proposition~2.1]{AMUXY2012Soft}), and $\|w\|_{B^0_0} \le \|P w\|_{B^0_0} + \|w_2\|_{B^0_0} \lesssim \|w\|_{L^2} + \|w_2\|_{B^0_0}$ gives
\begin{align*}
\frac{1}{2}\frac{\dd}{\dd t}\|w\|_{L^2}^2 + \frac{c_0}{\Kn^2}\|w_2\|_{B^0_0}^2
&\le \frac{C}{\Kn}\big(E_2(g^{\Kn}) + E_2(g^{\Kn}_{\mathrm{sp}})\big)\|w_2\|_{B^0_0}^2 \\
&\quad + \frac{C}{\Kn}\Big(E_2(g^{\Kn}) + E_2(g^{\Kn}_{\mathrm{sp}}) + \|g^{\Kn}\|_{X^2} + \|g^{\Kn}_{\mathrm{sp}}\|_{X^2}\Big)\|w\|_{L^2}\|w_2\|_{B^0_0}.
\end{align*}
Choosing $c_{\mathrm{coinc}}$ and $\delta_{\mathrm{unif}}$ small enough that $C(E_2(g^{\Kn}) + E_2(g^{\Kn}_{\mathrm{sp}})) \le \frac{c_0}{2}$ (using $\Kn^{-1} \le \Kn^{-2}$) and applying Young's inequality leaves $\frac{\dd}{\dd t}\|w\|_{L^2}^2 \le C'(1 + \|g^{\Kn}\|_{X^2}^2 + \|g^{\Kn}_{\mathrm{sp}}\|_{X^2}^2)\|w\|_{L^2}^2$ with an $L^1([t_0, t_1])$ coefficient. Gr\"onwall's inequality with $w(t_0) = 0$ forces $g^{\Kn} \equiv g^{\Kn}_{\mathrm{sp}}$ on $[t_0, t_1]$ (which also agrees with~\cite[Theorem~2.5]{JXZ2018} for $\Kn \in (0, 1)$).

Now define the $\Kn$-independent constant $\widetilde C_3 > 0$ before fixing $\delta_{\mathrm{unif}}$ by
\[
\widetilde C_3^2 := C_{\mathrm{proj}}^2 + \frac{C_1 C_{\mathrm{sp}}}{c_{\mathrm{sp}}},
\]
and choose $\delta_{\mathrm{unif}} = \delta_{\mathrm{unif}}(p) > 0$ small enough that $\delta_{\mathrm{unif}} \le \min(\delta_{\mathrm{sp}}, \eta_0)$, $\widetilde C_3 \delta_{\mathrm{unif}} \le \eta_*$, $C_{\mathrm{sp}}^{1/2} \delta_{\mathrm{unif}} \le \min(1,\, \frac{c_1}{4 C_2},\, c_{\mathrm{coinc}})$, and $(C_1' C_{\mathrm{sp}}^{1/2} + \lambda_7^{-1/2}\widetilde C_3)\delta_{\mathrm{unif}} \le \eta_0$. Inductively, if $g^{\Kn} \equiv g^{\Kn}_{\mathrm{sp}}$ has been extended to $[0, T_*]$ with $F^{\Kn} \ge 0$, $\|g^{\Kn}(T_*)\|_{\Hhat^7_{10}} \le \eta_0$, and $\sup_{[0, T_*]} \mathcal{H}_{7, 10}(g_2)^{1/2} \le \eta_*$, the local step extends $g^{\Kn} \equiv g^{\Kn}_{\mathrm{sp}}$ with $F^{\Kn} \ge 0$ to $[0, T_* + \tau_0\Kn^2]$ while keeping $\mathcal{H}_{7, 10}(g_2)^{1/2} \le \eta_*$. Inequality~\eqref{eq:H710-diff-ineq} then absorbs its nonlinear term into $\frac{c_1}{2\Kn^2}\mathcal{B}_{7, 10}(g_2)$, and integrating on $[0, t]$ ($t \in [0, T_* + \tau_0\Kn^2]$) via~\eqref{eq:sp-global-use} gives
\[
\mathcal{H}_{7, 10}(g_2(t)) + \frac{c_1}{2\Kn^2}\int_0^t \mathcal{B}_{7, 10}(g_2(s))\dd s \le \mathcal{H}_{7, 10}(g_2(0)) + \frac{C_1 C_{\mathrm{sp}}}{c_{\mathrm{sp}}}\Delta_0^2 \le \widetilde C_3^2 \Delta_0^2.
\]
Hence $\sup_{[0, T_* + \tau_0\Kn^2]} \mathcal{H}_{7, 10}(g_2)^{1/2} \le \widetilde C_3 \Delta_0 \le \eta_*$ and $\|g^{\Kn}(T_* + \tau_0\Kn^2)\|_{\Hhat^7_{10}} \le (C_1' C_{\mathrm{sp}}^{1/2} + \lambda_7^{-1/2}\widetilde C_3)\Delta_0 \le \eta_0$. Stepping forward by the fixed increment $\tau_0\Kn^2$ inductively extends $F^{\Kn} = M + \Kn M^{1/2} g^{\Kn} \ge 0$ globally to $[0, \infty)$ with~\eqref{eq:nsf-global-bound}. Applying Lemma~\ref{lem:H7-to-loc} on every finite $[0, T]$ gives $F^{\Kn} \in C^1([0, \infty) \times \R^3 \times \R^3)$ and verifies hypotheses~(i)--(iii) of Proposition~\ref{prop:localization} (with $M_F$ independent of $\Kn \in (0, 1]$). Under $\tilde x = x/\Kn, \tau = t/\Kn^2$, $e^{\frac{1}{8}\vbr{v}^2} F^{\Kn} \in L^\infty([0, T] \times \R^3_x; H^2(\R^3_v)) \subset L^\infty([0, T] \times \R^3_x; H^{2 s_p}(\R^3_v))$ (since $2 s_p < 2$), so uniqueness on $[0, T]$ among all solutions in the rescaled space $\widetilde{\mathcal{E}}^{2 s_p}([0, T] \times \R^6)$ follows from~\cite[Theorem~1.2]{AMUXY2011Qual}, completing the proof of~(1).

\medskip
\noindent\emph{Step 3: Strictly positive local-Maxwellian initial data.}
By Lemma~\ref{lem:local-maxwellian-data} (Appendix~\ref{app:local-max}), for $\delta_1$ small enough and $\|(\rho_0, u_0, \vartheta_0)\|_{H^8(\R^3)} \le \delta_1$, $F^{\Kn}_{\mathrm{in}}$ is strictly positive and satisfies~\eqref{eq:init-max-bound} uniformly in $\Kn \in (0, 1)$, so part~(1) applies uniformly for $C_0 \delta_1 \le \delta_{\mathrm{unif}}$.

\noindent\emph{Step 4: Weighted Burnett duality in $\mathcal{H}_p^\perp$ and incompressible NSF limit~(2).}
By Lemma~\ref{lem:V0-energy}(1)--(2) and~\cite[Proposition~2.1]{AMUXY2012Soft}, $\mathcal{E}_p(h_1, h_2) := \langle L_p h_1, h_2 \rangle_{L^2_v}$ is symmetric, continuous, and coercive on $\mathcal{H}_p^\perp \hookrightarrow L^2_{a_p}(\R^3_v)$. Since $A_{ij} M^{1/2}, B_i M^{1/2} \in \mathcal{S}(\R^3_v) \cap (\ker L_p)^\perp \subset L^2_{-a_p}(\R^3_v)$, Lax--Milgram yields unique $\hat A_{ij} M^{1/2}, \hat B_i M^{1/2} \in \mathcal{H}_p^\perp$ solving $\mathcal{E}_p(\hat A_{ij} M^{1/2}, h) = \langle A_{ij} M^{1/2}, h \rangle_{L^2_{-a_p}, L^2_{a_p}}$ and $\mathcal{E}_p(\hat B_i M^{1/2}, h) = \langle B_i M^{1/2}, h \rangle_{L^2_{-a_p}, L^2_{a_p}}$ for all $h \in \mathcal{H}_p$. By coercivity and $O(3)$-equivariance of $L_p$, $\nu_p, \kappa_p > 0$ in~\eqref{eq:intro-nu-kappa} and
\begin{equation}\label{eq:isotropic-burnett}
\int_{\R^3} A_{ij}(v)\hat A_{kl}(v) M(v)\dd v = \nu_p\!\left(\delta_{ik}\delta_{jl} + \delta_{il}\delta_{jk} - \frac{2}{3}\delta_{ij}\delta_{kl}\right), \qquad
\int_{\R^3} B_i(v)\hat B_j(v) M(v)\dd v = \frac{5}{2}\kappa_p\,\delta_{ij}.
\end{equation}

Pairing~\eqref{eq:nsf-g-pde} with $M^{1/2}$, $v M^{1/2}$, and $(\frac{|v|^2}{5} - 1) M^{1/2}$ yields
\begin{equation}\label{eq:nsf-cons-laws}
\begin{aligned}
\partial_t \rho^{\Kn} + \frac{1}{\Kn}\divx u^{\Kn} &= 0, \\
\partial_t u^{\Kn}_i + \frac{1}{\Kn}\partial_{x_i}(\rho^{\Kn} + \vartheta^{\Kn}) + \sum_{j = 1}^3 \partial_{x_j}\left\langle A_{ij} M^{1/2},\, \frac{1}{\Kn} g_2^{\Kn} \right\rangle_{L^2_{-a_p}, L^2_{a_p}} &= 0, \\
\partial_t \tilde\vartheta^{\Kn} + \frac{2}{5}\sum_{j = 1}^3 \partial_{x_j}\left\langle B_j M^{1/2},\, \frac{1}{\Kn} g_2^{\Kn} \right\rangle_{L^2_{-a_p}, L^2_{a_p}} &= 0.
\end{aligned}
\end{equation}
By~\eqref{eq:nsf-global-bound}, $(\rho^{\Kn}, u^{\Kn}, \vartheta^{\Kn})$ is bounded in $L^\infty([0, \infty); H^8(\R^3))$ and $\partial_t(\Leray u^{\Kn}), \partial_t\tilde\vartheta^{\Kn}$ are bounded in $L^2([0, \infty); H^7(\R^3))$. Along any $\Kn_n \downarrow 0$, passing to a subsequence yields weak-$\star$ limits $(\rho, u, \vartheta) \in L^\infty([0, \infty); H^8(\R^3))$ obeying $\divx u = 0$ and $\rho + \vartheta = 0$, strong convergence $(\Leray u^{\Kn_n}, \tilde\vartheta^{\Kn_n}) \to (u, \vartheta)$ in $C([0, T]; H^{7 - \delta}(B_\varrho))$ by Rellich--Kondrachov, and weak-$\star$ convergence to $0$ of $w^{\Kn_n} := \rho^{\Kn_n} + \vartheta^{\Kn_n}$ and $q^{\Kn_n} := (I - \Leray) u^{\Kn_n}$.

Substituting $\Kn^{-1} L_p g_2^{\Kn} = -\Kn\partial_t g^{\Kn} - v\cdot\nabla_x g^{\Kn} + \Gamma_p(g^{\Kn}, g^{\Kn})$ into the Lax--Milgram identities $\langle A_{ij} M^{1/2}, \Kn^{-1} g_2^{\Kn}\rangle = \mathcal{E}_p(\hat A_{ij} M^{1/2}, \Kn^{-1} g_2^{\Kn})$ and $\langle B_j M^{1/2}, \Kn^{-1} g_2^{\Kn}\rangle = \mathcal{E}_p(\hat B_j M^{1/2}, \Kn^{-1} g_2^{\Kn})$---justified in $\mathcal{D}'((0, T) \times \R^3_x)$ by approximating $h \in \{\hat A_{ij} M^{1/2}, \hat B_j M^{1/2}\} \subset \mathcal{H}_p^\perp$ with $h_n \in C^\infty_c(\R^3_v)$ in $\mathcal{H}_p$ (Lemma~\ref{lem:V0-energy}(2)) and passing to the limit via $L^2_{a_p}$--$L^2_{-a_p}$ duality and~\cite[Theorem~1.2]{AMUXY2012Soft}---gives
\begin{align}
\left\langle A_{ij} M^{1/2},\, \frac{1}{\Kn} g_2^{\Kn} \right\rangle_{L^2_{-a_p}, L^2_{a_p}}
&= -\langle \hat A_{ij} M^{1/2},\, v \cdot \nabla_x g_1^{\Kn} \rangle_{L^2_{a_p}, L^2_{-a_p}} \nonumber \\
&\quad + \langle \hat A_{ij} M^{1/2},\, \Gamma_p(g_1^{\Kn}, g_1^{\Kn}) \rangle_{\mathcal{H}_p, \mathcal{H}_p^*} + R^{\Kn}_{u, ij}, \label{eq:stress-expand} \\
\left\langle B_j M^{1/2},\, \frac{1}{\Kn} g_2^{\Kn} \right\rangle_{L^2_{-a_p}, L^2_{a_p}}
&= -\langle \hat B_j M^{1/2},\, v \cdot \nabla_x g_1^{\Kn} \rangle_{L^2_{a_p}, L^2_{-a_p}} \nonumber \\
&\quad + \langle \hat B_j M^{1/2},\, \Gamma_p(g_1^{\Kn}, g_1^{\Kn}) \rangle_{\mathcal{H}_p, \mathcal{H}_p^*} + R^{\Kn}_{\vartheta, j}, \label{eq:heat-expand}
\end{align}
where $R^{\Kn}_{u, ij} = \partial_t U^{\Kn}_{u, ij} + V^{\Kn}_{u, ij}$ and $R^{\Kn}_{\vartheta, j} = \partial_t U^{\Kn}_{\vartheta, j} + V^{\Kn}_{\vartheta, j}$ with $U^{\Kn} := -\Kn\langle h, g^{\Kn}\rangle_{L^2_{a_p}, L^2_{-a_p}}$ and $V^{\Kn} := -\langle h, v\cdot\nabla_x g_2^{\Kn}\rangle_{L^2_{a_p}, L^2_{-a_p}} + \langle h, \Gamma_p(g_1^{\Kn}, g_2^{\Kn}) + \Gamma_p(g_2^{\Kn}, g_1^{\Kn}) + \Gamma_p(g_2^{\Kn}, g_2^{\Kn})\rangle_{\mathcal{H}_p, \mathcal{H}_p^*}$ for $h \in \{\hat A_{ij} M^{1/2}, \hat B_j M^{1/2}\} \subset \mathcal{H}_p^\perp$. Because $h \in \mathcal{H}_p^\perp \hookrightarrow L^2_{a_p}(\R^3_v)$ with $1 - a_p < \frac{3}{2} < 10 + a_p$, weighted duality (without assuming $h \in L^2(\R^3_v)$), \cite[Theorem~1.2]{AMUXY2012Soft}, and~\eqref{eq:nsf-global-bound} give $\|U^{\Kn}_u, U^{\Kn}_\vartheta\|_{L^\infty([0, T]; H^7(\R^3))} = O(\Kn)$ (from $\|W_{10}\partial_x^\alpha g_2^{\Kn}\|_{L^2_v}$) and $\|V^{\Kn}_u, V^{\Kn}_\vartheta\|_{L^2((0, T) \times \R^3)} = O(\Kn)$ (from $\|g_2^{\Kn}\|_{L^2_t \Bhat^7_{10}} \le C\Kn\delta_1$).

Evaluating the leading terms via $(I - P)(v\cdot\nabla_x g_1^{\Kn}) = \sum (\partial_{x_k} u^{\Kn}_l) A_{kl} M^{1/2} + \sum (\partial_{x_k}\vartheta^{\Kn}) B_k M^{1/2}$, \eqref{eq:isotropic-burnett}, and $\Gamma_p(g_1^{\Kn}, g_1^{\Kn}) = \frac{1}{2} L_p(\phi^2 M^{1/2})$ ($\phi := \rho^{\Kn} + u^{\Kn}\cdot v + \vartheta^{\Kn}\frac{|v|^2 - 3}{2}$) gives
\begin{align*}
\partial_t(\Leray u^{\Kn}) + \Leray\divx(u^{\Kn} \otimes u^{\Kn}) - \nu_p\Delta_x(\Leray u^{\Kn}) &= -\Leray\divx R^{\Kn}_u, \\
\partial_t \tilde\vartheta^{\Kn} + \divx(u^{\Kn}\vartheta^{\Kn}) - \kappa_p\Delta_x \vartheta^{\Kn} &= -\frac{2}{5}\divx R^{\Kn}_\vartheta.
\end{align*}
Eliminating the quadratic acoustic terms $(q^{\Kn} \otimes q^{\Kn}, q^{\Kn} w^{\Kn})$ via $\partial_t w^{\Kn} + \frac{5}{3\Kn}\divx q^{\Kn} = f_1^{\Kn}$ and $\partial_t q^{\Kn} + \frac{1}{\Kn}\nabla_x w^{\Kn} = f_2^{\Kn}$ (exact cancellations as in~\cite[Section~4]{JXZ2018}, where $f_1^{\Kn} = \frac{5}{3}\partial_t\tilde\vartheta^{\Kn}$ and $f_2^{\Kn} = -(I - \Leray)\divx\langle A M^{1/2}, \Kn^{-1} g_2^{\Kn}\rangle$ are bounded in $L^2_t H^7_x$) and passing to $\Kn_n \downarrow 0$ against test functions $(\Phi, \Psi)$ shows that $(u, \vartheta) \in C([0, \infty); H^7(\R^3)) \cap L^\infty([0, \infty); H^8(\R^3))$ solves~\eqref{eq:nsf-intro} with initial datum $(\Leray u_0, \frac{3}{5}\vartheta_0 - \frac{2}{5}\rho_0)$ (from Lemma~\ref{lem:local-maxwellian-data}). Standard $L^2$ Gr\"onwall uniqueness for $L^\infty_t H^8(\R^3)$ solutions of~\eqref{eq:nsf-intro} upgrades subsequential convergence to~\eqref{eq:nsf-hydro-conv} for the full family $\Kn \downarrow 0$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:nsf-newton}}\label{subsec:proof-nsf-newton}

\begin{proof}[Proof of Theorem~\ref{thm:nsf-newton}]
Let $\delta_1 = \delta_1(p) > 0$, $F^{\Kn} = M + \Kn M^{1/2} g^{\Kn} \in C^1([0, \infty) \times \R^6)$, and $(u, \vartheta) \in C([0, \infty); H^7(\R^3)) \cap L^\infty([0, \infty); H^8(\R^3))$ be given by Proposition~\ref{prop:nsf-regularity}. Choose $\gamma_0, \delta_0 > 0$ with $2\gamma_0 + \delta_0 < \frac{1}{4}$. For each $m \ge 1$, set $T_m := m$ and $\gamma_m(t) := 2\gamma_0 + \frac{\delta_0}{2} - \frac{\delta_0}{4 m} t$; Proposition~\ref{prop:nsf-regularity}(1) verifies hypotheses~(i)--(iii) of Proposition~\ref{prop:localization} on $[0, m]$ ($\sigma = 1$, uniform $M_F$).

We construct a strictly monotone diagonal sequence $(\Kn_m, \Rball_m, R_m, \eps_m)_{m \ge 1}$ ($\Kn_m \downarrow 0$, $\Rball_m \uparrow \infty$, $R_m \uparrow \infty$, $\eps_m \downarrow 0$, $R_m^3 \eps_m / \Kn_m^2 \to 0$) inductively:
\begin{enumerate}
\item Choose $\Kn_m \in (0, \min(\frac{1}{2}, \frac{1}{m}))$ and set $V_m := \max\!\big(1, \sqrt{\gamma_0^{-1}\log(m/\Kn_m)}\big)$.
\item With $\Kn = \Kn_m$ fixed, pick $\Rball_m \ge \max(m, \Rball_0(\Kn_m, m))$ obeying
\[
\frac{C(\Kn_m, m)}{\Kn_m}\sup_{t \in [0, m]} \|\Res_{\Rball_m}^{(1)}(t)\|_{\infty, \gamma_m(t)} \le \frac{1}{m}.
\]
\item Pick $R_m \ge \max(m, R_0(\Kn_m, m))$ so that $\frac{C(\Kn_m, m)}{\Kn_m} R_m^{2 - 2p} \le \frac{1}{m}$ (since $C(\Kn_m, m) \asymp \exp(c_0 m / \Kn_m^2)$, this requires the exponential lower bound of Remark~\ref{rem:scope}(2)). By~\eqref{eq:gRR-err}, $g_m := g_{R_m, \Rball_m}$ ($M_m := M_{\Kn_m, \Rball_m} > 0$) obeys
\begin{equation}\label{eq:nsf-diag-gm}
\frac{1}{\Kn_m}\sup_{t \in [0, m]} \big\|g_m(t) - \zeta_{\Rball_m} F^{\Kn_m}(t)\big\|_{\infty, 2\gamma_0 + \delta_0/4} \le \frac{2}{m}, \qquad
\sup_{t \in [0, m]} \|g_m(t)\|_{\infty, 2\gamma_0} \le 2 M_F.
\end{equation}
\item With $(\Kn_m, \Rball_m, R_m)$ fixed, apply Proposition~\ref{prop:localization}(3) ($\sigma = 1$, $\mu_m = M_m/(\Kn_m \eps_m^2)$, $\tilde\eps_m = \eps_m\sqrt{\Kn_m/M_m}$) to choose $\eps_m \le \min(1/m, \Kn_m^2/(R_m^3 m), \eps_0(\Kn_m, \Rball_m, R_m, m))$ with $|\log\tilde\eps_m| \ge \max(2, m)$ so that $F_k^{(m)}(t) := M_m^k F_k^{\eps_m, R_m}(\Kn_m^{-1} t)$ satisfy
\begin{align}
\sup_{t \in [0, m]} \big\|F_k^{(m)}(t) - g_m(t)^{\otimes k}\big\|_{L^1((\R^3 \times \R^3)^k)} &\le \frac{1}{m} \qquad \forall\, 1 \le k \le \max(2, m), \label{eq:nsf-diag-Fk} \\
\begin{aligned}
&\frac{V_m^4}{\Kn_m^2}\sup_{t \in [0, m]} \Big(\big\|F_2^{(m)}(t) - g_m(t)^{\otimes 2}\big\|_{L^1} \\
&\qquad\qquad\quad + 2 M_m \big\|F_1^{(m)}(t) - g_m(t)\big\|_{L^1} + \Kn_m \eps_m^2 M_m\Big) \le \frac{1}{m},
\end{aligned} \label{eq:nsf-diag-var} \\
\frac{1}{\Kn_m}\sup_{t \in [0, m]} \iint_{\R^3 \times \R^3} (1 + |v|^2)\big|F_1^{(m)}(t, x, v) - g_m(t, x, v)\big|\dd x\dd v &\le \frac{1}{m}. \label{eq:nsf-diag-w1}
\end{align}
\end{enumerate}
(Combining~\eqref{eq:nsf-diag-gm}, \eqref{eq:nsf-diag-Fk}, and $F^{\Kn_m} = M + O(\Kn_m)$ immediately gives the local-equilibrium chaos noted in Remark~\ref{rem:scope}(2).)

Fix any finite $T > 0$, divergence-free $\varphi \in C^\infty_c(B_{R_*}; \R^3)$, and $\psi \in C^\infty_c(B_{R_*}; \R)$. For $m \ge \max(\lceil T \rceil, \lceil R_* \rceil)$, $\zeta_{\Rball_m} \equiv 1$ on $B_{R_*}$. Let $a \in \{\varphi(x) \cdot v,\; \psi(x)(\frac{|v|^2}{5} - 1)\}$ with macroscopic target $\bar I(t) \in \{\int \varphi \cdot u(t)\dd x,\; \int \psi\,\vartheta(t)\dd x\}$ and kinetic moment $I^{\Kn_m}(t) := \iint a M^{1/2} g^{\Kn_m}(t)\dd x\dd v$. By~\eqref{eq:nsf-hydro-conv} (using $\Leray\varphi = \varphi$), $\sup_{[0, T]} |I^{\Kn_m} - \bar I| \to 0$. Splitting $G_1^{(m)} - M^{1/2} g^{\Kn_m} = \Kn_m^{-1}(F_1^{(m)} - g_m) + \Kn_m^{-1}(g_m - \zeta_{\Rball_m} F^{\Kn_m})$ on $B_{R_*} \times \R^3_v$ and using $|a| \le C_a(1 + |v|^2)\mathbf{1}_{B_{R_*}}$ with~\eqref{eq:nsf-diag-gm} and~\eqref{eq:nsf-diag-w1} gives $\sup_{[0, T]} |\iint a G_1^{(m)}\dd x\dd v - I^{\Kn_m}| \le C_a'/m \to 0$, proving~\eqref{eq:thm-nsf-moments}.

Finally, for $\mathcal{O}_m(t, a)$ split $\mathcal{O}_m(t, a) - \bar I(t) = J_1^{(m)}(t) + J_2^{(m)}(t) + J_3^{(m)}(t)$ with $a_{V_m} := a\mathbf{1}_{|v| \le V_m}$ and $a_{V_m}^c := a\mathbf{1}_{|v| > V_m}$:
\begin{align*}
J_1^{(m)}(t) &:= \frac{1}{\Kn_m}\!\left(\Kn_m \eps_m^2 \sum_{i = 1}^N a_{V_m}\big(z_i(\Kn_m^{-1} t)\big) - \iint a_{V_m} g_m(t)\dd z\right), \\
J_2^{(m)}(t) &:= \frac{1}{\Kn_m}\!\left(\Kn_m \eps_m^2 \sum_{i = 1}^N a_{V_m}^c\big(z_i(\Kn_m^{-1} t)\big) - \iint a_{V_m}^c g_m(t)\dd z\right), \\
J_3^{(m)}(t) &:= \frac{1}{\Kn_m}\iint a(z)\big(g_m(t, z) - M(v)\big)\dd z - \bar I(t).
\end{align*}
We have $\sup_{[0, T]} |J_3^{(m)}| \to 0$ as above; $\|a_{V_m}\|_\infty \le 2 C_a V_m^2$, \eqref{eq:loc-Fk-def} ($k = 1, 2$), and~\eqref{eq:nsf-diag-var} yield $\sup_{[0, T]} \E[|J_1^{(m)}|] \le 2 C_a m^{-1/2} \to 0$; and~\eqref{eq:loc-Fk-def} ($k = 1$), \eqref{eq:nsf-diag-gm}, \eqref{eq:nsf-diag-w1}, and $e^{-\gamma_0 V_m^2} \le \Kn_m / m$ yield
\[
\sup_{t \in [0, T]} \E\big[|J_2^{(m)}(t)|\big]
\le \frac{C_a}{m} + \frac{C(a, \gamma_0, M_F)}{\Kn_m} e^{-\gamma_0 V_m^2} \le \frac{C'(a, \gamma_0, M_F)}{m} \xrightarrow{\;m \to \infty\;} 0,
\]
proving~\eqref{eq:thm-nsf-empirical} and uniform-in-time convergence in probability by Markov's inequality.
\end{proof}

\section{Discussion}\label{sec:discussion}

We collect four open problems lying beyond Theorem~\ref{thm:cutoff-stability}, Corollary~\ref{thm:noncutoff-newton}, and Theorems~\ref{thm:global-maxwellian}--\ref{thm:nsf-newton}.

\begin{conjecture}[Sub-$C^2_v$ cutoff-removal stability]\label{conj:sharp-rate}
Fix $p \in (1, 2]$. While Proposition~\ref{prop:born-sharpness} shows that the $R^{2 - 2p}$ rate of Theorem~\ref{thm:cutoff-stability} is sharp for plain shifted truncation on weighted $C^2_v$ solutions (whenever $Q_{\mathrm{Landau}}(f_0, f_0) \not\equiv 0$), relaxing $f$ from weighted $C^2_v$ to weighted H\"older regularity $C^{2 s_p + \delta}_v$ ($\delta > 0$, matching the diffusive order $2 s_p = 2/p \in [1, 2)$ of $\Qnc$) should still yield algebraic convergence $\|g_R - f\|_{\infty, \gamma} \lesssim R^{-\alpha(p, \delta)}$ for an explicit exponent $\alpha(p, \delta) > 0$.
\end{conjecture}

As shown in Remark~\ref{rem:c2-plateau}, sharpness of $R^{2 - 2p}$ depends on the cutoff profile: $c_{\mathrm{plain}}(p) > 0$ for all $p \in (1, 2]$, whereas for $C^2$ convex plateau profiles $c(g_p)$ changes sign across $p \in (1, 2]$, yielding pointwise $o(R^{2 - 2p})$ cancellation in the collision-operator difference $Q_R(f, f) - \Qnc(f, f)$ wherever $c(g_{p_*}) = 0$.

\begin{openquestion}[Mean-field transition at $p = 2$ and explicit scaling rates $R(\eps)$]\label{oq:untruncated}
For repulsive inverse-power potentials $\phi_\infty(\xi) = \xi^{-p}$:
\begin{enumerate}[label=(\alph*)]
\item For $p > 2$ (where $\eps^{p - 2} \to 0$), can one derive the nonlinear non-cutoff Boltzmann equation directly from the untruncated $N$-particle Newtonian flow ($R = \infty$ fixed before $\eps \to 0$)?
\item At $p = 2$, does the untruncated Boltzmann--Grad scaling yield the coupled nonlinear Vlasov--Boltzmann equation with force $-\nabla_x(\rho * |x|^{-2})$?
\item For $1 < p \le 2$ under range truncation, can one quantify an explicit divergence rate $R(\eps) \to \infty$ (and replace the exponential $R_m$ bound of Remark~\ref{rem:scope}(2) by a polynomial scaling $R_m^{2 - 2p} \ll \Kn_m$ via $R$-uniform linearized dissipation)?
\end{enumerate}
\end{openquestion}

\begin{openquestion}[Very soft compressible Euler and acoustic limits]\label{oq:euler}
For $1 < p \le 2$ under diverging range truncations, do three-dimensional Newtonian dynamics yield the compressible Euler and acoustic equations on arbitrary regular lifespans (extending~\cite{Goel2027Euler}, which relies on $\gamma_p + 2 s_p > 0$ for $p > 2$)?
\end{openquestion}

\begin{conjecture}[Grazing-collision transition as $p \downarrow 1$]\label{conj:coulomb-wall}
As $p \downarrow 1$, $\int_0^\pi \theta^2 b_p(\cos\theta)\sin\theta\dd\theta \sim C(p - 1)^{-1}$. Under the corresponding spacetime rescaling $(t, x) = ((p - 1)\tau, (p - 1)y)$ (or, at finite cutoff radius $R$, along $\log R \asymp (p - 1)^{-1}$), the rescaled very soft non-cutoff Boltzmann flows of Corollary~\ref{thm:noncutoff-newton} and Theorem~\ref{thm:global-maxwellian} should converge quantitatively to the spatially inhomogeneous nonlinear Landau equation~\cite{Goel2027Coulomb}, and $(p - 1)^{-1}\nu_p$, $(p - 1)^{-1}\kappa_p$ should converge (up to the grazing normalization constant) to the Coulomb--Landau viscosity and thermal diffusivity.
\end{conjecture}

\appendix

\section{Turning-point asymptotics and the \texorpdfstring{$w$}{w}-representation}\label{app:scattering}

This appendix supplies the self-contained proofs of Proposition~\ref{prop:product-kernel} and Lemma~\ref{lem:scattering-w} from Section~\ref{sec:scattering}.

\begin{proof}[Proof of Proposition~\ref{prop:product-kernel}]
Set $\tilde\xi := \xi/\impb$ and $\tilde\xi_{\min} := \xi_{\min}/\impb > 1$. The turning-point equation reads
\begin{equation}\label{eq:tp-zeta}
\tilde\xi_{\min}^{-2} + \zeta^{-p} \tilde\xi_{\min}^{-p} = 1.
\end{equation}
Multiplying $\zeta^{-p}\tilde\xi_{\min}^{-p} = 1 - \tilde\xi_{\min}^{-2}$ by $\tilde\xi_{\min}^2$ yields $\zeta^{-p}\tilde\xi_{\min}^{2 - p} = \tilde\xi_{\min}^2 - 1 =: \alpha \in (0, \infty)$. Since $\tilde\xi_{\min} = (1 + \alpha)^{1/2}$, this gives $\zeta^{-p} = \alpha(1 + \alpha)^{\frac{p}{2} - 1}$, i.e., the first formula in~\eqref{eq:alpha-param}. Differentiating its logarithm gives
\begin{equation}\label{eq:zeta-deriv}
\frac{\dd}{\dd\alpha}\log(\zeta^{-p}) = \frac{1}{\alpha} + \frac{\frac{p}{2} - 1}{1 + \alpha} = \frac{1 + \frac{p}{2}\alpha}{\alpha(1 + \alpha)} > 0 \qquad \forall \alpha \in (0, \infty),
\end{equation}
so $\alpha \mapsto \zeta(\alpha)$ is a smooth strictly decreasing diffeomorphism from $(0, \infty)$ onto $(0, \infty)$ (with $\zeta \to \infty$ as $\alpha \downarrow 0$ and $\zeta \to 0$ as $\alpha \to \infty$).

In~\eqref{eq:theta-formula}, substitute $u := \tilde\xi_{\min}/\tilde\xi \in (0, 1)$, so $\tilde\xi^{-2}\dd\tilde\xi = -\tilde\xi_{\min}^{-1}\dd u$. Using~\eqref{eq:tp-zeta},
\[
1 - \tilde\xi^{-2} - \zeta^{-p}\tilde\xi^{-p} = \tilde\xi_{\min}^{-2}(1 - u^2) + \zeta^{-p}\tilde\xi_{\min}^{-p}(1 - u^p) = \tilde\xi_{\min}^{-2}\big[(1 - u^2) + \alpha(1 - u^p)\big],
\]
and the factor $\tilde\xi_{\min}^{-1}$ cancels between numerator and denominator, yielding the second formula in~\eqref{eq:alpha-param}. For every $u \in (0, 1)$, $1 - u^p > 0$ and $(1 - u^2) + \alpha(1 - u^p) \ge (1 - u^2) \ge 1 - u$, while $1 - u^p \le p(1 - u)$, so differentiation under the integral sign is justified for all $\alpha \in [0, \infty)$ and gives
\begin{equation}\label{eq:Theta-deriv}
\widehat\Theta_p'(\alpha) = \int_0^1 \frac{1 - u^p}{\big[(1 - u^2) + \alpha(1 - u^p)\big]^{3/2}}\dd u > 0 \qquad \forall \alpha \in (0, \infty).
\end{equation}
As $\alpha \downarrow 0$, monotone convergence yields $\widehat\Theta_p(\alpha) \downarrow \pi - 2\int_0^1 (1 - u^2)^{-1/2}\dd u = 0$, while as $\alpha \to \infty$, $\widehat\Theta_p(\alpha) \uparrow \pi$. Thus $\widehat\Theta_p : (0, \infty) \to (0, \pi)$ is a smooth strictly increasing diffeomorphism, and $\Theta_p = \widehat\Theta_p \circ \zeta^{-1}$ is a smooth strictly decreasing diffeomorphism, proving~(i).

For~(ii), since $\impb = 2^{2/p} r^{-2/p} \zeta(\alpha)$ and $\dd^2 b = \impb\dd\impb\dd\varphi(\omega)$, we have
\[
B_p(r, \cos\theta) = r\,\frac{\impb}{\sin\theta}\left|\frac{\partial\impb}{\partial\theta}\right| = r^{1 - 4/p}\, b_p(\cos\theta), \qquad
b_p(\cos\theta) := 2^{4/p}\,\frac{\zeta(\alpha)\,|\zeta'(\alpha)|}{\sin\big(\widehat\Theta_p(\alpha)\big)\,\widehat\Theta_p'(\alpha)}.
\]
By~\eqref{eq:alpha-param} and~\eqref{eq:zeta-deriv},
\[
\zeta(\alpha)\,|\zeta'(\alpha)| = \frac{1}{p}\,\alpha^{-\frac{2}{p} - 1}(1 + \alpha)^{\frac{2}{p} - 2}\left(1 + \frac{p}{2}\alpha\right).
\]
At $\alpha = 0$, integrating~\eqref{eq:Theta-deriv} by parts using $\frac{\dd}{\dd u}\big(u(1 - u^2)^{-1/2}\big) = (1 - u^2)^{-3/2}$ (with vanishing boundary terms since $1 - u^p = O(1 - u)$ as $u \uparrow 1$) gives
\[
\widehat\Theta_p'(0) = \int_0^1 \frac{1 - u^p}{(1 - u^2)^{3/2}}\dd u = p\int_0^1 \frac{u^p}{\sqrt{1 - u^2}}\dd u = p\int_0^{\pi/2} \sin^p\varphi\dd\varphi = \frac{\sqrt{\pi}\,\Gamma\!\left(\frac{p+1}{2}\right)}{\Gamma\!\left(\frac{p}{2}\right)} = c_p > 0.
\]
Hence as $\alpha \downarrow 0$, $\theta = \widehat\Theta_p(\alpha) = c_p \alpha(1 + o(1))$, $\sin\theta = c_p \alpha(1 + o(1))$, and $\widehat\Theta_p'(\alpha) \to c_p$, so
\[
b_p(\cos\theta) = \frac{2^{4/p}}{p}\,\frac{\alpha^{-\frac{2}{p} - 1}(1 + o(1))}{c_p^2 \alpha(1 + o(1))} = \frac{2^{4/p}}{p}\,c_p^{\frac{2}{p}}\,\theta^{-2 - \frac{2}{p}}(1 + o(1)),
\]
proving the first limit in~\eqref{eq:bp-asymptotics}. As $\alpha \to \infty$, rescaling~\eqref{eq:alpha-param} and~\eqref{eq:Theta-deriv} by monotone convergence gives
\begin{align*}
\sqrt{\alpha}\,\big(\pi - \widehat\Theta_p(\alpha)\big) &= 2\int_0^1 \frac{\dd u}{\sqrt{1 - u^p + \alpha^{-1}(1 - u^2)}} \longrightarrow 2\int_0^1 \frac{\dd u}{\sqrt{1 - u^p}} = d_p, \\
\alpha^{3/2}\,\widehat\Theta_p'(\alpha) &= \int_0^1 \frac{1 - u^p}{\big[1 - u^p + \alpha^{-1}(1 - u^2)\big]^{3/2}}\dd u \longrightarrow \int_0^1 \frac{\dd u}{\sqrt{1 - u^p}} = \frac{d_p}{2},
\end{align*}
where $\int_0^1 (1 - u^p)^{-1/2}\dd u = \frac{1}{p} B(\frac{1}{p}, \frac{1}{2}) = \frac{\sqrt{\pi}\Gamma(1 + 1/p)}{\Gamma(1/2 + 1/p)} = d_p/2$ via $u^p = t$. Thus $\sin\theta\cdot\widehat\Theta_p'(\alpha) = \frac{d_p^2}{2}\alpha^{-2}(1 + o(1))$ while $\zeta(\alpha)|\zeta'(\alpha)| = \frac{1}{2}\alpha^{-2}(1 + o(1))$, so $b_p(\cos\theta) \to 2^{4/p}/d_p^2$ as $\theta \uparrow \pi$. Continuity and positivity on $(0, \pi)$ then yield~\eqref{eq:bp-twosided}.

Finally, for~(iii), the second limit in~\eqref{eq:bp-asymptotics} ensures that $b_p(\cos\theta)$ is uniformly bounded on $[\pi/2, \pi)$, so $b_p(-\cos\theta)$ is uniformly bounded on $(0, \pi/2]$ and $b_p^{\mathrm{sym}}(\cos\theta)\sin\theta \asymp \theta^{-1 - 2 s_p}$ on $(0, \pi/2]$. Under the measure-preserving involution $(\theta, \omega) \mapsto (\pi - \theta, -\omega)$ of $(0, \pi) \times \Sphere^1_{\hat z}$ (equivalently $\sigma \mapsto -\sigma$ on $\Sphere^2$), $v'$ and $v'_*$ swap, so
\begin{align*}
&\int_{\pi/2}^\pi b_p(\cos\theta)\sin\theta \int_{\Sphere^1_{\hat z}} \big(f(v') g(v'_*) + g(v') f(v'_*)\big)\dd\varphi(\omega)\dd\theta \\
&\qquad = \int_0^{\pi/2} b_p(-\cos\theta)\sin\theta \int_{\Sphere^1_{\hat z}} \big(f(v'_*) g(v') + g(v'_*) f(v')\big)\dd\varphi(\omega)\dd\theta,
\end{align*}
both integrals converging absolutely because $b_p(\cos\theta)$ is bounded on $[\pi/2, \pi)$. Adding the $(0, \pi/2]$ piece (whose symmetric integrand satisfies $f(v') g(v'_*) + g(v') f(v'_*) = f(v'_*) g(v') + g(v'_*) f(v')$ and $f(v) g(v_*) + g(v) f(v_*) = f(v_*) g(v) + g(v_*) f(v)$) proves $\Qnc(f, g) + \Qnc(g, f) = \Qncsym(f, g) + \Qncsym(g, f)$ and $\Qnc(f, f) = \Qncsym(f, f)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:scattering-w}]
For~(i), on $(0, R)$ we have $0 < \phi_R(\xi) = \xi^{-p} - R^{-p} < \xi^{-p}$, $\xi|\phi_R'(\xi)| = p\xi^{-p}$, and $\xi^2|\phi_R''(\xi)| = p(p + 1)\xi^{-p}$, while all three vanish on $(R, \infty)$. Hence $K_R(\impb) = p(p + 1)\impb^{-p} = C_K \impb^{-p}$ for $0 < \impb < R$ (or $\impb > 0$ when $R = \infty$) and $K_R(\impb) = 0$ for $\impb \ge R$ when $R < \infty$.

For~(ii), for $0 < \impb < R$ and $\eta > 0$, $\xi \mapsto \impb^2\xi^{-2} + \eta(\xi^{-p} - R^{-p})$ decreases strictly from $1 + \eta(\impb^{-p} - R^{-p}) > 1$ at $\xi = \impb$ to $\impb^2/R^2 < 1$ at $\xi = R$, yielding a unique root $\xi_{\min} \in (\impb, R)$. Setting $t := \xi_{\min}/\xi \in (0, 1)$ in~\eqref{eq:theta-formula} and using $s^2 + \eta\phi_R(\xi_{\min}) = 1$,
\[
1 - \frac{\impb^2}{\xi^2} - \eta\phi_R(\xi) = s^2(1 - t^2) + \eta\big(\phi_R(\xi_{\min}) - \phi_R(\xi_{\min}/t)\big),
\]
where both terms are nonnegative because $\phi_R$ is nonincreasing. Substituting $t = \sqrt{1 - w^2}$ ($w \in (0, 1)$, $\dd t/\sqrt{1 - t^2} = -\dd w/\sqrt{1 - w^2}$) and using $2\int_0^1 (1 - w^2)^{-1/2}\dd w = \pi$ yields~\eqref{eq:theta-w-rep}--\eqref{eq:DR-def}.

For~(iii), assume $\eta K_R(\impb) \le \frac{1}{2}$. If $R < \infty$ and $\impb \ge R$, then $K_R(\impb) = 0$, $\xi_{\min} = \impb$, $s = 1$, $D_R \equiv 0$, and $\theta_R \equiv 0$, so all claims in~(iii) hold trivially. Assume henceforth that $0 < \impb < R$ (or $\impb > 0$ when $R = \infty$), so $\xi_{\min} \in (\impb, R)$. Then $0 \le \eta\phi_R(\xi_{\min}) \le \eta K_R(\impb) \le \frac{1}{2}$, so $s^2 = 1 - \eta\phi_R(\xi_{\min}) \in [\frac{1}{2}, 1]$ and $\xi_{\min} = \impb/s \in [\impb, \sqrt{2}\,\impb]$. For $w \in (0, 1)$, set $u := \sqrt{1 - w^2}$. If $w \in [\frac{1}{\sqrt{2}}, 1]$, then $w^{-2}(\phi_R(\xi_{\min}) - \phi_R(\xi_{\min}/u)) \le 2\phi_R(\xi_{\min}) \le 2 K_R(\impb)$. If $w \in (0, \frac{1}{\sqrt{2}})$, then because $\phi_R$ is absolutely continuous on $[\xi_{\min}, \infty)$ with a.e.\ derivative $|\xi\phi_R'(\xi)| = p\xi^{-p}\mathbf{1}_{(0, R)}(\xi) \le K_R(\impb)$,
\begin{align*}
\phi_R(\xi_{\min}) - \phi_R(\xi_{\min}/u)
&= \int_u^1 \frac{\xi_{\min}}{\tau}\left|\phi_R'\!\left(\frac{\xi_{\min}}{\tau}\right)\right|\frac{\dd\tau}{\tau}
\le K_R(\impb)\,(-\log u) \\
&= -\frac{1}{2} K_R(\impb)\log(1 - w^2) \le K_R(\impb)\, w^2,
\end{align*}
using $-\frac{1}{2}\log(1 - x) \le x$ for $x \in [0, \frac{1}{2}]$. Since $s^{-2} \le 2$, we obtain $0 \le D_R(\impb, \eta; w) \le 4\eta K_R(\impb)$ for all $w \in (0, 1)$. Using $0 \le 1 - (1 + x)^{-1/2} \le \frac{1}{2} x$ for $x \ge 0$ in~\eqref{eq:theta-w-rep} gives $\theta_R(\impb, \eta) \le \int_0^1 4\eta K_R(\impb)(1 - w^2)^{-1/2}\dd w = 2\pi\eta K_R(\impb)$, proving~\eqref{eq:theta-grazing}.

To prove~\eqref{eq:eta-deriv-cancel} and joint $C^1$ regularity without $C^2$ smoothness across $\xi = R$, note first that $\impb^2\xi_{\min}^{-2} + \eta(\xi_{\min}^{-p} - R^{-p}) = 1$ with $2 s^2 + \eta p\xi_{\min}^{-p} \ge 1$ makes $\xi_{\min}(\impb, \eta) \in (\impb, R)$ smooth on $\{0 < \impb < R,\, \eta K_R(\impb) \le \frac{1}{2}\}$, with
\[
\frac{\eta}{\xi_{\min}}\,\partial_\eta \xi_{\min} = \frac{\eta\phi_R(\xi_{\min})}{2 s^2 + \eta p\xi_{\min}^{-p}} \in \big[0,\, \eta\phi_R(\xi_{\min})\big].
\]
Set $u_c := \xi_{\min}/R \in (0, 1)$ and $w_c := \sqrt{1 - u_c^2} \in (0, 1)$ (interpreting $u_c = 0, w_c = 1$ when $R = \infty$). Then $\xi_{\min}/u < R \iff w < w_c$, and writing $D_R(\impb, \eta; w) = \eta F_R(\xi_{\min}; w)$ with $F_R(\xi; w) := \frac{\xi^2}{\impb^2 w^2}(\phi_R(\xi) - \phi_R(\xi/u))$ gives two smooth branches meeting continuously at $w = w_c$:
\begin{itemize}[leftmargin=2em]
\item For $w \in (0, w_c)$: $F_R(\xi_{\min}; w) = \frac{\xi_{\min}^{2 - p}}{\impb^2}\frac{1 - u^p}{w^2}$ is homogeneous of degree $2 - p \in [0, 1)$ in $\xi_{\min}$, so $\xi_{\min}\partial_\xi F_R(\xi_{\min}; w) = (2 - p) F_R(\xi_{\min}; w) \in [0, 4 K_R(\impb)]$. Since $\frac{\eta}{\xi_{\min}}\partial_\eta\xi_{\min} \le \eta K_R(\impb)$,
\[
|\eta\,\partial_\eta D_R - D_R| = \eta\,|\xi_{\min}\partial_\xi F_R(\xi_{\min}; w)|\,\left(\frac{\eta}{\xi_{\min}}\,\partial_\eta \xi_{\min}\right) \le 4(\eta K_R(\impb))^2.
\]
\item For $w \in (w_c, 1)$: $\phi_R(\xi_{\min}/u) = 0$, so $F_R(\xi_{\min}; w) = \frac{\xi_{\min}^2}{\impb^2 w^2}(\xi_{\min}^{-p} - R^{-p})$ and $\xi_{\min}\partial_\xi F_R(\xi_{\min}; w) = 2 F_R(\xi_{\min}; w) - p\frac{\xi_{\min}^{2 - p}}{\impb^2 w^2}$. Since $u_c \in (0, 1)$ and $p \in (1, 2]$ imply $0 < 1 - u_c^p \le 1 - u_c^2 = w_c^2$, we have the sharp edge bound
\[
0 \le \frac{\eta}{\xi_{\min}}\,\partial_\eta \xi_{\min} \le \eta\phi_R(\xi_{\min}) = \eta\xi_{\min}^{-p}(1 - u_c^p) \le \eta\impb^{-p} w_c^2 \le \eta K_R(\impb)\, w_c^2.
\]
Using $2 F_R(\xi_{\min}; w) \le 8 K_R(\impb)$, $\frac{\xi_{\min}^2}{\impb^2} \le 2$, and $p\xi_{\min}^{-p} \le K_R(\impb)$, multiplying kills $w_c^2 / w^2 \le 1$ pointwise on $(w_c, 1)$:
\[
|\eta\,\partial_\eta D_R - D_R| \le \left(8 K_R(\impb) + \frac{2 K_R(\impb)}{w^2}\right)\eta^2 K_R(\impb)\, w_c^2 \le 10(\eta K_R(\impb))^2.
\]
\end{itemize}
Splitting~\eqref{eq:theta-w-rep} at the smooth moving breakpoint $w_c(\impb, \eta) \in (0, 1)$, continuity of $D_R$ across $w = w_c$ cancels the moving-boundary Leibniz terms identically for both $\partial_\eta$ and $\partial_\impb$. Because $|\eta\partial_\eta D_R| \le 4\eta K_R + 10(\eta K_R)^2$ uniformly on $(0, 1) \setminus \{w_c\}$ and $\partial_\impb D_R$ is uniformly bounded on $(0, w_c) \cup (w_c, 1)$ on compact subsets of $\{0 < \impb < R,\, \eta K_R(\impb) \le \frac{1}{2}\}$ (where $w_c$ stays bounded away from $0$ and $1$), dominated convergence shows that $(\impb, \eta) \mapsto \theta_R(\impb, \eta)$ is jointly $C^1$ and yields
\begin{align*}
\eta\,\partial_\eta \theta_R - \theta_R &= \int_0^1 \Big[(1 + D_R)^{-3/2}(\eta\partial_\eta D_R - D_R) \\
&\qquad\qquad + D_R(1 + D_R)^{-3/2} - 2\big(1 - (1 + D_R)^{-1/2}\big)\Big]\frac{\dd w}{\sqrt{1 - w^2}}.
\end{align*}
For $x \ge 0$, $h(x) := 2(1 - (1 + x)^{-1/2}) - x(1 + x)^{-3/2}$ satisfies $h(0) = 0$ and $h'(x) = \frac{3}{2} x(1 + x)^{-5/2} \in [0, \frac{3}{2} x]$, so $0 \le h(D_R) \le \frac{3}{4} D_R^2 \le 12(\eta K_R(\impb))^2$. Combining both bounds and integrating $(1 - w^2)^{-1/2}\dd w$ over $[0, 1]$ (integral $\pi/2$) yields $|\eta\partial_\eta\theta_R - \theta_R| \le \frac{\pi}{2}(10 + 12)(\eta K_R(\impb))^2 = 11\pi(\eta K_R(\impb))^2$.
\end{proof}

\section{Fixed-\texorpdfstring{$R$}{R} classical local existence and Scheff\'e \texorpdfstring{$L^1$}{L1} tightness}\label{app:fixedR}

This appendix establishes the fixed-$R$ bilinear Volterra kernel, damped Picard local $C^1_{t,x,v}$ existence (including the measure-preserving elastic involution~\eqref{eq:elastic-involution}), and the Scheff\'e $L^1$ tightness lemma used in Section~\ref{sec:newton-derivation}. Throughout, $\gamma(t) = 2\gamma_0 + \frac{\delta_0}{2} - \kappa_0 t$ is the linearly decreasing Gaussian exponent of~\eqref{eq:sec4-gamma} and $(S(r)h)(x, v) := h(x - r v, v)$ is free transport.

At any fixed $R \ge 1$, the active impact disk $\{b \in (v - v_*)^\perp : |b| < R\}$ has finite area $A_R := \pi R^2$. For measurable functions $p_1, p_2$ on $\R^3 \times \R^3$, define the truncated gain operator
\begin{equation}\label{eq:QRplus-def}
Q_R^+(p_1, p_2)(x, v) := \int_{\R^3} \int_{\substack{b \in (v - v_*)^\perp \\ |b| < R}} |v - v_*|\, p_1(x, v'_R)\, p_2(x, v'_{*,R})\dd^2 b \dd v_*
\end{equation}
and, for nonnegative $p_1, p_2$, the unsigned collision operator
\begin{equation}\label{eq:BR-def}
B_R(p_1, p_2)(x, v) := \int_{\R^3} \int_{\substack{b \in (v - v_*)^\perp \\ |b| < R}} |v - v_*| \Big( p_1(x, v'_R)\, p_2(x, v'_{*,R}) + p_1(x, v)\, p_2(x, v_*) \Big) \dd^2 b \dd v_*.
\end{equation}

\begin{lemma}[Bilinear Volterra kernel at fixed $R$]\label{lem:bilinear-volterra}
Let $\tilde\gamma : [0, T] \to [\gamma_{\min}, \gamma_{\max}]$ ($0 < \gamma_{\min} \le \gamma_{\max}$) be affine with slope $-\tilde\kappa < 0$, and let $\gamma_1(s) \ge \tilde\gamma(s)$. There exists $C_{\mathrm{V}} = C_{\mathrm{V}}(\gamma_{\min}, \tilde\kappa, T) < \infty$, independent of $R, s, t$, such that for all measurable $p_1, p_2$ on $\R^3 \times \R^3$ and all $0 \le s < t \le T$,
\begin{equation}\label{eq:bilinear-volterra}
\big\| S(t - s) B_R(|p_1|, |p_2|) \big\|_{\infty, \tilde\gamma(t)} \le C_{\mathrm{V}} R^2 (t - s)^{-1/2} \|p_1\|_{\infty, \tilde\gamma(s)} \|p_2\|_{\infty, \gamma_1(s)},
\end{equation}
and the same bound holds with the roles of $p_1$ and $p_2$ reversed. Furthermore, setting $\mathcal{W}(t, v) := \vbr{v}^2 e^{\tilde\gamma(t)|v|^2}$,
\begin{equation}\label{eq:W-volterra}
\begin{aligned}
&\big\| \mathcal{W}(t) S(t - s) Q_R^+(|p_1|, |p_2|) \big\|_\infty \\
&\quad \le C_{\mathrm{V}} R^2 (t - s)^{-1/2} \Big( \|\mathcal{W}(s) p_1\|_\infty \|p_2\|_{\infty, \tilde\gamma(s)} + \|p_1\|_{\infty, \tilde\gamma(s)} \|\mathcal{W}(s) p_2\|_\infty \Big).
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Write $\tau := t - s \in (0, T]$ and $y := x - \tau v$. By elastic kinetic energy conservation $|v'_R|^2 + |v'_{*,R}|^2 = |v|^2 + |v_*|^2$ and $\gamma_1(s) \ge \tilde\gamma(s)$, both products in~\eqref{eq:BR-def} obey
\[
|p_1(y, u)|\,|p_2(y, u_*)| \le \|p_1\|_{\infty, \tilde\gamma(s)} \|p_2\|_{\infty, \gamma_1(s)} e^{-\tilde\gamma(s)(|v|^2 + |v_*|^2)}
\]
(and symmetrically with reversed roles). Multiplying by $e^{\tilde\gamma(t)|v|^2} = e^{(\tilde\gamma(s) - \tilde\kappa \tau)|v|^2}$, using $|v - v_*| \le |v| + |v_*|$, $\sup_{v \in \R^3} |v| e^{-\tilde\kappa \tau |v|^2} = (2 e \tilde\kappa \tau)^{-1/2}$, $1 \le T^{1/2}\tau^{-1/2}$, and integrating over $|b| < R$ (area $\pi R^2$) and $v_* \in \R^3$ proves~\eqref{eq:bilinear-volterra}. For~\eqref{eq:W-volterra}, energy conservation gives $\vbr{v}^2 \le \vbr{v'_R}^2 + \vbr{v'_{*,R}}^2$, and integrating identically completes the proof.
\end{proof}

Crucially, because the cutoff-removal stability estimate of Section~\ref{sec:cutoff-stability} (Proposition~\ref{prop:Qhg}) places zero velocity derivatives on the truncated solution $g_R$ (requiring $C^2_v$ regularity only on the non-cutoff reference profile), fixed-$R$ local continuation requires only $C^1_{t, x, v}$ regularity for $g_R$.

\begin{proposition}[Fixed-$R$ local existence, nonnegativity, decay, and $C^1_{t,x,v}$ regularity]\label{prop:local-classical}
Fix $p \in (1, 2]$, the plain shifted truncation $\phi_R(\xi) = (\xi^{-p} - R^{-p})_+$, and parameters $\gamma_0, \delta_0, T, \omega > 0$, $R \ge 1$, and $M > 0$. Set $\tilde\gamma(t) := 2\gamma_0 - \kappa_1 t$ with $\kappa_1 := \frac{\gamma_0}{2T}$ and $\bar\gamma_0(t) := \gamma_0 - \kappa_1 t$ on $[0, T]$, so $\frac{3\gamma_0}{2} \le \tilde\gamma(t) \le 2\gamma_0 < \gamma(t)$ and $\frac{\gamma_0}{2} \le \bar\gamma_0(t) \le \gamma_0$ on $[0, T]$. There exists a step size $\Delta t = \Delta t(R, \omega, M, \gamma_0, \delta_0, T) \in (0, \min(T, 1/4)]$ with the following property. Let $t_0 \in [0, T)$ and $t_1 := \min(T, t_0 + \Delta t)$. Suppose $g_{\mathrm{in}} \in C^1(\R^3 \times \R^3)$ is nonnegative and satisfies
\begin{align*}
\|g_{\mathrm{in}}\|_{\infty, \gamma(t_0)} &\le \tfrac{3}{2} M, \qquad
B_{\mathrm{in}} := \|\vbr{v}^2 e^{\gamma(t_0)|v|^2} g_{\mathrm{in}}\|_\infty < \infty, \\
D_{\mathrm{in}} &:= \|\nabla_x g_{\mathrm{in}}\|_{\infty, \tilde\gamma(t_0)} + \|\nabla_v g_{\mathrm{in}}\|_{\infty, \tilde\gamma(t_0)} < \infty.
\end{align*}
Then the Cauchy problem
\begin{equation}\label{eq:local-cauchy}
(\partial_t + v \cdot \nabla_x) g = \omega\, Q_R(g, g) \quad \text{on } [t_0, t_1] \times \R^3 \times \R^3, \qquad g|_{t = t_0} = g_{\mathrm{in}},
\end{equation}
admits a unique nonnegative classical solution $g \in C^1([t_0, t_1] \times \R^3 \times \R^3)$ satisfying
\begin{align}
\sup_{t \in [t_0, t_1]} \|g(t)\|_{\infty, \gamma(t)} &\le 2 M, \qquad
\sup_{t \in [t_0, t_1]} \|\vbr{v}^2 e^{\gamma(t)|v|^2} g(t)\|_\infty \le 2 B_{\mathrm{in}}, \label{eq:local-g-W} \\
\sup_{t \in [t_0, t_1]} \Big(\|\nabla_x g(t)\|_{\infty, \tilde\gamma(t)} &+ \|\nabla_v g(t)\|_{\infty, \tilde\gamma(t)}\Big) \le 4 D_{\mathrm{in}}. \label{eq:local-C1}
\end{align}
Moreover, if $L_{\mathrm{in}} := \iint_{\R^3\times\R^3} e^{\bar\gamma_0(t_0)|v|^2} g_{\mathrm{in}}(x, v)\dd x\dd v < \infty$, then
\begin{equation}\label{eq:local-L1-exp}
\sup_{t \in [t_0, t_1]} \iint_{\R^3 \times \R^3} e^{\bar\gamma_0(t)|v|^2} g(t, x, v)\dd x\dd v \le 2 L_{\mathrm{in}}.
\end{equation}
\end{proposition}

\begin{proof}
Let $C_{\mathrm{V}}$ be the maximum of the Volterra constants in Lemma~\ref{lem:bilinear-volterra} for $(\gamma, \kappa_0)$ and $(\tilde\gamma, \kappa_1)$ on $[0, T]$, enlarged so that $C_{\mathrm{V}} \ge 2\pi ((2 e \kappa_1)^{-1/2} + T^{1/2}) \int_{\R^3} (1 + |v_*|) e^{-\gamma_0|v_*|^2}\dd v_*$, and pick $\Delta t \in (0, \min(T, 1/4)]$ with
\begin{equation}\label{eq:dt-small}
32\, C_{\mathrm{V}}\, \omega R^2 M \sqrt{\Delta t} \le \frac{1}{2}.
\end{equation}
Define the damped Picard iterates $g^{(0)}(t) := S(t - t_0) g_{\mathrm{in}}$ and, for $n \ge 0$, let $g^{(n+1)}$ solve
\begin{equation}\label{eq:picard-pde}
(\partial_t + v \cdot \nabla_x) g^{(n+1)} + \omega \nu_R[g^{(n)}] g^{(n+1)} = \omega Q_R^+(g^{(n)}, g^{(n)}), \qquad g^{(n+1)}(t_0) = g_{\mathrm{in}},
\end{equation}
along free-transport characteristics with damping factor $\mathcal{E}_n(s, t; x, v) := \exp(-\omega\int_s^t \nu_R[g^{(n)}](\tau, x - (t - \tau)v, v)\dd\tau) \in (0, 1]$ ($\nu_R[q](v) = \pi R^2\int |v - v_*| q(v_*)\dd v_*$).

With $\mathcal{W}(t)(v) := \vbr{v}^2 e^{\gamma(t)|v|^2}$, Lemma~\ref{lem:bilinear-volterra} and~\eqref{eq:dt-small} propagate inductively $g^{(n)} \ge 0$, $\|g^{(n)}(t)\|_{\infty, \gamma(t)} \le 2 M$, $\|\mathcal{W}(t) g^{(n)}(t)\|_\infty \le 2 B_{\mathrm{in}}$, $\|D_x^{(n)}(t)\|_{\infty, \tilde\gamma(t)} \le 2 D_x^{\mathrm{in}}$, and $\|D_v^{(n)}(t)\|_{\infty, \tilde\gamma(t)} \le 2 D_{\mathrm{in}}$ (where $D_\xi^{(n)} := \nabla_\xi g^{(n)}$): changing variables to $z := v - v_*$ makes the post-collisional shift $\hat v_R(z, b) = \frac{1}{2}(z'_R(z, b) - z)$ independent of $(y, v)$, so dominated convergence (via $\tilde\gamma \ge \frac{3\gamma_0}{2}$ and energy conservation) differentiates under the integral sign without differentiating $\theta_R$, yielding $\nabla_\xi \nu_R[g^{(n)}] = \nu_R[D_\xi^{(n)}]$ and $\nabla_\xi Q_R^+(g^{(n)}, g^{(n)}) = Q_R^+(D_\xi^{(n)}, g^{(n)}) + Q_R^+(g^{(n)}, D_\xi^{(n)})$. Differentiating the Duhamel representation in $v$ produces an extra $(t - \tau)\nabla_x\nu_R[g^{(n)}]$ integral which, via Fubini's theorem and $\mathcal{E}_n(\tau, t)\mathcal{E}_n(s, \tau) = \mathcal{E}_n(s, t)$, combines with the differentiated transport terms to yield exactly $-\int_{t_0}^t \mathcal{E}_n(s, t) S(t - s) D_x^{(n+1)}(s)\dd s$ (without assuming mixed second derivatives); Lemma~\ref{lem:bilinear-volterra} at $\tilde\gamma$ and~\eqref{eq:dt-small} close the $C^1$ bounds.

By~\eqref{eq:dt-small} and Lemma~\ref{lem:bilinear-volterra}, $d_n := \sup_{[t_0, t_1]} \|g^{(n+1)} - g^{(n)}\|_{\infty, \gamma}$ obeys $d_n \le \frac{1}{2} d_{n-1}$, and $D_n := \sup_{[t_0, t_1]} (\|D_x^{(n+1)} - D_x^{(n)}\|_{\infty, \tilde\gamma} + \|D_v^{(n+1)} - D_v^{(n)}\|_{\infty, \tilde\gamma})$ obeys $D_n \le \frac{1}{2} D_{n-1} + C(d_n + d_{n-1})$, so $g^{(n)}$ converges to the unique nonnegative classical solution $g \in C^1([t_0, t_1] \times \R^6)$ obeying~\eqref{eq:local-g-W}--\eqref{eq:local-C1}.

Finally, assume $L_{\mathrm{in}} < \infty$. On $\{(v, v_*, b) : v \neq v_*,\; b \in (v - v_*)^\perp \setminus \{0\},\; |b| < R\}$, with orthonormal incoming pair $(n, a) := (z/r, b/\impb)$, the reflection map
\begin{equation}\label{eq:elastic-involution}
n' := (\cos\theta_R)\, n + (\sin\theta_R)\, a, \qquad a' := (\sin\theta_R)\, n - (\cos\theta_R)\, a,
\end{equation}
with $z' := r n'$, $v'_R := \frac{v + v_*}{2} + \frac{1}{2} z'$, $v'_{*,R} := \frac{v + v_*}{2} - \frac{1}{2} z'$, and $\tilde b' := \impb a' \in (z')^\perp$, defines a measure-preserving involution $\mathcal{I}_R$ preserving $(v + v_*, r, \impb, \theta_R)$ and the collision measure $|v - v_*|\dd^2 b\dd v_*\dd v$. Using $0 \le \mathcal{E}_n \le 1$, $\mathcal{I}_R$, $|v'_R|^2 \le |v|^2 + |v_*|^2$, $\gamma(s) - \bar\gamma_0(t) \ge \gamma_0$, and~\eqref{eq:dt-small} inductively propagates $\sup_{[t_0, t_1]} \iint e^{\bar\gamma_0(t)|v|^2} g^{(n)}(t)\dd x\dd v \le 2 L_{\mathrm{in}}$, and Fatou's lemma proves~\eqref{eq:local-L1-exp}.
\end{proof}

\begin{lemma}[Uniform-in-time $L^1$ convergence via Scheff\'e tightness]\label{lem:scheffe-L1}
Let $f \in C([0, T] \times \R^3 \times \R^3)$ be nonnegative with $\iint_{\R^3\times\R^3} f(t)\dd x\dd v = 1$ for all $t \in [0, T]$. Let $(g_n)_{n \ge 1}$ be nonnegative measurable functions on $[0, T] \times \R^6$ with $\iint_{\R^3\times\R^3} g_n(t)\dd x\dd v = 1$ for all $t \in [0, T]$ and $\sup_{t \in [0, T]} \|g_n(t) - f(t)\|_{\infty, \gamma_*} \to 0$ for some $\gamma_* > 0$. Then
\begin{equation}\label{eq:scheffe-L1}
\lim_{n \to \infty} \sup_{t \in [0, T]} \|g_n(t) - f(t)\|_{L^1(\R^3 \times \R^3)} = 0.
\end{equation}
\end{lemma}

\begin{proof}
By Scheff\'e's lemma, $t \mapsto f(t)$ is continuous from compact $[0, T]$ into $L^1(\R^6)$. Given $\eta > 0$, compactness of $\{f(t) : t \in [0, T]\}$ in $L^1(\R^6)$ yields $R' > 0$ such that $\sup_{t \in [0, T]} \iint_{|x| > R'} f(t)\dd x\dd v < 2\eta$. Since $g_n(t), f(t) \ge 0$ have unit mass,
\[
\|g_n(t) - f(t)\|_{L^1} = 2\iint_{\R^6} \big(f(t) - g_n(t)\big)_+ \dd x\dd v \le \frac{8\pi}{3}(R')^3 \left(\frac{\pi}{\gamma_*}\right)^{3/2} \sup_{t \in [0, T]} \|g_n(t) - f(t)\|_{\infty, \gamma_*} + 4\eta.
\]
Letting $n \to \infty$ and then $\eta \downarrow 0$ proves~\eqref{eq:scheffe-L1}.
\end{proof}

\section{Regularity bridge and very soft functional tools}\label{app:tools}

This appendix records the regularity bridge used in Section~\ref{sec:newton-derivation} (Lemma~\ref{lem:H7-to-loc}) together with the three supporting functional lemmas used in Section~\ref{sec:nsf} (Lemmas~\ref{lem:V0-energy}, \ref{lem:L2p-second-order}, and~\ref{lem:soft-interp}).

\begin{lemma}[From declining-weight $\Hhat^7_{10}(\R^6)$ bounds to Proposition~\ref{prop:localization}]\label{lem:H7-to-loc}
Let $p \in (1, 2]$, $\sigma \in \{0, 1\}$, $\Kn \in (0, 1]$, and $T > 0$. Suppose $F^{\Kn} = M + \Kn^\sigma M^{1/2} g^{\Kn}$ is a (not a priori nonnegative) distributional solution of~\eqref{eq:boltz-scaled} on $[0, T] \times \R^3 \times \R^3$ such that
\begin{equation}\label{eq:H7-hyp}
\|g^{\Kn}\|_{L^\infty([0, T];\, \Hhat^7_{10}(\R^6))} \le K_0 < \infty.
\end{equation}
Then $g^{\Kn}$ admits a unique representative in $C([0, T]; H^6(\R^6))$ obeying $\sup_{t \in [0, T]} \|g^{\Kn}(t)\|_{\Hhat^7_{10}(\R^6)} \le K_0$, $F^{\Kn}$ admits a unique classical representative $F^{\Kn} \in C^1([0, T] \times \R^3 \times \R^3)$, and for every $\gamma_0, \delta_0 > 0$ with $2\gamma_0 + \delta_0 < \frac{1}{4}$:
\begin{enumerate}[label=(\arabic*)]
\item $F^{\Kn}$ satisfies hypothesis~\emph{(i)} of Proposition~\ref{prop:localization}, namely the uniform Gaussian $C^2_v$ bound
\[
\sup_{t \in [0, T]} \|F^{\Kn}(t)\|_{C^2_{v, 2\gamma_0 + \delta_0}} \le M_F, \qquad \|\nabla_x F^{\Kn}(0)\|_{\infty, 2\gamma_0 + \delta_0} < \infty,
\]
with $M_F$ depending only on $\gamma_0, \delta_0, K_0$ (independent of $\Kn \in (0, 1]$);
\item $F^{\Kn}$ satisfies the uniform-in-$t$ asymptotic equilibrium decay~\eqref{eq:loc-hyp-asymp} up to second velocity derivatives $|\nu| \le 2$;
\item if in addition $F^{\Kn}(0) \ge 0$ and $\inf_{x \in \R^3} \int_{\R^3} F^{\Kn}(0, x, v)\dd v > 0$ (the latter holds automatically whenever $\Kn^\sigma \|g^{\Kn}(0)\|_{\Hhat^7_{10}(\R^6)}$ is sufficiently small), then $M_{\Kn, \Rball} > 0$ for all $\Rball \ge 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $g := g^{\Kn}$. Using~\eqref{eq:Gamma-L-folded} and $\Qncsym(F^{\Kn}, F^{\Kn}) = \Qnc(F^{\Kn}, F^{\Kn})$, equation~\eqref{eq:boltz-scaled} reads
\begin{equation}\label{eq:g-scaled-lem}
\partial_t g = -\Kn^{-\sigma} v \cdot \nabla_x g - \Kn^{-(1 + \sigma)} L_p g + \Kn^{-1} \Gamma_p(g, g).
\end{equation}
Let $H^1_1(\R^6) := \{u \in L^2(\R^6) : \sum_{|\mu| + |\nu| \le 1} \|W_1 \partial_x^\mu \partial_v^\nu u\|_{L^2(\R^6)} < \infty\}$ and $H^{-1}_{-1}(\R^6) := (H^1_1(\R^6))^*$. For any test function $\varphi \in \mathcal{S}(\R^6)$ with $\|\varphi\|_{H^1_1(\R^6)} \le 1$, Proposition~\ref{prop:product-kernel} and~\cite[Proposition~2.2]{AMUXY2012Soft} (valid for all $0 < s < 1$, $\gamma > -3$) yield
\[
\|\varphi\|_{B^0_0(\R^6)} \lesssim \|\varphi\|_{L^2(\R^3_x; H^{s_p}_{s_p + \gamma_p/2}(\R^3_v))} \lesssim \|\varphi\|_{H^1(\R^6)} \le \|\varphi\|_{H^1_1(\R^6)} \le 1
\]
(since $s_p = \frac{1}{p} < 1$ and $s_p + \frac{\gamma_p}{2} = \frac{1}{2} - \frac{1}{p} \le 0$). Pairing~\eqref{eq:g-scaled-lem} with $\varphi$ at a.e.\ $t \in [0, T]$:
\begin{itemize}
\item By symmetry and nonnegativity of $L_p$ with Cauchy--Schwarz and~\cite[Propositions~2.1 and~2.2]{AMUXY2012Soft},
\[
|\langle L_p g, \varphi \rangle_{L^2(\R^6)}| \le \langle L_p g, g \rangle^{1/2} \langle L_p \varphi, \varphi \rangle^{1/2} \lesssim \|g\|_{B^0_0} \|\varphi\|_{B^0_0} \lesssim \|g\|_{H^1(\R^6)} \|\varphi\|_{H^1_1(\R^6)}.
\]
\item Since $\gamma_p - (-\frac{3}{2} - 2 s_p) = \frac{5}{2} - \frac{2}{p} > \frac{1}{2} > 0$ and $\gamma_p > -3$, applying~\cite[Theorem~1.2]{AMUXY2012Soft} pointwise in $x$, using $\|u\|_{L^2_{s_p + \gamma_p/2}} \le \|u\|_{L^2}$ (since $s_p + \frac{\gamma_p}{2} \le 0$), $|||u|||_{\Phi_{\gamma_p}} \lesssim \|u\|_{H^1_v}$, and $H^2(\R^3_x) \hookrightarrow L^\infty(\R^3_x)$, we obtain
\[
|\langle \Gamma_p(g, g), \varphi \rangle_{L^2(\R^6)}| \lesssim \|g\|_{L^\infty_x L^2_v}\big(\|g\|_{B^0_0} + \|g\|_{L^2}\big)\|\varphi\|_{B^0_0} \lesssim \|g\|_{H^3(\R^6)}^2 \|\varphi\|_{H^1_1(\R^6)}.
\]
\item For the transport term (since $\nabla_x g$ carries weight $W_{10} \ge W_1$),
\[
|\langle v \cdot \nabla_x g, \varphi \rangle_{L^2(\R^6)}| \le \|W_1 \nabla_x g\|_{L^2(\R^6)} \|\varphi\|_{L^2(\R^6)} \le \|g\|_{\Hhat^7_{10}(\R^6)} \|\varphi\|_{H^1_1(\R^6)}.
\]
\end{itemize}
Hence $\|\partial_t g\|_{L^\infty([0, T];\, H^{-1}_{-1}(\R^6))} \le C(\Kn, K_0) < \infty$.

Consequently, $g$ admits a unique time-continuous representative in $C([0, T]; H^{-1}_{-1}(\R^6))$ (still denoted $g$), Lipschitz in $H^{-1}_{-1}(\R^6)$ with constant $C(\Kn, K_0)$. For every $t \in [0, T]$, choosing $t_m \to t$ from the full-measure subset where $\|g(t_m)\|_{\Hhat^7_{10}(\R^6)} \le K_0$, weak compactness and weak lower semicontinuity in the Hilbert space $\Hhat^7_{10}(\R^6)$ imply $\|g(t)\|_{\Hhat^7_{10}(\R^6)} \le K_0$ at \emph{every} $t \in [0, T]$.

Now fix arbitrary $t_1, t_2 \in [0, T]$ and set $u := g(t_1) - g(t_2)$. For any velocity cutoff radius $V \ge 1$, pick $\chi_V(v) := \zeta(v/V)$ ($\chi_V \equiv 1$ on $B_V$, $\chi_V \equiv 0$ outside $B_{2V}$) and split $u = \chi_V u + (1 - \chi_V) u$:
\begin{itemize}
\item On $|v| \ge V$: $\|(1 - \chi_V) u\|_{L^2(\R^6)} \le V^{-10} \|W_{10} u\|_{L^2(\R^6)} \le 2 K_0 V^{-10}$.
\item On $|v| \le 2V$: since multiplication by $\chi_V$ maps $H^1(\R^6) \to H^1_1(\R^6)$ with norm $\lesssim V$, duality and $H^1$--$H^{-1}$ interpolation give
\[
\|\chi_V u\|_{L^2(\R^6)} \le \|\chi_V u\|_{H^1(\R^6)}^{1/2} \|\chi_V u\|_{H^{-1}(\R^6)}^{1/2} \le C K_0^{1/2} V^{1/2} \|u\|_{H^{-1}_{-1}(\R^6)}^{1/2} \le C(\Kn, K_0) V^{1/2} |t_1 - t_2|^{1/2}.
\]
\end{itemize}
Optimizing $V = \max(1, |t_1 - t_2|^{-1/21})$ (and using the trivial bound $\|u\|_{L^2(\R^6)} \le 2 K_0$ when $|t_1 - t_2| \ge 1$) yields $\|g(t_1) - g(t_2)\|_{L^2(\R^6)} \le C'(\Kn, K_0) |t_1 - t_2|^{10/21}$. Interpolating $H^6(\R^6)$ between $L^2(\R^6)$ and $H^7(\R^6)$ (using $\|u\|_{H^7(\R^6)} \lesssim \|u\|_{\Hhat^7_{10}(\R^6)} \le 2 K_0$) gives
\[
\|g(t_1) - g(t_2)\|_{H^6(\R^6)} \lesssim \|g(t_1) - g(t_2)\|_{L^2(\R^6)}^{1/7} K_0^{6/7} \le C''(\Kn, K_0) |t_1 - t_2|^{10/147},
\]
so $g \in C([0, T]; H^6(\R^6))$.

By Sobolev embedding $H^6(\R^6) \hookrightarrow C^2_b(\R^6)$, $g \in C([0, T]; C^2_b(\R^6))$ with $\sup_{[0, T]} \|g\|_{C^2_b} \le C K_0$. Since $2\gamma_0 + \delta_0 < \frac{1}{4}$, $e^{(2\gamma_0 + \delta_0)|v|^2} M(v)^{1/2} = (2\pi)^{-3/4} e^{-(\frac{1}{4} - 2\gamma_0 - \delta_0)|v|^2}$ is bounded with all $v$-derivatives, so Leibniz's rule on $F^{\Kn} = M + \Kn^\sigma M^{1/2} g$ gives $\sup_{[0, T]} \|F^{\Kn}\|_{C^2_{v, 2\gamma_0 + \delta_0}} \le M_F(\gamma_0, \delta_0, K_0)$ and $\|\nabla_x F^{\Kn}(0)\|_{\infty, 2\gamma_0 + \delta_0} \le C K_0 < \infty$, proving~(1).

For $F^{\Kn} \in C^1([0, T] \times \R^6)$, $v \cdot \nabla_x F^{\Kn}$ and each $Q_R(F^{\Kn}, F^{\Kn})$ are continuous on $[0, T] \times \R^6$ (via dominated convergence after translating $z = v - v_*$). By Proposition~\ref{prop:consistency}, $\sup_{[0, T]} \|Q_R(F^{\Kn}, F^{\Kn}) - \Qnc(F^{\Kn}, F^{\Kn})\|_{\infty, 2\gamma_0 + \delta_0/2} \le C M_F^2 R^{2 - 2p} \to 0$, so $\Qnc(F^{\Kn}, F^{\Kn}) \in C([0, T] \times \R^6)$. Testing~\eqref{eq:g-scaled-lem} against $\varphi \in C^\infty_c((0, T) \times \R^6)$ at cutoff $\theta \ge \theta_0 > 0$ and letting $\theta_0 \downarrow 0$ via Lemma~\ref{lem:Qnc-bilinear}(i) together with Proposition~\ref{prop:product-kernel}(iii) ($\Qncsym(F^{\Kn}, F^{\Kn}) = \Qnc(F^{\Kn}, F^{\Kn})$) identifies the distributional collision term with $\Qnc(F^{\Kn}, F^{\Kn})$, giving $\partial_t F^{\Kn} \in C([0, T] \times \R^6)$ and hence $F^{\Kn} \in C^1([0, T] \times \R^6)$.

For~(2), compactness of $\{g(t) : t \in [0, T]\}$ in $H^6(\R^6)$ implies $\sup_{[0, T]} \|\eta_{\Rball} g(t)\|_{H^6(\R^6)} \to 0$ as $\Rball \to \infty$ (where $\eta_{\Rball}(x) := 1 - \zeta(2x/\Rball)$), and multiplying $H^6 \hookrightarrow C^2_b$ by $e^{(2\gamma_0 + \delta_0)|v|^2} M(v)^{1/2}$ yields~\eqref{eq:loc-hyp-asymp}. Finally, (3) is immediate from $M_{\Kn, \Rball} = \int \zeta_{\Rball}(\int F^{\Kn}(0)\dd v)\dd x$.
\end{proof}

\begin{lemma}[Completeness, bounded multipliers on $\mathcal{H}_p$, density, and $\Vzero$ transport energy identity]\label{lem:V0-energy}
Fix $p \in (1, 2]$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Hilbert structure and Lipschitz multipliers:} $\mathcal{H}_p$ is a Hilbert space continuously embedded in $L^2_{s_p + \gamma_p/2}(\R^3_v)$, and $\mathcal{H}_p^\perp := \{h \in \mathcal{H}_p : P h = 0\}$ is a closed subspace of $\mathcal{H}_p$. Moreover, for any $\phi \in C^1(\R^3_v)$ with $M_0 := \|\phi\|_{L^\infty(\R^3_v)} < \infty$ and $M_1 := \|\nabla_v \phi\|_{L^\infty(\R^3_v)} < \infty$, multiplication by $\phi$ is bounded on $\mathcal{H}_p$:
\begin{equation}\label{eq:Hp-mult-bound}
|||\phi u|||_{\Phi_{\gamma_p}} \le C_p (M_0 + M_1)\, |||u|||_{\Phi_{\gamma_p}} \qquad \forall\, u \in \mathcal{H}_p.
\end{equation}
In particular, for every $\Delta \ge 0$, $|||W_{-\Delta} u|||_{\Phi_{\gamma_p}} \le C_{p, \Delta} |||u|||_{\Phi_{\gamma_p}}$.
\item \emph{Density:} $C^\infty_c(\R^3_v)$ is dense in $\mathcal{H}_p$, and $C^\infty_c(\R^6)$ is dense in $B^0_0(\R^6)$, in $\Vzero(\R^6)$, in $\Bhat^7_{10}(\R^6)$, and in $\Hhat^7_{10}(\R^6) \cap \Bhat^7_{10}(\R^6)$. In particular, $\Vzero(\R^6) \hookrightarrow L^2(\R^6) \hookrightarrow \Vzero(\R^6)^*$ is a Hilbert Gelfand triple.
\item \emph{Transport energy identity on $\Vzero$:} Let $T_* > 0$ and $c_v > 0$. Suppose $U$ belongs to $L^\infty([0, T_*]; L^2(\R^6)) \cap L^2([0, T_*]; B^0_0(\R^6))$ and satisfies $(\partial_t + c_v v \cdot \nabla_x) U = \mathcal{F}$ in $\mathcal{D}'((0, T_*) \times \R^6)$ with $\mathcal{F} \in L^2([0, T_*]; \Vzero(\R^6)^*)$. Then $U \in L^2([0, T_*]; \Vzero(\R^6))$ admits a unique representative in $C([0, T_*]; L^2(\R^6))$ and obeys
\begin{equation}\label{eq:transport-energy-id}
\frac{1}{2}\|U(t_2)\|_{L^2(\R^6)}^2 - \frac{1}{2}\|U(t_1)\|_{L^2(\R^6)}^2 = \int_{t_1}^{t_2} \langle \mathcal{F}(t),\, U(t) \rangle_{\Vzero^*, \Vzero}\dd t \qquad \forall\, 0 \le t_1 \le t_2 \le T_*.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Proof of~(1).}
If $\{h_m\}$ is Cauchy in $\mathcal{H}_p$, then~\eqref{eq:sec6-amuxy-equiv} implies $\{h_m\}$ is Cauchy in $L^2_{s_p + \gamma_p/2}(\R^3_v)$, hence converges in $L^2_{s_p + \gamma_p/2}(\R^3_v)$ (and a.e.\ along a subsequence) to some $h \in L^2_{s_p + \gamma_p/2}(\R^3_v)$; applying Fatou's lemma to the two nonnegative integrals $J_1, J_2$ shows $|||h_m - h|||_{\Phi_{\gamma_p}} \to 0$, so $\mathcal{H}_p$ is complete. Since every $\psi \in \ker L_p \subset \mathcal{S}(\R^3_v)$ belongs to $L^2_{-(s_p + \gamma_p/2)}(\R^3_v)$, the functional $h \mapsto \langle h, \psi \rangle_{L^2_v}$ is bounded on $\mathcal{H}_p$ by~\eqref{eq:sec6-amuxy-equiv}, so $\mathcal{H}_p^\perp$ is closed.

For the multiplier bound~\eqref{eq:Hp-mult-bound}, we immediately have $J_2(\phi u) \le M_0^2 J_2(u)$. In $J_1(\phi u)$, writing $(\phi u)' - (\phi u) = \phi(v')(u' - u) + (\phi(v') - \phi(v)) u$ gives
\[
J_1(\phi u) \le 2 M_0^2 J_1(u) + 2 \iiint_{\R^3 \times \R^3 \times \Sphere^2_+} \widetilde B_p(|v - v_*|, \cos\theta) M(v_*)\big|\phi(v') - \phi(v)\big|^2 |u(v)|^2 \dd\sigma\dd v_*\dd v.
\]
Since $|v' - v| = |v - v_*|\sin(\theta/2) \le |v - v_*|\theta$, we have $|\phi(v') - \phi(v)| \le \min(2 M_0, M_1 |v - v_*|\theta) \le (2 M_0 + M_1)\min(1, |v - v_*|\theta)$. Using $b_p^{\mathrm{sym}}(\cos\theta)\sin\theta \asymp \theta^{-1 - 2 s_p}$ on $(0, \pi/2]$ and $s_p \in [\frac{1}{2}, 1)$ (so $1 - 2 s_p > -1$), we evaluate the angular integral:
\begin{itemize}
\item if $|v - v_*| \le 1$, then $\int_0^{\pi/2} \theta^{-1 - 2 s_p} \min(1, |v - v_*|^2\theta^2)\dd\theta \lesssim |v - v_*|^2 \int_0^{\pi/2} \theta^{1 - 2 s_p}\dd\theta \lesssim |v - v_*|^{2 s_p}$ (since $2 > 2 s_p$);
\item if $|v - v_*| > 1$, splitting at $\theta_0 := |v - v_*|^{-1} \in (0, 1)$ gives $|v - v_*|^2 \int_0^{\theta_0} \theta^{1 - 2 s_p}\dd\theta + \int_{\theta_0}^{\pi/2} \theta^{-1 - 2 s_p}\dd\theta \lesssim |v - v_*|^{2 s_p}$.
\end{itemize}
Multiplying by $|v - v_*|^{\gamma_p} M(v_*)$ and integrating over $v_* \in \R^3$, since $\gamma_p + 2 s_p = 1 - \frac{2}{p} \in (-1, 0] > -3$, \cite[Lemma~2.5]{AMUXY2012Soft} (in dimension $n = 3$) gives $\int_{\R^3} |v - v_*|^{\gamma_p + 2 s_p} M(v_*)\dd v_* \lesssim \vbr{v}^{\gamma_p + 2 s_p}$. Therefore the extra integral is bounded by $C_p (M_0 + M_1)^2 \|u\|_{L^2_{s_p + \gamma_p/2}}^2 \le C_p'' (M_0 + M_1)^2 |||u|||_{\Phi_{\gamma_p}}^2$ via~\eqref{eq:sec6-amuxy-equiv}, proving~\eqref{eq:Hp-mult-bound}. Applying~\eqref{eq:Hp-mult-bound} to $\phi = W_{-\Delta}$ ($M_0 = 1$, $M_1 \le \Delta$) gives the final claim.

\medskip
\noindent\emph{Proof of~(2) and~(3).}
For~(2), truncating by $\zeta(x/R_x)\zeta(v/R)$ (bounded uniformly on $\mathcal{H}_p$ by~(1), with dominated convergence as $R_x, R \to \infty$) reduces to compactly supported functions in $L^2_x H^{s_p}_v$ (by~\eqref{eq:sec6-amuxy-equiv}), which standard $\R^6$ mollification approximates in $L^2_x H^{s_p}_v$ and hence in $B^0_0$, $\Vzero$, $\Bhat^7_{10}$, and $\Hhat^7_{10} \cap \Bhat^7_{10}$ (via the upper bound of~\eqref{eq:sec6-amuxy-equiv} and Leibniz's rule).

For~(3), set $T_{\delta, R} := \chi_R J_\delta^x$ ($\chi_R(v) := \zeta(v/R)$ and $\widehat{J_\delta^x u}(\xi, v) := \zeta(\delta\xi)\hat u(\xi, v)$) and $U_{\delta, R} := T_{\delta, R} U$. By~(1)--(2) and Plancherel, $T_{\delta, R} \to I$ strongly on $L^2([0, T_*]; \Vzero(\R^6))$, commutes with $\partial_t + c_v v\cdot\nabla_x$, and is self-adjoint on $L^2(\R^6)$, yielding $(\partial_t + c_v v\cdot\nabla_x) U_{\delta, R} = T_{\delta, R}\mathcal{F}$ with $c_v v\cdot\nabla_x U_{\delta, R} \in L^2([0, T_*]; L^2(\R^6)) \hookrightarrow L^2([0, T_*]; \Vzero^*)$ (since $|v| \le 2 R$ on $\supp\chi_R$). By Lions--Magenes on the Gelfand triple $\Vzero \hookrightarrow L^2 \hookrightarrow \Vzero^*$ (using $\langle c_v v\cdot\nabla_x U_{\delta, R}, U_{\delta, R}\rangle_{L^2} = 0$), $U_{\delta, R} \in C([0, T_*]; L^2(\R^6))$ satisfies $\frac{1}{2}\|U_{\delta, R}(t_2)\|_{L^2}^2 - \frac{1}{2}\|U_{\delta, R}(t_1)\|_{L^2}^2 = \int_{t_1}^{t_2} \langle \mathcal{F}, T_{\delta, R} U_{\delta, R}\rangle_{\Vzero^*, \Vzero}\dd t$. Applying the same identity to $(T_{\delta, R} - T_{\delta', R'}) U$ and averaging in $t_1 \in [0, T_*]$ shows $\{U_{\delta, R}\}$ is Cauchy in $C([0, T_*]; L^2(\R^6))$, and passing to the limit proves~\eqref{eq:transport-energy-id}.
\end{proof}

\begin{lemma}[Second-order azimuthal mixed-derivative bound for $L_{2, p}$]\label{lem:L2p-second-order}
Let $p \in (1, 2]$. For every multi-index $\beta \in \N_0^3$ and every $k, m \in \R$, there exists a constant $C_{p, \beta, k, m} < \infty$ such that for all $f \in H^{|\beta|}(\R^3_v)$ and $h \in L^2_m(\R^3_v)$ (reading the pairing as the canonical $L^2_{-m}$--$L^2_m$ dual pairing when $m < 0$),
\begin{equation}\label{eq:L2p-bound}
\begin{aligned}
\big|\langle W_k \partial_v^\beta L_{2, p} f,\, h \rangle_{L^2(\R^3_v)}\big|
&\le C_{p, \beta, k, m} \sum_{\beta_1 \le \beta} \big\|e^{-\frac{1}{160}|v|^2} \partial_v^{\beta_1} f\big\|_{L^2(\R^3_v)} \big\|e^{-\frac{1}{160}|v|^2} h\big\|_{L^2(\R^3_v)} \\
&\le C'_{p, \beta, k, m} \sum_{\beta_1 \le \beta} \|\partial_v^{\beta_1} f\|_{L^2_m(\R^3_v)} \|h\|_{L^2_m(\R^3_v)},
\end{aligned}
\end{equation}
whenever the right-hand side is finite.
\end{lemma}

\begin{proof}
By density of $\mathcal{S}(\R^3_v)$ it suffices to prove~\eqref{eq:L2p-bound} for $f, h \in \mathcal{S}(\R^3_v)$. Using energy conservation $M(v'_*) M(v') = M(v_*) M(v)$, we have $M(v)^{-1/2} M(v'_*)^{1/2} M(v') = M(v_*)^{1/2} M(v')^{1/2}$. By Lemma~\ref{lem:Qnc-bilinear} and Proposition~\ref{prop:product-kernel}(iii), the azimuthal-first principal value defining $L_{2, p} f(v) = -\Gamma_p(f, M^{1/2})(v)$ equals $L_{2, p} f(v) = \lim_{\theta_0 \downarrow 0} L_{2, p}^{(\theta_0)} f(v)$, where
\begin{align*}
L_{2, p}^{(\theta_0)} f(v) &:= -\int_{\R^3} \int_{\theta_0}^{\pi/2} \int_{\Sphere^1_{\hat z}} |v - v_*|^{\gamma_p} b_p^{\mathrm{sym}}(\cos\theta)\sin\theta \\
&\qquad\qquad \times \Big(M(v_*)^{1/2} M(v')^{1/2} f(v'_*) - M(v_*)^{1/2} M(v)^{1/2} f(v_*)\Big)\dd\omega\dd\theta\dd v_*,
\end{align*}
writing $z := v - v_*$ ($\hat z := z/|z|$) and $\sigma = \cos\theta\,\hat z + \sin\theta\,\omega$ with $\omega \in \Sphere^1_{\hat z}$. For each fixed $\theta_0 \in (0, \pi/2)$, both the gain and loss integrals converge absolutely (since $b_p^{\mathrm{sym}}(\cos\theta)\sin\theta \in L^1([\theta_0, \pi/2])$ and $\gamma_p > -3$). In the gain term, change variables to $u := v'_* - v$. Since $(v'_* - v) \perp (v' - v)$, we have
\[
u = -\cos\Big(\frac{\theta}{2}\Big)|z|\left(\cos\Big(\frac{\theta}{2}\Big)\hat z + \sin\Big(\frac{\theta}{2}\Big)\omega\right), \qquad
d := v' - v = |u|\tan\Big(\frac{\theta}{2}\Big)\tilde\omega,
\]
where $\hat u = -\cos(\frac{\theta}{2})\hat z - \sin(\frac{\theta}{2})\omega$ and $\tilde\omega := -\sin(\frac{\theta}{2})\hat z + \cos(\frac{\theta}{2})\omega \in \Sphere^1_{\hat u}$ are obtained from $(\hat z, \omega)$ by an orthogonal rotation in $\operatorname{span}\{\hat z, \omega\}$ (combined with sign reversal) at fixed $\theta$. By $SO(3)$-invariance of the unit-frame measure on $\{(e_1, e_2) \in \Sphere^2 \times \Sphere^2 : e_1 \perp e_2\}$, we have $\dd\hat z\dd\omega = \dd\hat u\dd\tilde\omega$, and since $|u| = |z|\cos(\theta/2)$, $|z|^{\gamma_p} \dd z\dd\sigma = |u|^{\gamma_p}\cos^{-3 - \gamma_p}(\theta/2)\dd u\,\sin\theta\dd\theta\dd\tilde\omega$. Moreover, momentum conservation $v'_* + v' = v_* + v$ gives $v_* = v'_* + (v' - v) = v + u + d$ and $v' = v + d$, while $d = |u|\tan(\frac{\theta}{2})\tilde\omega$ is completely independent of $v$. Combining the gain term with the loss term (setting $v_* = v + u$ in the loss term) yields
\[
L_{2, p}^{(\theta_0)} f(v) = -\int_{\R^3} f(v + u)\, |u|^{\gamma_p} K_p^{(\theta_0)}(v, u)\dd u,
\]
with kernel
\[
K_p^{(\theta_0)}(v, u) := \int_{\theta_0}^{\pi/2} b_p^{\mathrm{sym}}(\cos\theta)\sin\theta \int_{\Sphere^1_{\hat u}} \left[\cos^{-3 - \gamma_p}\!\Big(\frac{\theta}{2}\Big) F_{v, u}(d) - F_{v, u}(0)\right]\dd\tilde\omega\dd\theta,
\]
where $F_{v, u}(y) := M(v + u + y)^{1/2} M(v + y)^{1/2} = (2\pi)^{-3/2}\exp\!\big(-\frac{1}{4}(|v + u + y|^2 + |v + y|^2)\big)$.

Split the integrand as $\big(\cos^{-3 - \gamma_p}(\frac{\theta}{2}) - 1\big) F_{v, u}(d) + \big(F_{v, u}(d) - F_{v, u}(0)\big)$ and apply second-order Taylor's theorem at $y = 0$:
\[
F_{v, u}(d) - F_{v, u}(0) = \nabla_y F_{v, u}(0)\cdot d + \int_0^1 (1 - \tau)\, D_y^2 F_{v, u}(\tau d)[d, d]\dd\tau.
\]
Because $d = |u|\tan(\frac{\theta}{2})\tilde\omega$ and $\int_{\Sphere^1_{\hat u}} \tilde\omega\dd\tilde\omega = 0$, the first-order term integrates to zero identically over $\Sphere^1_{\hat u}$. Next, write $w := v + u$ and $m := \frac{w + v}{2}$, so $w = m + \frac{u}{2}$ and $v = m - \frac{u}{2}$. Because $d \perp u$ and $|d| = |u|\tan(\frac{\theta}{2}) \le |u|$ for all $\theta \in [0, \pi/2]$, the parallelogram identity gives
\[
|w + \tau d|^2 + |v + \tau d|^2 = 2|m + \tau d|^2 + \frac{1}{2}|u|^2 \qquad \forall\,\tau \in [0, 1].
\]
Since $|m|^2 = |(m + \tau d) - \tau d|^2 \le 2|m + \tau d|^2 + 2|u|^2$, we obtain
\begin{align*}
|w|^2 + |v|^2 = 2|m|^2 + \frac{1}{2}|u|^2
&\le 4|m + \tau d|^2 + \frac{9}{2}|u|^2 \\
&\le 9\left(2|m + \tau d|^2 + \frac{1}{2}|u|^2\right) = 9\big(|v + u + \tau d|^2 + |v + \tau d|^2\big),
\end{align*}
so $|v + u + \tau d|^2 + |v + \tau d|^2 \ge \frac{1}{9}(|v + u|^2 + |v|^2)$ for every $\tau \in [0, 1]$ and $\theta \in [0, \pi/2]$. Because $d$ is independent of $v$ and $\frac{1}{4}\cdot\frac{1}{9} = \frac{1}{36} > \frac{1}{40}$, differentiating in $v$ yields for every multi-index $\sigma \in \N_0^3$,
\[
|\partial_v^\sigma F_{v, u}(d)| + \sup_{\tau \in [0, 1]} |\partial_v^\sigma D_y^2 F_{v, u}(\tau d)| \le C_\sigma e^{-\frac{1}{40}(|v + u|^2 + |v|^2)}.
\]
Since $|\cos^{-3 - \gamma_p}(\frac{\theta}{2}) - 1| \le C_p \theta^2$, $|d|^2 \le C |u|^2\theta^2$, and $\int_0^{\pi/2} b_p^{\mathrm{sym}}(\cos\theta)\theta^2\sin\theta\dd\theta \lesssim \int_0^{\pi/2} \theta^{1 - 2 s_p}\dd\theta < \infty$ (as $s_p < 1$), passing to $\theta_0 \downarrow 0$ by dominated convergence yields $L_{2, p} f(v) = -\int_{\R^3} f(v + u)\, |u|^{\gamma_p} K_p(v, u)\dd u$ with $K_p := \lim_{\theta_0 \downarrow 0} K_p^{(\theta_0)}$ obeying
\[
|\partial_v^\sigma K_p(v, u)| \le C_{p, \sigma}(1 + |u|^2) e^{-\frac{1}{40}(|v + u|^2 + |v|^2)} \qquad \forall\,\sigma \in \N_0^3.
\]
Differentiating $L_{2, p} f(v) = -\int f(v + u)|u|^{\gamma_p} K_p(v, u)\dd u$ by Leibniz's rule (justified by dominated convergence since $\gamma_p > -3$), absorbing $W_k(v) e^{-\frac{1}{80}|v|^2} \le C_k$, and using $|v + u|^2 + |v|^2 \ge \frac{1}{2}|u|^2$ to split $e^{-\frac{1}{80}(|v + u|^2 + |v|^2)} \le e^{-\frac{1}{320}|u|^2} e^{-\frac{1}{160}|v + u|^2} e^{-\frac{1}{160}|v|^2}$ yields
\[
\big|\langle W_k \partial_v^\beta L_{2, p} f,\, h \rangle_{L^2(\R^3_v)}\big| \le C_{p, \beta, k} \sum_{\beta_1 \le \beta} \iint_{\R^3 \times \R^3} G(u)\, e^{-\frac{1}{160}|v + u|^2} |\partial_v^{\beta_1} f(v + u)|\, e^{-\frac{1}{160}|v|^2} |h(v)|\dd u\dd v,
\]
where $G(u) := |u|^{\gamma_p}(1 + |u|^2) e^{-\frac{1}{320}|u|^2} \in L^1(\R^3)$ (since $\gamma_p > -3$). Applying Young's convolution inequality gives~\eqref{eq:L2p-bound}.
\end{proof}

\begin{lemma}[$L^2_{\gamma_p/2}$ weight absorption and global Fourier interpolation]\label{lem:soft-interp}
Fix $p \in (1, 2]$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{$|\beta| = 0$ weight absorption:} For every $k \ge 0$ and $\delta > 0$, there exists $C(p, k, \delta) < \infty$ such that for all $u \in \mathcal{H}_p$ with $W_k u \in \mathcal{H}_p$,
\begin{equation}\label{eq:soft-interp-beta0}
\|W_k u\|_{L^2_{\gamma_p/2}(\R^3_v)}^2 \le \delta |||W_k u|||_{\Phi_{\gamma_p}}^2 + C(p, k, \delta) |||u|||_{\Phi_{\gamma_p}}^2.
\end{equation}
\item \emph{$|\beta| \ge 1$ global Fourier interpolation:} For every $k \in \R$, $\delta > 0$, and multi-index $\beta \in \N_0^3$ with $|\beta| \ge 1$, there exists $C(p, k, \delta) < \infty$ such that for any $\beta' = \beta - e_i$ ($|\beta'| = |\beta| - 1$),
\begin{equation}\label{eq:soft-interp-beta1}
\|W_k \partial_v^\beta h\|_{L^2_{\gamma_p/2}(\R^3_v)}^2 \le \delta |||W_k \partial_v^\beta h|||_{\Phi_{\gamma_p}}^2 + C(p, k, \delta) \|W_k \partial_v^{\beta'} h\|_{L^2_{\gamma_p/2}(\R^3_v)}^2.
\end{equation}
In particular, for $k = 10 - |\beta|$ ($1 \le |\beta| \le 7$), the last term obeys
$\|W_{10 - |\beta|} \partial_v^{\beta'} h\|_{L^2_{\gamma_p/2}}^2 \le C'(p, \delta)\, |||W_{10 - |\beta'|} \partial_v^{\beta'} h|||_{\Phi_{\gamma_p}}^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Proof of~(1).}
Split $\int_{\R^3} \vbr{v}^{2 k + \gamma_p} |u(v)|^2\dd v$ at $|v| \le R_0$ versus $|v| > R_0$ ($R_0 \ge 1$). On $|v| > R_0$, $\vbr{v}^{2 k + \gamma_p} = \vbr{v}^{-2 s_p} \vbr{v}^{2(k + s_p + \gamma_p/2)} \le \vbr{R_0}^{-2 s_p} \vbr{v}^{2(k + s_p + \gamma_p/2)}$. On $|v| \le R_0$, $\vbr{v}^{2 k + \gamma_p} = \vbr{v}^{2(k - s_p)} \vbr{v}^{2(s_p + \gamma_p/2)} \le \vbr{R_0}^{2 k} \vbr{v}^{2(s_p + \gamma_p/2)}$ (since $k \ge 0$ and $s_p > 0$). Choosing $R_0 \ge 1$ so that $C_p' \vbr{R_0}^{-2 s_p} \le \delta$ (possible since $s_p = \frac{1}{p} \ge \frac{1}{2} > 0$) and applying~\eqref{eq:sec6-amuxy-equiv} yields~\eqref{eq:soft-interp-beta0}.

\medskip
\noindent\emph{Proof of~(2).}
Set $w := W_{k + \gamma_p/2} \partial_v^\beta h$, so $\|w\|_{L^2(\R^3_v)} = \|W_k \partial_v^\beta h\|_{L^2_{\gamma_p/2}(\R^3_v)}$ and $\|w\|_{H^{s_p}(\R^3_v)} = \|W_k \partial_v^\beta h\|_{H^{s_p}_{\gamma_p/2}(\R^3_v)}$. By Young's inequality with conjugate exponents $1 + s_p$ and $(1 + s_p)/s_p$, for every $\eta > 0$ and $\xi \in \R^3$, $1 = \vbr{\xi}^{\frac{2 s_p}{1 + s_p}} \vbr{\xi}^{-\frac{2 s_p}{1 + s_p}} \le \eta \vbr{\xi}^{2 s_p} + C(\eta, s_p) \vbr{\xi}^{-2}$. Plancherel gives $\|w\|_{L^2}^2 \le \eta \|w\|_{H^{s_p}}^2 + C(\eta, s_p) \|w\|_{H^{-1}}^2$. Writing $w = \partial_{v_i}(W_{k + \gamma_p/2} \partial_v^{\beta'} h) - (\partial_{v_i} W_{k + \gamma_p/2})\partial_v^{\beta'} h$ and using $|\partial_{v_i} W_{k + \gamma_p/2}| \le |k + \frac{\gamma_p}{2}| W_{k + \gamma_p/2}$ gives $\|w\|_{H^{-1}(\R^3_v)} \le (1 + |k + \frac{\gamma_p}{2}|) \|W_k \partial_v^{\beta'} h\|_{L^2_{\gamma_p/2}(\R^3_v)}$. Taking $\eta := \delta / C_p'$ and applying~\eqref{eq:sec6-amuxy-equiv} proves~\eqref{eq:soft-interp-beta1}. When $k = 10 - |\beta|$ and $|\beta'| = |\beta| - 1$, we have $(10 - |\beta|) + \frac{\gamma_p}{2} = (10 - |\beta'|) + s_p + \frac{\gamma_p}{2} - (1 + s_p) < (10 - |\beta'|) + s_p + \frac{\gamma_p}{2}$, so $\|W_{10 - |\beta|} \partial_v^{\beta'} h\|_{L^2_{\gamma_p/2}}^2 \le \|W_{10 - |\beta'|} \partial_v^{\beta'} h\|_{L^2_{s_p + \gamma_p/2}}^2 \le C_p' |||W_{10 - |\beta'|} \partial_v^{\beta'} h|||_{\Phi_{\gamma_p}}^2$.

\end{proof}

\section{Uniform-in-\texorpdfstring{$\Kn$}{Kn} local nonnegative existence and local-Maxwellian bounds}\label{app:local-max}

This appendix supplies the uniform-in-$\Kn$ local nonnegative $\Hhat^7_{10}(\R^6)$ existence lemma (Lemma~\ref{lem:local-H7-nonneg}) and the local-Maxwellian initial-data bounds (Lemma~\ref{lem:local-maxwellian-data}) invoked in Section~\ref{sec:nsf}.

\begin{lemma}[Uniform-in-$\Kn$ local nonnegative $\Hhat^7_{10}(\R^6)$ existence]\label{lem:local-H7-nonneg}
Fix $p \in (1, 2]$. For any target tolerance $\epsilon_{\max} > 0$, there exist constants $\epsilon_0 \in (0, \epsilon_{\max}]$, $\tau_0 \in (0, 1]$, and $\eta_0 \in (0, \epsilon_0]$, depending only on $(p, \epsilon_{\max})$ and completely independent of $\Kn \in (0, 1]$, such that for every $\Kn \in (0, 1]$ and every $g_{\mathrm{in}} \in \Hhat^7_{10}(\R^6)$ satisfying $\|g_{\mathrm{in}}\|_{\Hhat^7_{10}(\R^6)} \le \eta_0$ and $F_{\mathrm{in}} := M + \Kn M^{1/2} g_{\mathrm{in}} \ge 0$, the time-rescaled Cauchy problem
\begin{equation}\label{eq:tau-rescaled-boltz}
\partial_\tau \check g + \Kn\, v \cdot \nabla_x \check g + L_p \check g = \Kn\, \Gamma_p(\check g, \check g) \quad \text{on } [0, \tau_0] \times \R^6, \qquad \check g\big|_{\tau = 0} = g_{\mathrm{in}},
\end{equation}
admits a solution $\check g \in C([0, \tau_0]; \Hhat^7_{10}(\R^6)) \cap L^2([0, \tau_0]; \Bhat^7_{10}(\R^6))$ satisfying
\begin{equation}\label{eq:local-H7-ball}
\|\check g\|_{L^\infty([0, \tau_0];\, \Hhat^7_{10}(\R^6))}^2 + \int_0^{\tau_0} \|\check g(\tau)\|_{\Bhat^7_{10}(\R^6)}^2 \dd\tau \le \epsilon_0^2
\end{equation}
and pointwise nonnegativity $\check F(\tau, x, v) := M(v) + \Kn M(v)^{1/2} \check g(\tau, x, v) \ge 0$ everywhere on $[0, \tau_0] \times \R^6$.
\end{lemma}

\begin{proof}
Write $H := \Hhat^7_{10}(\R^6)$ and $B := \Bhat^7_{10}(\R^6)$. Fix a small hierarchical parameter $b \in (0, \frac{1}{2})$ (chosen below independently of $\Kn \in (0, 1]$), set $\lambda_j := b^j$ ($j = 0, \dots, 7$), and equip $H$ with the equivalent inner product
\[
\langle u, w \rangle_{\widetilde H} := \sum_{j = 0}^7 \lambda_j \sum_{\substack{|\alpha| + |\beta| \le 7 \\ |\beta| = j}} \langle W_{10 - j} \partial_x^\alpha \partial_v^\beta u,\, W_{10 - j} \partial_x^\alpha \partial_v^\beta w \rangle_{L^2(\R^6)},
\]
so that $\lambda_7 \|u\|_H^2 \le \|u\|_{\widetilde H}^2 \le \|u\|_H^2$.

\medskip
\noindent\emph{Step A: Linearized a priori estimate and Riesz-test regularity.}
Given $f \in L^\infty([0, \tau_0]; H) \cap L^2([0, \tau_0]; B)$ with $\|f\|_{L^\infty_\tau H}^2 + \|f\|_{L^2_\tau B}^2 \le \epsilon_0^2$, consider
\begin{equation}\label{eq:lem-lin-prob}
\partial_\tau h + \Kn\, v \cdot \nabla_x h + L_{1, p} h = \Kn\, \Gamma_p(f, h) - L_{2, p} f, \qquad h\big|_{\tau = 0} = g_{\mathrm{in}}.
\end{equation}
Pairing~\eqref{eq:lem-lin-prob} with $h$ in $\widetilde H$ and bounding the four terms as in Step~1 of Proposition~\ref{prop:nsf-regularity} (using $\Kn \le 1$, $W_{10 - j} \le W_{10 - (j - 1)}$ for the transport commutator, \cite[Proposition~4.8, Eq.~(4.10)]{AMUXY2012Soft} + \eqref{eq:Hhat-L1-dual} + small $b \in (0, \frac{1}{2})$ for $\langle L_{1, p} h, h\rangle_{\widetilde H} \ge c_0\lambda_7\|h\|_B^2 - C\|h\|_{\widetilde H}^2$, \eqref{eq:Hhat-trilinear} with $\|f\|_H \le \epsilon_0$ for $\Kn\langle\Gamma_p(f, h), h\rangle_{\widetilde H}$, and Lemma~\ref{lem:L2p-second-order} with $m = 0$ for $\langle L_{2, p} f, h\rangle_{\widetilde H}$) yields, for $C\epsilon_0 \le \frac{c_0 \lambda_7}{4}$, the $\Kn$-independent inequality
\begin{equation}\label{eq:lem-lin-apriori}
\frac{\dd}{\dd\tau}\|h\|_{\widetilde H}^2 + c_1 \|h\|_B^2 \le C_1\big(1 + \|f\|_B^2\big)\|h\|_{\widetilde H}^2 + C_1\|f\|_H^2.
\end{equation}

Given any $\psi \in \mathcal{S}(\R^6)$, Lax--Milgram on $\widetilde H$ yields a unique $\varphi \in \widetilde H$ obeying $\langle \varphi, w \rangle_{\widetilde H} = \langle \psi, w \rangle_{L^2(\R^6)}$ for all $w \in \widetilde H$. We verify directly that $\nabla_{x, v}\varphi \in \widetilde H$ (hence $\varphi \in \widetilde H \cap B$) and $W_1 \varphi, W_1 \nabla_x \varphi \in \widetilde H$:
\begin{itemize}[leftmargin=2em]
\item \emph{First derivatives ($\nabla_{x, v}\varphi \in \widetilde H$):} Let $D_h^{e_i} u(z) := h^{-1}(u(z + h e_i) - u(z))$ ($|h| \in (0, 1]$). Because $W_{10 - j}(v)$ is independent of $x$, testing with $w = -D_{-h}^{x_i} D_h^{x_i}\varphi \in \widetilde H$ immediately gives $\|D_h^{x_i}\varphi\|_{\widetilde H}^2 = \langle D_h^{x_i}\psi, D_h^{x_i}\varphi \rangle_{L^2}$, hence $\|\partial_{x_i}\varphi\|_{\widetilde H} \le \|\partial_{x_i}\psi\|_{L^2}$ and $\langle \partial_{x_i}\varphi, w \rangle_{\widetilde H} = \langle \partial_{x_i}\psi, w \rangle_{L^2}$ for all $w \in \widetilde H$. For $v_i$, testing with $w = -D_{-h}^{v_i} D_h^{v_i}\varphi \in \widetilde H$ and using $W_{10 - j}(v \pm h e_i) \asymp W_{10 - j}(v)$ and $|D_h^{v_i} W_{10 - j}^2(v)| \le C W_{10 - j}(v) W_{10 - j}(v + h e_i)$ uniformly for $|h| \le 1$ absorbs the commutator by Young's inequality and yields $\|\partial_{v_i}\varphi\|_{\widetilde H} \lesssim \|\varphi\|_{\widetilde H} + \|\partial_{v_i}\psi\|_{L^2}$. Since $s_p < 1$ and $a_p \le 0$, \eqref{eq:sec6-amuxy-equiv} gives $\|\varphi\|_B \lesssim \|\varphi\|_{\widetilde H} + \|\nabla_v \varphi\|_{\widetilde H} < \infty$.
\item \emph{One velocity weight ($W_1 \varphi, W_1 \nabla_x \varphi \in \widetilde H$):} Let $u \in \widetilde H$ satisfy $\langle u, w \rangle_{\widetilde H} = \langle F, w \rangle_{L^2}$ for all $w \in \widetilde H$ with $W_1 F \in L^2(\R^6)$, and set $m_r(v) := \zeta(v/r)\vbr{v} \in C^\infty_c(\R^3_v)$ ($r \ge 1$), which obeys $|\partial_v^\tau m_r| \lesssim 1$ uniformly in $r \ge 1$ for every $|\tau| \ge 1$. Testing with $w = m_r^2 u \in \widetilde H$ and expanding $\partial_v^\beta(m_r^2 \partial_x^\alpha u)$ by Leibniz's rule (using $W_{10 - j} \le W_{10 - |\sigma_3|}$ on every lower-order term $\partial_v^{\sigma_3} u$, $|\sigma_3| < j$), single-commutator terms absorb into $\frac{1}{4}\sum \lambda_j \|W_{10 - j} m_r \partial_x^\alpha\partial_v^\beta u\|_{L^2}^2 + C\|u\|_{\widetilde H}^2$ and double-commutator terms are bounded by $C\|u\|_{\widetilde H}^2$, yielding $\sum \lambda_j \|W_{10 - j} m_r \partial_x^\alpha\partial_v^\beta u\|_{L^2}^2 \lesssim \|u\|_{\widetilde H}^2 + \|W_1 F\|_{L^2}^2$ uniformly in $r \ge 1$. Sending $r \to \infty$ by Fatou's lemma (and commuting $W_1$ back past $\partial_v^\beta$) gives $W_1 u \in \widetilde H$. Applying this to $u = \varphi$ ($F = \psi$) and $u = \partial_{x_i}\varphi$ ($F = \partial_{x_i}\psi$) yields $W_1 \varphi, W_1 \nabla_x \varphi \in \widetilde H$.
\end{itemize}

\medskip
\noindent\emph{Step B: Galerkin existence for~\eqref{eq:lem-lin-prob}.}
Choose a countable $\widetilde H$-orthonormal basis $\{e_m\}_{m \ge 1} \subset \mathcal{S}(\R^6)$ whose finite linear span is dense in $\mathcal{S}(\R^6)$ (e.g.\ Gram--Schmidt orthonormalization in $\widetilde H$ of the 6D Hermite functions). On $V_K := \operatorname{span}\{e_1, \dots, e_K\}$, the finite-dimensional linear ODE system
\begin{align*}
\langle \partial_\tau h_K + \Kn\, v \cdot \nabla_x h_K + L_{1, p} h_K,\, e_m \rangle_{\widetilde H}
&= \langle \Kn\, \Gamma_p(f, h_K) - L_{2, p} f,\, e_m \rangle_{\widetilde H} \qquad (1 \le m \le K), \\
h_K(0) &= \Pi_K^{\widetilde H} g_{\mathrm{in}},
\end{align*}
has $L^2([0, \tau_0])$ coefficients and admits a unique absolutely continuous solution $h_K : [0, \tau_0] \to V_K$. Testing against $h_K(\tau) \in V_K$ yields~\eqref{eq:lem-lin-apriori}, and Gr\"onwall's inequality gives, uniformly in $K \ge 1$,
\[
\|h_K\|_{L^\infty([0, \tau_0];\, \widetilde H)}^2 + c_1 \int_0^{\tau_0} \|h_K(\tau)\|_B^2 \dd\tau \le 2 e^{C_1(\tau_0 + \epsilon_0^2)}\Big(\|g_{\mathrm{in}}\|_{\widetilde H}^2 + C_1 \tau_0 \epsilon_0^2\Big).
\]
Extracting a weak-$\star$ limit in $L^\infty([0, \tau_0]; H)$ and a weak limit in the Hilbert space $L^2([0, \tau_0]; H \cap B)$ produces $h \in L^\infty([0, \tau_0]; H) \cap L^2([0, \tau_0]; B)$ obeying
\begin{equation}\label{eq:lem-lin-bound}
\|h\|_{L^\infty([0, \tau_0];\, H)}^2 + \int_0^{\tau_0} \|h(\tau)\|_B^2 \dd\tau \le C_* e^{C_*(\tau_0 + \epsilon_0^2)}\Big(\|g_{\mathrm{in}}\|_H^2 + \tau_0 \epsilon_0^2\Big)
\end{equation}
with $C_* \ge 1$ depending only on $p$ (independent of $\Kn \in (0, 1]$). For any $\psi \in \mathcal{S}(\R^6)$ and $\eta \in C^\infty([0, \tau_0])$ with $\eta(\tau_0) = 0$, let $\varphi \in \widetilde H \cap B$ be the Step~A Lax--Milgram solution for $\psi$ (with $\nabla_{x, v}\varphi, W_1 \varphi, W_1 \nabla_x \varphi \in \widetilde H$). Truncating $\varphi$ by $\zeta(x/R_x)\zeta(v/R_v)$, mollifying in $\R^6$ (since $\varphi \in H^8(\R^6)$), and approximating in $\mathcal{S}(\R^6)$ by elements of $\bigcup_K V_K$ yields $\varphi_r \in \bigcup_K V_K$ with $\varphi_r \to \varphi$ in $\widetilde H \cap B$ and $W_1 \nabla_x \varphi_r \to W_1 \nabla_x \varphi$ in $\widetilde H$. Define the integrated-by-parts transport bilinear form
\begin{align*}
\mathcal{T}_{\widetilde H}(w, \phi) &:= \sum_{j = 0}^7 \lambda_j \sum_{\substack{|\alpha| + |\beta| \le 7 \\ |\beta| = j}} \Bigg(-\langle W_{10 - j}\partial_x^\alpha\partial_v^\beta w,\, W_{10 - j} v \cdot \nabla_x \partial_x^\alpha\partial_v^\beta \phi \rangle_{L^2} \\
&\qquad\qquad\qquad\qquad\quad + \sum_{i : \beta_i \ge 1} \beta_i \langle W_{10 - j}\partial_x^{\alpha + e_i}\partial_v^{\beta - e_i} w,\, W_{10 - j}\partial_x^\alpha\partial_v^\beta \phi \rangle_{L^2}\Bigg),
\end{align*}
which obeys $|\mathcal{T}_{\widetilde H}(w, \phi)| \lesssim \|w\|_{\widetilde H}(\|\phi\|_{\widetilde H} + \|W_1\nabla_x\phi\|_{\widetilde H})$ (since $|v| \le W_1(v)$ and $W_{10 - j} \le W_{10 - (j - 1)}$) and satisfies $\langle v \cdot \nabla_x w, \phi \rangle_{\widetilde H} = \mathcal{T}_{\widetilde H}(w, \phi)$ identically for every $w \in \mathcal{S}(\R^6)$ (in particular for $w = h_K(\tau) \in V_K$ and $w \in C^\infty_c(\R^6)$). Testing the Galerkin ODE against $\eta(\tau)\varphi_r$, integrating by parts in $\tau$ and rewriting $\langle v \cdot \nabla_x h_K, \varphi_r \rangle_{\widetilde H} = \mathcal{T}_{\widetilde H}(h_K, \varphi_r)$, sending $K \to \infty$ (where by~\eqref{eq:Hhat-trilinear} and~\eqref{eq:Hhat-L1-dual} of Proposition~\ref{prop:dilation-modulation}, $w \mapsto \int_0^{\tau_0}\eta \langle \Gamma_p(f, w), \varphi_r \rangle_{\widetilde H}\dd\tau$ and $w \mapsto \int_0^{\tau_0}\eta \langle L_{1, p} w, \varphi_r \rangle_{\widetilde H}\dd\tau$ are bounded on $L^2([0, \tau_0]; H \cap B)$ with norm $\lesssim (1 + \|f\|_{L^\infty_\tau H} + \|f\|_{L^2_\tau B})\|\eta\|_{L^\infty}\|\varphi_r\|_B$, so $h_K \rightharpoonup h$ passes directly), and then sending $r \to \infty$ yields $\mathcal{T}_{\widetilde H}(h, \varphi)$ and the $\widetilde H$-pairings against $\varphi$. Finally, for every $w \in C^\infty_c(\R^6)$, $v \cdot \nabla_x w \in C^\infty_c(\R^6) \subset \widetilde H$, so Lax--Milgram gives $\mathcal{T}_{\widetilde H}(w, \varphi) = \langle v \cdot \nabla_x w, \varphi \rangle_{\widetilde H} = \langle v \cdot \nabla_x w, \psi \rangle_{L^2} = -\langle w, v \cdot \nabla_x \psi \rangle_{L^2}$. Likewise, for $f, h \in C^\infty_c(B_{R_x} \times B_{R_v})$, all three collision terms $w \in \{\Gamma_p(f, h), L_{1, p} h, L_{2, p} f\}$ vanish for $|x| > R_x$ and lie in $\widetilde H$: for $L_{2, p} f$ this follows directly from Lemma~\ref{lem:L2p-second-order} ($k = 10 - |\beta|$, $m = 0$) by $L^2_v$ duality; for $\Gamma_p(f, h)$, energy conservation $|v|^2 \le |v'|^2 + |v'_*|^2 \le 2 R_v^2$ forces $\supp_v \Gamma_p(f, h) \subset B_{\sqrt{2} R_v}$, where Leibniz's rule and Lemma~\ref{lem:Qnc-bilinear}(ii) bound every $\partial_x^\alpha\partial_v^\beta \Gamma_p(f, h)$ in $L^\infty(B_{R_x} \times B_{\sqrt{2} R_v})$; and for $L_{1, p} h = -M^{-1/2}\Qncsym(M, M^{1/2} h)$, the same bound controls $|v| \le 2 R_v$, while on $|v| > 2 R_v$ the loss term vanishes and in the gain term $|v'| \le R_v$ forces $|v - v_*| \ge \frac{1}{2}|v| > R_v$, $\theta \ge |v|/|v - v_*|$ (angular integral $\lesssim |v|^{\gamma_p} \le R_v^{\gamma_p}$ since $\gamma_p + 2 s_p \le 0$), and $|v'_*|^2 \ge |v|^2 + |v_*|^2 - R_v^2$, giving $|\partial_x^\alpha\partial_v^\beta L_{1, p} h| \lesssim \vbr{v}^{|\beta|} e^{-\frac{1}{4}|v|^2}\mathbf{1}_{|x| \le R_x} \in L^2_{10}(\R^6)$. Hence Lax--Milgram applies directly to give $\langle \Gamma_p(f, h), \varphi \rangle_{\widetilde H} = \langle \Gamma_p(f, h), \psi \rangle_{L^2}$, $\langle L_{1, p} h, \varphi \rangle_{\widetilde H} = \langle L_{1, p} h, \psi \rangle_{L^2}$, and $\langle L_{2, p} f, \varphi \rangle_{\widetilde H} = \langle L_{2, p} f, \psi \rangle_{L^2}$, and all four identities extend to $H \cap B$ by $C^\infty_c$ density in Lemma~\ref{lem:V0-energy}(2), Proposition~\ref{prop:dilation-modulation}, \cite[Theorem~1.2 and Proposition~2.1]{AMUXY2012Soft}, and Lemma~\ref{lem:L2p-second-order}, yielding the distributional weak formulation of~\eqref{eq:lem-lin-prob} with $h(0) = g_{\mathrm{in}}$.

\medskip
\noindent\emph{Step C: Uniform iteration, contraction, nonnegativity, and time continuity.}
Initialize $\check g^0 \equiv 0$ ($\check F^0 \equiv M > 0$) and inductively define $\check g^{n + 1}$ ($n \ge 0$) as the Step~B solution of~\eqref{eq:lem-lin-prob} with $f = \check g^n$:
\begin{equation}\label{eq:lem-iter-pde}
\partial_\tau \check g^{n + 1} + \Kn\, v \cdot \nabla_x \check g^{n + 1} + L_{1, p} \check g^{n + 1} = \Kn\, \Gamma_p(\check g^n, \check g^{n + 1}) - L_{2, p} \check g^n, \qquad \check g^{n + 1}\big|_{\tau = 0} = g_{\mathrm{in}}.
\end{equation}
Shrink $\epsilon_0 \in (0, \epsilon_{\max}]$ and $\tau_0 \in (0, 1]$ so that $C\epsilon_0 \le \frac{c_0 \lambda_7}{4}$, $C_* e^{C_*(\tau_0 + \epsilon_0^2)}\tau_0 \le \frac{1}{2}$, and the contraction requirement below holds; set $\eta_0 := \epsilon_0 / \sqrt{2 C_* e^{C_*(\tau_0 + \epsilon_0^2)}}$. Whenever $\|g_{\mathrm{in}}\|_H \le \eta_0$, induction via~\eqref{eq:lem-lin-bound} gives
\[
\|\check g^n\|_{L^\infty([0, \tau_0];\, H)}^2 + \int_0^{\tau_0} \|\check g^n(\tau)\|_B^2 \dd\tau \le \epsilon_0^2 \qquad \forall\, n \ge 0.
\]

For contraction, set $w^n := \check g^n - \check g^{n - 1}$ ($n \ge 1$). Then $w^{n + 1}|_{\tau = 0} = 0$ and
\[
\partial_\tau w^{n + 1} + \Kn\, v \cdot \nabla_x w^{n + 1} + L_{1, p} w^{n + 1} = \Kn\, \Gamma_p(\check g^n, w^{n + 1}) + \Kn\, \Gamma_p(w^n, \check g^n) - L_{2, p} w^n.
\]
Because $s_p < 1$ and $a_p = s_p + \frac{\gamma_p}{2} \le 0$ (so $W_{a_p} = \vbr{v}^{a_p}$ and $\nabla_v W_{a_p}$ are bounded), the upper bound in~\eqref{eq:sec6-amuxy-equiv} gives $|||u|||_{\Phi_{\gamma_p}} \lesssim \|u\|_{H^{s_p}_{a_p}} = \|W_{a_p} u\|_{H^{s_p}(\R^3_v)} \le \|W_{a_p} u\|_{H^1(\R^3_v)} \lesssim_p \|u\|_{H^1(\R^3_v)}$, so by $H^2(\R^3_x) \hookrightarrow L^\infty(\R^3_x)$,
\[
\sup_{x \in \R^3}\Big(\|\check g^n(\tau, x, \cdot)\|_{L^2_v} + |||\check g^n(\tau, x, \cdot)|||_{\Phi_{\gamma_p}}\Big) \lesssim \|\check g^n(\tau)\|_{H^3(\R^6)} \le \|\check g^n(\tau)\|_H \le \epsilon_0.
\]
Consequently, \cite[Theorem~1.2 and Proposition~2.1]{AMUXY2012Soft} and Lemma~\ref{lem:L2p-second-order} show that the right-hand side minus $L_{1, p} w^{n + 1}$ lies in $L^2([0, \tau_0]; \Vzero(\R^6)^*)$, so Lemma~\ref{lem:V0-energy}(3) justifies pairing with $w^{n + 1}$ in $L^2(\R^6)$. Using $\langle L_{1, p} w^{n + 1}, w^{n + 1} \rangle \ge \eta_{\mathrm{coer}} \|w^{n + 1}\|_{B^0_0}^2 - C \|w^{n + 1}\|_{L^2}^2$ (\cite[Eq.~(4.9)]{AMUXY2012Soft}, since $\gamma_p < 0$), $|\langle L_{2, p} w^n, w^{n + 1} \rangle| \le C\|w^n\|_{L^2}\|w^{n + 1}\|_{L^2}$ (Lemma~\ref{lem:L2p-second-order}), and~\cite[Theorem~1.2]{AMUXY2012Soft} (with $s_p + \frac{\gamma_p}{2} \le 0$), we obtain
$\Kn|\langle \Gamma_p(\check g^n, w^{n + 1}), w^{n + 1} \rangle_{L^2}| \le C \epsilon_0 (\|w^{n + 1}\|_{B^0_0} + \|w^{n + 1}\|_{L^2}) \|w^{n + 1}\|_{B^0_0}$ and
$\Kn|\langle \Gamma_p(w^n, \check g^n), w^{n + 1} \rangle_{L^2}| \le C \epsilon_0 (\|w^n\|_{L^2} + \|w^n\|_{B^0_0}) \|w^{n + 1}\|_{B^0_0}$.
Absorbing $C\epsilon_0 \le \frac{\eta_{\mathrm{coer}}}{4}$ and applying Young's inequality gives
\[
\frac{\dd}{\dd\tau}\|w^{n + 1}\|_{L^2}^2 + \eta_{\mathrm{coer}} \|w^{n + 1}\|_{B^0_0}^2 \le C_2 \|w^{n + 1}\|_{L^2}^2 + C_2 \|w^n\|_{L^2}^2 + C_2 \epsilon_0^2 \|w^n\|_{B^0_0}^2.
\]
Integrating on $[0, \tau_0]$ with $w^{n + 1}(0) = 0$ via Gr\"onwall and choosing $\epsilon_0, \tau_0$ small enough that $C_2' e^{C_2 \tau_0}(\tau_0 + \epsilon_0^2) \le \frac{1}{4}$ gives the contraction $\|w^{n + 1}\|_{L^\infty_\tau L^2}^2 + \eta_{\mathrm{coer}} \|w^{n + 1}\|_{L^2_\tau B^0_0}^2 \le \frac{1}{4}(\|w^n\|_{L^\infty_\tau L^2}^2 + \eta_{\mathrm{coer}} \|w^n\|_{L^2_\tau B^0_0}^2)$,
so the iterates $\{\check g^n\}$ converge strongly in $C([0, \tau_0]; L^2(\R^6)) \cap L^2([0, \tau_0]; B^0_0(\R^6))$ (and weakly-$\star$ in $L^\infty([0, \tau_0]; H)$, weakly in $L^2([0, \tau_0]; B)$) to a limit $\check g \in L^\infty([0, \tau_0]; H) \cap L^2([0, \tau_0]; B)$ obeying~\eqref{eq:local-H7-ball}. Passing to the limit $n \to \infty$ in~\eqref{eq:lem-iter-pde} against any $\psi \in \mathcal{S}(\R^6)$ (via~\cite[Theorem~1.2]{AMUXY2012Soft} and strong $L^\infty_\tau L^2 \cap L^2_\tau B^0_0$ convergence) shows that $\check g$ solves~\eqref{eq:tau-rescaled-boltz} with $\check g(0) = g_{\mathrm{in}}$.

To establish nonnegativity $\check F \ge 0$, note that~\eqref{eq:lem-iter-pde} is algebraically equivalent to $\partial_\tau \check F^{n + 1} + \Kn v \cdot \nabla_x \check F^{n + 1} = \Qncsym(\check F^n, \check F^{n + 1})$ with $\check F^n := M + \Kn M^{1/2} \check g^n$, $\check F^0 \equiv M > 0$, and $\check F^{n + 1}|_{\tau = 0} = F_{\mathrm{in}} \ge 0$. Rescaling $\tilde x := x/\Kn$ at fixed $\Kn \in (0, 1]$ and setting $\tilde F^n(\tau, \tilde x, v) := \check F^n(\tau, \Kn \tilde x, v)$ yields the unscaled half-angle linear Cauchy problem $\partial_\tau \tilde F^{n + 1} + v \cdot \nabla_{\tilde x} \tilde F^{n + 1} = \Qncsym(\tilde F^n, \tilde F^{n + 1})$ of~\cite[Eq.~(5.2)]{AMUXY2011Qual} with $\tilde F^0 \equiv M > 0$ and $\tilde F^{n + 1}|_{\tau = 0} = F_{\mathrm{in}}(\Kn \tilde x, v) \ge 0$. Taking the scale-invariant $L^\infty_x$ supremum before rescaling, Sobolev embedding $H^2(\R^3_x) \hookrightarrow L^\infty(\R^3_x)$ gives $\sup_{\tilde x \in \R^3} \|\partial_v^\beta \check g^n(\tau, \Kn \tilde x, \cdot)\|_{L^2_v} = \sup_{x \in \R^3} \|\partial_v^\beta \check g^n(\tau, x, \cdot)\|_{L^2_v} \lesssim \|\check g^n(\tau)\|_{H^6(\R^6)} \le \|\check g^n(\tau)\|_H \le \epsilon_0$ for every $|\beta| \le 4$. Hence $e^{\frac{1}{8}\vbr{v}^2}\tilde F^n \in L^\infty([0, \tau_0] \times \R^3_{\tilde x}; H^4(\R^3_v))$ for all $n \ge 0$. Moreover, applying the same Lemma~\ref{lem:V0-energy}(3) argument used below for $\check g$ to the linear equation~\eqref{eq:lem-iter-pde} gives $\check g^{n + 1} \in C([0, \tau_0]; \Hhat^7_{10}(\R^6))$ for every $n \ge 0$, so $\tilde F^{n + 1}$ has a well-defined continuous trace at $\tau = 0$ and its negative part obeys $0 \le \tilde F^{n + 1}_- \le \Kn M^{1/2}|\check g^{n + 1}(\cdot, \Kn\cdot, \cdot)| \in C([0, \tau_0]; L^2(\R^6))$. Because~\eqref{eq:sec6-param-range} gives $\max\{-3, -\frac{3}{2} - 2 s_p\} < \gamma_p < 2 - 2 s_p$ for every $p \in (1, 2]$, the nonnegativity induction of~\cite[Proposition~5.1]{AMUXY2011Qual} applies directly: given any $n \ge 0$ with $\tilde F^n \ge 0$ on $[0, \tau_0]$ and $\tilde F^{n + 1}|_{\tau = 0} \ge 0$, setting $g^n := e^{(\rho - \kappa\tau)\vbr{v}^2}\tilde F^n$ ($\rho = \frac{1}{8}$, $\kappa := \frac{\rho}{2\tau_0}$, so $\rho - \kappa\tau \in [\frac{\rho}{2}, \rho]$ on $[0, \tau_0]$), $\phi(\tilde x, v) := (1 + |\tilde x|^2 + |v|^2)^{\alpha/2}$ ($\alpha > \frac{3}{2}$), and testing $\partial_\tau g^{n + 1} + v\cdot\nabla_{\tilde x} g^{n + 1} + \kappa\vbr{v}^2 g^{n + 1} = \Gamma_\tau(g^n, g^{n + 1})$ against $g^{n + 1}_- \phi^{-2}$ ($s_- := \min(s, 0)$) yields a nonpositive gain term $A_2 \le 0$ (using only $\tilde F^n \ge 0$) and a remainder $A_1 \lesssim \|g^n\|_{L^\infty_{\tau,\tilde x} H^{2 s_p}_v} \|g^{n + 1}_- \phi^{-1}\|_{L^2}^2$ (since $a_p \le 0$). Gr\"onwall on $\frac{1}{2}\|g^{n + 1}_- \phi^{-1}\|_{L^2}^2$ with $g^{n + 1}_-|_{\tau = 0} = 0$ gives $\tilde F^{n + 1} \ge 0$; starting from the strictly positive base iterate $\tilde F^0 \equiv M > 0$, induction yields $\tilde F^n \ge 0$ for all $n \ge 0$ and hence $\check F \ge 0$ a.e.\ on $[0, \tau_0] \times \R^6$. Finally, applying Lemma~\ref{lem:V0-energy}(3) to each $W_{10 - |\beta|}\partial_x^\alpha\partial_v^\beta \check g$ ($|\alpha| + |\beta| \le 7$, via~\eqref{eq:Hhat-trilinear}, \eqref{eq:Hhat-L1-dual}, and Lemma~\ref{lem:L2p-second-order}) yields $\check g \in C([0, \tau_0]; \Hhat^7_{10}(\R^6)) \hookrightarrow C([0, \tau_0]; C^3_b(\R^6))$, so $\check F \ge 0$ everywhere on $[0, \tau_0] \times \R^6$.
\end{proof}

\begin{lemma}[Uniform local-Maxwellian initial data bounds]\label{lem:local-maxwellian-data}
Fix $p \in (1, 2]$. There exist constants $\delta_{\mathrm{M}} > 0$ and $C_0 = C_0(p) < \infty$, independent of $\Kn \in (0, 1)$, such that for every $U_0 = (\rho_0, u_0, \vartheta_0) \in H^8(\R^3; \R \times \R^3 \times \R)$ with $\|U_0\|_{H^8(\R^3)} \le \delta_1 \le \delta_{\mathrm{M}}$, the local-Maxwellian initial density $F^{\Kn}_{\mathrm{in}} := M[1 + \Kn \rho_0,\, \Kn u_0,\, 1 + \Kn \vartheta_0]$ is strictly positive everywhere on $\R^6$, and $g_{\Kn, 0} := (F^{\Kn}_{\mathrm{in}} - M)/(\Kn M^{1/2})$ admits the expansion $g_{\Kn, 0}(x, v) = (\rho_0(x) + u_0(x)\cdot v + \vartheta_0(x)\frac{|v|^2 - 3}{2}) M(v)^{1/2} + \Kn\, r_{\Kn, 0}(x, v)$ satisfying
\begin{equation}\label{eq:init-max-bound}
\|g_{\Kn, 0}\|_{H^8(\R^3_x; L^2(\R^3_v))} + \|g_{\Kn, 0}\|_{\Hhat^7_{10}(\R^6)} \le C_0 \delta_1, \qquad
\|r_{\Kn, 0}\|_{H^8(\R^3_x; L^2(\R^3_v))} + \|r_{\Kn, 0}\|_{\Hhat^7_{10}(\R^6)} \le C_0 \delta_1^2
\end{equation}
uniformly for all $\Kn \in (0, 1)$.
\end{lemma}

\begin{proof}
For $U_0 := (\rho_0, u_0, \vartheta_0) \in H^8(\R^3)$ with $\|U_0\|_{H^8(\R^3)} \le \delta_1$, Sobolev embedding $H^8(\R^3) \hookrightarrow L^\infty(\R^3)$ gives $\|U_0\|_{L^\infty(\R^3)} \le \frac{1}{4}$ for $\delta_1$ sufficiently small, so $F^{\Kn}_{\mathrm{in}} > 0$ everywhere for every $\Kn \in (0, 1)$. Setting $\mathcal{M}(U, v) := M[1 + \rho, u, 1 + \vartheta](v)$, the first- and second-order Taylor integral identities at $U = 0$ give $g_{\Kn, 0}(x, v) = \int_0^1 (D_U \mathcal{M})(s\Kn U_0(x), v)\cdot U_0(x)\, M(v)^{-1/2}\dd s$ and the stated expansion with $r_{\Kn, 0}(x, v) := \int_0^1 (1 - s)(D_U^2 \mathcal{M})(s\Kn U_0(x), v)[U_0(x), U_0(x)] M(v)^{-1/2}\dd s$, since $(D_U \mathcal{M})(0, v)\cdot U_0 = (\rho_0 + u_0\cdot v + \vartheta_0\frac{|v|^2 - 3}{2}) M(v)$. Since $\frac{1}{2(1 + s\Kn\vartheta_0)} - \frac{1}{4} \ge \frac{3}{20} > 0$, completing the square gives $\sup_{|U| \le 1/4} |D_U^\gamma \partial_v^\beta (\mathcal{M}(U, v) M(v)^{-1/2})| \le C_{\gamma, \beta} e^{-|v|^2/10}$ for all $|\gamma| + |\beta| \le 10$ (which absorbs $W_{10}(v) = \vbr{v}^{10}$). Standard Moser composition bounds in the Banach algebra $H^8(\R^3)$ therefore yield~\eqref{eq:init-max-bound} uniformly in $\Kn \in (0, 1)$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under the author's supervision and steering, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\href}[2]{#2}


\begin{thebibliography}{10}
\setlength{\itemsep}{1.2pt plus 0.5pt minus 0.5pt}

\bibitem{ADVW2000}
Radjesvarane Alexandre, Laurent Desvillettes, C{\'e}dric Villani, and Bernt
  Wennberg, \emph{Entropy dissipation and long-range interactions}, Arch.
  Ration. Mech. Anal. \textbf{152} (2000), no.~4, 327--355.

\bibitem{AMUXY2010}
Radjesvarane Alexandre, Yoshinori Morimoto, Seiji Ukai, Chao-Jiang Xu, and Tong
  Yang, \emph{Regularizing effect and local existence for the non-cutoff
  {B}oltzmann equation}, Arch. Ration. Mech. Anal. \textbf{198} (2010), no.~1,
  39--123, arXiv:0909.1229.

\bibitem{AMUXY2011Hard}
\bysame, \emph{The {B}oltzmann equation without angular cutoff in the whole
  space: {II}, global existence for hard potential}, Anal. Appl. (Singap.)
  \textbf{9} (2011), no.~2, 113--134, arXiv:1005.0447.

\bibitem{AMUXY2011Qual}
\bysame, \emph{Boltzmann equation without angular cutoff in the whole space:
  qualitative properties of solutions}, Arch. Ration. Mech. Anal. \textbf{202}
  (2011), no.~2, 599--661, arXiv:1008.3442.

\bibitem{AMUXY2012Soft}
\bysame, \emph{The {B}oltzmann equation without angular cutoff in the whole
  space: {I}, global existence for soft potential}, J. Funct. Anal.
  \textbf{262} (2012), no.~3, 915--1010, arXiv:1007.0304.

\bibitem{Arsenio2012}
Diogo Ars{\'e}nio, \emph{From {B}oltzmann's equation to the incompressible
  {N}avier--{S}tokes--{F}ourier system with long-range interactions}, Arch.
  Ration. Mech. Anal. \textbf{206} (2012), no.~2, 367--488.

\bibitem{Ayi2017}
Nathalie Ayi, \emph{From {N}ewton's law to the linear {B}oltzmann equation
  without cut-off}, Comm. Math. Phys. \textbf{350} (2017), no.~3, 1219--1274.

\bibitem{CaoCarrapatoso2026}
Chuqi Cao and Kleber Carrapatoso, \emph{Hydrodynamic limit for the non-cutoff
  {B}oltzmann equation}, Ann. Inst. H. Poincar{\'e} C Anal. Non Lin{\'e}aire
  \textbf{43} (2026), no.~2, 417--482, arXiv:2304.06362.

\bibitem{Chaturvedi2021}
Sanchit Chaturvedi, \emph{Stability of vacuum for the {B}oltzmann equation with
  moderately soft potentials}, Ann. PDE \textbf{7} (2021), no.~2, Paper No.~15,
  104 pp., arXiv:2005.12257.

\bibitem{DHM2024}
Yu~Deng, Zaher Hani, and Xiao Ma, \emph{Long time derivation of the {B}oltzmann
  equation from hard sphere dynamics}, arXiv:2408.07818, 2024.

\bibitem{DHM2025}
\bysame, \emph{Hilbert's sixth problem: derivation of fluid equations via
  {B}oltzmann's kinetic theory}, arXiv:2503.01800, 2025.

\bibitem{DJW2026}
Yu~Deng, Ning Jiang, and Yulong Wu, \emph{Long time derivation of the
  {B}oltzmann equation from dynamics of short-range potentials},
  arXiv:2611.20208, 2026.

\bibitem{DesvillettesPulvirenti1999}
Laurent Desvillettes and Mario Pulvirenti, \emph{The linear {B}oltzmann
  equation for long-range forces: a derivation from particle systems}, Math.
  Models Methods Appl. Sci. \textbf{9} (1999), no.~8, 1123--1145.

\bibitem{DuanLiu2013}
Renjun Duan and Shuangqian Liu, \emph{The {V}lasov--{P}oisson--{B}oltzmann
  system without angular cutoff}, Comm. Math. Phys. \textbf{324} (2013),
  no.~1, 1--45, arXiv:1310.2726.

\bibitem{GSRT2013}
Isabelle Gallagher, Laure Saint-Raymond, and Benjamin Texier, \emph{From
  {N}ewton to {B}oltzmann: hard spheres and short-range potentials}, Zurich
  Lectures in Advanced Mathematics, European Mathematical Society (EMS),
  Z{\"u}rich, 2013.

\bibitem{Goel2027Coulomb}
Dave Goel, \emph{Newton's laws yield {L}andau's (1936) nonlinear {C}oulomb
  equation and fluid limits for {D}ebye-screened potentials}, preprint, January
  2, 2027, \url{https://hexagonmath.org/2701.02282}.

\bibitem{Goel2027NonCutoff}
\bysame, \emph{Hilbert's (1900) sixth problem ({B}oltzmann and
  {N}avier--{S}tokes--{F}ourier) is solved for inverse-power gases ($p > 2$)
  under diverging cutoffs}, preprint, January 3, 2027,
  \url{https://hexagonmath.org/2701.02384}.

\bibitem{Goel2027Euler}
\bysame, \emph{Hilbert's (1900) sixth problem: {N}ewton's laws yield
  large-amplitude compressible {E}uler flows for inverse-power gases},
  preprint, January 4, 2027, \url{https://mathpreprints.org/XQFRS.MLSHD}.

\bibitem{GolseSaintRaymond2004}
Fran{\c{c}}ois Golse and Laure Saint-Raymond, \emph{The {N}avier--{S}tokes
  limit of the {B}oltzmann equation for bounded collision kernels}, Invent.
  Math. \textbf{155} (2004), no.~1, 81--161.

\bibitem{Grad1963}
Harold Grad, \emph{Asymptotic theory of the {B}oltzmann equation, {II}},
  Rarefied Gas Dynamics, Vol.~I (Proc. 3rd Internat. Sympos., Palais de
  l'UNESCO, Paris, 1962), Academic Press, New York, 1963, pp.~26--59.

\bibitem{GressmanStrain2011}
Philip~T. Gressman and Robert~M. Strain, \emph{Global classical solutions of
  the {B}oltzmann equation without angular cut-off}, J. Amer. Math. Soc.
  \textbf{24} (2011), no.~3, 771--847, arXiv:1011.5441.

\bibitem{HeJiangZhou2020}
Ling-Bing He, Jin-Cheng Jiang, and Yu-Long Zhou, \emph{On the cutoff
  approximation for the {B}oltzmann equation with long-range interaction},
  J. Stat. Phys. \textbf{181} (2020), no.~5, 1817--1905.

\bibitem{HeYaoZhou2021}
Ling-Bing He, Zheng-An Yao, and Yu-Long Zhou, \emph{Asymptotic analysis of the
  {B}oltzmann equation with very soft potentials from angular cutoff to
  non-cutoff}, Commun. Math. Sci. \textbf{19} (2021), no.~2, 287--324.

\bibitem{HeZhou2018}
Ling-Bing He and Yu-Long Zhou, \emph{High order approximation for the
  {B}oltzmann equation without angular cutoff}, Kinet. Relat. Models
  \textbf{11} (2018), no.~3, 547--596, arXiv:1701.05697.

\bibitem{HeZhou2022}
\bysame, \emph{Asymptotic analysis of the linearized {B}oltzmann collision
  operator from angular cutoff to non-cutoff}, Ann. Inst. H. Poincar{\'e} C
  Anal. Non Lin{\'e}aire \textbf{39} (2022), no.~5, 1097--1178,
  arXiv:1805.02151.

\bibitem{HST2020}
Christopher Henderson, Stanley Snelson, and Andrei Tarfulea, \emph{Local
  well-posedness of the {B}oltzmann equation with polynomially decaying initial
  data}, Kinet. Relat. Models \textbf{13} (2020), no.~4, 837--867,
  arXiv:1910.07138.

\bibitem{HST2025}
\bysame, \emph{Classical solutions of the {B}oltzmann equation with irregular
  initial data}, Ann. Sci. {\'E}c. Norm. Sup{\'e}r. (4) \textbf{58} (2025),
  no.~1, 107--201, arXiv:2207.03497.

\bibitem{HW2022}
Christopher Henderson and Weinan Wang, \emph{Local well-posedness for the
  {B}oltzmann equation with very soft potential and polynomially decaying
  initial data}, SIAM J. Math. Anal. \textbf{54} (2022), no.~3, 2845--2875,
  arXiv:2106.09062.

\bibitem{Hilbert1900}
David Hilbert, \emph{Mathematische {P}robleme}, Nachr. K{\"o}nigl. Ges. Wiss.
  G{\"o}ttingen Math.-Phys. Kl. (1900), 253--297, English transl. by M.~W.
  Newson, Bull. Amer. Math. Soc. \textbf{8} (1902), no.~10, 437--479.

\bibitem{JiangLiu2019}
Jin-Cheng Jiang and Tai-Ping Liu, \emph{Boltzmann collision operator for the
  infinite range potential: a limit problem}, Ann. Inst. H. Poincar{\'e} C
  Anal. Non Lin{\'e}aire \textbf{36} (2019), no.~6, 1639--1677.

\bibitem{JXZ2018}
Ning Jiang, Chao-Jiang Xu, and Huijiang Zhao, \emph{Incompressible
  {N}avier--{S}tokes--{F}ourier limit from the {B}oltzmann equation: classical
  solutions}, Indiana Univ. Math. J. \textbf{67} (2018), no.~5, 1817--1855,
  arXiv:1401.6374.

\bibitem{King1975}
Francis King, \emph{{BBGKY} hierarchy for positive potentials}, Ph.D. thesis,
  University of California, Berkeley, 1975.

\bibitem{Lanford1975}
Oscar~E. Lanford, III, \emph{Time evolution of large classical systems},
  Dynamical Systems, Theory and Applications, Lecture Notes in Phys., vol.~38,
  Springer, Berlin, 1975, pp.~1--111.

\bibitem{LeBihan2026}
Corentin Le~Bihan, \emph{Long-time validity of the linearized {B}oltzmann
  uncut-off and the linearized {L}andau equations from the {N}ewton law},
  Comm. Pure Appl. Math. \textbf{79} (2026), no.~7, 1673--1745,
  arXiv:2408.03597.

\bibitem{Maxwell1867}
James~Clerk Maxwell, \emph{On the dynamical theory of gases}, Philos. Trans.
  Roy. Soc. London \textbf{157} (1867), 49--88.

\bibitem{NVW2021}
Alessia Nota, Juan~J.~L. Vel{\'a}zquez, and Raphael Winter, \emph{Interacting
  particle systems with long-range interactions: scaling limits and kinetic
  equations}, Atti Accad. Naz. Lincei Rend. Lincei Mat. Appl. \textbf{32}
  (2021), no.~2, 335--377, arXiv:2003.11605.

\bibitem{OpenAI2026}
{OpenAI}, \emph{The {B}oltzmann--{G}rad limit for stable radial potentials on
  regular kinetic intervals}, OpenAI Math Release preprint, No.~364, September
  23, 2026.

\bibitem{PSS2014}
Mario Pulvirenti, Chiara Saffirio, and Sergio Simonella, \emph{On the validity
  of the {B}oltzmann equation for short range potentials}, Rev. Math. Phys.
  \textbf{26} (2014), no.~2, 1450001, 64 pp.

\bibitem{SaintRaymond2009}
Laure Saint-Raymond, \emph{Hydrodynamic limits of the {B}oltzmann equation},
  Lecture Notes in Mathematics, vol.~1971, Springer, Berlin, 2009.

\bibitem{Spohn1991}
Herbert Spohn, \emph{Large scale dynamics of interacting particles}, Texts and
  Monographs in Physics, Springer-Verlag, Berlin, 1991.

\bibitem{Strain2012}
Robert~M. Strain, \emph{Optimal time decay of the non cut-off {B}oltzmann
  equation in the whole space}, Kinet. Relat. Models \textbf{5} (2012), no.~3,
  583--613, arXiv:1011.5561.

\bibitem{Villani2002}
C{\'e}dric Villani, \emph{A review of mathematical topics in collisional
  kinetic theory}, Handbook of Mathematical Fluid Dynamics, Vol.~I,
  North-Holland, Amsterdam, 2002, pp.~71--305.

\bibitem{XuZhouLi2026}
Yuan Xu, Fujun Zhou, and Yongsheng Li, \emph{Diffusive limit of the
  {V}lasov--{P}oisson--{B}oltzmann system without angular cutoff}, Kinet. Relat.
  Models \textbf{20} (2026), 105--164, arXiv:2312.16588.

\end{thebibliography}
\end{document}